\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\def\paperTitle{Bounded Gaps Between Primes: An Upper Bound of 16,158 for $H_2$}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}. The authors would like to thank Eleanor M. Song and Lichen Zhang for very helpful discussions.}
\and Song Yue
}

\newcommand{\ind}{\mathbf 1}

\renewcommand{\d}{\mathrm{d}} 
\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\tr}{tr}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{December 25, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
Let $p_n$ denote the $n$th prime and define $H_2:=\liminf_{n\to\infty}(p_{n+2}-p_n)$.
Maynard~\cite{m15} proved that $H_2$ is finite.
Polymath~\cite{p14} obtained the bound $H_2\le398130$.
Stadlmann~\cite[v1]{s23} lowered this bound to $396516$ and then to $396504$ in~\cite[v2]{s23}.
Roeling~\cite{r26} proved that $H_2\le33118$, and Lewulis~\cite{l26} proved that $H_2\le31140$.
Kapila~\cite[v1]{k26} obtained $H_2\le20370$ and improved the bound to $19844$ in~\cite[v2]{k26}. 
Song and Yue~\cite{sy26_h2_16192} proved $H_2\le16192$.
In this paper, we prove that $H_2\le16158$, so there are infinitely many triples of consecutive primes with span at most $16158$.
\end{abstract}

\newpage

\section{Introduction}

What is the least integer $D$ for which $[x,x+D]$ contains at least three primes for infinitely many positive integers $x$?
Let $p_n$ denote the $n$th prime and let $g_n:=p_{n+1}-p_n$ be the $n$th prime gap.
For each integer $m\ge1$, set
\[
H_m:=\liminf_{n\to\infty}(p_{n+m}-p_n).
\]
The answer to our question is $H_2$.
For a single gap, $H_1\le D$ means that $g_n\le D$ for infinitely many $n$.
For three consecutive primes, the span is the sum of two successive gaps,
\[
p_{n+2}-p_n=g_n+g_{n+1}.
\]
Thus $H_2\le D$ means that $g_n+g_{n+1}\le D$ for infinitely many $n$.
For example, the triples $(101,103,107)$ and $(137,139,149)$ both start with a gap of $2$.
Their second gaps are $4$ and $10$, so their spans are $6$ and $12$, respectively.

For a fixed $D$, only finitely many ordered pairs of positive integers have sum at most $D$, and all prime gaps after the first are even.
Consequently, $H_2\le D$ is equivalent to the existence of fixed positive even integers $a$ and $b$ with $a+b\le D$ such that
\[
p_{n+1}-p_n=a \qquad\text{and}\qquad p_{n+2}-p_{n+1}=b
\]
for infinitely many $n$.

Three primes greater than $3$ have span at least $6$, since one of $p,p+2,p+4$ is divisible by $3$.
For span $6$, the two possible patterns are
\[
(p,p+2,p+6) \qquad\text{and}\qquad (p,p+4,p+6).
\]
The overlapping triples $(101,103,107)$ and $(103,107,109)$ realize these two patterns.
An increasing tuple of integers is admissible if it omits at least one residue class modulo every prime.
Both $(0,2,6)$ and $(0,4,6)$ are admissible, whereas $(0,2,4)$ occupies every residue class modulo $3$.
The prime tuples conjecture of Hardy and Littlewood~\cite{hl23} predicts infinitely many occurrences of each of the two admissible patterns and hence $H_1=2$ and $H_2=6$.

How small can $p_{n+m}-p_n$ be relative to $\log p_n$?
Goldston, Pintz, and Y{\i}ld{\i}r{\i}m~\cite{gpy09} proved that for every integer $m\ge1$,
\[
\liminf_{n\to\infty}\frac{p_{n+m}-p_n}{\log p_n}\le(\sqrt{m}-1)^2,
\]
so the upper bounds for this limit inferior are $0$ for pairs and $3-2\sqrt{2}$ for triples.
Even for pairs, a bound of the form $p_{n+1}-p_n\le\varepsilon\log p_n$ allows the gap to grow with $n$ for any fixed $\varepsilon>0$.
Can the span itself stay bounded along an infinite subsequence?

Zhang~\cite{z14} proved $H_1<7\times10^7$.
Maynard~\cite{m15} proved $H_1\le600$ and showed that $H_m$ is finite for every fixed $m\ge1$, including $m=2$.
Polymath~\cite{p14} obtained $H_1\le246$ and $H_2\le398{,}130$.

Song and Yue~\cite{sy26_236} proved that infinitely many pairs of consecutive primes differ by at most $236$.
In~\cite{sy26_176}, they lowered the upper bound for $H_1$ to $176$.
Their next paper~\cite{sy26_168} gave $H_1\le168$.
Song and Yue~\cite{sy26_162} then proved $H_1\le162$.
In~\cite{sy26_158}, they reduced the bound to $158$.
Song and Yue~\cite{sy26_156} obtained $H_1\le156$.
Song and Yue~\cite{sy26_152} gives $H_1\le152$.

For triples of consecutive primes, Stadlmann~\cite[v1]{s23} obtained $H_2\le396{,}516$ and improved this bound to $396{,}504$ in~\cite[v2]{s23}.
Roeling~\cite{r26} obtained $H_2\le33{,}118$.
Lewulis~\cite{l26} proved $H_2\le31{,}140$.
Kapila~\cite[v1]{k26} reported $H_2\le20{,}370$ and sharpened the bound to $19{,}844$ in~\cite[v2]{k26}.
Song and Yue~\cite{sy26_h2_16192} proved that infinitely many triples of consecutive primes have span at most $16{,}192$.

\subsection{Our Results}

We state our result as follows.

\begin{theorem}[Informal version of Theorem~\ref{thm:span_of_three_primes}]
\label{thm:main_result}
Every admissible $1919$-tuple has infinitely many translates containing at least three primes.
We also have $H_2\le16158$.
\end{theorem}

We improved Song and Yue~\cite{sy26_h2_16192} of the upper bound for $H_2$ from $16{,}192$ to $16{,}158$.

\begin{table}[!ht]
\centering
\begin{tabular}{|l|l|l|l|}
\hline
Year & Authors & Reference & $H_2\le$ \\
\hline
2013 & Maynard & \cite[Theorem~1.1]{m15} & Finite \\
2014 & Polymath & \cite[Theorem~4(ii)]{p14} & $398{,}130$ \\
2023 & Stadlmann & \cite[v1, Corollary~1]{s23} & $396{,}516$ \\
2023 & Stadlmann & \cite[v2, Corollary~1]{s23} & $396{,}504$ \\
2026 & Roeling & \cite[Section~5.30]{r26} & $33{,}118$ \\
2026 & Lewulis & \cite[Theorem~2]{l26} & $31{,}140$ \\
2026 & Kapila & \cite[v1, Theorem~1.1]{k26} & $20{,}370$ \\
2026 & Kapila & \cite[v2, Theorem~1.1]{k26} & $19{,}844$ \\
2026 & Song, Yue & \cite[Theorem~1.1]{sy26_h2_16192} & $16{,}192$ \\
\hline
2026 & This work & Theorem~\ref{thm:main_result} & $16{,}158$ \\
\hline
\end{tabular}
\caption{Upper bounds for the limit inferior $H_2$ of the spans of three consecutive primes.}
\label{tab:h2_upper_bounds}
\end{table}

\section{Preliminary}\label{sec:preliminaries}
\subsection{The product measure and the marginal integrals}

\begin{definition}\label{def:parameters}
Fix $k:=1941$ and put $b:=k-1$, $\sigma:=1$ and $\lambda:=0.2713925$.
For a nonnegative vector $t$, put $S(t):=\sum_i t_i$.
\end{definition}

\begin{definition}\label{def:types}
Call $\epsilon_i\in\{0,\ldots,13\}$ the type of position $i$ for $1\le i\le k$.
Put
\[
 \mathcal J_r:=\{i:\epsilon_i=r\},\qquad
 k_r:=|\mathcal J_r|,\qquad
 \ell^*:=(k_0,\ldots,k_{13}).
\]
We specify the types in Definition~\ref{def:end_types}.
\end{definition}

\begin{definition}\label{def:type_constants}
For each type $0\le r\le13$ in Definition~\ref{def:types}, use $\mathsf U$ from Definition~\ref{def:seed} to set
\[
 c_r:=\frac{1940\,\mathsf U_{14}(14r)}{1931\cdot100000}.
\]
\end{definition}

\begin{definition}\label{def:factor}
Put $T:=3400/8192$ and $\delta_0:=9/50$.
With $b$ and $c_r$ from Definitions~\ref{def:parameters} and~\ref{def:type_constants}, put $g^{(r)}(t):=\ind_{[0,T]}(t)/(c_r+bt)$ for $0\le r\le13$ and $t\ge0$.
Set $Z_*(u):=(1+\delta_0)u/(\delta_0 T+u)$.
\end{definition}

\begin{definition}\label{def:integers}
Put $T_0(x):=1$, $T_1(x):=x$ and $T_{r+1}(x):=2xT_r(x)-T_{r-1}(x)$ for $r\ge1$.
For $0\le v<31$ use the integers $s_v,B_{v,p},C_{v,r}$ in Subsection~\ref{sec:trial_coefficients}.
Set
\[
 \psi_v(z):=1+2^{-26}z\sum_{p=0}^{10} B_{v,p} T_p(2z-1),\qquad
 Y_v(t):=2^{-s_v}\prod_i\psi_v(Z_*(t_i)).
\]
The product is over the positions present in $t$.
\end{definition}

\begin{definition}\label{def:height_coefficients}
For $1\le i\le11$ put $\widehat a_i:=\mathsf S_{35}(420+35(i-1))$ with $\mathsf S$ from Definition~\ref{def:seed}.
\end{definition}

\begin{definition}\label{def:height_powers}
For $1\le s\le8$ put
\[
 \zeta_s:=2^{(32-17s)/20},\qquad
 \widehat b_s:=\lfloor 10^{10}\exp(-\zeta_s)+1/2\rfloor .
\]
Set $w_{s,0}:=1$ and $w_{s,l+1}:=10^{-10}\lfloor\widehat b_s w_{s,l}+1/2\rfloor$ for $0\le l<4095$.
\end{definition}

\begin{definition}\label{def:height_multiplier}
For $0\le j<4096$ put $x_j:=(11j-40950)/(40950-9j)$.
With Definitions~\ref{def:height_coefficients} and~\ref{def:height_powers} set
\[
 \kappa_j:=10^{-7}\lfloor 10^7+10^{-3}(
 \sum_{r=1}^3\widehat a_r T_r(x_j)+\sum_{s=1}^8\widehat a_{3+s}w_{s,4095-j})+1/2\rfloor.
\]
\end{definition}

\begin{definition}\label{def:height_values}
For $0\le j<4096$ and $0\le v<31$ use Definitions~\ref{def:integers} and~\ref{def:height_multiplier} to set
\[
 h_{j,v}:=2^{-57}\sum_{r=0}^{26} C_{v,r}\lfloor 2^{32}\kappa_j T_r(x_j)+1/2\rfloor.
\]
\end{definition}

\begin{definition}\label{def:heights}
Set $e_j:=(4096+j)/8192$ for $0\le j\le4096$.
With $h_{j,v}$ from Definition~\ref{def:height_values} put
\[
 H_v(s):=\sum_{j=0}^{4095} h_{j,v}\ind_{(e_j,e_{j+1}]}(s),\qquad
 D(t):=\sum_{v=0}^{30} H_v(S(t))Y_v(t).
\]
\end{definition}

\begin{definition}\label{def:edge_pairs}
We use a sieve for narrow admissible tuples as in Sutherland~\cite{s13}.
Let $p_j$ denote the $j$th prime and put $Q:=\prod_{j=2}^{47}p_j$.
With $\mathsf U$ from Definition~\ref{def:seed} put
\[
 \mathcal B:=\{(\mathsf U_{10}(820+20j),\mathsf U_{10}(830+20j)):j\in\mathbb Z,\ 0\le j<9\}.
\]
Set
\[
 \mathcal S_{47}:=\{u\in[401,8647]\cap\mathbb Z:\gcd(u,Q)=1,\
 u\not\equiv b\bmod p\ \text{for all }(p,b)\in\mathcal B\}.
\]
For $48\le j\le295$ and $b\in\mathbb Z$ put
\[
 N_j(b):=\#\{u\in\mathcal S_{j-1}:u\equiv b\bmod p_j\},\qquad
 h_j:=\min_{0\le b<p_j}N_j(b).
\]
If $h_j=0$ put $\mathcal S_j:=\mathcal S_{j-1}$. Otherwise put
\[
 x_j:=\min\{u\in\mathcal S_{j-1}:N_j(u)=h_j\},\qquad
 \mathcal S_j:=\{u\in\mathcal S_{j-1}:u\not\equiv x_j\bmod p_j\}.
\]
Thus if all classes occur, we delete a smallest class, breaking ties by its least member.
For instance $p_{48}=223$, $h_{48}=3$ and $\mathcal S_{47}\setminus\mathcal S_{48}=\{3662,5669,6338\}$.
We have $|\mathcal S_{47}|=1990$ and $\mathcal S_{94}=\mathcal S_{295}$ with $1941$ elements.
Write these as $\xi_1<\cdots<\xi_k$ and put
\[
 \mathcal P_0:=\{(i,l):1\le i<l\le k,\ \xi_l-\xi_i>8079\}.
\]
\end{definition}

\begin{definition}\label{def:end_types}
For the pairs in Definition~\ref{def:edge_pairs} set
\[
 d_i^+:=\#\{l:(i,l)\in\mathcal P_0\},\qquad
 d_i^-:=\#\{l:(l,i)\in\mathcal P_0\}.
\]
For an integer $d\ge0$ put
\[
\begin{aligned}
 \rho_+(d)&:=\min\{13,\lfloor 2d/5\rfloor+\ind_{(20,\infty)}(d)\},\\
 \rho_-(d)&:=\max\{0,\lfloor(2d-4)/7\rfloor,\lfloor(9d-50)/20\rfloor\}.
\end{aligned}
\]
Take $\epsilon_i:=\rho_+(d_i^+)+\rho_-(d_i^-)$ in Definition~\ref{def:types}.
Only the first $33$ positions have $d_i^+>0$ and only the last $35$ have $d_i^->0$.
The largest values of $d_i^+$ and $d_i^-$ are $35$ and $33$, respectively.
Thus $0\le\epsilon_i\le13$. Counting the types gives $k_0=1889$ and $\min_r k_r=2$.
\end{definition}

\begin{definition}\label{def:edge_parameters}
Put $\gamma:=266/8$. For $0\le r\le13$ use Definition~\ref{def:seed} to set
\[
 \alpha_r:=\mathsf U_7(200+7r),\qquad \lambda_r^*:=\mathsf U_8(300+8r).
\]
\end{definition}

\begin{definition}\label{def:edge_variables}
With Definitions~\ref{def:end_types} and~\ref{def:edge_parameters} set $\eta_i:=\alpha_{\epsilon_i}/1000$ and
\[
 X^{(r)}(u):=\lambda^*_r P(Z_*(u)),\qquad
 P(z):=\frac{156z-352z^2+400z^3-192z^4}{12500}.
\]
\end{definition}

\begin{definition}\label{def:edges}
With $\mathcal P_0$ from Definition~\ref{def:edge_pairs} and $X_i:=X^{(\epsilon_i)}(t_i)$ from Definition~\ref{def:edge_variables}, put
\[
 R(t):=\sum_{(i,l)\in\mathcal P_0}X_i X_l-\sum_{i=1}^k\eta_i X_i.
\]
\end{definition}

\begin{definition}\label{def:trial}
For $t\in[0,\infty)^k$ use Definitions~\ref{def:heights} and~\ref{def:edges} to set
\[
 F_0(t):=(1-\gamma R(t))D(t)\prod_{i=1}^k g^{(\epsilon_i)}(t_i).
\]
\end{definition}

\begin{definition}\label{def:bands}
Put $m_*:=4060$ and $t_j:=(61476+j)/65536$ for $0\le j\le m_*$.
Set $I_0:=[0,t_0]$ and $I_j:=(t_{j-1},t_j]$ for $1\le j\le m_*$.
\end{definition}

\begin{definition}\label{def:quotient}
For real $U\in L^2([0,\infty)^k)$ of bounded support, put $I(U):=\int U^2$ and let $M_iU$ denote integration in coordinate $i$ over $[0,\infty)$.
For $I(F_0)>0$ and $0\le j\le m_*$, put
$Q_j:=\sum_{i=1}^k\int_{S(t)\in I_j}(M_i F_0(t))^2\,\d t/I(F_0)$.
\end{definition}

\begin{definition}\label{def:law}
For $g^{(r)}$ in Definition~\ref{def:factor}, put $m_{2,r}:=\int_0^T (g^{(r)})^2$ and $f^{(r)}:=(g^{(r)})^2/m_{2,r}$.
For a vector $\ell:=(\ell_0,\ldots,\ell_{13})$ of nonnegative integers put $n:=\sum_{r=0}^{13}\ell_r$.
Let $\E_\ell$ denote expectation for $n$ independent coordinates of which $\ell_r$ have density $f^{(r)}$ for each $r$.
Write $e^{(r)}$ for the unit vector in position $r$ with indices starting at zero.
For $0\le w\le T$ and integers $0\le p\le15$, set $J_{r,p}(w):=\int_0^w Z_*(u)^p g^{(r)}(u)\,\d u$.
For one type at a time we write $c,g,f,m_2,J_p$ for $c_r,g^{(r)},f^{(r)},m_{2,r},J_{r,p}$, respectively.
\end{definition}

\begin{definition}\label{def:moments}
For a set of omitted positions put $U:=R(t)$ with the corresponding $X_i$ set to zero.
For each omitted position $i$ put $V_i:=\sum_{j\in N_i}X_j-\eta_i$, where $N_i$ consists of its remaining neighbours in $\mathcal P_0$.
For a single omitted position $i$ put $V:=V_i$, so $R=U+X_i V$.
Put $P_{v,\tau}^{(r)}(u):=\psi_v(Z_*(u))X^{(r)}(u)^\tau$ for $\tau=0,1$.
For $\epsilon_i=r$ put
\[
 M^{(r)}_{v,\tau}(s):=\int_0^T H_v(s+u)P_{v,\tau}^{(r)}(u)g^{(r)}(u)\,\d u.
\]
On the remaining variables $t$ put
\[
 \mathcal M_i:=\sum_v Y_v(t)((1-\gamma U)M^{(r)}_{v,0}(S(t))-\gamma V M^{(r)}_{v,1}(S(t))).
\]
Define
\[
 D_0^*:=\E_{\ell^*}[(1-\gamma R)^2D(t)^2],\quad
 N_{j,r}:=\frac1{k_r}\sum_{i\in\mathcal J_r}
 \E_{\ell^*-e^{(r)}}[\ind_{S\in I_j}\mathcal M_i^2].
\]
Here $0\le j\le m_*$ and $k_r>0$. In each expectation the variables retain their position labels.
\end{definition}

\begin{lemma}\label{lem:reduction}
If $D_0^*>0$, then
\[
 I(F_0)=D_0^*\prod_{r=0}^{13}m_{2,r}^{k_r},\qquad Q_j=\sum_{r:k_r>0}\frac{k_r N_{j,r}}{m_{2,r}D_0^*}.
\]
\end{lemma}
\begin{proof}
In Definition~\ref{def:trial}, replacing each $(g^{(r)})^2$ by $m_{2,r}f^{(r)}$ gives the first equality.
Fix $i$ with $\epsilon_i=r$.
Insertion of $u$ adds $u$ to $S$ and multiplies $Y_v$ by $\psi_v(Z_*(u))$.
Since $R=U+X^{(r)}(u)V$, integration gives $M_iF_0(t)=\mathcal M_i\prod_{a\ne i}g^{(\epsilon_a)}(t_a)$.
Summing the squared integrals over $S\in I_j$ and $i\in\mathcal J_r$ gives
$k_r N_{j,r}(\prod_{u=0}^{13} m_{2,u}^{k_u})/m_{2,r}$.
Sum over $r$ and divide by $I(F_0)$.
\end{proof}

\subsection{Transforms and tail estimates}

\begin{definition}\label{def:weighted}
Set $\mathcal C:=\{(v,w):0\le v\le w<31\}$.
For $\alpha=(v,w)\in\mathcal C$ put $Y_\alpha:=Y_vY_w$.
Use the law of Definition~\ref{def:law} with $\ell=\ell^*$ or $\ell=\ell^*-e^{(r)}$ for $k_r>0$.
Orient each pair of $\mathcal P_0$ by increasing type, breaking ties by increasing index.
Let $\mathcal P_{(a,r)}$ consist of the resulting pairs $(i,l)$ with $(\epsilon_i,\epsilon_l)=(a,r)$.
Put
\[
 G(x,y):=\sum_{(i,l)\in\mathcal P_0}
 x^{\min(\epsilon_i,\epsilon_l)}y^{\max(\epsilon_i,\epsilon_l)}.
\]
For $0\le a\le r\le13$ set
\[
 n_{(a,r)}:=[x^ay^r]G(x,y),\qquad
 \mathcal R:=\{(a,r):0\le a\le r\le13,\ n_{(a,r)}>0\}
\]
with $\mathcal R$ in lexicographic order.
Each pair contributes its monomial once, so $n_\omega=|\mathcal P_\omega|$.
For instance $G(0,y)=4y^{11}+10y^{12}+27y^{13}$.
Counting over the first $33$ positions gives
\[
 |\mathcal R|=68,\qquad G(1,1)=470,\qquad
 \sum_{\omega\in\mathcal R}n_\omega^2=4438.
\]
For $\omega=(a,r)$ and $(i,l)\in\mathcal P_\omega$ omit $i,l$ and use
$\ell:=\ell^{(a,r)}:=\ell^*-e^{(a)}-e^{(r)}$.
Put $V:=V_i$ and $W:=V_l$ as in Definition~\ref{def:moments}.
Then $R=U+X_i V+X_l W+X_i X_l$, with $U$ as in Definition~\ref{def:moments}.
\end{definition}

\begin{definition}\label{def:weights_extra}
Use the following ordered lists of monomials $\theta$.
With no omission take $1,R,R^2$.
With one omission take $1,U,V,U^2,UV,V^2$.
With two omissions append $W,UW,W^2,VW$ to this last list.
\end{definition}

\begin{definition}\label{def:omission_average}
For each list in Definition~\ref{def:weights_extra}, let $\E_\ell^\circ$ denote expectation under the product law, averaging uniformly over the omitted position in $\mathcal J_r$ or the omitted pair in $\mathcal P_\omega$ when applicable.
In quantities indexed by $n$ we suppress $\ell$, $\theta$ and the omission class when understood.
\end{definition}

\begin{definition}\label{def:transforms}
For $z\in\mathbb C$ and integers $0\le j\le30$, set $\mu_j(z):=\int_0^TZ_*(t)^j e^{zt}f(t)\,\d t$ using Definition~\ref{def:law}.
Write $\mu_{r,j}$ for $\mu_j$ with $f=f^{(r)}$.
For $\alpha=(v,w)$ in Definition~\ref{def:weighted} use Definition~\ref{def:omission_average} to set
\[
 \Phi_{\alpha,n}(z):=\E_\ell^\circ[\theta Y_\alpha(t)e^{zS(t)}],\qquad
 b_{\alpha,p}:=[u^p](\psi_v(u)\psi_w(u)).
\]
For a remaining position $i$ and $0\le l\le2$ set
\[
 G_{i,l}:=\sum_{p=0}^{22} b_{\alpha,p}
 \sum_{j=0}^{4l}([u^j](\lambda^*_{\epsilon_i}P(u))^l)\mu_{\epsilon_i,p+j}(z).
\]
\end{definition}

\begin{lemma}\label{lem:moment_transform}
For each omission write $\theta=\sum_h c_h\prod_i X_i^{h_i}$ over the remaining positions.
Then $\Phi_{\alpha,n}(z)$ is the average over omissions of
\[
 2^{-s_v-s_w}\sum_h c_h\prod_i G_{i,h_i}.
\]
\end{lemma}
\begin{proof}
We have $h_i\le2$ and $\sum_i h_i\le4$ by Definition~\ref{def:weights_extra}.
The integral of $\psi_v(Z_*(t_i))\psi_w(Z_*(t_i))X_i^l e^{zt_i}$ against $f^{(\epsilon_i)}$ is $G_{i,l}$ by polynomial multiplication.
Independence gives the formula.

We give the evaluation when every $G_{i,0}$ is nonzero.
Put
\[
 G:=\prod_i G_{i,0},\qquad x_i:=G_{i,1}/G_{i,0},\qquad
 h_i:=G_{i,2}/G_{i,0}-x_i^2 .
\]
After removing $G$, a monomial has value obtained by replacing $X_i$ by $x_i$ and $X_i^2$ by $x_i^2+h_i$.
Denote this linear operation by $\mathcal L$.

Let $E'$ consist of the edges remaining in $\mathcal P_0$, and let $N_i$ be the remaining neighbours of $i$.
Put $\gamma_i:=\sum_{j\in N_i}x_j-\eta_i$ for any position $i$.
With $U=R$ if there is no omission, we have
\[
 \begin{aligned}
 \mathcal L(U)&=\sum_{(i,l)\in E'} x_i x_l-\sum_{i\ {\rm remaining}}\eta_i x_i,\\
 \mathcal L(U^2)&=\mathcal L(U)^2+\sum_{i\ {\rm remaining}} h_i \gamma_i^2+\sum_{(i,l)\in E'}h_i h_l.
\end{aligned}
\]
For an omitted position $i$ we have
\[
\begin{aligned}
 \mathcal L(V_i)&=\gamma_i,\qquad
 \mathcal L(V_i^2)=\gamma_i^2+\sum_{j\in N_i}h_j,\\
 \mathcal L(U V_i)&=\mathcal L(U)\gamma_i+\sum_{j\in N_i}h_j \gamma_j .
\end{aligned}
\]
For two omitted positions $i,l$ we have $\mathcal L(V_i V_l)=\gamma_i \gamma_l$ since their neighbour sets are disjoint.
Indeed, writing $X_j=x_j+(X_j-x_j)$, a term linear in a centered variable has value zero and its square contributes $h_j$.
In the square of $U$ the centered linear terms have coefficients $\gamma_j$ and the centered quadratic terms are indexed by $E'$.
This gives the displayed formulas. Multiplying by $2^{-s_v-s_w}G$ and averaging gives the desired transform.
\end{proof}

\begin{definition}\label{def:small_coordinates}
For the remaining coordinates in Definition~\ref{def:weighted} and $0\le w\le T$ put
$Y(w):=\sum_{i:t_i<w}t_i$.
\end{definition}

\begin{lemma}[Temme~{\cite[Section~3.5(v)]{t26}}]\label{lem:quadrature}
On any interval of length $L>0$, the $48$-point Gauss--Legendre rule is exact through degree $95$ and has positive weights summing to $L$.
\end{lemma}

\subsection{Admissible tuples and Selberg sums}

\begin{definition}\label{def:admissible}
An increasing integer tuple is admissible if it misses a residue class modulo every prime.
Fix an admissible $k$-tuple $\mathcal H:=(a_1,\ldots,a_k)$ with $k$ as in Definition~\ref{def:parameters}.
Write $\mathrm{DHL}[k,3]$ for the assertion that every such tuple has infinitely many translates containing at least three primes.
\end{definition}

\begin{definition}\label{def:scale}
For real $X$ tending to infinity, set $W_X:=\prod_{p\le\log\log\log X}p$ over primes,
$\xi_X:=\varphi(W_X)\log X/W_X$ and $D_X:=X/(W_X\xi_X^k)$.
Here $\varphi$ is Euler's totient and $\log_X t:=\log t/\log X$ for $t>0$.
\end{definition}

\begin{definition}\label{def:progression}
For $\mathcal H$ and $W_X$ from Definitions~\ref{def:admissible} and~\ref{def:scale}, choose $\nu_X$ modulo $W_X$ with $(\nu_X+a_i,W_X)=1$ for all $i$.
Put $\mathcal N_X:=\{n\in\mathbb Z:X\le n<2X,\ n\equiv\nu_X\bmod W_X\}$.
\end{definition}

\begin{lemma}\label{lem:scale_growth}
A class as in Definition~\ref{def:progression} exists and $W_X=(\log\log X)^{1+o(1)}$.
For fixed $u>0$, the number of primes in $[X^u,X^{2u}]$ tends to infinity.
\end{lemma}
\begin{proof}
For each $p\mid W_X$ choose the negative of a missing residue of $\mathcal H$ and combine the choices by the Chinese remainder theorem.
The prime number theorem gives $\sum_{p\le y}\log p\sim y$ and $\#\{p\le y\}\sim y/\log y$ as $y\to\infty$.
Setting $y:=\log\log\log X$ in the first estimate and exponentiating gives the asserted size of $W_X$.
Subtracting the two prime counts at $X^{2u}$ and $X^u$ gives an asymptotic of $X^{2u}/(2u\log X)$, which tends to infinity.
\end{proof}

\begin{definition}\label{def:selberg_factors}
For a real smooth compactly supported function $H$ on $[0,\infty)$ and positive integers $d,m$, set
$a_{H,X}(d):=\mu(d)H(\log_X d)$ and $\Lambda_{H,X}(m):=\sum_{d\mid m}a_{H,X}(d)$,
where $\mu$ is the M\"obius function.
\end{definition}

\begin{definition}\label{def:pairing}
Fix an integer $r\ge1$ and functions $F_j,G_j$ as in Definition~\ref{def:selberg_factors} supported in $[0,s_j],[0,t_j]$, respectively, for $1\le j\le r$.
Put $c_r:=\prod_{j=1}^r\int_0^\infty F'_j(u)G'_j(u)\,\d u$.
\end{definition}

\begin{lemma}[Polymath~{\cite[Theorem~20(i)]{p14}}]\label{lem:selberg_mass}
In Definitions~\ref{def:progression} and~\ref{def:pairing}, if $r=k$ and $\sum_j(s_j+t_j)<1$, then
\[
 \sum_{n\in\mathcal N_X}\prod_{j=1}^k
 \Lambda_{F_j,X}(n+a_j)\Lambda_{G_j,X}(n+a_j)
 =D_X(c_k+o(1)).
\]
\end{lemma}

\begin{definition}\label{def:coprime_sum}
For $d,e\in\mathbb N^r$, write $l_j:=[d_j,e_j]$ for the least common multiple of $d_j,e_j$.
A star on the sum over $d,e$ requires the $l_j$ to be pairwise coprime and each coprime to $W_X$ from Definition~\ref{def:scale}.
\end{definition}

\begin{lemma}[Polymath~{\cite[Lemma~30]{p14}}]\label{lem:selberg_totient}
For the functions in Definition~\ref{def:pairing}, the sum of Definition~\ref{def:coprime_sum} satisfies
\[
 \sum_{d,e\in\mathbb N^r}^{*}
 \prod_{j=1}^r\frac{a_{F_j,X}(d_j)a_{G_j,X}(e_j)}{\varphi(l_j)}
 =\xi_X^{-r}(c_r+o(1)).
\]
\end{lemma}

\begin{lemma}\label{lem:box_density}
For $n\in\{b,k\}$, on any bounded box in $[0,\infty)^n$ with positive side lengths, finite sums of products of smooth one-variable functions supported in the respective sides are dense in $L^2$.
\end{lemma}
\begin{proof}
Finite linear combinations of rectangle indicators are dense on the box.
Approximate each interval indicator by smooth functions between $0$ and $1$ supported in its interior and converging pointwise there to $1$.
Their products converge in $L^2$ to the rectangle indicator by dominated convergence.
\end{proof}

\subsection{Distribution estimates}

\begin{lemma}[Alp\"oge~\cite{alp26}, Slijep\v{c}evi\'c~{\cite[Theorem~1.1]{sli26}}, Sutherland~{\cite[Item~3]{s26}}]\label{lem:dirichlet}
For every Dirichlet character $\chi$ modulo an integer $q\ge1$, we have $L(s,\chi)\ne0$ for $\Re s>1/2$, except at the pole $s=1$ when $\chi$ is principal.
\end{lemma}

\begin{definition}\label{def:lists}
In a possibly empty list of primes, count lengths $\log_X p$ with multiplicity as in Definition~\ref{def:scale}. Write $v$ for the total and $A(y)$ for the sum of lengths at least $y$.
Call the list extended if all lengths are at most $0.15$, $v\le0.2852$, $A(0.057)\le0.1869$ and
$A(y)+1.5y\le\max(v,0.23977,0.21479+y)$ for $10^{-9}\le y<0.057$.
\end{definition}

\begin{definition}\label{def:moduli}
For $d\in[0.52497,0.5704]$ let $\mathcal Q^*(d)$ consist of all squarefree divisors of $W_Xd_1d_2$, where $d_1,d_2$ are the products of two extended lists of Definition~\ref{def:lists} with combined length at most $d$, as in Song and Yue~\cite[Definitions~4.42--4.44, 4.112 and~4.136]{sy26_158}.
\end{definition}

\begin{definition}\label{def:discrepancy}
For a finitely supported function $f$ on the integers, let $\Delta_q(f,a)$ be the sum of $f$ on the unit class $a\bmod q$ minus the mean of these sums over all unit classes modulo $q$.
Write $\tau(q)$ for the divisor count.
\end{definition}

\begin{definition}\label{def:unit_lists}
For a fixed integer $C\ge1$ choose at most $C$ units modulo each prime $p$, using the same choices for all moduli.
For squarefree $q$, let $\mathcal A(q)$ consist of the classes reducing to those choices at every $p\mid q$.
An empty maximum is zero.
\end{definition}

\begin{definition}\label{def:distribution}
Write $f\in\mathcal E_C(d)$ if for all fixed $D,A>0$, uniformly in the choices of Definition~\ref{def:unit_lists},
$\sum_{q\in\mathcal Q^*(d)}\tau(q)^D\max_{a\in\mathcal A(q)}|\Delta_q(f,a)|\ll_{D,A,C}X(\log X)^{-A}$.
Allow $f$ and the lists to depend on $X$.
\end{definition}

\begin{definition}\label{def:shifted_lists}
For the tuple of Definition~\ref{def:admissible}, write $f\in\mathcal E_i^*(d)$ for the same bound with the sole choice $\nu_X+a_i$ at $p\mid W_X$ and all nonzero choices $a_i-a_j$, $j\ne i$, at $p\nmid W_X$.
Constants may depend on the fixed shifts.
\end{definition}

\begin{definition}\label{def:levels}
For $0\le j\le m_*$ use $t_j$ from Definition~\ref{def:bands}.
Put $d_j:=(\lceil 2708836(1+t_j+18/65536)\rceil+39)/10^7$.
In particular $d_0=0.5250641$, $d_{1574}=0.5315700$, $d_{1575}=0.5315742$, $d_{1654}=0.5319007$, $d_{1705}=0.5321115$, $d_{1706}=0.5321156$ and $d_{4060}=0.5418456$.
For a fixed integer $h$ put $I_h^*:=[X+h,2X+h)$ and $\pi_h:=\ind_{\mathbb P\cap I_h^*}$.
A sequence $f$ has mass $\mu_f$ if $\sum_m f(m)=(\mu_f+o(1))X/\log X$.
\end{definition}

\begin{definition}\label{def:five}
For $0\le j\le1705$ put
\[
 A_j:=
 \begin{cases}
 0.30004+4\max(d_j-0.5,0.025)&0\le j\le1574,\\
 0.300012+4(\max(d_j,0.531578)-0.5)&1575\le j\le1586,\\
 0.4268826&1587\le j\le1654,\\
 0.30+4(d_j+0.0000002-0.5)-0.000721&1655\le j\le1705.
 \end{cases}
\]
Let $\Psi_{h,j}$ be $\pi_h$ minus $24$ times the indicator of squarefree integers $m\in I_h^*$ with five prime factors such that $\log_m(pp')<A_j$ for every pair of distinct prime factors $p,p'$.
For the second choice put
\[
 t^\dagger_j:=\max(0.525334,d_j+0.0000002),\quad
 A'_j:=\begin{cases}
 \min(A_j,0.2987042+4(t^\dagger_j-0.5))&0\le j\le1704,\\
 A_j&\text{otherwise}.
 \end{cases}
\]
Let $\Psi'_{h,j}$ use $A'_j$ in place of $A_j$ in the same definition.
\end{definition}

The nonvanishing used in \cite[Lemmas~4.3 and~4.9]{sy26_158} is given by Lemma~\ref{lem:dirichlet}.
We use the following distribution estimates.

\begin{lemma}[Song and Yue~{\cite[Lemma~4.114]{sy26_158}}]\label{lem:one_group}
For $0.52497\le d\le0.5704$, take a convolution of a coefficient at scale $M$ and a smooth factor at scale $N$ as in \cite[Definitions~2.2 and~4.6]{sy26_158}, supported in $[X/2,3X]$ with $MN\asymp X$.
If $\log_X N\ge2d-0.74997$, the convolution belongs to $\mathcal E_C(d)$ for any fixed $C$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.36, 4.153--4.154 and~4.176]{sy26_158}}]\label{lem:convolutions}
For $0.525\le t\le0.54$ take the two groups of \cite[Lemma~4.65]{sy26_158} with their coefficient, support and Siegel--Walfisz conditions.
If the smaller scale exponent is between $0.30+4(t-0.5)+0.000030$ and $1/2$, their convolution belongs to $\mathcal E_C(t-0.000002)$ for any fixed $C$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemma~3.642]{sy26_156}}]\label{lem:middle_three}
For a coefficient of exponent $0\le w\le0.139481$ and three smooth factors of scales $N_1,N_2,N_3$ as in \cite[Definition~3.636]{sy26_156}, assume $N_iN_l\ge X^{1-0.42632-o(1)}$ for all distinct $i,l$.
Their convolution belongs to $\mathcal E_C(0.531570)$ for every fixed $C$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.69--4.73 and proof of Lemma~4.157]{sy26_158}}]\label{lem:five_tool}
At the cutoff $0.40004\le a\le0.42604$, use the signed combination of the three counts of \cite[Definitions~4.67--4.68]{sy26_158}, with roughness exponent $1-2a-0.00002$.
This function is the prime indicator minus $24$ times the five-prime indicator of Definition~\ref{def:five} with cutoff $a$.
Its mass $\nu$ satisfies $1-\nu\le (5a-2)^4/(720(1-2a)(a/2)^4)$.
The rough factor expansion in \cite[Lemmas~4.72--4.73]{sy26_158} reduces the distribution estimate to the one-group, two-group and three-factor estimates there.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[proof of Lemma~3.890, Lemmas~4.177--4.179 and Theorem~4.180]{sy26_158}}]\label{lem:expansion}
For the short tests of \cite[Definitions~4.170--4.175]{sy26_158}, one can remove the exclusion of balanced subsets modulo the shifted discrepancy estimate.
With the primes of a marked set fixed, the expansion of the remaining rough factor consists of parts of exponent at most $\sigma+o(1)$ and one smooth factor.
Here $\sigma$ is the roughness parameter in \cite[Definition~4.170]{sy26_158}.
The coefficient and grouping conditions for Lemmas~\ref{lem:one_group} and~\ref{lem:convolutions} hold at the crossings in \cite[proof of Theorem~4.180]{sy26_158}.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[proof of Lemma~4.71 and Definitions~4.115--4.116]{sy26_158}}]\label{lem:mass_law}
Fix $r\ge2$.
For squarefree $m\in I_h^*$ with exactly $r$ prime factors in increasing order, put $u_i:=\log_m p_i$.
Let $G$ be bounded and piecewise constant on a finite polyhedral partition of the ordered simplex with $u_1$ bounded away from zero, and zero elsewhere.
Then $G(u)$ has mass
\[
 \int_{0<u_1<\cdots<u_r,\ \sum_i u_i=1}
 \frac{G(u)}{u_1\cdots u_r}\,\d u_1\cdots\d u_{r-1},
\]
where the sequence is zero outside the specified integers.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemma~2.32]{sy26_158}}]\label{lem:divisor_moments}
For each fixed $D>0$, $\sum_{m\le X}\tau(m)^D\ll_D X(\log X)^{O_D(1)}$.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Lemma~3.845]{sy26_158}}]\label{lem:bilinear_tool}
Fix $c_0>0$.
Let $\alpha,\beta$ be divisor-bounded coefficients at scales $M,N$ with $MN\asymp X$, $X^{c_0}\le N\le X^{1/2}$ and $\beta$ having the Siegel--Walfisz property of \cite[Definition~2.3]{sy26_158}.
For each squarefree modulus in a family $\mathcal D$ choose one splitting $rq$, with $r\asymp R$, $q\asymp Q$ and
\[
 R\le NX^{-c_0},\qquad Q\le N,\qquad RQ^2\le X^{1-c_0},\qquad RQ\ge X^{1/2+c_0}.
\]
Choose one divisor of $r$ of size $D$ for each $r$ and one divisor of $q$ of size $V$ for each $q$, up to constant factors.
Put $H:=RQ^2/M$, $K:=MHV^2/D$ and $J:=1+HV^2D/N$.
If
\[
 \max\{H/V^2,DH^2/N,JK^{1/2}H^2/N,JK^{3/2}H^2/(ND)\}\le X^{-c_0},
\]
then for every fixed $A>0$ and every coherent class $a$ we have
\[
 \sum_{b_0\in\mathcal D}|\Delta_{b_0}(\alpha*\beta,a)|\ll_A X(\log X)^{-A}.
\]
Here a coherent class uses one fixed unit at each prime.
\end{lemma}

\begin{lemma}[Song and Yue~{\cite[Definition~2.3 and proof of Lemma~3.890]{sy26_158}}]\label{lem:prime_interval}
Fix $c_0>0$.
For $X^{c_0}\le N\le X$ and any interval $J\subseteq[N,2N]$, the coefficient $\ind_{\mathbb P\cap J}$ at scale $N$ has the Siegel--Walfisz property of Lemma~\ref{lem:bilinear_tool}, uniformly in $J$.
\end{lemma}

\begin{lemma}\label{lem:enlarge}
For $0.525\le t\le0.543$, let $\mathcal D(t)$ consist of the squarefree integers $b_0c$ with $b_0\in\mathcal Q^*(t-0.0000002)$, all prime factors of $c$ at most $X^\epsilon$ for $\epsilon:=10^{-9}$, and $t-10^{-7}\le\log_X(b_0c)\le t$.
Let $f$ be supported on $[X/2,3X]$ with $|f|\le X^{o(1)}$.
If the estimate of Definition~\ref{def:distribution} holds on $\mathcal D(t)$ for every fixed list size, then $f\in\mathcal E_C(t-0.0000002)$.
\end{lemma}
\begin{proof}
We use the enlargement argument of Song and Yue~\cite[Lemmas~4.49 and~4.63]{sy26_158}.
Fix $b_0$ and put $Y:=X^t/b_0$.
We have $X^{0.00000019}\le Y\le X^{0.543}$ for large $X$ by Lemma~\ref{lem:scale_growth}.
Put $l:=\lceil(\log_X Y)/\epsilon\rceil$ and $Z:=Y^{1/l}$.
Then $190\le l\le543000000$ and $X^{0.9\epsilon}\le Z\le X^\epsilon$.
Choose $l$ distinct primes coprime to $b_0$ in $[(1-1/(2l))Z,Z]$.
By the prime number theorem and $l=O(1)$ there are $\gg Y/(\log X)^{543000000}$ different products $c$.
Each lies in $[Y/2,Y]$, giving $b_0c\in\mathcal D(t)$.

Adjoin one independent uniform unit to each prime list.
For a maximizing class modulo $b_0$, sum over its unit lifts modulo $b_0c$.
The sum of the discrepancies equals that of $f\ind_{(\cdot,c)=1}$ modulo $b_0$.
Removing the coprimality condition costs $O(X^{1-0.8\epsilon}/b_0)$ for both the sum and the mean, since each prime $p\mid c$ exceeds $X^{0.89\epsilon}$ and $pb_0<X$.
The sum of the discrepancies over the lifts is bounded in absolute value by $\varphi(c)$ times the expected maximum over the enlarged lists.
Average over the products $c$ and use $\varphi(c)\le Y$.
On summing over $b_0$, a modulus $b_0c$ occurs at most $\tau(b_0c)$ times.
The assumed bound with list size $C+1$ absorbs this divisor and the fixed logarithmic power.
The sum of the errors has a power saving by dyadic summation of Lemma~\ref{lem:divisor_moments}.
\end{proof}

\begin{lemma}[Song and Yue~{\cite[Theorem~4.7]{sy26_158}}]\label{lem:smooth_divisor}
Fix $0<\eta_0<10^{-3}$ and take the convolution of Lemma~\ref{lem:one_group} at scales $M,N$.
Consider the squarefree moduli $q$ with $\theta:=\log_X q\in[0.52,0.592]$ for which there is a divisor $r$ satisfying
\[
 2\theta-1+2\eta_0\le\log_X r\le2\theta-1+3\eta_0,\qquad
 \log_X N\ge2\theta-3/4+5\eta_0.
\]
The sum in Definition~\ref{def:distribution} over these moduli is $O(X^{1-\eta_0/2})$ for each fixed $C,D$.
\end{lemma}

\begin{lemma}\label{lem:late_smooth}
For $0.53158\le t\le0.542999$ take the convolution of Lemma~\ref{lem:one_group} with $\log_X N\ge2t-0.7499994$.
It belongs to $\mathcal E_C(t-0.0000002)$ for each fixed $C$.
\end{lemma}
\begin{proof}
Take $q\in\mathcal D(t)$ in Lemma~\ref{lem:enlarge} and put $\theta:=\log_X q$ and $\eta_0:=10^{-7}$.
Divide the prime factors of $q$ between parts of lengths
\[
 2\theta-1+2.5\eta_0,\qquad 1-\theta-2.5\eta_0.
\]
Place all primes of length at least $0.057$ in the second part.
Their combined length is at most $2\cdot0.1869$ by Definition~\ref{def:lists}, whereas the second part has length above $0.457$.
Place the remaining primes in decreasing order.
If a prime of length $10^{-9}<y<0.057$ does not fit in either part, both unused lengths are less than $y$.
For the two lists with sums $A_1(y),A_2(y)$ we then have
\[
 \theta<A_1(y)+A_2(y)+y
 \le\max\{t-0.0000002,0.52497,0.49999+y\}-2y<\theta,
\]
where the first step follows since the assigned lengths and the failing prime contribute to the two sums, the second follows from Definition~\ref{def:lists} and the bounds on the individual and combined lengths, and the third follows from $\theta\ge t-10^{-7}$.
Any later failure leaves less than $2\cdot10^{-9}$ unused.
Thus the product in the first part gives the divisor in Lemma~\ref{lem:smooth_divisor}, since $2\cdot10^{-9}<\eta_0/2$.
Also $2\theta-3/4+5\eta_0\le2t-0.7499995$.
The convolution is bounded by $X^{o(1)}$ by the divisor bounds.
Apply Lemma~\ref{lem:smooth_divisor} and then Lemma~\ref{lem:enlarge}.
\end{proof}

\begin{lemma}\label{lem:late_bilinear}
Let $0.53158\le t\le0.542999$ and put $a:=0.30+4(t-0.5)+0.000004$.
For the coefficients of Lemma~\ref{lem:bilinear_tool} with $a-10^{-6}\le\gamma:=\log_X N\le1/2$, the convolution supported in $[X/2,3X]$ belongs to $\mathcal E_C(t-0.0000002)$ for every fixed $C$.
\end{lemma}
\begin{proof}
We extend the argument of Song and Yue~\cite[Lemmas~4.153--4.154 and~4.176]{sy26_158}.
For each modulus in $\mathcal D(t)$ of Lemma~\ref{lem:enlarge}, fix a representation by the two original lists and the added factors.
For a modulus of exponent $\theta\in[t-10^{-7},t]$, put $\lambda':=2\theta-1$ and $\delta:=10^{-7}$.
The four prescribed lengths are
\[
 (\gamma-2\lambda'-9\delta,\ 2\lambda'+6.5\delta,\
 1/2-\gamma+0.75\delta,\ \lambda'/2+1.75\delta).
\]
The first length is at least $0.300002$ and the second exceeds $0.12615$. The first three sum to $0.499999825$.
The large primes of length at least $0.057$ have total at most $0.3738$.
If there are at most three, put the largest two, or all if fewer, in the first part since each is at most $0.15$.
If a third prime occurs, two of the three come from the same list.
Hence the third largest has length at most $0.1869/2=0.09345$ and fits in the second part.
With at least four, assign each large prime to one of the lists.
Each list has at most three large primes.

If one list has three, its two smallest have sum at most $2\cdot0.1869/3$ and fit in the second part.
The remaining total is at most $0.3738-2\cdot0.057=0.2598$.
Otherwise both lists have two.
If a larger one from either list fits in the second part, the remainder has total at most $0.1869+0.09345$.
If neither fits, the two smaller ones have total below $0.3738-2\cdot0.12615$, and the two larger ones fit in the first part.
Insert smaller primes in decreasing order in any part with enough space.
At a failure with $10^{-9}<y<0.057$ let $A_1(y),A_2(y)$ be the two sums of Definition~\ref{def:lists}.
The assigned length is at most $A_1(y)+A_2(y)-y$.
Every unused space is below $y$, and the fourth is at most $\lambda'/2+1.75\delta$.
Hence
\[
 \theta<A_1(y)+A_2(y)+3y,\qquad
 0.499999825<A_1(y)+A_2(y)+2y .
\]
The sum of the two maxima in Definition~\ref{def:lists} is at most $\max(t-0.0000002,0.52497,0.49999+y)$, since each list has total at most $0.2852$.
The first two alternatives contradict the first inequality and the third contradicts the second.
At a failure with $y\le10^{-9}$ put all remaining factors into the first part.
The unused spaces then have total below $4\cdot10^{-9}$ before this assignment, so every partial sum differs from its target by at most $4\cdot10^{-9}$.
For the four products $b_1,\ldots,b_4$ take $r:=b_1b_2$, $q:=b_3b_4$, $u:=b_2$ and $v:=b_4$.
The differences $\gamma-\log_X r$, $\log_X u-2\lambda'$ and $\log_X v-\lambda'/2$ are within $4\cdot10^{-9}$ of $2.5\delta$, $6.5\delta$ and $1.75\delta$, respectively.

Choose one split for each modulus.
Divide $r,q,r/u,v$ into dyadic ranges and let $R,Q,D,V$ denote their scales.
Within a block choose a single divisor of size $D$ for each $r$ and one of size $V$ for each $q$.
Only divisibility and the dyadic ranges enter Lemma~\ref{lem:bilinear_tool}.
We take $c_0:=\delta/10$.
The exponent of $R$ is $\gamma-e+o(1)$ with $e:=\gamma-\log_X r\in[2\delta,3\delta]$ and $RQ\ge X^{0.53}$ for large $X$.
The exponents of $RQ^2,Q$ are at most $2t-a+13\delta+o(1)$ and $t-a+13\delta+o(1)$, respectively, below $0.651,0.126$.

In the notation of Lemma~\ref{lem:bilinear_tool} put
\[
 h:=\lambda'+e,\quad
 \rho:=\log_X u-2\lambda'-e,\quad \xi':=2\log_X v-\lambda'-e .
\]
We have $3\delta\le\rho\le5\delta$ and $0.2\delta\le\xi'\le1.8\delta$.
The exponents of $H,V^2,D$ are $h,h+\xi',\gamma-2h-\rho$ up to $o(1)$.
Thus $J=O(1)$ since $\xi'<\rho$.
The exponent of $K$ is $1-2\gamma+4h+\xi'+\rho+o(1)$.
The four exponents in the maximum of that lemma are, up to $o(1)$,
\[
 -\xi',\quad -\rho,\quad
 4h-2\gamma+1/2+(\xi'+\rho)/2,\quad
 10h-5\gamma+3/2+(3\xi'+5\rho)/2 .
\]
Since $\gamma\ge0.30+2\lambda'+30\delta$, the last two are at most $-0.1+(-60+12+3.4)\delta$ and $(-150+30+15.2)\delta$ up to $o(1)$.
All four are below $-c_0$.
Lemma~\ref{lem:bilinear_tool} therefore applies on each block.

To insert the maxima, choose one unit uniformly and independently from each nonempty prime list.
For a squarefree modulus $b_0$ with a nonempty list the reciprocal probability of a maximizing class is at most $\tau(b_0)^{\log_2 C}$.
For $\tau(b_0)\le(\log X)^B$ this and the divisor weight cost fixed logarithmic powers.
For the remaining moduli we use a pointwise bound.
Write $f:=\alpha*\beta$, so that $|f(m)|\ll(\log X)^A\tau(m)^A$ for some fixed $A$ by the coefficient bounds.
For $m\le3X$ we have
\[
 \tau(m)^A\ll_A\sum_{d\mid m,\ d\le X^{1/4}}\tau(d)^{10A}.
\]
Indeed at most four prime factors counted with multiplicity exceed $X^{1/4}$.
Group the remaining factors successively into products at most $X^{1/4}$, starting a new product only when necessary.
Each two consecutive products together exceed $X^{1/4}$, so there are at most ten products.
Submultiplicativity and the largest divisor count among them give the bound, including $d=1$ for the empty list.

For a unit class modulo $b_0$ only $d$ coprime to $b_0$ can occur.
For each such $d$ there are $O(X/(db_0))$ multiples in the class since $db_0\le X^{1/4+0.543}$.
The same holds for the mean over the unit classes.
Dyadic summation of Lemma~\ref{lem:divisor_moments} thus gives
\[
 |\Delta_{b_0}(f,a_0)|\ll(X/b_0)(\log X)^{O_A(1)}
\]
for every unit $a_0$.
When $\tau(b_0)>(\log X)^B$, insert $\tau(b_0)(\log X)^{-B}$ and apply Lemma~\ref{lem:divisor_moments} again.
Taking $B$ sufficiently large and absorbing the logarithmic number of blocks gives the estimate on $\mathcal D(t)$.
Lemma~\ref{lem:enlarge} now proves the assertion.
\end{proof}

\subsection{A local estimate for the cubic sum}

\begin{definition}\label{def:cubic_local}
For a prime $p$ put $G_p:=\widehat{\mathbb F_p^\times}$ and $e_p(t):=\exp(2\pi i t/p)$.
We write character groups additively, so $(x+y)(t)=x(t)y(t)$ and $0$ is the trivial character.
For $t\in\mathbb F_p^\times$ put
\[
 L_p(t):=\frac1p\sum_{abc=t}e_p(a+b+c),\qquad K_p(t):=L_p(t)+\frac1{p(p-1)}.
\]
For $C\in\mathbb F_p^\times$ and $z,y\in\mathbb F_p^\times$ with $z\ne1$ put $w:=y(z-1)^3/C$.
Define $B_C(x,h)$ by the character expansion
\[
 \ind_{z\ne1} K_p(z/w)\overline{K_p(1/w)}
 =\sum_{x,h\in G_p} B_C(x,h)x(z)h(y),
\]
with the function on the left zero at $z=1$. Put $P_C(x,h):=p B_C(x,h)$.
\end{definition}

We recall the facts about finite field Mellin transforms that we use.
Take $\ell\ne p$ prime and fix an identification of $\overline{\mathbb Q}_\ell$ with $\mathbb C$.
Write $\mathcal L_h$ for the Kummer sheaf with trace function $h$.
At both zero and infinity we specify tame characters by the restriction of $\mathcal L_h$ in the coordinate $z$.

\begin{definition}\label{def:kloosterman_sums}
For $2\le n\le4$ and $z\ne0$ put
\[
 \mathrm{Kl}_n(z):=p^{-(n-1)/2}\sum_{x_1\cdots x_n=z}e_p(\sum_i x_i).
\]
Use $\mathrm{Kl}_2(0):=-p^{-1/2}$. In particular $\mathrm{Kl}_3(z)=L_p(z)$.
Over $\mathbb F_{p^v}$ replace $p$ in the normalization by $p^v$, use the additive character induced by the trace and lift multiplicative characters by the norm.
\end{definition}

\begin{lemma}[Katz~{\cite[Sections~1.3, 7.4 and~11.0.2 and Theorems~4.1.1 and~11.1]{k88}}]\label{lem:kloosterman_tool}
On the units $(-1)^{n-1}\mathrm{Kl}_n$ is the trace of a geometrically irreducible sheaf $\mathcal K_n$ lisse of rank $n$ and pure of weight zero on $\mathbb G_m$, over all finite extensions.
It has a single unipotent block at zero and all breaks at infinity equal to $1/n$.
For $p$ odd and $n=2,3$ its geometric monodromy group is $\mathrm{SL}_n$.
A tame pullback of ramification index $e$ multiplies breaks by $e$.
The tensor product of representations of single distinct breaks has the larger break.
\end{lemma}

\begin{lemma}[Deligne~{\cite[Arcata and Rapport sur la formule des traces, Sections~1--3]{d77}, \cite[Theorem~3.3.1]{d80}}, Milne~{\cite[Theorem~24.1]{mi13}} and Beilinson, Bernstein and Deligne~{\cite[Sections~2.2, 4.1 and~5.1--5.3]{bbd82}}]\label{lem:perverse}
For a separated morphism $\pi$ of finite type over a finite field, the stalks of $R\pi_!$ are given by compactly supported cohomology of the geometric fibers.
The alternating Frobenius trace on compactly supported cohomology is the sum of stalk traces over rational points, over every finite extension.
On a smooth connected nonproper geometric curve a lisse sheaf has $H_c^0=0$.
On a smooth connected geometric variety of dimension $n$, a lisse sheaf $F$ has $H_c^{2n}(F)(n)$ dual to the invariants of $F^\vee$.

The functor $R\pi_!$ preserves the upper bound on weights of mixed complexes.
For $\pi$ affine it takes perverse sheaves to complexes in nonnegative perverse degrees.
On a smooth variety of pure dimension $n$, a lisse sheaf shifted by $n$ is perverse.
On a curve a constructible sheaf shifted by one is in nonpositive perverse degrees.
A mixed perverse sheaf of weights at most zero has a finite filtration with simple pure perverse quotients of weights at most zero.
Pure perverse sheaves are geometrically semisimple. On a smooth curve their geometric simple summands are punctual or shifted middle extensions.
\end{lemma}

\begin{lemma}[Katz~{\cite[Section~2]{k07}}]\label{lem:hypergeometric_sheaf}
For $0\ne h\in G_p$ the two lists $(0,0,0)$ and $(-h,-h,-h)$ give a geometrically irreducible hypergeometric middle extension sheaf $\mathcal H_h$ on $\mathbb G_m$ over $\mathbb F_p$, lisse of rank three and pure of weight five off $1$, with trace at $z\ne1$ equal to
\[
 -\sum_{a_1a_2a_3=z b_1b_2b_3}
 e_p(\sum_i a_i-\sum_i b_i)h(b_1b_2b_3),
\]
where all six variables are nonzero.
It is tame at $0,1,\infty$. At zero and infinity it has a single Jordan block of size three with characters $0,-h$, respectively.
At $1$ it has a pseudoreflection of determinant $-3h$ in the local coordinate $z-1$.
\end{lemma}

\begin{definition}\label{def:mellin}
On $\mathbb G_m$ take perverse sheaves with no geometric shifted Kummer subobject or quotient.
Use middle multiplicative convolution as tensor product.
Write $d(N):=\chi_c(\mathbb G_m,N)$ for the geometric compactly supported Euler characteristic and $r(N)$ for the generic rank in degree $-1$.
Write $t_N(z)$ for the alternating trace of geometric Frobenius on the stalk at $z$ and set
\[
 T_N(x):=\sum_{z\in\mathbb F_p^\times}\overline{x(z)}t_N(z).
\]
For a direct sum of shifted middle extensions and punctual sheaves call $x$ good if, after the ordinary twist by $\mathcal L_{-x}$, there are no inertia invariants at zero or infinity in any summand.
\end{definition}

\begin{lemma}[Katz~{\cite[Chapters~2--5, Theorem~6.1 and Corollary~8.3]{k12}}]\label{lem:mellin_group}
For a direct sum $N$ of geometrically irreducible objects of Definition~\ref{def:mellin} pure of weight zero, use the arithmetic and geometric Tannakian groups of $N$.
They are reductive, and the geometric group is normal in the arithmetic group.
The representation of an object $M$ in the category generated by $N$ has dimension $d(M)$.
The object $M$ is geometrically irreducible exactly when this representation restricts irreducibly to the geometric group.
The objects in this category are pure of weight zero.
The dual is the pullback of the Verdier dual by inversion.
The groups project onto the corresponding groups of each summand.
For a geometrically irreducible summand the geometric identity component acts irreducibly if no multiplicative translate by $a\ne1$ over $\overline{\mathbb F}_p$ is isomorphic to it.
\end{lemma}

\begin{lemma}[Katz~{\cite[Lemmas~2.1 and~3.3, Corollaries~3.2 and~4.2, Chapter~5, proof of Theorem~7.2 and Theorem~16.1]{k12}}]\label{lem:mellin_trace}
For $N$ as in Lemma~\ref{lem:mellin_group}, the compactly supported cohomology of its ordinary twist by $\mathcal L_{-x}$ is concentrated in degree zero and has dimension $d(N)$.
Its Frobenius trace is $T_N(x)$ and it is pure of weight zero for good $x$.
Write $j_0:\mathbb G_m\hookrightarrow\mathbb A^1$ for the inclusion.
For $x\in G_p$ let $g_x$ be the Frobenius class in the arithmetic group for the Tannakian fiber functor
\[
 \omega_x(M):=H^0(\mathbb A^1_{\overline{\mathbb F}_p},j_{0!}(M\otimes\mathcal L_{-x})).
\]
For good $x$ the eigenvalues of $g_x$ on $\omega_x(M)$ have absolute value one and $T_M(x)=\tr[g_x\mid\omega_x(M)]$ for each $M$ in the generated category.
For every $x$ and each summand $F$ of $N$, a unipotent Jordan block of $F\otimes\mathcal L_{-x}$ of size $e$ at zero or infinity contributes one eigenvalue of $g_x$ on $\omega_x(F)$ of absolute value $p^{-e/2}$ or $p^{e/2}$, respectively.
All remaining eigenvalues on $\omega_x(F)$ have absolute value one.
For all $x$ we have $|T_M(x)|\le d(M)$.
If $M$ is geometrically irreducible and nonpunctual, $|t_M(z)|\le r(M)/\sqrt p$.
\end{lemma}

\begin{lemma}[Katz~{\cite[Chapter~2 and proof of Theorem~20.3]{k12}}]\label{lem:gen_rank}
For a middle extension $F$ on $\mathbb G_m$, $d(F[1])$ is the sum of the Swan conductors including those at zero and infinity, plus the drops in rank at points of $\mathbb G_m$.
For two objects $F[1],H[1]$ of Definition~\ref{def:mellin}, their middle convolution is the image of the convolution with compact supports in the ordinary convolution.
Both convolutions are perverse.
At generic $a$, the stalk in degree $-1$ of the convolution with compact supports is
\[
 H^1_c(\mathbb G_m,F\otimes [z\mapsto a/z]^*H)
\]
over the algebraic closure, with the other compact cohomology groups zero.
\end{lemma}

\begin{lemma}\label{lem:mellin_mean}
Take a bounded number of geometrically irreducible objects $F_i$ of Definition~\ref{def:mellin} pure of weight zero, with bounded $r(F_i)$ and $d(F_i)$.
Let $V_i$ be their representations for $N:=\bigoplus_i F_i$, and let $G$ be the geometric group of $N$.
Let $V$ be a tensor product of a bounded number of $V_i$ and their duals, with repetition allowed.
Denote by $T(x)$ the corresponding product of the $T_{F_i}(x)$, using complex conjugation for duals.
Then
\[
 \E_{x\in G_p}[T(x)]=\tr[\mathrm{Frob}_p\mid V^G]+O(p^{-1/2}),
\]
where the invariant space corresponds to an object supported at $1$.
All finite group averages are uniform.
\end{lemma}
\begin{proof}
Let $M$ be the object corresponding to $V$.
We first bound its generic rank.
Suppose two geometric simple factors are shifted middle extensions of generic ranks $r,r'$ and dimensions $d,d'$.
In Lemma~\ref{lem:gen_rank}, for generic $a$ the singularities of the two sheaves in $\mathbb G_m$ are disjoint, so the ordinary tensor product there is a middle extension.
At each such point its rank drop and Swan conductor are those of the singular factor multiplied by the rank of the other.
At each end its Swan conductor is at most $r'$ times the first Swan conductor plus $r$ times the second.
Indeed the break on a tensor product of two break spaces is at most the larger break, since every higher ramification group acting trivially on both acts trivially on their tensor product.
Thus the compactly supported convolution has generic rank at most $r'd+rd'$ by Lemma~\ref{lem:gen_rank}, and the same holds for its image.
A punctual geometric simple factor just translates the other factor.
Ranks are unchanged on taking duals. Since dimensions multiply and every geometric simple constituent has positive dimension, induction gives $r(M)\ll1$.

There are $O(1)$ characters bad for some $F_i$, since at either end the number for each summand is at most its generic rank.
On the others $T(x)=T_M(x)$ by Lemma~\ref{lem:mellin_trace}, since the eigenvalues have absolute value one.
Both functions are bounded on the exceptions by the same lemma.
Character orthogonality gives $\E_x[T_M(x)]=t_M(1)$.
The contribution of the nonpunctual geometric summands is $O(r(M)/\sqrt p)$ by the stalk weight bound in Lemma~\ref{lem:mellin_trace}.
Summands permuted without fixed summand have trace zero.
The punctual part at $1$ is precisely the geometric unit part for convolution, giving the claimed trace by Lemma~\ref{lem:mellin_group}.
\end{proof}

\begin{lemma}[Young~{\cite[Theorem~1.3]{y24}}]\label{lem:rationals}
Let $A,B\ge1$, let $a,b$ range over coprime positive integers and let $c_{a,b}$ be supported on $ab\le B$.
For every $\epsilon>0$ we have
\[
 \sum_{f\le A}\sum_{\chi\bmod f}^{*}
 |\sum_{a,b}c_{a,b}\chi(a)\overline{\chi(b)}|^2
 \ll_\epsilon (A^2+B)^{1+\epsilon}\sum_{a,b}|c_{a,b}|^2 ,
\]
where the star denotes primitive characters.
\end{lemma}

\begin{definition}\label{def:finite_sums}
Let $k_0$ be a finite field of odd characteristic and take $\ell:=2$. Write $k$ for a finite extension of $k_0$ and $q$ for its cardinality.
We use functions of $a\in(k^\times)^d$ of the form
\[
 F_k(a):=q^e\sum_{z\in V_a(k)}
 \psi(f(a,z))\prod_{i=1}^m\chi_i(g_i(a,z)).
\]
Here $e$ is an integer, $V$ is given by polynomial equalities and inequations over $k_0$, $V_a$ denotes its fiber, and $f,g_i$ are rational functions defined on $V$ with the $g_i$ nonvanishing there.
The characters are an additive character $\psi$ and multiplicative characters $\chi_i$ of $k_0$, lifted by the trace and norm respectively.
We also allow finite sums of these functions with integer coefficients.
The bounds on the data are bounds on the numbers of terms, variables, conditions and characters, the degrees of all polynomials including numerators and denominators, $|e|$ and the absolute values of the integer coefficients.
\end{definition}

\begin{lemma}[Deligne~{\cite[Sections~1.2 and~3.3]{d80}}, Sawin, Forey, Fres\'an and Kowalski~{\cite[v4, Theorem~6.8, Propositions~6.19 and~7.5 and Section~7.3]{sffk23}}]\label{lem:finite_tools}
In Definition~\ref{def:finite_sums}, $F_k$ is the alternating trace of a mixed complex with integral weights over $k_0$.
On a dense open subset it is a virtual sum of traces of irreducible lisse sheaves pure of integral weights.
For $d=0$ it is a signed sum of powers $\lambda^{[k:k_0]}$ with the number of terms bounded in terms of the bounds on the data.
\end{lemma}

\begin{lemma}\label{lem:finite_norm}
In Definition~\ref{def:finite_sums} with $d=1$, let $b$ be an integer.
Suppose that as $[k:k_0]\to\infty$,
\[
 S_k:=\sum_{a\in k^\times}|F_k(a)|^2=o(q^b).
\]
Then $S_k\ll q^{b-1}$ over all extensions including $k_0$, with the implied constant depending only on the bounds on the data.
\end{lemma}
\begin{proof}
We first allow constants depending on the field and the functions.
Put $q_0:=|k_0|$ and $n:=[k:k_0]$.
For distinct nonzero complex numbers $\lambda_i$, if $\sum_i c_i\lambda_i^n=o(R^n)$ for $R>0$, then $c_i=0$ for $|\lambda_i|\ge R$.
Indeed consecutive values starting at $n$ determine the $c_i\lambda_i^n$ by a fixed invertible Vandermonde matrix.

At any closed point of degree $r$, use the extensions of degrees divisible by $r$.
The trace at such a point is $o(q^{b/2})$ by the hypothesis.
After cancellation of equal eigenvalues every remaining eigenvalue has absolute value at most $q_0^{r(b-1)/2}$ by the preceding observation and the integral weights of Lemma~\ref{lem:finite_tools}.
In particular the finitely many points outside the open set in that lemma contribute $O(q^{b-1})$.
On the open set all terms of weights at least $b$ may be dropped since their total trace vanishes at every point over every extension.

Write the part of weight $b-1$ on the open set $U$ as $\sum_i m_i t_{i,k}$, where $t_{i,k}$ is the trace of $\mathcal F_i$ and the $\mathcal F_i$ are pairwise nonisomorphic irreducible lisse sheaves over $k_0$.
The terms of smaller weights have absolute value $O(q^{(b-2)/2})$.
Hence
\[
 \sum_{a\in U(k)}|\sum_i m_i t_{i,k}(a)|^2=o(q^b).
\]
For $W_{ij}:=H^2_c(U_{\overline{k}_0},\mathcal F_i\otimes\mathcal F_j^\vee)$ we have
\[
\begin{aligned}
 q^{-b}\sum_{a\in U(k)} t_{i,k}(a)\overline{t_{j,k}(a)}
 &=q^{-1}\sum_{a\in U(k)}t_{\mathcal F_i\otimes\mathcal F_j^\vee,k}(a)\\
 &=q^{-1}\tr[\mathrm{Frob}_{k_0}^n\mid W_{ij}]+O(q^{-1/2}),
\end{aligned}
\]
where the first step follows from purity and the second step follows from Lemma~\ref{lem:perverse} since the sheaf in the tensor product has weight zero and the degree one cohomology has weights at most one.

The eigenvalue $q_0$ occurs on $W_{ij}$ precisely when there is a nonzero morphism $\mathcal F_i\to\mathcal F_j$ over $k_0$.
Indeed by the duality in Lemma~\ref{lem:perverse} this is equivalent to a nonzero Frobenius fixed vector among the geometric morphisms.
Thus it occurs exactly when $i=j$.
In the sum of the normalized traces with coefficients $m_i m_j$, the coefficient of $1^n$ is at least $\sum_i m_i^2$.
This sum of traces tends to zero, so the Vandermonde argument gives $m_i=0$ for every $i$.
It follows that $S_k=O(q^{b-1})$.

Expanding the absolute square and conjugating the characters gives an expression for $S_k$ as in Definition~\ref{def:finite_sums} with $d=0$ and bounded data.
In the power sum of Lemma~\ref{lem:finite_tools} every base of absolute value greater than $q_0^{b-1}$ therefore cancels, by the same Vandermonde argument.
The uniform bound on the number of terms now proves the assertion.
\end{proof}

\begin{lemma}\label{lem:cubic_mean}
For a prime $p$, write $P:=P_1$ as in Definition~\ref{def:cubic_local}.
For units $a,d$ modulo $p$ put
\[
 U(x,w;a,d):=\E_{h,v\in G_p}[P(x,h)\overline{P(x+2v,h+v)}P(x+2v,w+v)h(a)v(d)] .
\]
Then uniformly in $a,d$ we have $\E_{x,w\in G_p}[|U(x,w;a,d)|^2]\ll p^{-2}$.
\end{lemma}
\begin{proof}
Assume $p>3$ and write $m:=p-1$.
For $s\in\mathbb F_p^\times$ define the matrix
\[
 V_s(x,y):=m^{-1}\sum_{2h=x+y}P(x,h)h(s).
\]
In the product at $x,y$ below write the internal indices as $2h-x,x+2v$.
The three summation variables are $h,h+v,w+v$ with $2w=x+y$.
This gives
\[
 (V_{as/d}V_{s/d}^*V_s)(x,y)
 =m^{-1}\sum_{2w=x+y}w(s)U(x,w;a,d).
\]
Averaging the squared Hilbert--Schmidt norm over $s$ therefore gives $\E_{x,w}[|U(x,w;a,d)|^2]$ by character orthogonality.

Use the same unitary transformations on every $V_s$, multiplying on the two sides by the matrices with entries $m^{-1/2}x(a)$ and $m^{-1/2}y(b)$ respectively.
The new entries for $a\ne b$ are
\[
 \begin{aligned}
 m^{-2}\sum_{x,h}P(x,h)x(a/b)h(sb^2)
 &=\frac{p}{m^2}K_p(\frac{a}{s(a-b)^3})
                  \overline{K_p(\frac{b}{s(a-b)^3})},
 \end{aligned}
\]
by substituting $z:=a/b$, $y:=sb^2$ in Definition~\ref{def:cubic_local}.
The diagonal entries are zero.

For a finite extension $k$ of $\mathbb F_p$ of size $q$, let $A_s$ be the matrix given by the same formula on $k^\times$, with scalar $1/q$ and both $K_p$ replaced by $\mathrm{Kl}_3$ over $k$.
At $q=p$ the change from the transformed $V_s$ has Hilbert--Schmidt norm $O(p^{-1})$ by the entry bound.
Each matrix has Hilbert--Schmidt norm $O(1)$, so replacing all three factors in a matrix product changes its Hilbert--Schmidt norm by $O(p^{-1})$ at most.

For fixed $a,s$ the product of the two Kloosterman sums in row $a$ is the trace on $b\ne0,a$ of the tensor of two pullbacks of $\mathcal K_3$, dualizing the second.
Both pullbacks have bounded conductor and geometric group $\mathrm{SL}_3$.
Indeed the two rational maps are separable of degree three and induce finite index subgroups on suitable opens, and the breaks at the pole $b=a$ are one by Lemma~\ref{lem:kloosterman_tool}.
The kernel of the projection of their joint geometric group to the first factor projects onto the second factor.
Its image is normal and contains a nontrivial unipotent from $b=0$ since only the second factor is ramified there.
This gives the whole second group by simplicity modulo the center.
Thus the tensor is geometrically irreducible.

The tensor is ramified at $a$.
Otherwise wild inertia on each factor would act by scalars, since tensoring two invertible matrices gives the identity only when both are scalar.
A pro-$p$ group has trivial image in the center of $\mathrm{SL}_3$ for $p>3$, contradicting the positive break.
For two different row indices $a,a'$ the sheaves, even with different parameters $s,s'$, are therefore geometrically nonisomorphic by ramification at $a$.
Lemma~\ref{lem:fourier_tools} bounds the inner product of the rows of these matrices by $O(q^{-3/2})$, allowing the bounded number of omitted arguments.
For equal indices the entry bound gives $O(q^{-1})$ for the inner product.
Consequently each row of $A_u A_v^*$ has squared norm $O(q^{-2})$ for any parameters $u,v$.
Also $\|A_s\|_{\rm op}^4\le\sum_{a,b}|(A_s A_s^*)(a,b)|^2=O(q^{-1})$.
Hence every row of $A_u A_v^* A_s$ has squared norm $O(q^{-5/2})$.
Fix a row index in $\mathbb F_p^\times$.
By expansion the entries of this row have the form in Definition~\ref{def:finite_sums}, with the singular arguments excluded by inequations and with an additive character lifted by trace.
Lemma~\ref{lem:finite_norm} with $b:=-2$ gives squared norm $O(p^{-3})$ uniformly for this row over $\mathbb F_p$.
Summing over the rows proves the required squared Hilbert--Schmidt bound $O(p^{-2})$.
\end{proof}

\subsection{Three smooth factors}

\begin{definition}\label{def:cubic_data}
Use the scale convention of Song and Yue~\cite[Definitions~4.4 and~4.8]{sy26_158}, so all scales and moduli are polynomially bounded in $X$.
Write $U\ll_\circ V$ for $|U|\le X^{o(1)}V$.
For squarefree $b$ put
\[
 K_b(t):=\prod_{p\mid b}K_p(t/(b/p)^3)
\]
on units, with $K_p$ from Definition~\ref{def:cubic_local}. Set this to zero on a fraction with either entry a nonunit.
Take $H_1,H_2,H_3,M\ge1$ and put $H:=H_1H_2H_3$, $Z:=HM$.
Let $w$ be the Dirichlet convolution of three sequences $w_i(n/H_i)\ind_{(n,d_i)=1}$ for fixed positive integers $d_i$ and smooth weights of fixed compact support in $(0,\infty)$ with every fixed derivative $\ll_\circ1$.
Let $\alpha$ be supported on $m\asymp M$ with $|\alpha_m|\ll_\circ1$.
For $R,Q\ge1$, $R\le r<2R$, $Q\le q<2Q$, $r>1$ and $rq$ squarefree, take units $a_{rq}$ with $a_{rq}\equiv a_r\bmod r$ and put
\[
 T_{r,q}:=\sum_{h,m}w(h)\alpha_m K_{rq}(a_{rq}h/m).
\]
The weights and coefficients are independent of $r,q$.
\end{definition}

\begin{definition}\label{def:determinant}
For fixed $r$ and $(h,m)=1$ put $b_q(h,m):=w(h)\alpha_m K_r(a_r h/(q^3m))$.
Take $W$ smooth, nonnegative, at least one on $[1,2]$ and supported in $[1/2,3]$.
For two coprime pairs $(h,m),(h',m')$ write $D:=hm'-h'm$ and put
\[
 D_r:=\sum_{q\ge1,\ (q,r)=1}qW(q/Q)\sum_{q\mid D}b_q(h,m)\overline{b_q(h',m')},
\]
where the inner sum is over the two pairs.
For $D\ne0$ set $t:=D/q$, $g:=(h,|t|)$, $l:=(m,|t|)$ and $j:=t/(gl)$.
Use $(h,m)=(gu,lv)$, $(h',m')=(gu',lv')$, $H':=H/g$, $M':=M/l$, $Z':=H'M'$ and $D':=uv'-u'v$.
\end{definition}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.78, 4.81, 4.83 and~4.85]{sy26_158}}]\label{lem:determinant}
For the sum restricted to $(h,m)=1$, the sum of squares over $q$ at fixed $r$ is bounded by $D_r$.
The terms with $D=0$ are $\ll_\circ Q^2Z$.
For nonvanishing terms with $D\ne0$ the substitution of Definition~\ref{def:determinant} is bijective with
\[
 q=D'/j>0,\quad j\mid D',\quad 0<|j|\ll Z'/Q,\quad (qgl,r)=(g,l)=1,
\]
and $(u,v)=(u,ljr)=(v,gjr)=1$ with the same conditions on $u',v'$.
For fixed $(h,m)=d$, division gives $\ll_\circ 1$ sums of the coprime type with $M$ replaced by $M/d$ and $H$ by $H/d$, up to constant factors.
\end{lemma}

\begin{definition}\label{def:det_characters}
For $D\ne0$ put $z:=uv'/(u'v)$, $y:=v'v^3(u')^2$.
At $p\mid r$ write $e:=\operatorname{ord}_p(j)$, so $e=0$ is allowed.
Expand the product of the two local $K_p$ factors, the second conjugated, with the condition $p^e\Vert D'$, in characters $x(z)h_0(y)$ modulo $p^{e+1}$ and $p$, respectively.
At $p^e\Vert j$ with $e\ge1$ and $p\nmid r$ use the uniform average of $x(z)$ modulo $p^e$.
The four characters acting on $u,u',v,v'$ are
\[
 x,\qquad -x+2h_0,\qquad -x+3h_0,\qquad x+h_0,
\]
with $h_0=0$ outside $r$. Extend every character, including the principal character, by zero on nonunits. Test principality on each argument after taking the product over primes.
\end{definition}

\begin{lemma}[Song and Yue~{\cite[Lemmas~4.87--4.88, 4.90 and~4.93--4.94]{sy26_158}}]\label{lem:det_tools}
With Definitions~\ref{def:cubic_data}--\ref{def:det_characters} the following hold.
\begin{itemize}
\item For $p\mid r$, $p\nmid j$, the coefficient of $x(z)h_0(y)$ is $B_{C_p}(x,h_0)$ with
$C_p:=a_r g j^3/(l(r/p)^3)\bmod p$.
The absolute coefficient sum for $x=0$ is $O(\sqrt p)$.
\item For $p\mid r$, $p^e\Vert j$ with $e\ge1$, the absolute coefficient sum is $O(p)$ and the sum restricted to $x=0$ is $O(p^{-e})$.
At fixed $h_0$ and fixed restriction of $x$ to the kernel of reduction modulo $p^e$, the coefficients are constant on the extensions.
\item With $u,u',v,v',g,l,r$ fixed, the part of this character expansion principal on both $u,u'$, including the characters on $v,v'$ and multiplied by $|j|$, has partial sums $\ll_\circ1$ in $j$ of either sign.
\item Put $W_2(s):=sW(s)$. On the indicated scales $W_2(D'/(jQ))$ is a superposition of products of imaginary powers on $u,v'$ with frequency $\xi$ and on $u',v$ with frequency $\zeta-\xi$.
The absolute integral of the coefficients is $\ll_\circ1$ and one can truncate at polynomial frequencies with $|\zeta|\le X^\epsilon$ for every fixed $\epsilon>0$, up to arbitrary power saving.
\item For polynomially bounded positive integers $c,d$, a polynomially bounded frequency $\xi$ and a character $\chi$ of polynomially bounded modulus, the sum of $w(cu)\chi(u)u^{i\xi}$ over $(u,d)=1$ is $\ll_\circ\sqrt{H/c}$ for nonprincipal $\chi$ and also for principal $\chi$ if $|\xi|>X^\epsilon$.
For conductor $f>1$ it is also $\ll_\circ f^3(1+|\xi|)^3$.
\end{itemize}
\end{lemma}

\begin{lemma}\label{lem:cubic_average}
Let $b$ be squarefree, $G:=\prod_{p\mid b}G_p$, $m:=|G|$, $P:=\prod_{p\mid b}P_1$ with one factor at each prime, and $M_i\le M$ for $i=1,2$.
Let $a_i(n)\ll_\circ1$ be supported at scales $M_i$, independent of the modulus $n_0$ and character $\psi\bmod n_0$ below.
For $t\in G$ set
\[
 g_1(t):=\sum_n a_1(n)t(n)\overline{\psi(n)},\qquad
 g_2(t):=\sum_n a_2(n)t(n)\psi(n).
\]
For a unit $C$ modulo $b$, possibly depending on $n_0,\psi$, define
\[
 V(x,y):=m^{-1}\sum_{2h=x+y}P(x,h)\overline{h(C)}
             g_1(-x+3h)g_2(x+h).
\]
For $L\ge1$ put
\[
 \|V\|_0:=\sup_{|f_1|,|f_2|\le1}m^{-1}|\sum_{x,y} V(x,y)f_1(x)f_2(y)|,\qquad
 \mathcal N:=L^{-1}\sum_{n_0\asymp L,\ (n_0,b)=1}
 \frac1{\varphi(n_0)}\sum_{\psi\bmod n_0}\|V\|_0.
\]
Then
\[
 \mathcal N\ll_\circ b^{-1/3}\sqrt{M_1M_2}(1+M/L^{1/3}).
\]
\end{lemma}
\begin{proof}
Write $n_0=kf$ where $f$ is the conductor of $\psi$.
At fixed $k$ impose $(n,k)=1$ in each $a_i(n)$ and use the primitive character $\chi$ modulo $f$ in the sums.
Put $F:=L/k$ and write
\[
\begin{aligned}
 T(x,h)&:=P(x,h)g_1(-x+3h)g_2(x+h),\\
 S(x,w)&:=\E_{h,v}[T(x,h)\overline{T(x+2v,h+v)}T(x+2v,w+v)].
\end{aligned}
\]
In the product $VV^*V$ at $x,y$ write the two internal indices as $2h-x$ and $x+2v$, respectively.
The three summation variables are $h,h+v,w+v$ with $2w=x+y$.
Indeed if the three variables are $h,h',h''$, we recover $v=h'-h$ and $w=h''-v$.
Hence
\[
 (VV^*V)(x,y)=m^{-1}\sum_{2w=x+y}\overline{w(C)}S(x,w).
\]
It follows that
\[
 \|V\|_0^6\le \|V\|_{\rm op}^6
 =\|VV^*V\|_{\rm op}^2\le\sum_{x,y}|(VV^*V)(x,y)|^2
 \le 2^{\omega(b)}\E_{x,w}[|S(x,w)|^2],
\]
where the first step follows by Cauchy--Schwarz, the second by singular value decomposition, the third by the Hilbert--Schmidt bound and the fourth by Cauchy--Schwarz on the at most $2^{\omega(b)}$ choices of $w$.
The upper bound is independent of $C$.

Expand the six sums in $S$ in the three pairs of arguments $(n_1,n_2),(n'_1,n'_2),(n''_1,n''_2)$ in order.
Only arguments coprime to $b$ occur.
Put
\[
\begin{aligned}
 A&:=n_2n'_1n''_2, & B&:=n_1n'_2n''_1,\\
 a&:=(n_1/n'_1)^3 n_2/n'_2, & d&:=(n''_1/n'_1)(n''_2/n'_2)^3
\end{aligned}
\]
with $a,d$ interpreted modulo $b$.
Each summand is $\chi(A)\overline{\chi(B)}$ times a coefficient independent of $f,\chi$ of absolute value at most $X^{o(1)}|U(x,w;a,d)|$, with $U$ given by the product of the local averages in Lemma~\ref{lem:cubic_mean}.
Indeed the factors containing $h,v$ apart from the three $P$ terms are $h(a)v(d)$, with all other character values of modulus one.
By that lemma and independence over primes, $\E_{x,w}[|U(x,w;a,d)|^2]\ll_\circ b^{-2}$.

Group the expansion by $D:=(A,B)$, writing the corresponding sum as $S_D$.
It vanishes unless $(D,f)=1$.
For these $f$ use the reduced arguments $A/D,B/D$.
There are $O((M_1M_2)^3/D^2)$ possible pairs and each has $\ll_\circ1$ preimages by the divisor bound.
For fixed $D$ apply Lemma~\ref{lem:rationals} to these pairs, dropping the restriction $(D,f)=1$ after reduction in the nonnegative upper bound.
Their height is $O(M^6)$.
Averaging the squared coefficients over $x,w$ gives
\[
 \sum_{f\asymp F}\sum_{\chi\bmod f}^{*}\E_{x,w}[|S_D(x,w)|^2]
 \ll_\circ(F^2+M^6)(M_1M_2)^3/(D^2b^2).
\]
The triangle inequality in this joint Euclidean norm and harmonic summation give the same bound for $S$ with $D$ replaced by one.
Thus the sixth moment bound and H\"older's inequality over $O(F^2)$ characters give
\[
 \sum_{f\asymp F}\sum_{\chi\bmod f}^{*} \|V\|_0
 \ll_\circ F^2 b^{-1/3}\sqrt{M_1M_2}(1+M/F^{1/3}).
\]
Summing with weights $\ll_\circ L^{-2}$ over $k\ll L$ proves the result since $\sum_{k\ge1} k^{-5/3}<\infty$.
\end{proof}

\begin{lemma}\label{lem:cubic}
In Definition~\ref{def:cubic_data}, if $R^{2/3}Z\le Q^2$, $R^2M^3Z^2\le Q^5$ and $R^4M\le Q$, then
\[
 \sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2Z .
\]
\end{lemma}
\begin{proof}
We extend the argument of Song and Yue~\cite[Theorem~4.97]{sy26_158}.
The determinant reduction in Lemma~\ref{lem:determinant} uses only Cauchy--Schwarz on the primitive classes $[h:m]$ modulo $q$, the second moment of $K_q$ and the indicated changes of variables.
The local expansions, partial sums in $j$ and separated weights of Lemma~\ref{lem:det_tools} use no upper bound on $RZ/Q^2$.
In particular the separation uses $|j|Q/Z'\ll1$ and the smooth sum bound uses Lemma~\ref{lem:dirichlet}.

We bound $D_r$ by $O(Q^2Z X^{o(1)})$.
It suffices to treat $D\ne0$ at fixed $g,l$ with bound $\ll_\circ Q^2Z'$, since $Z'=Z/(gl)$.
The weight is $QW_2(D'/(jQ))$.
On the part principal on both $u,u'$, use the partial sums of Lemma~\ref{lem:det_tools} over each signed interval $J\le |j|<2J$.
The remaining weight $QW_2(D'/(jQ))/|j|$ has supremum and total variation $O(Q/J)$ and requires $|D'|\ll JQ$.
At fixed $u,v,v'$ there are $O(1+JQ/M')=O(JQ/M')$ choices of $u'$ since $M'\ll Q$.
Thus partial summation costs $\ll_\circ(Q/J)H'(M')^2 JQ/M'=Q^2Z'$.

For exactly one principal character on $u,u'$ we may take it on $u$ by interchanging the pairs and reversing $j$.
Then $x=0$ at every prime, so the character on $u'$ has conductor dividing $r$.
The absolute coefficient sum is $\ll_\circ\sqrt R/|j|$ by Lemma~\ref{lem:det_tools} and $n/\varphi(n)\le\tau(n)$.
Fix $v,v'$ and separate the weight.
If $|\xi|>X^\epsilon$ both smooth sums are $\ll_\circ\sqrt{H'}$.
Otherwise bound the sum on $u$ by $O(H'X^{o(1)})$ and that on $u'$ by $O(R^3X^{3\epsilon+o(1)})$ using $|\zeta|\le X^\epsilon$.
Since $\epsilon$ is arbitrary, summation over $j$ gives $\ll_\circ Q\sqrt R H'(M')^2(1+R^3)\ll_\circ Q^2 Z'$ by $R^4M\le Q$.

Now both characters on $u,u'$ are nonprincipal.
Use M\"obius inversion with $d\mid(u,v)$ and $d'\mid(u',v')$, so $(dd',gljr)=1$ by the separate unit conditions.
Put $M_1:=M'/d$ and $M_2:=M'/d'$.
Fix the sign of $j$ and write $|j|=j_1 n_0$, with all primes of $j_1$ dividing $r$ and $(n_0,r)=1$.
There are $\ll_\circ1$ choices of $j_1$.
Indeed for any $\epsilon>0$ the count up to $Y$ is at most
$Y^\epsilon\prod_{p\mid r}(1-p^{-\epsilon})^{-1}\le Y^\epsilon(1-2^{-\epsilon})^{-\omega(r)}$,
and $Y\ll Z'/Q$ is polynomially bounded.

Fix $j_1$, put $r_1:=(r,j_1)$ and $b:=r/r_1$, and use a dyadic range $L\le n_0<2L$ with $L\ll Z'/(j_1Q)$.
For $p\mid r_1$ fix the full characters of Definition~\ref{def:det_characters}.
The absolute values of their coefficients are independent of $n_0$.
In fact for $e:=\operatorname{ord}_p(j)\ge1$ the local function is supported on $z=1+p^e B\bmod p^{e+1}$ with $p\nmid B$ and there equals
\[
 |K_p(\frac{a_r g(j/p^e)^3}{l(r/p)^3y B^3})|^2 .
\]
This follows from $D'=u'v(z-1)$ and $q=D'/j$.
Changing $n_0$ from one to its current value replaces $y$ by $y/n_0^3$ and multiplies each coefficient by $\overline{h_{0,p}(n_0^3)}$.
Thus summing the absolute weights of these choices costs $\ll_\circ r_1$ by Lemma~\ref{lem:det_tools}.
At the primes of $n_0$ the expansion gives a uniform average over $\psi\bmod n_0$.

The separated weights can be taken with a common integrable majorant throughout this range.
Indeed set $\delta:=j_1 LQ/Z'\ll1$ and use logarithmic coordinates
$w:=\log(uv'/(u'v))$, $t:=\log(u'v/Z')$.
With fixed smooth cutoffs on their bounded ranges, the function
$W_2(Z'\exp(t)(\exp(w)-1)/(jQ))$ is supported on $|w|\ll\delta$ and has derivatives of orders $i,k$ in $w,t$ bounded by $O_{i,k}(\delta^{-i})$.
Thus the Fourier transform in these variables is bounded for every fixed $A$ by
\[
 O_A(\delta(1+\delta|\xi|)^{-A}(1+|\zeta|)^{-A}),
\]
by integration by parts.
The phase in Fourier inversion is $(uv')^{i\xi}(u'v)^{i(\zeta-\xi)}(Z')^{-i\zeta}$.
We may restrict to polynomial frequencies with arbitrary power saving.
The integral of the majorant is bounded for $A>1$.

At fixed frequencies the two smooth sums depend on the characters $x,h$ modulo $b$ through $x,-x+2h$ respectively, where $h$ denotes the component of $h_0$.
Set each sum to zero where its full character is principal.
By Lemma~\ref{lem:det_tools} their supremum norms are $\ll_\circ\sqrt{H'/d}$ and $\ll_\circ\sqrt{H'/d'}$.
The remaining two sums have the form $g_1(-x+3h),g_2(x+h)$ of Lemma~\ref{lem:cubic_average}.
Indeed after division by $d,d'$ the other character factors, imaginary powers and coprimalities are independent of $n_0$, since the unit conditions there are imposed by $\psi$.
The restriction $(n_0,dd'r_1)=1$ may be dropped in the nonnegative norm bound.
The factors modulo $b$ from $d,d'$ multiply to $h((dd')^3)$.
Moreover $P_{C_p}(x_p,h_p)=\overline{h_p(C_p)}P_1(x_p,h_p)$ by scaling $y$ in Definition~\ref{def:cubic_local}.
The combined phase is therefore $\overline{h(C)}$ for an allowed unit $C$ in Lemma~\ref{lem:cubic_average}.

The normalization from summing in $x,h$ with the coefficients $B_{C_p}$ is $\varphi(b)^2/b\le b$ times the normalized bilinear form there.
Consequently the cost at fixed $g,l,d,d',j_1,L$ is
\[
 \ll_\circ Qr_1 b \frac{H'}{\sqrt{dd'}} L\mathcal N ,
\]
including the absolute frequency integral.
By Lemma~\ref{lem:cubic_average} this costs
\[
\begin{aligned}
 &\ll_\circ Q\frac{Z'}{dd'}r_1 b^{2/3}(L+ML^{2/3})\\
 &\ll_\circ Q\frac{Z'}{dd'}R^{2/3}(Z'/Q+M(Z'/Q)^{2/3})\\
 &\ll_\circ Q^2\frac{Z'}{dd'},
\end{aligned}
\]
where the first step uses $H'\sqrt{M_1M_2}=Z'/\sqrt{dd'}$, the second step uses $r_1b\asymp R$, $L\ll Z'/(j_1 Q)$ and $r_1\le j_1$, and the third follows from $Z'\le Z$, $R^{2/3}Z\le Q^2$ and $R^2M^3Z^2\le Q^5$.
Sum harmonically over $d,d'$ and over the $\ll_\circ1$ remaining choices.

This proves the required bound on $D_r$.
Sum over $r$ and apply the coprime reduction of Lemma~\ref{lem:determinant}.
For each common divisor $d$ the scale conditions persist up to fixed factors, and the square root of the bound is $\ll_\circ \sqrt R Q\sqrt Z/d$.
The triangle inequality and harmonic summation finish the proof.
\end{proof}

\begin{lemma}\label{lem:transfer}
Use the family $\mathcal D(t)$ in Lemma~\ref{lem:enlarge} at an exponent $t\in[0.5315,0.53749]$.
Take a convolution of a coefficient of length $M:=X^w$ and three smooth factors of lengths $N_i$, at scales $MN_1N_2N_3\asymp X$ with the bounds of \cite[Definition~2.2]{sy26_158} and support in $[X/2,3X]$.
Suppose $0\le w\le0.145$ and $N_i\le X^{0.450}$.
In a dyadic range for conductors $f>X^{0.4998}$ with a coherent choice, fix the complementary divisor $d$ of the enlarged modulus and $l_i\mid d$.
Put $F_*\asymp f$, $m:=l_1l_2l_3$ and take $f=rq$ with $r\asymp R>1$ and $q\asymp Q$.
The contribution of each frequency range is bounded by
\[
 X^{o(1)}\frac{X}{\varphi(d)M m F_*^2}\sum_{r,q}|T_{r,q}|,
 \qquad Z\ll X^{1.5\cdot10^{-6}}F_*^3 m M^2/X ,
\]
using at most $X^{o(1)}$ ranges and sums as in Definition~\ref{def:cubic_data}, up to arbitrary power saving.
\end{lemma}
\begin{proof}
We give the frequency reduction of Song and Yue~\cite[Lemmas~3.638--3.642]{sy26_156} for the indicated range of $w$.
For a primitive $\chi\bmod f$ impose coprimality to $d$ in the coefficient and expand it in the three smooth sums by M\"obius inversion.
For the terms $l_i\mid n_i$ use Lemma~\ref{lem:quad_tools}, giving the factors
\[
 \frac{\chi(l_i)N_i\tau_f(\chi)}{l_i f}
 \sum_{h_i\ne0}\overline{\chi(h_i)}\widehat W_i(h_iN_i/(l_i f)).
\]
Retain dyadic ranges of $|h_i|$ at scales $1\le H_i\ll X^{5\cdot10^{-7}}l_iF_*/N_i$ by rapid decay, using a smooth partition.
In particular $F_*/N_i\gg X^{0.0498}$.
For fixed signs put $\sigma:=\operatorname{sgn}(h_1h_2h_3)$.
For squarefree $f>1$, character orthogonality gives
\[
 \frac1{\varphi(f)}\sum_{\chi\bmod f}^*\tau_f(\chi)^3\overline{\chi(y)}
 = f K_f(y).
\]
Indeed at $p$ removing the principal character adds $1/(p-1)$ to the unrestricted normalized sum, and the local Gauss sums acquire factors $\chi_p(f/p)$ by the Chinese remainder theorem.

Let $a_f$ denote the chosen unit modulo $f$.
For each coefficient index $n$ use $y:=\sigma a_f|h_1h_2h_3|/(mn)$, using the zero convention on nonunits.
For fixed $d,l_i$, the unit $a_{rq}:=\sigma a_f/m$ has fixed reduction modulo $r$ for each $r$ by coherence.
Use the same primewise choices for omitted pairs and the unit one on primes dividing $d$.
To remove the dependence of the three Fourier weights on $f$, regard their product as $G(f/F_*)$ on $[1,2]$ and use
\[
 G(f/F_*)=G(1)+\int_1^2\ind_{s\le f/F_*}G'(s)\,\d s .
\]
Each derivative term replaces one weight by its derivative multiplied by its argument and a bounded scalar.
All fixed derivatives in $|h_i|/H_i$ are $\ll_\circ1$ by the Schwartz bounds.
Thus one may take absolute values after summation over the characters and then drop the remaining restrictions on the moduli.
The resulting bound has factor $O(N_1N_2N_3/(\varphi(d)m F_*^2))$ and $Z=MH_1H_2H_3$ satisfies the asserted bound by multiplication of the three cutoffs.
\end{proof}

\begin{lemma}\label{lem:three}
For $0.53158\le t\le0.53749$ put $a:=0.30+4(t-0.5)+0.000004$ and
\[
 w_*:=\min\{0.145,(1-t-8(2t-1)/3-0.000010)/2,(9-15t)/7-0.000003\}.
\]
For a convolution as in Lemma~\ref{lem:transfer} with $N_iN_l\ge X^{1-a-o(1)}$ for distinct $i,l$ and $0\le w\le w_*$, the sequence belongs to $\mathcal E_C(t-0.0000002)$ for every fixed $C$.
\end{lemma}
\begin{proof}
We check the exponent range in the argument of Song and Yue~\cite[Lemmas~3.638--3.642]{sy26_156}.
Fix a coherent choice.
The principal character cancels in the discrepancy.
For conductors $1<f\le X^{0.4998}$ write the enlarged modulus as $df$.
Every primitive character modulo $f$ induces a character modulo $df$ by restricting to integers coprime to $d$.
In a dyadic block $f\asymp F_*$ at fixed $d$, the contribution is at most
$X^{o(1)}\sqrt{X(F_*^2+M)}/\varphi(d)$.
Indeed the three smooth sums have product $\ll_\circ\sqrt{X/M}$ by the smooth character estimate of Lemma~\ref{lem:det_tools} applied to the convolution of the three factors.
The coefficient sum satisfies the mean square bound in Lemma~\ref{lem:quad_tools}.
Cauchy--Schwarz gives the stated block bound since the total weight is $O(F_*)$.
Hence the block contributes $\ll_\circ X^{0.9998}/\varphi(d)$ since $M\le X^{0.145}$ and $F_*\le X^{0.4998}$.
For the large conductors, the placement of a divisor of the conductor is verified below.
Here $w_*\le0.145$ and $N_i\le X^{a+o(1)}\le X^{0.450}$ by the other two lengths and $MN_1N_2N_3\asymp X$.

Write $\theta:=\log_X(df)$, $\nu:=\log_X f$, $U:=\theta-\nu$ and $\epsilon:=10^{-9}$, so $t-10^{-7}\le\theta\le t$.
For $\nu>0.4998$ take $y_0:=2\theta-1-3U/4+0.000002$.
There is a divisor of $df$ of exponent within $2\epsilon$ of $y_0$.
Indeed $0.039<y_0<0.075$ and $\theta-y_0>0.46$.
In the placement of \cite[Lemma~4.100]{sy26_158} the primes of lengths at least $0.057$ have total at most $0.3738$ and go in the larger part.
Place the remaining primes in decreasing order.
For a failure at length $y$ with $\epsilon<y<0.057$ the assigned total including that prime, plus $y$, would exceed $\theta$.
It is at most $\max(t-0.0000002,0.52497,0.49999+y)-2y<\theta$ by the two list conditions as in \cite[Lemma~4.153]{sy26_158}.
Any later failure leaves at most $2\epsilon$ space.

Take $r$ to be the greatest common divisor of the chosen divisor and $f$ and put $s':=\log_X r$.
We have
\[
 2\nu-1+0.0000019< y_0-U-2\epsilon\le s'\le y_0+2\epsilon,
\]
where the first step follows by substitution and $U\ge0$, the second step follows since at most the divisor $d$ is lost, and the third step follows from the upper endpoint of the placement.
Also $s'>0.0075$ since $y_0-U=(\theta+7\nu)/4-1+0.000002$, $\theta\ge0.5315799$ and $\nu>0.4998$.
We have $5s'+w-\nu\le9t-5+0.145+0.000011<0$ by substitution since the coefficient of $U$ is negative.
This gives $R^4 M\le Q$.
For the two remaining hypotheses of Lemma~\ref{lem:cubic} we have
\[
\begin{aligned}
 \log_X(R^{2/3}Z/Q^2)
 &\le (8/3)s'+\nu+\log_X m+2w-1+0.0000015+o(1)\\
 &\le (8/3)(2t-1)+t+2w-1+0.00000684+o(1)\\
 &\le -0.00000316+o(1),\\
 \log_X(R^2 M^3 Z^2/Q^5)
 &\le 7s'+\nu+2\log_X m+7w-2+0.000003+o(1)\\
 &\le 15t-9-U/4+7w+0.000017014+o(1)\\
 &\le -0.000003986+o(1),
\end{aligned}
\]
where in each calculation the first step follows from Lemma~\ref{lem:transfer} with $RQ\asymp F_*$, the second follows by substituting the upper bound on $s'$, $\nu=\theta-U$, $m\le d^3$ and $\theta\le t$, and the third follows from the respective bounds on $w$ and $U\ge0$.
For the contribution $E_d$ of a fixed range there, we have
\[
\begin{aligned}
 (\varphi(d)|E_d|/X)^2
 &\le X^{o(1)} F_* RQ^2Z/(M^2m^2F_*^4)\\
 &\ll X^{1.5\cdot10^{-6}+o(1)}F_*^2/(XRm)\\
 &\ll X^{-0.0000004+o(1)},
\end{aligned}
\]
where the first step follows from Cauchy--Schwarz over $O(F_*)$ moduli and Lemma~\ref{lem:cubic}, the second step follows from the bound on $Z$ and $RQ\asymp F_*$, and the third step follows from the lower bound on $s'$.
Choose just one splitting for each modulus.
For fixed $d$ there are $X^{o(1)}$ divisor and scale choices.
Summation over $d$ costs $\sum_{d\le X}1/\varphi(d)\ll(\log X)^{O(1)}$ by Lemma~\ref{lem:divisor_moments}.
This also sums the small conductors.
We have a fixed power saving for each coherent choice on $\mathcal D(t)$.
For the maxima in the lists and the divisor weights use the averaging and truncation in the proof of Lemma~\ref{lem:late_bilinear}.
The pointwise divisor bound used there holds also for the present convolution, since its coefficients are divisor-bounded.
Lemma~\ref{lem:enlarge} proves the assertion.
\end{proof}

\begin{lemma}\label{lem:cost_tight}
Put $d_*:=0.5326952$ and retain only the moduli $q_0\le X^{0.53269315}$ in $\mathcal Q^*(d_*)$.
For a convolution as in Lemma~\ref{lem:transfer} at $t:=0.5326933$ with
\[
 N_iN_l\ge X^{1-0.4294849-o(1)}\quad(i\ne l),
 \qquad 0\le w\le0.14422736,
\]
the estimate of Definition~\ref{def:distribution} holds on this restricted family for any fixed list size.
\end{lemma}
\begin{proof}
Take $t_*:=0.5326933$ and enlarge each $q_0$ to a squarefree product $q_0 c$ of exponent $\theta\in[t_*-10^{-7},t_*]$ as in Lemma~\ref{lem:enlarge}.
Its proof applies with $Y:=X^{t_*}/q_0\ge X^{0.00000015}$ and $l\ge150$.
The primes of $c$ have lengths in $[0.89\cdot10^{-9},10^{-9}]$, and there are at most $543000000$ of them.
The original two lists are used only for placing a divisor of the enlarged modulus.

Repeat the proof of Lemma~\ref{lem:three} through the treatment of the small conductors.
For the large conductors use the notation $df=q_0c$, $\nu:=\log_X f$, $U:=\theta-\nu$ and put
\[
 y_0:=2\theta-1-3U/4+0.00000003.
\]
There is a divisor of $df$ of exponent between $y_0$ and $y_0+10^{-6}$.
Indeed the primes of length at least $0.057$ fit in the second part of capacity $\theta-y_0>0.46$ as before.
Fill both parts of capacities $y_0,\theta-y_0$ in decreasing order through the primes of length $y>10^{-6}$.
If such a prime fails to fit, the total including it plus $y$ exceeds $\theta$.
This contradicts
\[
 \max(d_*,0.52497,0.49999+y)-2y<\theta
\]
by the two list bounds as in Lemma~\ref{lem:three}.
Then add remaining primes to the first part until its length reaches $y_0$.
This gives the asserted interval.

Take $r$ to be the greatest common divisor of this divisor with $f$.
As in Lemma~\ref{lem:three}, $s':=\log_X r$ satisfies
\[
 2\nu-1+0.00000003\le y_0-U\le s'\le y_0+10^{-6}
\]
and $s'>0.0075$, $5s'+w-\nu<0$.
In the proof of Lemma~\ref{lem:transfer} retain the ranges with
$H_i\ll X^{5\cdot10^{-9}}l_i F_*/N_i$.
The same Schwartz bounds give arbitrary power saving on the other ranges, and the retained weights still have every fixed derivative $\ll_\circ 1$.
This replaces $1.5\cdot10^{-6}$ by $1.5\cdot10^{-8}$ in the bound on $Z$.
The reduction uses only the indicated sizes, squarefreeness and coherence.
With $m\le d^3$ the two remaining exponents in Lemma~\ref{lem:cubic} are bounded above, up to $o(1)$, by
\[
\begin{aligned}
 (8/3)(2t_*-1+0.00000103)+t_*+2w-1+1.5\cdot10^{-8}&<-0.004,\\
 15t_*-9+7w+7\cdot0.00000103+3\cdot10^{-8}-U/4&<-0.0000017.
\end{aligned}
\]
Here the coefficients of $U$ arise by substituting $s'\le 2\theta-1-3U/4+0.00000103$ and $\nu=\theta-U$ in the two bounds of Lemma~\ref{lem:three}.
The bound on $(\varphi(d)|E_d|/X)^2$ in that proof becomes $X^{-1.5\cdot10^{-8}+o(1)}$ by the lower bound on $s'$.
The summations and insertion of the divisor weights and maxima are unchanged.
\end{proof}

\subsection{A short factor in the coefficient}

\begin{lemma}\label{lem:short_inverse}
Let $C\ge1$, $q$ and $|\xi|$ be polynomially bounded in $X$.
For a character $\chi\bmod q$ and a smooth $W$ on a fixed compact subinterval of $(0,\infty)$ with all fixed derivatives $\ll_\circ1$, we have
\[
 \sum_n\mu(n)\chi(n)n^{i\xi}W(n/C)\ll_\circ\sqrt C .
\]
\end{lemma}
\begin{proof}
Put $e:=1$ for a principal character and $e:=0$ otherwise.
The function $D(s):=L(s,\chi)((s-1)/(s+1))^e$ is holomorphic and nonzero for $\Re s>1/2$ by Lemma~\ref{lem:dirichlet}.
Fix $0<\epsilon<1/4$ and a polynomially bounded $v$.
On the closed disk of center $2+iv$ and radius $R:=3/2-\epsilon/2$ we have $|D|\le X^{O(1)}$.
Indeed the character sums through $u\ge1$ are $eu\varphi(q)/q+O(q)$ by periodicity, so partial summation gives the bound after removing the pole.
Take the holomorphic logarithm there, normalized by the Euler product and the logarithm of the pole factor at the center.
It is bounded independently of $v,q$ on the disk of radius $1/2$, and its real part is bounded above by $O(\log X)$ on the larger disk.

The Taylor coefficients $a_j$ of this logarithm at the center satisfy
\[
 |a_j|\ll_\epsilon\min(2^j,R^{-j}\log X).
\]
The first bound follows from the smaller circle.
For $j\ge1$ the $j$th Fourier coefficient of the real part on the larger circle is $R^ja_j/2$.
The mean of this real part equals $\Re a_0=O(1)$, so its absolute integral is $O(\log X)$.
This gives the second bound, also valid for $j=0$.
On the disk of radius $3/2-\epsilon$ these bounds give $\log D=o(\log X)$ uniformly.
Indeed sum the first estimate up to any fixed degree, and divide the remaining geometric bound by $\log X$ before letting the degree tend to infinity.
Thus $1/L(s,\chi)\ll_\circ1$ for $1/2+\epsilon\le\Re s\le2$ and polynomially bounded imaginary parts.

Mellin inversion on $\Re s=2$ gives the sum in the statement as the integral of $C^s\widehat W(s)/L(s-i\xi,\chi)$ against $\d s/(2\pi i)$, with $\widehat W(s):=\int_0^\infty W(y)y^{s-1}\,\d y$.
Truncate at height $X$ and move to $\Re s=1/2+\epsilon$.
The tails on the original line and the horizontal integrals have arbitrary power saving by integration by parts in $\widehat W$.
The remaining integral is $\ll_\circ C^{1/2+\epsilon}$, proving the lemma since $\epsilon$ is arbitrary.
\end{proof}

\begin{lemma}\label{lem:short_average}
In Lemma~\ref{lem:cubic_average} suppose that $a_i$ is the Dirichlet convolution of a coefficient on scale $B_i$ bounded by $X^{o(1)}$ and
\[
 \mu(n)\ind_{(n,d_i)=1}\chi_i(n)n^{i\xi_i}W_i(n/C_i)
\]
on scale $C_i$, with fixed polynomially bounded data as in Lemma~\ref{lem:short_inverse}.
Here $B_iC_i\asymp M_i$, $C_1C_2\ll C^2$ and $B_1 B_2\ll B^2$, with all scales at least one.
Then
\[
 \mathcal N\ll_\circ b^{-1/3}\sqrt{M_1M_2}C^{2/3}(1+B/L^{1/3}).
\]
\end{lemma}
\begin{proof}
Write $g_i=G_i A_i$ for the sums from the two factors in order, with all character twists of Lemma~\ref{lem:cubic_average} on each.
By Lemma~\ref{lem:short_inverse} we have $|A_i|\ll_\circ\sqrt{C_i}$, incorporating the coprimality condition into the character.
Use $V_0$ for the matrix of Lemma~\ref{lem:cubic_average} with $G_i$ in place of $g_i$.
If $N_6(T):=(\sum_j\sigma_j(T)^6)^{1/6}$ for the singular values of a matrix $T$, the proof there bounds the average of $N_6(V_0)$ by
\[
 b^{-1/3}\sqrt{B_1B_2}(1+B/L^{1/3})X^{o(1)} .
\]
Indeed $N_6(V_0)^6=\|V_0V_0^*V_0\|_{\rm HS}^2$.
In that proof the height of the reduced arguments is $O((B_1B_2)^3)$, since the product before reduction contains three factors on each scale.
Thus the term $M^6$ in the large sieve bound may be replaced by $B^6$.
The bound holds with the same freedom in the phase parameter of $V_0$.

Fix a representative $x_0$ modulo $2G$ and write $x=2X_0+x_0$, $y=2Y_0-x_0$, choosing one lift of each argument.
On these rows and columns the solutions of $2h=x+y$ are $h=X_0+Y_0+\delta$ for $\delta\in G[2]$.
There are $|G/2G|=|G[2]|\le2^{\omega(b)}$ choices of each of $x_0,\delta$.
For fixed $\delta$ the summand from $V_0$ is an average of restrictions of $V_0$ with modified phase parameters, multiplied by unit row, column and constant factors.
Indeed average $(h-X_0-Y_0-\delta)(z)$ over the units $z\bmod b$ to select the solution.
The factor $h(z)$ changes only the phase parameter, and $X_0,Y_0$ depend on the row and column separately.

To obtain the summand from $V$, multiply entries by
\[
 K(x,y):=A_1(X_0+3Y_0-x_0+3\delta)A_2(3X_0+Y_0+x_0+\delta)
\]
on this rectangle, and put $K=0$ elsewhere.
Entrywise multiplication by $K$, written $T\mapsto K\circ T$, has norm $\ll_\circ(C_1C_2)^{1/2}$ for the Hilbert--Schmidt norm by the pointwise bound.
For the operator norm it has norm $\ll_\circ C_1C_2$, since expansion of the two sums gives $O(C_1C_2)$ products of row and column factors bounded by $X^{o(1)}$.
We claim that
\[
 \|K\circ T\|_{\rm op}\ll_\circ(C_1C_2)^{5/6}N_6(T).
\]
Normalize $N_6(T)=1$ and in a singular value decomposition replace each positive singular value $\sigma$ by $\sigma^{3(1-z)}$, leaving zeros unchanged.
The resulting matrix $T(z)$ has Hilbert--Schmidt norm one on $\Re z=0$ and operator norm one on $\Re z=1$.
Test $K\circ T(z)$ between two fixed unit vectors.
Divide the resulting scalar function by $(C_1C_2)^{(1+z)/2}$, multiply by $\exp(z^2)$ and apply the maximum modulus principle on rectangles of increasing height in the strip.
The function tends uniformly to zero at the horizontal ends for each fixed matrix.
The two norm bounds give the claim at $z=2/3$.

Apply the claim to the modified matrices, with the unit factors included.
Averaging and summing over the choices above costs $\ll_\circ1$ in addition to the displayed bounds, since the proof for $N_6$ is uniform even for a phase parameter chosen separately for each modulus and character.
Finally $(C_1C_2)^{5/6}\sqrt{B_1B_2}\ll C^{2/3}\sqrt{M_1M_2}$, proving the result.
\end{proof}

\begin{lemma}\label{lem:short_three}
Use Lemma~\ref{lem:transfer} with $0.53275<t<0.53283$, $w\le0.145$.
Suppose the coefficient is a convolution of a coefficient bounded by $X^{o(1)}$ on scale $M/P$ and $\mu(n)W(n/P)$ on scale $P:=X^\lambda$, with $W$ as in Lemma~\ref{lem:short_inverse}.
Suppose that for some $k\in\{1,2\}$ we have $c:=\lambda/k$ satisfying
\[
 15t-9+7w+0.000018\le c\le
 \frac32(1-\frac83(2t-1)-t-2w-0.000007).
\]
Then the sequence belongs to $\mathcal E_D(t-0.0000002)$ for each fixed list size $D$.
\end{lemma}
\begin{proof}
Put $C:=X^c$. In Lemma~\ref{lem:cubic} replace the first two scale conditions by
\[
 R^{2/3}Z C^{2/3}\le Q^2,\qquad R^2M^3 Z^2\le Q^5 C .
\]
In every reduction imposing $D\mid uv$ on an argument of the coefficient, let $u$ be the short variable and put $D_1:=(D,u)$, $D_2:=D/D_1$.
Divide $u,v$ by $D_1,D_2$ respectively and impose coprimality of $u/D_1$ with $D_2$.
For squarefree $D_1$ the short coefficient becomes $\mu(D_1)\mu(u/D_1)$ times the coprimality restriction with $D_1$ and the smooth weight at the reduced scale.
For other $D_1$ it vanishes.
Thus each reduction costs at most $\tau(D)$ cases.
Twists by characters and imaginary powers, and the separate coprimalities, respect this factorization.
In particular the twists at primes of $r_1$ in that proof are fixed independently of $n_0$, and the conditions at primes of $n_0$ still come from $\psi$.
All reduced short and long scales are bounded by constant multiples of $P,M/P$ respectively.
For $k=1$ use this separation on both arguments.
For $k=2$ separate only the first argument, leaving the full coefficient on the second.
This coefficient is still bounded by $X^{o(1)}$ by the divisor bound.
Its short factor may be taken to be the indicator of one, using a smooth weight supported near one.
Thus in both cases the products of the two short scales and the two long scales are $\ll C^2$ and $\ll (M/C)^2$ respectively.

Apply Lemma~\ref{lem:short_average} with $B:=M/C$ in the case of two nonprincipal characters on $u,u'$ of Definition~\ref{def:determinant}.
The cost at fixed $g,l,d,d',j_1,L$ in Lemma~\ref{lem:cubic} is now
\[
\begin{aligned}
 &\ll_\circ Q\frac{Z'}{dd'}r_1 b^{2/3} C^{2/3}(L+(M/C)L^{2/3})\\
 &\ll_\circ Q\frac{Z'}{dd'} R^{2/3} C^{2/3}(Z'/Q+(M/C)(Z'/Q)^{2/3})\\
 &\ll_\circ Q^2\frac{Z'}{dd'},
\end{aligned}
\]
where the first step follows from the new average, the second from $r_1 b\asymp R$, $r_1\le j_1$ and $L\ll Z'/(j_1Q)$, and the third from the two new scale conditions and $Z'\le Z$.
These same upper scales may still be used after division by a common divisor of $h,m$, while the product scale $Z$ decreases by its square.
The principal terms and the summations in Lemma~\ref{lem:cubic} are unchanged.

Use this estimate in the proof of Lemma~\ref{lem:three}.
The small conductors, divisor placement, bound $R^4M\le Q$ and final summation there use only $w\le0.145$, $N_i\le X^{0.450}$ and the indicated range of $t$.
The two exponents in its remaining scale comparisons are now bounded, up to $o(1)$, by
\[
\begin{aligned}
 &\frac83(2t-1)+t+2w-1+0.00000684+2c/3\le-0.00000016,\\
 &15t-9+7w+0.000017014-c\le-0.000000986,
\end{aligned}
\]
where the bounds follow by adding the exponent of $C^{2/3}$ and subtracting that of $C$ respectively, then substituting the hypotheses on $c$.
This proves the assertion.
\end{proof}

\subsection{Products of local incidence matrices}

We use a shorter range in one of the two groups in Lemma~\ref{lem:late_bilinear}.
For this purpose we estimate a sum of incidence matrices over a frequency window.
We first work at one prime.

\begin{definition}\label{def:incidence_operator}
For an odd prime $p$ put $\psi:=e_p$ and $\phi_t(x):=\psi(tx)$ for $x,t\in\mathbb F_p$ in this subsection.
Use the norm $\|f\|_2^2:=\E_x[|f(x)|^2]$ and write $\|A\|$ for the induced matrix norm.
Use ordinary matrix multiplication.
For $a\in\mathbb F_p^\times$ and $u,v\in\mathbb F_p$ put
\[
 A_{u,v}(s,t):=p^{-3/2}\sum_{E\ne0,j}
 \psi(\frac{a}{E(j+sE)}-\frac{a}{E(j+tE)}+uE+vj),
\]
with zero summand at a pole.
\end{definition}

\begin{definition}\label{def:ft_tool}
Use middle extension sheaves on $\mathbb A^1$ pure of weight zero on the lisse open.
The conductor is the generic rank plus the number of geometric singularities on $\mathbb P^1$ plus the sum of the Swan conductors.
Write $\mathcal L_{\psi(tx)}$ for the Artin--Schreier sheaf with trace $\phi_t(x)$.
It has break one at infinity for $t\ne0$ and is lisse on $\mathbb A^1$.
Use the normalized Fourier transform
\[
 \widehat f(z):=-p^{-1/2}\sum_{x\in\mathbb F_p}\psi(xz)f(x)
\]
and the opposite sign in the character for its inverse.
\end{definition}

\begin{lemma}[Katz~{\cite[Sections~8.2.3--8.2.5, 8.4.1 and~8.5.5--8.5.6]{k88}}, Fouvry, Kowalski and Michel~{\cite[Sections~3.3--3.4 and Theorem~4.1]{fkm15}}, Sawin, Forey, Fres\'an and Kowalski~{\cite[v4, Corollary~7.4 and Theorem~7.13(1)]{sffk23}}]\label{lem:fourier_tools}
In Definition~\ref{def:ft_tool} the following hold.
\begin{itemize}
\item The sheaves are geometrically semisimple and the traces at every point are bounded in absolute value by the generic rank.
Over any finite field of cardinality $q$, the traces $f,g$ of two geometrically irreducible sheaves of bounded conductor which are not geometrically isomorphic satisfy
$|\E_x[f(x)\overline{g(x)}]|\ll q^{-1/2}$.
For each such $f$ we have $\E_x[|f(x)|^2]=1+O(q^{-1/2})$.
\item Let $F$ be geometrically irreducible and not geometrically isomorphic to any $\mathcal L_{\psi(tx)}$ over the algebraic closure.
Its Fourier transform is a geometrically irreducible middle extension of the same kind, with trace the Fourier transform of the trace, conductor bounded in terms of the original conductor and inverse given by the opposite sign.
\item At a geometric point $z$, this Fourier transform is lisse if and only if every break at infinity of $F\otimes\mathcal L_{\psi(zx)}$ is at least one.
\end{itemize}
\end{lemma}

\begin{lemma}\label{lem:inc_matrix}
In Definition~\ref{def:incidence_operator} we have $\|A_{u,v}\|\ll1$ for $(u,v)\ne(0,0)$ and $\|A_{0,0}\|\ll\sqrt p$.
For $v\ne0$ put $c:=u/v$.
In coordinates $s-c,t-c$ the matrix differs by $O(p^{-1/2})$ in operator norm from
\[
 J C_v J,\qquad
 Jf(s):=\ind_{s\ne0} f(1/s),\qquad
 C_v f(s):=p^{-1/2}\sum_{t\ne s}\mathrm{Kl}_3(\frac{-av^2}{s-t}) f(t).
\]
Here $Jf(0):=0$.
\end{lemma}
\begin{proof}
In the basis $(\phi_x)_x$ the entry in row $x$ and column $y$ is
\[
 p^{-1/2}
 \sum_{E\ne0,\ vE=y-x}\psi(uE)
 \mathrm{Kl}_2(-ax/E^2)\mathrm{Kl}_2(-ay/E^2).
\]
Indeed set $k:=j+sE$, $l:=j+tE$ in the two transforms.
Summing over $j$ imposes the displayed relation and the sums over $k,l$ give the two real Kloosterman sums, including the convention at zero.
For $v=0$ the matrix is diagonal.
The bound for $u=0$ follows from Lemma~\ref{lem:kloosterman_tool}.
For $u\ne0$ and $x\ne0$, the squared Kloosterman sum as a function of $E$ is the trace of a bounded conductor sheaf tame at infinity, by Lemma~\ref{lem:kloosterman_tool}.
It has no constituent isomorphic to $\mathcal L_{\psi(-uE)}$.
Lemma~\ref{lem:fourier_tools} gives the bound, and for $x=0$ it follows directly.

Suppose $v\ne0$.
Taking $j+cE$ as the new variable gives $A_{u,v}(s,t)=A_{0,v}(s-c,t-c)$.
It suffices to consider $u=0$.
Let $\chi$ be the quadratic character and put $G(\eta):=\sum_{x\ne0}\eta(x)\psi(x)$ with the additive notation of Definition~\ref{def:cubic_local} for multiplicative characters.
Set
\[
 P(s,t):=\sum_{j\ne0}\psi(a(t-s)/j^2+vj).
\]
For $st(s-t)\ne0$ write $d:=1/s-1/t$.
We claim
\[
 p^{3/2}A_{0,v}(s,t)=p\mathrm{Kl}_3(-av^2/d)-P(s,t).
\]
The terms with $j=0$ give $-1+\chi(ad)G(\chi)$.
For $j\ne0$ put $E=j\alpha$, including $\alpha=0$ after combining the two fractions and subtracting $P(s,t)$.
The equation $(1+\alpha s)(1+\alpha t)=(t-s)y$ has $1+\chi(1+4y/d)$ roots.
Only $y\ne0$ occurs and the combined fraction is $a/(yj^2)$.
The constant term in the root count gives one after summing in $y,j$.
Setting $r:=d/y$ in the other term leaves
\[
 k(d):=p^{-1}\sum_{j,r\ne0}\chi(r(r+4))\psi(ar/(dj^2)+vj)
\]
with multiplier $p$.

We check $k(d)=\mathrm{Kl}_3(-av^2/d)-p^{-1}G(\chi)\chi(ad)$.
Write $J_0(\eta,\mu):=\sum_x\eta(x)\mu(1-x)$, extending all characters by zero.
For $\eta\notin\{0,\chi\}$,
\[
\begin{aligned}
 \sum_{d\ne0}\eta(d) k(d)
 &=p^{-1}\eta(-4av^2)\chi(-1)G(-\eta)G(-2\eta)J_0(\eta+\chi,\chi)\\
 &=p^{-1}\eta(-av^2)G(-\eta)^3,
\end{aligned}
\]
where the first step follows by summing first in $d$, then in $j$ and setting $r:=-4x$, and the second step follows from the identities
\[
 J_0(\eta+\chi,\chi)=G(\eta+\chi)G(\chi)/G(\eta),\qquad
 G(-2\eta)G(\chi)=\eta(1/4)G(-\eta)G(-\eta+\chi).
\]
Indeed $J_0(\mu,\nu)=G(\mu)G(\nu)/G(\mu+\nu)$ when $\mu+\nu\ne0$ by grouping the product according to the sum of the arguments.
Counting the solutions of $4x(1-x)=y$ gives $J_0(\mu,\mu)=\mu(1/4)J_0(\mu,\chi)$ for $\mu\ne0$, giving the second identity for $\mu=-\eta$.
Use also $G(\mu)G(-\mu)=\mu(-1)p$ for $\mu\ne0$ by orthogonality.
For $\eta=0,\chi$ the first line gives $-1/p,\chi(a)G(\chi)/p$, respectively, since $J_0(\chi,\chi)=-\chi(-1)$ and $J_0(0,\chi)=-1$.
The transform of $\mathrm{Kl}_3(-av^2/d)$ is $p^{-1}\eta(-av^2)G(-\eta)^3$ for every $\eta$ by expansion.
This proves the formula for $k$ by inversion and gives the claim.

On $s=t\ne0$ the unnormalized sum is $1=-P(s,t)$.
With exactly one of $s,t$ zero the root equation is linear and the sum is $1-P(s,t)$.
At $(0,0)$ it is $1-p$.
The norm of $P$ is at most $2p$, since in the additive basis each frequency receives contributions from at most two values of $j$.
The remaining exceptional entries have sum of squared absolute values $O(p^2)$.
Division by $p^{3/2}$ proves the approximation.
Finally the multiplier of $C_v$ on $\phi_x$ for $x\ne0$ is $\mathrm{Kl}_4(av^2 x)$ by expansion, and at zero it is $-p^{-3/2}$.
Lemma~\ref{lem:kloosterman_tool} proves the norm bound.
\end{proof}

\begin{definition}\label{def:trace_class}
For a finite set $S\subseteq\mathbb F_p$ use sums of boundedly many of the following functions with bounded complex coefficients.
\begin{itemize}
 \item traces of geometrically irreducible middle extension sheaves as in Definition~\ref{def:ft_tool}, of bounded conductor and lisse off $S$ on the affine line,
 \item $\sqrt p\ind_{x=s}$ for $s\in S$.
\end{itemize}
Denote this class by $\mathcal V(S)$.
We allow the bounds to depend on the fixed number of operations.
\end{definition}

\begin{lemma}\label{lem:trace_step}
For $v\ne0$, $A_{u,v}$ maps $\mathcal V(S)$ into $\mathcal V(S\cup\{u/v\})$ up to an error of norm $O(p^{-1/2})$.
\end{lemma}
\begin{proof}
Each function in Definition~\ref{def:trace_class} has bounded norm.
By Lemma~\ref{lem:inc_matrix} it suffices to work with $JC_vJ$ after translation.
Under $J$ the nonzero exceptional points are inverted, and zero is added to the exceptional set.
Indeed on the units this is ordinary pullback and the value at zero can be removed by adding a multiple of the indicated point mass.
Thus it suffices to check that $C_v$ preserves $\mathcal V(S)$ up to the stated error.

The point mass at $s$ gives the trace of $\mathrm{Kl}_3(-av^2/(x-s))$ off $s$, with change at $s$ of bounded size upon taking the middle extension.
An additive character is an eigenvector with bounded eigenvalue.
Take any remaining trace $f$ of a sheaf $F$.
By Lemma~\ref{lem:fourier_tools} we have the irreducible Fourier transform $\widehat F$.
The Fourier transform of $C_v f$ is the product of $\widehat f(z)$ with $\mathrm{Kl}_4(-av^2 z)$ off zero by the multiplier calculation.
Form the tensor product there and take the middle extension from the common lisse open.
The conductor stays bounded, since the ranks and the number of singular points are bounded and breaks in a tensor product are at most the maximum of the two largest breaks.
The change on the bounded number of omitted points is bounded pointwise, so its norm is $O(p^{-1/2})$ also after Fourier inversion.

For clarity, on decomposing a pure sheaf geometrically it suffices to take the geometrically irreducible constituents fixed up to isomorphism by Frobenius.
The other isotypic components are permuted without fixed points and contribute zero to the trace at rational points.
On a fixed isotypic component choose a Frobenius action on the irreducible factor and write the action on its multiplicity space as a matrix.
Absorb one of its eigenvalues in the action on the irreducible factor.
The resulting factor is pure of weight zero and the remaining eigenvalue ratios have modulus one by purity.
Thus the coefficients in the trace decomposition are bounded by the multiplicities.

For any geometric $s\notin S$ the breaks of $\widehat F\otimes\mathcal L_{\psi(-sz)}$ at infinity are all at least one by Lemma~\ref{lem:fourier_tools} applied to the inverse transform.
They stay at least one on tensoring with the fourth Kloosterman sheaf by Lemma~\ref{lem:kloosterman_tool}, since its break is $1/4$.
The same holds for every constituent.
A constituent of the form $\mathcal L_{\psi(tz)}$ must therefore have $t\in S$ and gives a point mass there under inversion.
All remaining constituents give middle extensions lisse off $S$ by Lemma~\ref{lem:fourier_tools}.
This proves the assertion.
\end{proof}

\subsection{Translated products}

Through Lemma~\ref{lem:mixed_triple} work over all finite extensions $k$ of a fixed finite field $k_0$ of odd characteristic.
Put $q:=|k|$ and use a nontrivial additive character lifted by trace.
Definitions~\ref{def:incidence_operator}, \ref{def:ft_tool} and~\ref{def:trace_class} and Lemmas~\ref{lem:inc_matrix} and~\ref{lem:trace_step} apply with the field and its size so changed.
Indeed their proofs use character orthogonality, the quadratic root count and the same sheaf estimates over $k$.
Use uniform probability for function norms and put $\|M\|_{\rm HS}^2:=\tr[MM^*]$ for matrices.
Through Lemma~\ref{lem:cotlar_primes} set $A_{0,0}:=0$ and retain Definition~\ref{def:incidence_operator} at other arguments.
We have $A_{u,v}^*=A_{-u,-v}$, leaving the center $u/v$ unchanged for $v\ne0$.

\begin{lemma}[Katz~{\cite[Theorem~11.1]{k88}}]\label{lem:wild_kl}
The geometric monodromy group of $\mathcal K_4$ is $\mathrm{Sp}_4$.
\end{lemma}

\begin{lemma}[Deligne and Katz~{\cite[Theorem~7.0.7, Sections~8.2.3--8.2.5, 8.4.1 and~8.5.2--8.5.6]{k88}, \cite[proof of Theorem~16.1]{k12}}]\label{lem:ft_weights}
Let $F$ be as in the second part of Lemma~\ref{lem:fourier_tools}.
Write $\operatorname{drop}_a F$ for the generic rank minus the dimension of the stalk at $a$, using the middle extension also at infinity.
Let $b_i$ denote the breaks at infinity with multiplicity.
Then
\[
 \operatorname{drop}_0\widehat F=\sum_i\max(0,1-b_i).
\]
The stalk of $\widehat F$ at zero is $H^1_c(\mathbb A^1_{\bar k},F)$ with weights shifted down by one.
For $j:\mathbb A^1\hookrightarrow\mathbb P^1$, $H^1(\mathbb P^1_{\bar k},j_* F)$ is pure of weight one.
The weights of the eigenvalues on a middle extension stalk are $1-e$ with one entry per unipotent inertia block of size $e$.
Here the blocks are taken on the generalized eigenspace of eigenvalue one for tame inertia on the wild inertia invariants.
\end{lemma}

\begin{lemma}\label{lem:ft_blocks}
For $F$ as in Lemma~\ref{lem:ft_weights}, the unipotent blocks of $\widehat F$ at zero of size greater than one have sizes $e+1$, with one occurrence for each unipotent block of $F$ at infinity of size $e$.
\end{lemma}
\begin{proof}
The projective middle extension has no global geometric section by irreducibility and exclusion of the trivial sheaf.
The exact sequence for the point at infinity gives
\[
 0\longrightarrow F_{\bar\eta}^{I_\infty}
 \longrightarrow H^1_c(\mathbb A^1_{\bar k},F)
 \longrightarrow H^1(\mathbb P^1_{\bar k},j_*F)\longrightarrow0,
\]
where $\bar\eta$ is a geometric generic point.
By Lemma~\ref{lem:ft_weights} the strictly negative weights of the transformed stalk at zero are precisely $-e$, giving the result by the same lemma.
\end{proof}

\begin{lemma}[Katz~{\cite[Sections~2.3.1 and~8.5.2--8.5.6]{k88}}]\label{lem:crossing_euler}
On an open subset of the projective line the compactly supported Euler characteristic of a tame lisse sheaf of rank $h$ is $h$ times two minus $h$ times the number of missing geometric points.
In Lemma~\ref{lem:ft_weights}, if $F$ is lisse off zero on the affine line and tame at zero, then
\[
 \operatorname{rank}\widehat F=\operatorname{drop}_0 F+\sum_i\max(0,b_i-1).
\]
\end{lemma}

\begin{lemma}\label{lem:irreducible_column}
Let $v\ne0$ and $c:=u/v$.
Take for $f$ either $\sqrt q\,\ind_{x=y}$ with $y\ne c$ or the trace of a geometrically irreducible, geometrically nonconstant sheaf as in Definition~\ref{def:ft_tool}, lisse at $c$.
Then $A_{u,v} f$ is a single geometrically irreducible trace of the same class up to a fixed sign and an error $O(q^{-1/2})$ in function norm.
The only possible affine singularities of the output sheaf are $c$ and the original point or affine singularities.
At $c$ inertia is tame unipotent with invariant dimension one third of the rank.
The conductor is bounded in terms of the input conductor in the trace case, and absolutely in the point case.
\end{lemma}
\begin{proof}
Use $JC_vJ$ in centered coordinates by Lemma~\ref{lem:inc_matrix}.
For a point at $s_0:=y-c\ne0$ the assertion follows from Lemma~\ref{lem:kloosterman_tool} by pulling back $\mathcal K_3$ under
\[
 s\longmapsto -av^2/(1/s-1/s_0).
\]
The change of the bounded values at $0,s_0$ costs $O(q^{-1/2})$ in norm.

For a trace let $G$ be the middle extension after the first inversion.
It is lisse at infinity and geometrically nonconstant, so it cannot be an additive sheaf.
Put $r:=\operatorname{rank}G$ and $d:=\operatorname{rank}\widehat G$.
The transform $\widehat G$ is lisse off zero by Lemma~\ref{lem:fourier_tools}.
At zero it has $r$ blocks of size two by Lemma~\ref{lem:ft_blocks}.
Their contribution to the drop is already $r$, the full drop by Lemma~\ref{lem:ft_weights}.
In particular $d\ge2r$ and inertia is unipotent with every remaining block of size one.

Write $T$ for the middle extension of $\widehat G$ tensored on the units with the pullback of $\mathcal K_4$ under $z\mapsto-av^2z$.
We show that $T$ is geometrically irreducible.
In the joint geometric group the kernel of projection to the first factor maps to a normal subgroup of $\mathrm{Sp}_4$ by Lemma~\ref{lem:wild_kl}.
If this kernel is finite, the joint Lie algebra injects into the first endomorphism algebra and surjects onto $\operatorname{Lie}(\mathrm{Sp}_4)$.
The logarithm $N$ of a joint tame generator at zero lies in the joint Lie algebra since the generator is unipotent.
In the first representation $N^2=0$, so $(\operatorname{ad}N)^3=0$ on the joint Lie algebra.
In the second representation $N$ has a single block of size four by Lemma~\ref{lem:kloosterman_tool}.
On $\operatorname{Lie}(\mathrm{Sp}_4)$, identified with the symmetric square of the standard representation by the symplectic form, its third adjoint power is nonzero.
Indeed on the square of a cyclic vector $w$ it gives $2w(N^3w)+6(Nw)(N^2w)$ in the symmetric algebra.
This contradicts surjectivity.
Thus the kernel contains the entire second factor since $\mathrm{Sp}_4$ is connected with simple Lie algebra.
The two irreducible representations therefore give an irreducible tensor product.

Let $H$ be the inverse Fourier transform of $T$.
At zero $T$ has $d$ unipotent blocks, one of size four for each size-one block of $\widehat G$ and two of sizes three and five for each size-two block.
Indeed on the tensor product of blocks of sizes two and four the logarithm is the sum of the logarithms on the two factors.
It has a two-dimensional kernel and nilpotency index five, as is seen on Jordan bases.
By Lemma~\ref{lem:ft_blocks} applied from $H$ to $T$, the unipotent blocks at infinity on $H$ all have size at least two and total dimension $4d-d=3d$.
By Lemma~\ref{lem:crossing_euler} applied to $\widehat G$ its inverse transform has rank
\[
 r=\operatorname{drop}_0\widehat G+\sum_i\max(0,b_i-1)
\]
with $b_i$ the breaks of $\widehat G$ at infinity.
Since the drop is $r$, all $b_i$ are at most one.
This remains true for $T$ since the fourth Kloosterman multiplier has break $1/4$.
Thus
\[
 \operatorname{rank} H=\operatorname{drop}_0 T=3d,
\]
where the first step follows from Lemma~\ref{lem:crossing_euler} and the second from the $d$ blocks of total size $4d$ at zero.
The unipotent blocks at infinity of $H$ exhaust its inertia representation.
The last inversion gives the assertion at $c$.
Lissity elsewhere, the conductor and the trace comparison follow as in Lemma~\ref{lem:trace_step}, since now the tensor product is geometrically irreducible.
\end{proof}

\begin{lemma}[Sawin, Forey, Fres\'an and Kowalski~{\cite[v4, Theorem~6.8, Proposition~6.19, Lemma~6.26, Theorem~6.27(ii), Remark~6.28 and Section~7.3]{sffk23}}]\label{lem:bounded_lisse}
The complex in Lemma~\ref{lem:finite_tools} admits a stratification of its support into smooth geometrically irreducible locally closed varieties on which all ordinary cohomology sheaves are lisse.
The number of strata and the degrees of their closures are bounded in terms of the bounds on the data.
The geometric strata can be taken to be permuted by Frobenius.
For constructible adic complexes, direct image without proper supports commutes with generic base change.
\end{lemma}

We allow affine arguments in Definition~\ref{def:finite_sums}, by separating the zero coordinates, and an overall integral power of $\sqrt q$, by a constant twist.
We call these functions finite sums.
On each stratum take its field of definition given by the Frobenius orbit and combine the pure constituents of the alternating sum up to arithmetic isomorphism over this field.
Denote the highest remaining weight by $m$, taking $m:=-\infty$ for the zero sum.

\begin{lemma}\label{lem:finite_strata}
Let $F$ be a finite sum and $Y$ a stratum of dimension $d$ with $m$ finite.
Over extensions of the field of $Y$,
\[
 |F|\ll q^{m/2}\quad\hbox{on }Y,\qquad
 \lim_{\text{Ces\`aro}}q^{-d-m}\sum_{Y(k)}|F|^2\ge1 .
\]
The second assertion holds on replacing $Y$ by any dense open over the same field.
In particular if $F\ge0$ and $\sum_{Y(k)}F=o(q^d)$, or if $F=O(q^{-1/2})$ at all but $o(q^d)$ points there, then $m<0$.

For any fixed number of arguments, if $\sum_x |F(x)|^2=o(q^b)$ over extensions of the initial field for an integer $b$, this sum is $O(q^{b-1})$.
If it is $o(\sqrt q)$ it is $O(1)$.
The implied constants in the conclusions depend only on the bounds on the data.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:bounded_lisse}.
A point over $k$ belongs to a stratum defined over $k$ since the strata are disjoint.
The bound follows first with field-dependent constant by purity, and then uniformly at each point by the dimension-zero Vandermonde argument in Lemma~\ref{lem:finite_norm}.
For the second assertion apply the second moment argument of that lemma on the smooth stratum, using Lemma~\ref{lem:perverse} in top degree $2d$.
After normalization only weight $m$ and degree $2d$ contribute.
The Ces\`aro mean retains the constant powers, whose coefficient is at least the sum of squared arithmetic multiplicities at weight $m$ by Schur's lemma.
The stated criteria follow by the first bound and this lower bound.

For the sum of squares the largest growth exponent over extensions is the largest $d+m$ for the nonzero strata.
Indeed the upper bound follows by summing the first estimate squared, allowing constants depending on the field, and the lower bound along a subsequence follows by taking extensions of the field of a maximizing stratum.
This exponent is integral.
The dimension-zero argument of Lemma~\ref{lem:finite_norm} applied to the expanded sum gives uniformity.
\end{proof}

\begin{lemma}[Deligne~{\cite[Th\'eor\`emes de finitude, Th\'eor\`eme~1.9]{d77}}, Beilinson, Bernstein and Deligne~{\cite[Sections~1.4, 2.1--2.2, 4.1 and~5.1--5.3]{bbd82}} and Laumon~{\cite[(1.2.2.3)--(1.2.2.4), (1.2.2.9), (1.3.1.1) and (1.3.2.2)--(1.3.2.4)]{l87}}]\label{lem:relative_fourier}
Use perverse middle extension from a smooth dense open of an irreducible variety of dimension $n$.
A pure lisse sheaf of weight zero gives after shift by $n$ and middle extension a pure perverse sheaf of weight $n$.
Its ordinary stalk degrees on an adapted boundary stratum of dimension $d$ are strictly below $-d$, with weights in degree $j$ at most $n+j$.
A perverse extension is the middle extension if it has no subobject or quotient supported on the boundary.
Middle extension commutes with exterior products and \'etale localization.
On restriction to the geometric generic fiber over a smooth parameter space, with shift by minus the parameter dimension, perversity and middle extension are preserved.
For generic base change of direct images we also use Lemma~\ref{lem:bounded_lisse}.

On a vector bundle of rank $r$ the relative Fourier transform with the Artin--Schreier kernel, shift by $r$ and normalization $q^{-r/2}$ is an equivalence preserving perversity, simplicity and purity of the same weight.
The natural comparison of the transforms with and without proper supports is an isomorphism.
The inverse uses the opposite character.
The transform commutes with base change.
Restriction to the line dual to a linear projection is the one-dimensional transform of the compact direct image under that projection, up to shift and constant twist.
\end{lemma}

In particular in ambient dimension $n$ a simple pure perverse sheaf of weight $n$ has squared trace $O(q^{n-d})$ on its smooth open of support dimension $d$, and $O(q^{n-e-1})$ on a boundary stratum of dimension $e$.
Such comparisons allow constants depending on the fixed initial data.
We compare invariant dimensions on general closed fibers by generic base change for the direct image of the open immersion, whose degree-zero stalk gives the inertia invariants.
To restrict a middle extension to general closed fibers, take a stratification adapted to its ordinary and extraordinary restrictions.
For a stratum of dimension $d$ on the boundary these have degrees strictly below and strictly above $-d$, respectively.
After shrinking the smooth parameter base the dimensions of the nonempty fiber strata decrease by the dimension of the base.
Both restrictions commute with this base change, since for a closed inclusion $i$ with complementary open $j$ we may use generic base change for $Rj_*$ in the triangle
\[
 i_*i^!K\longrightarrow K\longrightarrow Rj_*j^*K\longrightarrow i_*i^!K[1].
\]
Thus after shifting by minus the base dimension the same strict bounds hold on the fibers, giving middle extension there.

\begin{lemma}\label{lem:plane_sheaf}
Let $Y$ on affine $d$-space be an alternating trace of a mixed complex of integral weights over $k_0$ on a dense open.
Suppose the normalized second moment tends to one over extensions and every proper closed subset contributes $o(1)$ to this moment.
Then on a dense open $Y$ agrees up to a fixed sign and $O(q^{-1/2})$ with the trace of a geometrically irreducible pure lisse sheaf of weight zero.
Extending this trace by zero gives normalized mean square error $o(1)$.
Constants may depend on the complex and the field.

Suppose in addition that on a general fixed coordinate line over a finite extension $Y$ agrees in norm over all further extensions up to sign and $o(1)$ with the trace of a pure geometrically irreducible sheaf as in Definition~\ref{def:ft_tool}.
Then on its open in that line the lisse sheaf agrees geometrically with this sheaf.
\end{lemma}
\begin{proof}
On a dense open combine the virtual sum of pure lisse traces up to arithmetic isomorphism.
As in the proof of Lemma~\ref{lem:finite_strata}, the second moment excludes a positive highest weight.
Terms of negative weight contribute $O(q^{-1/2})$ pointwise.
Write the weight-zero part as $\sum_i m_i t_{W_i,k}$ with nonzero integer coefficients and pairwise arithmetically nonisomorphic irreducible sheaves.
As in Lemma~\ref{lem:finite_norm}, the normalized second moment is up to $o(1)$ a sum with coefficients $m_i m_j$ of Frobenius traces on the duals of the geometric morphism spaces from $W_i$ to $W_j$.
Here one uses Lemma~\ref{lem:perverse} in top degree $2d$.
These eigenvalues have modulus one since the morphism spaces are subspaces of pure weight-zero fibers after a finite extension.
The coefficient of the constant power is at least $\sum_i m_i^2$ by Schur's lemma.
The Vandermonde argument gives exactly one term $W$ with coefficient $\pm1$.
Its geometric endomorphism space is one-dimensional since any further eigenvalues would contribute with positive multiplicities.
This proves geometric irreducibility by semisimplicity.

The mean square comparison follows since the omitted subset contributes $o(1)$.
On the specified line take its field of definition and restrict to its nonempty open.
The two traces agree up to sign and $o(1)$ in norm on this open by both comparisons.
The same second moment argument here shows geometric irreducibility of the restriction by Lemma~\ref{lem:perverse}.
Its nonvanishing correlation with the given trace gives geometric isomorphism by the same lemma.
\end{proof}

\begin{definition}\label{def:translated_product}
For even $2\le n\le16$ and distinct $(t_i,k_i)\in k_0^2$ put
\[
 P(u,v):=\prod_{i=1}^n A_{u+t_i,v+k_i}^{\epsilon_i},\qquad
 \epsilon_i\in\{1,*\},
\]
\[
 S_{b,c}:=\E_{u,v}[\psi(-bu+cv)P(u,v)],\qquad B_{b,c}:=\sqrt q\,S_{b,c}.
\]
\end{definition}

\begin{lemma}\label{lem:moving_input}
Let $v+k_i\ne0$ for every $i$.
Then uniformly in $b$ and the data, for every $\epsilon>0$,
\[
 \|\E_u[\psi(-bu)P(u,v)]\|\ll_\epsilon q^{-1/2+\epsilon}.
\]
In particular $\|B_{b,c}\|\ll_\epsilon q^\epsilon$ at every pair.
\end{lemma}
\begin{proof}
First keep all data fixed over the initial field.
We work in the original coordinates of Definition~\ref{def:incidence_operator}.
Take two fixed test functions, each a trace as in Definition~\ref{def:trace_class} or a normalized point mass $\sqrt q\,\ind_{x=s}$.
Omit the bounded number of $u$ for which two centers $(u+t_i)/(v+k_i)$ coincide or one lies among the singular points or point masses of the two tests.
Indeed the centers are distinct nonconstant affine functions of $u$.
We claim that the normalized scalar product of $P(u,v)$ applied to the first test with the second test is $O(q^{-1/2})$ for all remaining $u$.

Use the translated $JC_{v+k_i}J$ of Lemma~\ref{lem:inc_matrix}, starting at the right.
A constant first input gives an output of norm $O(q^{-1/2})$ since the first inversion changes it only at the center and the zero multiplier is $-q^{-3/2}$.
For a point mass or a geometrically nonconstant trace, apply Lemma~\ref{lem:irreducible_column} at each step.
Each new center avoids all earlier affine singularities since the centers are distinct and avoid any input singularities and point masses.
The result up to sign and error $O(q^{-1/2})$ in norm is a pure geometrically irreducible trace.
All conductors are bounded in terms of the data.
Thus at the final step the resulting sheaf has a singularity where the second test sheaf is lisse.
Lemma~\ref{lem:fourier_tools} proves the scalar product bound, including a point mass by the trace bound.

The same conclusion with $o(1)$ holds after averaging with the character for any two fixed finite sums of bounded function norm over extensions.
Indeed Lemma~\ref{lem:finite_strata} excludes positive weights on the open line.
The terms of negative weights there have norm $o(1)$.
For the terms of weight zero decompose geometrically as in Lemma~\ref{lem:trace_step}, with bounded coefficients, and use normalized point masses at the remaining finitely many points.
Only the finitely many fixed geometric constituents are needed over extensions, since an isotypic component not fixed by Frobenius contributes zero.
The omitted $u$ cost $O(1/q)$ by Lemma~\ref{lem:inc_matrix}.

Write $M$ for the single average.
Applying it or its adjoint to a fixed finite sum of bounded norm therefore gives norm $o(1)$, by taking the output itself as second test.
It is again a finite sum of bounded norm by Lemma~\ref{lem:inc_matrix}.
Inductively every column of an alternating product of $j$ copies of $M,M^*$ has squared Euclidean norm $O_j(q^{-j})$ uniformly.
This is clear for $j=0$.
Take the field of the column index as initial field and multiply the column by $q^{(j+1)/2}$ to have bounded function norm.
The preceding assertion at the next step gives squared Euclidean norm $o(q^{-j})$ for the unscaled column.
Lemma~\ref{lem:finite_strata} gives $O_j(q^{-j-1})$ uniformly.
Summing over columns gives $\|M\|^{2j}\ll_j q^{1-j}$, proving the first assertion.
For the second assertion average over $v$, bounding the at most sixteen omitted averages trivially.
\end{proof}

\begin{lemma}\label{lem:fixed_vector}
Let $f$ be a fixed finite sum in one variable of bounded function norm over extensions.
For $B_{b,c}$ of Definition~\ref{def:translated_product} one has
\[
 \|B_{b,c}f\|_2\ll1
 \quad\hbox{at all pairs},\qquad
 \|B_{b,c}f\|_2\ll q^{-1/2}
 \quad\hbox{outside boundedly many pairs}.
\]
The bounds including the count are uniform in the bounds on the data.
\end{lemma}
\begin{proof}
We show that on every geometric curve $C$ in the frequency plane, taking a field of definition first,
\[
 \sum_{(b,c)\in C(k)}\|B_{b,c}f\|_2^2=o(q).
\]
The contribution of a vector of norm $o(1)$ has this bound even over all pairs by Parseval and Lemma~\ref{lem:inc_matrix}.
As in Lemma~\ref{lem:moving_input} we can therefore take $f$ to be one pure geometrically irreducible trace or one normalized point mass.
The constant trace satisfies the bound by the first step of that proof and Parseval, since only boundedly many $v$ are omitted.

For the other inputs put $Y(z,u,v):=(P(u,v)f)(z)$.
On a dense open this is a mixed trace by the sheaf operations of Lemma~\ref{lem:perverse}.
Its normalized second moment is $1+O(q^{-1/2})$.
Indeed for all but $O(q)$ pairs $(u,v)$ the moving center argument gives a single geometrically irreducible trace in $z$ with error $O(q^{-1/2})$ in norm.
The remaining pairs use the operator bound.
Any fixed proper closed subset contributes $O(q^{-1})$ to the normalized second moment, since outside $O(q)$ pairs it cuts the line in boundedly many points on which the approximating trace is bounded.
Lemma~\ref{lem:plane_sheaf} now gives up to sign a pure geometrically irreducible lisse trace on a dense open approximating $Y$ in normalized mean square with error $o(1)$.
On general $z$-lines its sheaf $L$ agrees geometrically with the moving center sheaf by the same correlation argument.
In particular it has nontrivial inertia at
\[
 z=(u+t_1)/(v+k_1).
\]
By generic base change as after Lemma~\ref{lem:relative_fourier}, the general $u$-line has a singularity at $u=z(v+k_1)-t_1$.

Take the perverse middle extension of $L[3]$ and perform the relative Fourier transform in $u,v$.
By Lemma~\ref{lem:relative_fourier} and Parseval its trace up to sign approximates $qS_{b,c}f(z)$ with normalized mean square error $o(1)$.
Indeed adding the middle extension stalks before transforming costs $O(q^{-1})$ in normalized mean square.
Let $D$ be its irreducible support.
If $D$ projects dominantly to the frequency plane, the part above $C$ contributes $O(q^{-1})$ to the normalized mean square of this trace.
On the top stratum this follows from the dimension drop by at least one, and on the other strata from the strict support bound in Lemma~\ref{lem:relative_fourier}.
This gives the desired curve estimate by the normalization of $B_{b,c}$.

Suppose instead that the projection is contained in a curve or a point.
It cannot have $b$ constant, since inversion in $c$ preserves this support restriction and inversion in $b$ would give an additive sheaf or zero on the general $u$-line.
Thus its closure is a curve generically finite over the $b$-line.
Over a finite extension of the function field splitting its branches $c_i(b)$, partial inversion in $c$ gives for the $u$-transform at general fixed geometric $z,v$ a direct sum
\[
 \bigoplus_i U_i(z,b)\otimes\mathcal L_{\psi(-v c_i(b))}
\]
up to a constant twist and shift, with the $U_i$ independent of $v$.
Indeed only the points in the finite generic $c$-fiber occur.
One may take ordinary cohomology in this identity.

At infinity in $b$, on the upper group at one, this transform contains the character $\chi_{z(v+k_1)-t_1}$ of $\mathcal L_{\psi(-(z(v+k_1)-t_1)b)}$.
Indeed restrict the original middle extension to a general $u$-line over a finite extension.
By purity and Lemma~\ref{lem:fourier_tools} its lisse part is geometrically semisimple, and some summand has the indicated singularity.
This summand is not additive.
By the inverse Fourier lissity criterion of that lemma the singularity forces a break strictly below one after the inverse twist.
The invariants of the upper group at one are exactly the sum of these break spaces.

Restrict the upper group at one to the finite-index subgroup fixing the branches, without changing the numbering on the original group.
Purely inseparable extensions do not change this Galois group.
Its representations here are semisimple since wild inertia has finite image, being pro-$p$ in a compact $\ell$-adic group with an open pro-$\ell$ subgroup.
For each fixed general $z$, some branch and some one-dimensional constituent of the corresponding $U_i$ on this subgroup must account for the indicated character after the twist.
Choose more distinct general $z$ than branches and infinitely many common general $v$ in the algebraic closure.
For infinitely many such $v$ all the choices are fixed, since the lists are finite.
Two distinct $z,z'$ then use the same branch.
Dividing the identities first at $z,z'$ and then at $v$ and a fixed $v'$ in this set shows that $\chi_{(z-z')(v-v')}$ is trivial on this subgroup for infinitely many parameters.
This is impossible since the characters are distinct on the original upper group at one and only finitely many can factor through its action on the cosets.
This proves dominance.

Finally the sum of the squared norms over all pairs is $O(q)$ by Parseval.
The curve estimate and Lemma~\ref{lem:finite_strata} applied to $\|B_{b,c}f\|_2^2$ therefore leave only strata of dimension zero with nonnegative highest weight.
Their size is bounded by Lemma~\ref{lem:bounded_lisse}.
At all other pairs apply Lemma~\ref{lem:finite_strata} to the sum of squares over the vector coordinate to obtain the second assertion.
At every pair Lemma~\ref{lem:moving_input} gives $O_\epsilon(q^\epsilon)$ for the squared norm for each $\epsilon>0$, so the same estimate for sums of squares gives the first assertion.
\end{proof}

\begin{lemma}\label{lem:cross_products}
Suppose $B':=B_{b',c'}$ has bounded Hilbert--Schmidt norm over extensions.
Then outside boundedly many pairs $(b,c)$,
\[
 \|B_{b,c}^*B'\|_{\rm HS}+\|B_{b,c}(B')^*\|_{\rm HS}\ll q^{-1/2}.
\]
The bounds including the count are uniform in the data.
\end{lemma}
\begin{proof}
Take the first product, the second following by adjoints.
Write $f_y$ for column $y$ of $B'$.
The squared Euclidean norms have bounded sum, so outside boundedly many indices they are $O(q^{-1})$ over further extensions, by Lemmas~\ref{lem:bounded_lisse} and~\ref{lem:finite_strata}.
At the remaining indices they are $O(1)$ by the same sum of squares estimate.
Apply Lemma~\ref{lem:fixed_vector} to $q f_y$ in the first case and $\sqrt q f_y$ in the second, giving bounded function norm in either case.
On any fixed curve $C$ the sum of squared output function norms is $O_C(1)$ uniformly in $y$, since all but boundedly many terms are $O(q^{-1})$.
On all pairs the sum is $O(q)$.
Dividing out the normalizations and summing over $y$ gives
\[
 \sum_{(b,c)\in C(k)}\|B_{b,c}^*B'\|_{\rm HS}^2\ll_C1,\qquad
 \sum_{b,c}\|B_{b,c}^*B'\|_{\rm HS}^2\ll q .
\]
Apply Lemmas~\ref{lem:bounded_lisse} and~\ref{lem:finite_strata} as at the end of the preceding proof, now using both entry variables.
\end{proof}

\subsection{The two outer centers}

\begin{lemma}[The Stacks Project~{\cite[Tags 0BMB, 0EYG, 0BND and 03AJ]{st26}}]\label{lem:crossing_purity}
On a regular variety, or its strict localization, a finite \'etale cover of a dense open extends uniquely as a finite \'etale cover if it is unramified in codimension one.
At a regular divisor, tame ramification is killed \'etale locally by adjoining a root of its equation of order prime to the characteristic and divisible by the tame indices.
Finite \'etale covers of a connected scheme correspond to finite continuous sets for its \'etale fundamental group.
For an abelian sheaf, first cohomology classifies torsors.
\end{lemma}

\begin{lemma}[Deligne~{\cite[Expos\'e~XIII, 2.1.2--2.1.8 and 2.1.11]{d73}} and Gabber in Illusie~{\cite[Corollaire~4.6]{i94}}]\label{lem:crossing_cycles}
For a morphism to a smooth curve let $\Phi$ denote vanishing cycles at a fixed value shifted by $-1$.
This functor is perverse exact, commutes with proper direct images and its stalk is determined on the strict localization.
For a proper morphism the difference of the Euler characteristics on the special and geometric generic fibers equals the Euler characteristic of $\Phi$ on the special fiber.
On the smooth locus of the morphism $\Phi$ vanishes for lisse sheaves, and also for extension by zero from the complement of a relative smooth divisor of a lisse sheaf tamely ramified along that divisor.
\end{lemma}

\begin{lemma}\label{lem:outer_centers}
Use Definition~\ref{def:translated_product} in the original basis, with
\[
 Y(x,y,u,v):=\sqrt q\,P(u,v)(x,y),\qquad c_i:=(u+t_i)/(v+k_i).
\]
On a dense open in the four variables there is a geometrically irreducible pure lisse sheaf $\mathcal L$ of weight zero such that for a fixed sign $\sigma$,
\[
 \E_{x,y,u,v}[|Y-\sigma t_{\mathcal L,k}|^2]=o(1)
\]
over extensions, extending the trace by zero.
Over a dense open in $(u,v)$ the sheaf is lisse off
\[
 x=y,\qquad x=c_i,\qquad y=c_i\quad(1\le i\le n).
\]
At the generic points of $x=c_1$ and $y=c_n$ it is tame with invariant dimension $R/3$ for $R:=\operatorname{rank}\mathcal L$.
\end{lemma}
\begin{proof}
Delete in $(u,v)$ the lines where a denominator vanishes or two centers coincide.
These are proper conditions since the shifts are distinct.
For $y$ outside the centers apply the proof of Lemma~\ref{lem:moving_input} with input $\sqrt q\,\ind_y$.
On the $x$-line this gives a pure geometrically irreducible trace up to sign and error $O(q^{-1/2})$ in norm.
The sheaf is lisse off $y$ and the centers.

Lemma~\ref{lem:irreducible_column} gives tame inertia with invariant dimension one third of the rank at $c_1$.
Applying the same calculation to the adjoint and dualizing gives the assertion at $c_n$ on the $y$-line.

Use Lemma~\ref{lem:plane_sheaf} on $Y$, a finite sum by expansion.
Indeed the normalized second moment is $1+O(q^{-1/2})$ by the column approximation, Lemma~\ref{lem:fourier_tools} and the bounded column norms on the $O(q^2)$ omitted triples $(y,u,v)$.
Any fixed proper closed subset contributes $O(q^{-1})$ to this moment.
Outside $O(q^2)$ triples it meets the line in boundedly many points, with bounded approximating trace and normalized squared error $O(q^{-1})$ on the whole line.
This gives the stated comparison.
Lemma~\ref{lem:plane_sheaf} identifies the restriction of $\mathcal L$ on general closed $x$-lines geometrically with the preceding sheaf, and similarly for $y$-lines.

For a divisor in the complement of the lisse open which dominates $(y,u,v)$, generic base change for the ordinary direct image by the open immersion identifies the generic dimension of inertia invariants with that on general closed $x$-lines.
This is the stalk comparison after Lemma~\ref{lem:relative_fourier}, requiring no separability for the equality of dimensions.
Thus inertia is trivial there except possibly at $x=y$ and $x=c_i$.
Similarly for divisors dominating $(x,u,v)$.
A divisor dominating neither has an equation independent of both $x$ and $y$, so remove its image in the $(u,v)$-plane.
Lemma~\ref{lem:crossing_purity} applied to the finite quotients of a stable lattice now gives the asserted lisse open.
The same stalk comparison gives invariant dimension $R/3$ at both indicated divisors.

To see tameness at $x=c_1$, take any finite quotient from a reduction of the lattice.
Pull back near the generic point by an $N$th root of $x-c_1$, where $N$ is the prime-to-characteristic part of the order of its finite monodromy group.
The pullback is unramified there on general closed $x$-lines by the tame calculation.
Apply the same generic base change on this cover to the permutation sheaf of the finite torsor.
Its invariant dimension at the generic point is full, so this quotient is tame.
The argument applies separately to every quotient and also at $y=c_n$.
\end{proof}

\begin{lemma}\label{lem:outer_crossing}
In the strict localization of a smooth surface at the transverse intersection of the curves $a=0$ and $b=0$, let a lisse sheaf $V$ of positive rank $R$ off the two curves be tame along each, with invariant dimension $R/3$ at each.
For the perverse middle extension and $s:=\alpha a+\beta b$ with $\alpha\beta\ne0$, the shifted vanishing cycles at the intersection are nonzero.
\end{lemma}
\begin{proof}
We work geometrically, rescaling to $\alpha=\beta=1$.
The representation on the complement of the two curves factors through the product of the two tame Kummer groups.
Indeed for each finite quotient adjoin roots of $a,b$ of order prime to the characteristic divisible by both tame indices.
The new strictly local ring is regular since the two roots replace $a,b$ in the regular system of parameters.
The cover is unramified in codimension one by Lemma~\ref{lem:crossing_purity}, hence extends and is trivial there.
Pass to the limit.
Write $T_1,T_2$ for the actions of the two generators.
The same argument applies in higher dimension at the intersection of two members of a regular system of parameters.
In particular the two actions persist under restriction transverse to both divisors, since the Kummer roots restrict to the corresponding roots there.

Use the Kummer sheaf on the two-dimensional torus given by this representation and let $K$ be its perverse middle extension to the plane shifted back by two.
This suffices by Lemmas~\ref{lem:relative_fourier} and~\ref{lem:crossing_cycles}, since the stalks in question are determined in the strict localization.
Off the origin $K$ is the ordinary direct image from the torus.
Indeed at a single axis the units have all prime-to-characteristic roots on the strict localization, so the assertion is the middle extension description on a curve.
At the origin let $X$ denote the strict localization, $U$ the complement of the two axes in $X$ and $j:U\to X-\{0\}$ the inclusion.
The only possible stalk degrees of $K$ there are $0,1$ and their groups are
\[
 H^i(X-\{0\},j_* V),\qquad i=0,1.
\]
Indeed the strict stalk bound gives vanishing in degrees at least two and the strict costalk bound gives the isomorphism in degrees below two by the open-closed triangle.

The degree-zero dimension is
\[
 h:=\dim(\ker(T_1-I)\cap\ker(T_2-I)).
\]
The degree-one group injects by the low-degree Leray sequence into $H^1(U,V)$ with classes restricting trivially to both generic inertia groups.
Represent a class by a continuous crossed homomorphism of the fundamental group.
For finite modules this follows from the torsor interpretation of Lemma~\ref{lem:crossing_purity}.
For a stable lattice the degree-zero groups at the finite levels are finite, so one takes the inverse limit in degree one.
Compatible classes admit compatible representatives by lifting the coboundary corrections one step at a time.
Inverting the uniformizer gives the assertion.
The extension of the trivial representation by $V$ given by the cocycle is tame on both axes since it splits on both inertia groups.
It therefore factors through the same product of Kummer groups by the finite quotient argument.

Subtract a coboundary to make the value at the first generator zero.
Commutation puts the value at the second in $\ker(T_1-I)$.
We may still subtract $(T_2-I)\ker(T_1-I)$.
The quotient has dimension $h$, bounding degree one by $h$.
Thus $\chi(K_0)\ge0$.

Compactify the projection $s=a+b$ to $\mathbb P^1_a\times\mathbb A^1_s$ and extend by zero.
At infinity, $w:=1/a$ gives $b=-a(1-sw)$, so the Kummer sheaf is tame along $w=0$ there.
By Lemma~\ref{lem:crossing_cycles} there are no vanishing cycles there, applying the tame assertion to each finite reduction and passing to the adic sheaf.
The remaining points of the special fiber away from the origin are smooth with lisse sheaf.
The compactly supported Euler characteristic of $K$ on the geometric generic fiber is $-R+2R/3=-R/3$.
Indeed the projective line minus three points carries a tame sheaf, and the two finite stalks have dimension $R/3$ each.
On the special fiber the punctured affine line contributes zero by Lemma~\ref{lem:crossing_euler}, so the Euler characteristic is $\chi(K_0)\ge0$.
Lemma~\ref{lem:crossing_cycles} gives the assertion since the shift by two preserves Euler characteristics.
\end{proof}

\begin{lemma}\label{lem:outer_radial}
Let $\mathcal W$ be the relative Fourier transform in $(u,v)$ with phase $-bu+cv$ of the perverse middle extension of $\mathcal L[4]$ of Lemma~\ref{lem:outer_centers}.
It is geometrically simple of full support.
Write $W[4]$ for its restriction to a lisse dense open.
On no dense open does there exist a nonzero geometric morphism
\[
 W(x,y,b,c)\longrightarrow U(x,b,c)\otimes V(y,b,c)
\]
for lisse sheaves $U,V$ on dense opens of the indicated spaces.
\end{lemma}
\begin{proof}
Restrict the input to general closed geometric $x,y$ with shift by $-2$.
This is the perverse middle extension on the $(u,v)$-plane by the discussion after Lemma~\ref{lem:relative_fourier}.
Denote it by $K$.
The two lines $x=c_1$ and $y=c_n$ meet transversely at
\[
 v_0:=\frac{yk_n-xk_1+t_1-t_n}{x-y},\qquad
 u_0:=x(v_0+k_1)-t_1.
\]
The change from $(x,y)$ to $(u_0,v_0)$ is birational with inverse $x=c_1,y=c_n$, since the first and last shifts differ.
Thus for general $x,y$ the intersection lies over the open of Lemma~\ref{lem:outer_centers} with all centers distinct.
Only these two divisors pass through the point.
Their equations $u+t_1-x(v+k_1)$ and $u+t_n-y(v+k_n)$ are part of a regular system of parameters in four-space and remain parameters on the plane.
The tame representations restrict as in the proof of Lemma~\ref{lem:outer_crossing}.

For $\rho\ne x,y$ project by $\pi(u,v):=u-\rho v$ and put $s_0:=u_0-\rho v_0$.
Then $\pi-s_0$ is a linear combination of the two equations with both coefficients nonzero.
By Lemma~\ref{lem:outer_crossing} the shifted vanishing cycles at $s_0$ are nonzero at the intersection.
They vanish on its punctured neighborhood in this fiber by smoothness and lissity.
Thus the intersection gives a nonzero punctual direct summand, in degree zero by perversity.

Compactify $\pi$ by a projective $v$-line and extend by zero.
By Lemma~\ref{lem:crossing_cycles} the shifted vanishing cycles of $R\pi_!K$ are the cohomology of the shifted vanishing cycles on this compactified fiber.
The punctual direct summand survives in degree zero.
Exactness in that lemma shows that $ {}^p H^0(R\pi_!K)$ has nonzero vanishing cycles at $s_0$.
A geometric simple subquotient is therefore punctual at $s_0$ or a middle extension singular there.
We can work over a finite extension for such a constituent, by the weight filtration and geometric semisimplicity of the pure quotients.

Under the Fourier transform with kernel $\psi(-bs)$ this subquotient gives on the upper group at one at $b=\infty$ the character $\chi_{s_0}$ of $\mathcal L_{\psi(-bs_0)}$.
For the punctual sheaf this is immediate.
For the singular middle extension use the inverse lissity criterion of Lemma~\ref{lem:fourier_tools} as in Lemma~\ref{lem:fixed_vector}, allowing a constant weight twist.
The singular summand cannot be additive.
By perverse exactness of Fourier transform and semisimplicity on this upper group the same character thus occurs on a generic cohomology sheaf of the transform of $R\pi_!K$.
Indeed on a lisse open of the line perverse cohomology is ordinary cohomology shifted by one.

By Lemma~\ref{lem:relative_fourier} the restriction of $\mathcal W$ to $c=\rho b$ at $x,y$ is this last transform shifted by three and tensored with a constant sheaf of weight $-1$.
It has nonzero generic stalk for general $x,y,\rho$, proving full support.
Geometric simplicity follows from Lemma~\ref{lem:relative_fourier}.
In particular on a general such line $W$ has the indicated character.

Suppose the stated morphism exists.
It is injective by geometric irreducibility, which persists on restriction since a connected finite \'etale cover of a smooth connected variety stays connected on a smaller dense open.
Write $m,n'$ for the respective ranks of $U,V$.
Choose a general $\rho$ and $mn'+1$ distinct general values of $x$, then infinitely many common $y$ so that for each pair the corresponding line meets all necessary opens and has the indicated inertia character.
Take the same geometric generic point of the $b$-line throughout.
On the upper group at one write $U_x,V_y$ for the representations on the corresponding lines.
Number their irreducible summands.
For each $x,y$ there are indices $i,j$ with
\[
 U_{x,i}\simeq V_{y,j}^\vee\otimes\chi_{s_0(x,y)}
\]
by semisimplicity and tensor duality.
There are only finitely many lists of pairs, one per chosen $x$.
Some list recurs for infinitely many $y$, and two distinct $x,x'$ use the same pair in this list.
Then $\chi_{s_0(x,y)-s_0(x',y)}$ occurs in $U_{x,i}\otimes U_{x',i}^\vee$ for all such $y$.
Only finitely many characters can occur.
Since different coefficients give distinct characters on this group, the difference $s_0(x,y)-s_0(x',y)$ is constant for infinitely many $y$.
But
\[
 s_0(x,y)=xk_1-t_1-(x-\rho)k_n+
 \frac{(x-\rho)((k_n-k_1)x+t_1-t_n)}{x-y}.
\]
The two rational functions of $y$ have genuine simple poles at distinct points since the first and last shifts differ.
This proves the lemma.
\end{proof}

\begin{definition}\label{def:three_diff}
For a matrix-valued function $A$ of $s=(u,v)$ put $\Delta_d A(s):=A(s)^*A(s+d)$.
\end{definition}

\begin{lemma}\label{lem:mixed_triple}
For every product in Definition~\ref{def:translated_product} the following hold.
\begin{itemize}
\item Outside boundedly many $b$ and boundedly many $c$ for each remaining $b$, one has $\|S_{b,c}\|\ll_\epsilon q^{-1+\epsilon}$ for every $\epsilon>0$.
\item Outside boundedly many pairs $(b,c)$, one has $\|B_{b,c}\|_{\rm HS}\ll1$ over all further extensions.
\end{itemize}
The counts and bounds are uniform in the data.
In particular this applies to $\Delta_{d_3}\Delta_{d_2}\Delta_{d_1}A$ whenever the eight subset sums are distinct.
\end{lemma}
\begin{proof}
Use $W$ of Lemma~\ref{lem:outer_radial}, with trace extended by zero, and write
\[
 B:=B_{b,c},\qquad M(x,y):=\sigma t_{W,k}(x,y,b,c)/q
\]
with the sign of Lemma~\ref{lem:outer_centers}.
For fixed data over extensions,
\[
 \E_{b,c}[\|B-M\|_{\rm HS}^2]=o(1),\qquad \|M\|_{\rm HS}\ll1 .
\]
Indeed the normalized Fourier transform of $Y$ is $q B$ entrywise, so use Parseval and Lemma~\ref{lem:outer_centers}.
The boundary stalks of each middle extension contribute $O(q^{-1})$ to the normalized mean square by Lemma~\ref{lem:relative_fourier}.
The second bound follows from purity on the open.

For any fixed geometric curve $C$ of frequencies, taking a field of definition first,
\[
 q^{-1}\sum_{C(k)}\|S_{b,c}\|_{\rm HS}^2
 \le 2q^{-2}\sum_{C(k)}\|M\|_{\rm HS}^2+2\E_{b,c}[\|B-M\|_{\rm HS}^2]=o(1),
\]
where the first step follows by the squared triangle inequality and the second by the two estimates above.
The mean of $\|S_{b,c}\|_{\rm HS}^2$ over the whole plane is also $o(1)$.
Lemmas~\ref{lem:bounded_lisse} and~\ref{lem:finite_strata} therefore give negative highest weight outside boundedly many points.
At every remaining pair the same sum of squared entries is $O(q^{-1})$ uniformly by Lemma~\ref{lem:finite_strata}, proving the second assertion.

Put $t(x,y):=t_{W,k}(x,y,b,c)$.
We have
\[
 \E_{b,c}[\tr[(MM^*)^2]]
 =\E_{x,y,x',y',b,c}[t(x,y)\overline{t(x,y')}t(x',y')\overline{t(x',y)}]
 =o(1),
\]
where the first step follows by expanding the trace, and the second follows by Lemma~\ref{lem:perverse} on the common open of the six variables as we now verify.
Purity replaces the conjugates by dual sheaves, and degrees below twelve contribute $O(q^{-1/2})$.
A nonzero top group would give a nonzero geometric map from the tensor product to the constant sheaf.
On fixing general $x',y'$ it remains nonzero since it is a morphism of local systems.
It would give a nonzero map from $W(x,y,b,c)$ to
\[
 W(x,y',b,c)\otimes W(x',y,b,c)\otimes W(x',y',b,c)^\vee .
\]
Absorbing the last factor into the first contradicts Lemma~\ref{lem:outer_radial}.
On deleting the finite exceptional set above we have $\|B\|_{\rm HS}\ll1$.
There the mean of $\tr[(BB^*)^2]$ also tends to zero, since
\[
 \|BB^*-MM^*\|_{\rm HS}\le(\|B\|+\|M\|)\|B-M\|_{\rm HS}.
\]
Thus this nonnegative finite sum has negative highest weight outside a proper closed set of bounded degree by Lemmas~\ref{lem:bounded_lisse} and~\ref{lem:finite_strata}.
This excludes boundedly many $b$ and boundedly many $c$ for each remaining $b$.
For the other pairs $\|B\|=o(1)$ over extensions.
Use alternating products of $B$ and $B^*$ starting with $B$.
Every step by right multiplication gives $o(q^{1-j})$ for the squared norm of a row of the product with $j$ factors, hence $O_j(q^{-j})$ uniformly by that lemma, starting with the identity matrix.
Summing over rows gives $\|B\|^{2j}\ll_j q^{1-j}$, proving the first assertion.
\end{proof}

\begin{lemma}[Cotlar and Stein, in Tao~{\cite[Lemma~4.4.1]{t12}}]\label{lem:cotlar_stein}
Let $T_i$ be finitely many operators on a Hilbert space.
If both $\sum_j\|T_i^*T_j\|^{1/2}$ and $\sum_j\|T_iT_j^*\|^{1/2}$ are at most $M$ for every $i$, then $\|\sum_i T_i\|\le M$.
\end{lemma}

\begin{lemma}\label{lem:cotlar_primes}
Let $B$ be squarefree and $d\mid B$ with $2\nmid B/d$.
At each prime $p\mid B$ use the triple difference of Lemma~\ref{lem:mixed_triple}, allowing arbitrary shifts at $p\mid d$ and the same matrix formula at $p=2$.
At every $p\mid B/d$ require that the eight subset sums are distinct.
Write $S_{b,c}$ for the tensor product of the local double coefficients, with both local arguments multiplied by arbitrary fixed units, possibly different at each prime.
For $W\ge1$, $\tau\in\mathbb R$ and $|\omega_{b,c}|\le1$, with $W,B$ polynomially bounded in $X$, we have
\[
 \|\sum_{|b|,|c+\tau b|\le W}\omega_{b,c} S_{b,c}\|
 \ll_\circ d(B^{-1/2}+W^2/B).
\]
\end{lemma}
\begin{proof}
Partition the frequency pairs according to the following prime products among the primes of $B/d$.
Use $a_0$ for the primes where the Hilbert--Schmidt assertion is exceptional.
Among the other primes use $a_b$ for the exceptional $b$ of the first assertion and $a_c$ for the exceptional $c$ at the remaining $b$.
Put $a:=a_0a_ba_c$.
For this fixed partition the norm at each pair is
\[
 \ll_\circ d\sqrt a/B
\]
by the trivial bound at $d$, Lemma~\ref{lem:moving_input} at $a$ and Lemma~\ref{lem:mixed_triple} elsewhere.

Fix one pair in this partition.
For either product of Lemma~\ref{lem:cotlar_stein} let $e$ be $a_0$ times the product of the primes of $a_ba_c$ where the other pair is among the boundedly many exceptions of Lemma~\ref{lem:cross_products}.
At each prime of $a/e$ that lemma saves a further $p^{-1/2}$ on the product.
At fixed $e$ the other pair has boundedly many residue pairs per prime in $e$, boundedly many first residues per prime in $a_b$ and boundedly many second residues for each given first residue per prime in $a_c$.
These statements are unchanged by the two unit multipliers.
Thus the sum of square roots of norms at fixed $e$ is
\[
 \ll_\circ \frac{d\sqrt a}B(e/a)^{1/4}
 (1+W/[e,a_b])(1+W/[e,a_c])
\]
by the Chinese remainder theorem, counting $b$ first and then $c$.
Writing $a=e r_b r_c$ with $r_b\mid a_b$, $r_c\mid a_c$, we have
\[
 \sqrt a(e/a)^{1/4}(1+W/[e,a_b])(1+W/[e,a_c])
 \le\sqrt B+2WB^{1/4}+W^2\le2(\sqrt B+W^2),
\]
where the first step follows by expanding with denominators $e r_b,e r_c$ and numerator $\sqrt e(r_b r_c)^{1/4}$, and the second follows from the arithmetic-geometric mean inequality.
Sum over the divisor choices, applying Lemma~\ref{lem:cotlar_stein} within each partition.
This proves the estimate.
\end{proof}

\subsection{The incidence estimate}

\begin{definition}\label{def:window}
Let $q$ be squarefree and $a$ a unit modulo $q$.
For a function $F$ on $\mathbb Z/q\mathbb Z$ put
\[
 I F(E,j):=\sum_{z\bmod q}F(z)\exp(2\pi i\frac{a/(Ej+E^2z)}q),
\]
where division in the numerator is modulo $q$ and a nonunit denominator gives a zero summand.
Use a smooth nonnegative weight on $(l,j)$ of the form
\[
 W((l-l_0)/D_1,(j-j_0-\tau l)/D_2),\qquad E:=c+bl,
\]
where $b$ is a unit modulo $q$, $W$ has fixed compact support and bounded derivatives of every fixed order, and $D_1,D_2\ge1$.
Write $U:=q/D_1$, $V:=q/D_2$.
All scales are polynomially bounded in $X$ and we use $\ll_\circ$ from Definition~\ref{def:cubic_data}.
\end{definition}

\begin{definition}\label{def:crt_matrix}
Retain the squarefreeness and scale conventions of Definition~\ref{def:window}.
For $q=m_1m_2m_3 B$ write $\mathcal A_{u,v}$ for the tensor product over $p\mid q$ of the matrices $A_{b_pu,c_pv}$ of Definition~\ref{def:incidence_operator}, with fixed units $a_p,b_p,c_p$ at each prime.
Use the same formula at $p=2$.
Write $\mathcal A^0_{u,v}$ for the product with the local matrix replaced by zero whenever both frequencies are zero modulo that prime.
Allow any factor of the modulus to be one.
\end{definition}

\begin{lemma}\label{lem:shift_inc}
In Definition~\ref{def:crt_matrix} take $q=m_1m_2m_3 B$, $U,V\ge1$ and put
\[
 w:=\min(U,V),\qquad W:=1+B/w,\qquad
 Z:=\frac{1}{\sqrt B}+\frac{W^2}B,
\]
\[
 \mathcal R_q:=m_1/w+(m_2/w)^{1/2}+(m_3/w)^{1/4}+Z^{1/8}.
\]
For real $\alpha,\beta,\tau$ and a Schwartz function $f$ with uniformly bounded Schwartz seminorms we have
\[
 \frac1{UV}\|\sum_{u,v\in\mathbb Z}
 \exp(2\pi i(\alpha u+\beta v))f((u+\tau v)/U,v/V)\mathcal A^0_{u,v}\|
 \ll_\circ \mathcal R_q.
\]
\end{lemma}
\begin{proof}
Products of at most eight modified matrices have norm $\ll_\circ1$ by Lemma~\ref{lem:inc_matrix}.
We may suppose $m_i\le w$ and $W\le\sqrt B$ by absolute summation.
Write $L_i:=\lfloor w/m_i\rfloor$.
At step $i$ take the uniform average over translations $\delta$ given by
\[
  (m_i(h-\lfloor\tau k\rfloor),m_i k),\qquad 0\le h,k<L_i .
\]
Their sizes in $u+\tau v,v$ are $O(w)$.

Write $s:=(u,v)$.
Factor the current product as $P(s)\otimes Q(s)$ on $m_i$ and the remaining parts of the modulus.
The first factor is invariant under these translations.
Denote the current scalar weight by $\omega(s)$ and put
\[
 T(s):=\E_\delta[\omega(s+\delta)Q(s+\delta)].
\]
For $\rho(s):=(1+(u+\tau v)^2/U^2+v^2/V^2)^{-2}$ the squared norm of the current sum divided by $(UV)^2$ is bounded by
\[
 (UV)^{-2}\|\sum_s \rho(s)P(s)P(s)^*\|\,\|\sum_s T(s)^*T(s)/\rho(s)\|
 \ll_\circ (UV)^{-1}\|\sum_s T(s)^*T(s)/\rho(s)\|.
\]
The first bound follows by factoring a block row with entries $\sqrt{\rho(s)}P(s)\otimes1$ and block column with entries $1\otimes T(s)/\sqrt{\rho(s)}$, and the second from $\sum_s \rho(s)\ll UV$.
Expanding and translating gives an average of normalized norms for products
$Q(s)^*Q(s+\delta'-\delta)$, with weight
$\overline{\omega(s)}\omega(s+\delta'-\delta)/\rho(s-\delta)$.
The linear phase cancels up to a constant and the new weights are still uniformly Schwartz in the scaled coordinates.

At step $i$ write the difference of the translations as
\[
 d_i:=(m_i H_i,m_i K_i),\qquad
 |K_i|<L_i,\qquad |H_i+\tau K_i|\le2L_i .
\]
Each pair has probability at most $1/L_i^2$.
Let $T_i$ be the multiset of sums $\sum_{j=1}^i\epsilon_jd_j$ with $\epsilon_j\in\{0,1\}$, and $T_0:=\{(0,0)\}$.
Put $a_0:=(B,2)$ and for $i=1,2,3$ let $a_i$ be the product of $a_0$ and the odd prime divisors of $B$ at which $T_i$ has a collision.
For fixed previous differences the event $a_i/a_{i-1}=a$ has probability
\[
 \ll_\circ (1/a+1/L_i)^2.
\]
Indeed each new prime imposes $d_i\in T_{i-1}-T_{i-1}$ modulo that prime.
Use the Chinese remainder theorem with boundedly many possibilities per prime, counting $K_i$ first and then $H_i$ in the interval prescribed by $K_i$.

Let $S(u,v)$ denote the final product on $B$, obtained by starting at the modified matrix and replacing the current product $P(s)$ by $P(s)^*P(s+d_i)$ at the three steps.
At the primes of $B/a_3$ apply Lemma~\ref{lem:mixed_triple} after the two unit scalings of Definition~\ref{def:crt_matrix}.
At the last step before taking the square root, for fixed $\epsilon>0$, Poisson summation in both variables reduces it to a sum of
\[
 S_{b,c}:=\E_{u,v\bmod B}[S(u,v)\exp(2\pi i(cv-bu)/B)]
\]
with bounded coefficients at $|b|,|c+\tau b|\le WX^\epsilon$, up to an arbitrary power saving.
Indeed for the final scaled Schwartz weight $f_1$ the coefficient is $\widehat f_1(-bU/B,(c+\tau b)V/B)$, with $\widehat f_1$ using the negative sign.
By Lemma~\ref{lem:cotlar_primes} the norm of this sum is
\[
 \ll_\circ X^{2\epsilon} a_3 (B^{-1/2}+W^2/B).
\]

There is also the trivial bound $\ll_\circ1$ by absolute summation.
For $0<\gamma\le1$ and $Y\ge0$ we have
\[
 \sum_{d\mid B}(1/d+1/L_i)^2\min(1,Yd^\gamma)
 \ll_\circ Y+L_i^{-2}
\]
by bounding the squared factor by $2/d^2+2/L_i^2$.
First use this with $\gamma=1$ averaging over the third difference and $Y:=a_2(B^{-1/2}+W^2/B)$, absorbing $X^{2\epsilon}$ by the arbitrariness of $\epsilon$.
Then take the square root and average over the second difference with $\gamma=1/2$.
Take the square root again and average over the first with $\gamma=1/4$.
The last square root gives the assertion.
\end{proof}

\begin{lemma}\label{lem:strong_window}
Use Definition~\ref{def:window} with $q=m_1m_2m_3 B$ and $U,V\ge1$.
Then with $\mathcal R_q$ from Lemma~\ref{lem:shift_inc} we have
\[
 \sum_{l,j}W((l-l_0)/D_1,(j-j_0-\tau l)/D_2)|IF(c+bl,j)|^2
 \ll_\circ (D_1D_2+q^{3/2}\mathcal R_q)\sum_{z\bmod q}|F(z)|^2 .
\]
\end{lemma}
\begin{proof}
Complete both row variables by Poisson summation.
With the convention $\widehat W(s,t):=\int W(x,y)\exp(-2\pi i(sx+ty))\,\d x\,\d y$, the matrix of the completed quadratic form, up to transposition, is
\[
 \frac{q^{3/2}}{UV}\sum_{u,v\in\mathbb Z}
 \omega(u,v)\widehat W((u+\tau v)/U,v/V)\mathcal A_{u,v}
\]
with a linear phase $\omega$ from the translations of the rows.
Indeed $l\mapsto c+bl$ is bijective on residues, and each additive character factors over $p\mid q$ with a unit multiplier.

The term at $(0,0)$ costs $\ll_\circ q^2/(UV)=D_1D_2$.
For fixed $\epsilon>0$ truncate to $|v|\le VX^\epsilon$, $|u+\tau v|\le UX^\epsilon$ with arbitrary power saving by rapid decay.
We may absorb $X^{O(\epsilon)}$ since $\epsilon$ is arbitrary.
Group the nonzero pairs by $g:=(q,u,v)$.
Local factors over $g$ are constant of norm $\ll_\circ\sqrt g$, and the rest give the modified matrices for $q/g$ in the variables $u/g,v/g$ with changed unit multipliers.
These matrices vanish if the common divisor is larger than $g$.

For $v=0$, $u\ne0$ the count at fixed $g$ is at most $2UX^\epsilon/g$, giving $\ll_\circ X^\epsilon/V$ after division by $UV$ before the factor $q^{3/2}$.
For $v\ne0$ the count is $O(X^{2\epsilon}(U/g+1)V/g)$.
If $g>\min(U,V)$ this gives $\ll_\circ X^{2\epsilon}(1/U+1/V)$ after including the norm and dividing by $UV$.
For $g\le\min(U,V)$ restore the full Schwartz weight with the same power saving.
Include the origin in each such sum, since its term vanishes for $g<q$ and costs $O_\circ(D_1D_2)$ for $g=q$.
Apply Lemma~\ref{lem:shift_inc} with lengths $U/g,V/g$, replacing each modulus factor $m_i,B$ by its quotient by the greatest common divisor with $g$.
The expression $\mathcal R_q$ increases by at most a factor $g$, since $W$ there increases by at most $g$ and $Z$ by at most $g^3$.
The two lengths and the local norm supply $g^{-3/2}$ after normalization.
Summing over $g\mid q$ proves the estimate.
\end{proof}

\begin{lemma}\label{lem:reduction_inc}
Use the data and scale assumptions of Lemma~\ref{lem:bilinear_tool} up to the definition of $H,K,J$.
Write $\Delta:=D$, $V_*:=V$ in that lemma.
Suppose $H/V_*^2$, $\Delta H^2/N$ and $HV_*^2/\Delta$ save fixed powers of $X$, and $J\ll_\circ1$.
For the conclusion of Lemma~\ref{lem:bilinear_tool} it suffices to have the following bounds for the windows of Definition~\ref{def:window} with $D_i\ll_\circ\Delta$.
The modulus $q$ is squarefree and divides
\[
 r_1 a_1 a_2 b_1 b_2 b_3 b_4,\qquad
 r_1\ll_\circ R/\Delta,\quad a_i\ll_\circ Q/V_*,\quad b_i\ll_\circ V_* .
\]
If in the original splits the quotient of $r$ by its chosen divisor has no prime factor above $X^{0.1127}$, we can require the same of $r_1$.
If every chosen divisor of size $V_*$ has prime factors at most $X^{0.0002}$, we can require this bound for each $b_i$.
For each fixed $y>0$ any common upper bound on the sum of the lengths at least $y$ in these divisors can also be required of each $b_i$.
If every quotient of $r$ by its chosen divisor contains at most two primes above $X^{0.04151}$ this can also be imposed on $r_1$.
For any fixed $y>0$, if all original factors at scale $Q$ have their prime factors at most $X^y$, this can also be imposed on both $a_i$.
Any common upper bound on the sum of the lengths at least $y$ in each original factor at scale $Q$ holds separately for $a_1$ and $a_2$.
For each such window bound the weighted sum of squares by
$X^{o(1)}(D_1D_2+P)\sum_z|F(z)|^2$ for a common $P$ satisfying
$PH^2/(N\Delta)\le X^{-c_1}$ for some fixed $c_1>0$.
\end{lemma}

\begin{proof}
We use the reduction of Song and Yue~\cite[Section~3.61, Lemmas~3.850, 3.857, 3.859, 3.861, 3.863 and proofs of Lemmas~3.864--3.865]{sy26_158}.
In the notation of \cite[Definitions~3.851--3.862]{sy26_158}, $H$ here is $H_0$ there.
The dispersion step uses the initial scale conditions and the first two Cauchy inequalities give the diagonal cost $H_0/S_*$ with $S_*:=V_*^2$.
For a nonzero frequency, the modulus $q'$ of \cite[Lemma~3.863]{sy26_158} divides $r_1a_1a_2[b,b']$, where brackets denote the least common multiple and the four factors of $bb'$ are the $b_i$ above.
Each divisor used to define a $b_i$ loses at most the common modulus $q_0$ on passing to the coprime part, so $a_i\ll_\circ Q/V_*$.
The $a_i$ divide the original factors of size $Q$ since the dispersion step only removes primes from these factors, giving both assertions about the $a_i$.
Each $b_i$ divides one of the chosen divisors of size $V_*$ by \cite[Definitions~3.851--3.852]{sy26_158}, so inherits the bounds on its prime factors and on the sum of their lengths above any given threshold.
The small primes moved in the dispersion step cost $X^{o(1)}$.
For each enlarged $r$ keep one of the original divisors $d$ of size $\Delta$.
The new $r_1=r/d$ acquires only primes at most $\exp((\log X)^{1/3})$, giving both assertions about its prime factors.

More explicitly, denote the small truncation exponent there by $\epsilon$, the energy by $C_w$ and the common divisor of $b,b'$ by $v$.
The bound on the squared input norm in the proof of \cite[Lemma~3.864]{sy26_158} uses $H^2\Delta/N$ with a fixed saving, and $N\le M X^{o(1)}$.
For the row variables in \cite[Lemma~3.863]{sy26_158}, write $E$ in its fixed class modulo $q_0$.
The step $q_0$ is a unit modulo $q'$.
On one interval of center $\tau$ for $j/e$, we have $e=tE$ and $|j-\tau tE|\ll\Delta/(wJ_f)$ in the notation of \cite[Lemma~3.864]{sy26_158}.
Hence Definition~\ref{def:window} applies with
\[
 D_1:=\Delta/(wtq_0),\qquad D_2:=\Delta/(wJ_f).
\]
Indeed $wt\le |y|$, $|y|q_0\ll X^{\epsilon+o(1)}HS_*/v$ and $1\le J_f\ll X^{\epsilon+o(1)}J$ by the frequency cutoff and the definition of $J_f$.
Thus both lengths exceed one for small enough $\epsilon$ by the saving on $HV_*^2/\Delta$.
There are $O(J_f)$ intervals and their areas sum to $O((\Delta/w)^2)$.
Thus replacing the remaining window terms by $P$ gives for the positive sum in \cite[Definition~3.860]{sy26_158}
\[
 U_w\ll X^{O(\epsilon)+o(1)}\kappa^2(Nw/\Delta)C_w((\Delta/w)^2+P).
\]
For the reduced sum $T$ of \cite[Definition~3.855]{sy26_158} it follows that
\[
\begin{aligned}
 \frac{|T|^2}{(\Delta q_0\kappa vN)^2}
 &\ll X^{o(1)}\frac{\sum_w U_w/w}{(q_0\kappa vN)^2}\\
 &\ll X^{O(\epsilon)+o(1)}
 \frac{(\Delta^2+P)\sum_w C_w}{q_0^2 v^2N\Delta}\\
 &\ll X^{O(\epsilon)+o(1)}\frac{(\Delta^2+P)H^2}{N\Delta},
\end{aligned}
\]
where the first step follows by Cauchy--Schwarz as in \cite[Lemma~3.861]{sy26_158}, the second follows by substitution and the third follows from $\sum_w C_w\ll X^{O(\epsilon)+o(1)}v H^2/q_0$ in \cite[Lemma~3.859]{sy26_158}.
Here $\kappa$ is the common divisor in \cite[Definition~3.846]{sy26_158}.
These bounds only require the stated power savings since $\epsilon$ can be arbitrarily small.
In particular the original bound on $JK^{3/2}$ is not needed in the reduction.

\end{proof}

\begin{definition}\label{def:smallmod}
Put $A_q(y):=\sum_{p\mid q,\ \log_X p\ge y}\log_X p$, with $p$ prime.
Let $\mathcal Q_0^*(d)$ consist of the moduli in $\mathcal Q^*(d)$ with every prime factor below $X^{0.1127}$ and
\[
 \begin{aligned}
 A_q(0.0000042)&\le d-0.00021,& A_q(0.000034)&\le d-0.0125,\\
 A_q(0.057)&\le0.372,&
  A_q(y)+2y+0.043&\le d\quad(0.0002\le y<0.057).
 \end{aligned}
\]
Write $\mathcal E_{C,0}(d)$ and $\mathcal E_{i,0}^*(d)$ for Definitions~\ref{def:distribution} and~\ref{def:shifted_lists} on this family.
For $0.525\le t\le0.542999$ put
\[
 \lambda_0:=2t-1,\qquad a(t):=0.30+2\lambda_0-0.0012958.
\]
\end{definition}

\begin{lemma}\label{lem:inc_scale}
Use Definition~\ref{def:smallmod} and the windows of Lemma~\ref{lem:reduction_inc} with all prime factors of $r_1$ at most $X^{0.1127}$, and of each $b_i$ at most $X^{0.0002}$.
For an integer $b$ write $A_b(y)$ for the sum in Definition~\ref{def:smallmod} with $b$ in place of $q$.
Suppose $A_{a_i}(0.0002)\le0.0837$ for $i=1,2$, and that for each $b_i$ we have
\[
 A_{b_i}(0.000034)\le\log_X V_*-0.010,\qquad
 A_{b_i}(0.0000042)\le\log_X V_*-0.00010 .
\]
Put $\gamma:=\log_X N$ and $z:=0.3+2\lambda_0-\gamma$.
Suppose $a(t)-0.000314\le\gamma\le0.30+2\lambda_0+0.000003$ and
\[
\begin{aligned}
 \Delta&\le X^{0.30-z}, & X^{0.4+2z-o(1)}&\le K\le X^{0.403222+o(1)},\\
 V_*^2&\le X^{\lambda_0+0.0000005}, &
 Q/V_*&\le X^{0.2-2\lambda_0+z+0.0000003+o(1)},\\
 R/\Delta&\le X^{2\lambda_0+0.000001},&
 K^{3/2}H^2/(N\Delta)&\le X^{5z+0.000005}.
\end{aligned}
\]
Then the window bounds in Lemma~\ref{lem:reduction_inc} hold.
\end{lemma}
\begin{proof}
Take $P:=K^{3/2}X^{-5z-0.000006}$. Then $PH^2/(N\Delta)\le X^{-0.000001}$ by the last hypothesis.
The product of the seven upper bounds for the factors of $q$ is $RQ^2 V_*^2/\Delta=K$ up to $X^{o(1)}$.
Put $l:=\log_X(K/q)$, so $l\ge-o(1)$.
We have $-0.000003\le z\le0.0016098$.

If $l\ge0.006$, use the unrestricted window bound
\[
 \ll_\circ (D_1D_2+\sqrt q(D_1+D_2)+q^{3/2})\sum_y |F(y)|^2 .
\]
This follows from the completion in Lemma~\ref{lem:strong_window} without taking differences.
For $v\ne0$, counting multiples of $g$ in the two ranges costs $O(X^{2\epsilon}(U/g+1)V/g)$ before the norm factor $\ll_\circ\sqrt g$.
The terms with $v=0$ are as before.
This works for all positive $U,V$.
Here $q^{3/2}\le K^{3/2}X^{-0.009}$ and $\sqrt q(D_1+D_2)\ll_\circ K^{3/2}X^{-0.099}$, both admissible.

Now let $l<0.006$.
We have
\[
 q\ge X^{0.393994-o(1)},\qquad \min(U,V)\ge X^{0.1+3z-l-o(1)},
\]
where the first bound follows from $q=KX^{-l}$ and $z\ge-0.000003$, and the second follows from $D_i\ll_\circ\Delta\le X^{0.30-z}$ and the lower bound for $K$.
For $m_1,m_2,m_3,B$ in Lemma~\ref{lem:strong_window} take the respective capacities in exponent
\[
 (M_1,M_2,M_3,L):=(0.09677,0.08871,0.07260,0.14520).
\]
Assign each prime of $q$ to one of the seven factors it divides and keep the same names for the resulting divisors.
For $t\ge0.533$ put $a_1,a_2$ in $m_2,m_3$ respectively.
Indeed their exponents are at most $0.201611-2\lambda_0\le0.069611$ for large $X$.
The exponent of $r_1$ is at most $2\lambda_0+0.000002<0.172$.
Insert the primes of $r_1$ in decreasing order in the first available part among $m_1,B$.
At failure with length $y$ both parts would have unused lengths below $y$, giving
\[
 0.172>M_1+L-y,\qquad y>0.0699.
\]
The part $B$ must already contain a prime since $y\le0.1127$.
If $m_1$ is empty then $y>M_1$ and $2y>0.172$.
Otherwise each part contains a prime of length at least $y$, impossible since $3y>0.172$.

For $0.525\le t<0.533$ put $r_1$ in $B$ since its exponent is below $0.132002$.
Place the primes of length at least $0.0002$ in $a_1,a_2$ in the two parts $m_1,m_2$ respectively.
Their lengths in each part sum to at most $0.0837$ by hypothesis.

Insert all remaining primes together in decreasing order in the first available part among the four.
At a failure with length $y$, let $T_y$ be the sum of the lengths of the primes already placed and the failing prime.
We would have
\[
 0.40328=M_1+M_2+M_3+L<T_y+3y,
\]
where the inequality follows since all four unused lengths are less than $y$ before inserting the prime.
For $y<0.0000042$ this contradicts $T_y\le0.403222+o(1)$.
For $0.0000042\le y<0.000034$ every inserted prime from the $b_i$ has length at least $0.0000042$, so $T_y\le\log_X K-4\cdot0.00010+o(1)$ by the four bounds in the hypothesis.
This also contradicts the displayed inequality.
For $0.000034\le y\le0.0002$ the corresponding bound is $T_y\le\log_X K-4\cdot0.010+o(1)$, again impossible.
In particular $\log_X B\ge0.393994-M_1-M_2-M_3-o(1)>0.1359$.

Put $u:=0.1+3z$.
At $z=0.0016098$ and hence throughout the range by the slopes,
\[
\begin{aligned}
 \min\{u-M_1,(u-M_2)/2,(u-M_3)/4,0.1359/16,u/8,(2u-L)/8\}
 \ge 5z+0.000007 .
\end{aligned}
\]
Thus $\mathcal R_q\ll_\circ X^{-5z-0.000007+l}$ by the bound on $w:=\min(U,V)$ and
\[
 Z\ll B^{-1/2}+1/w+B/w^2 .
\]
Since $q^{3/2}=K^{3/2}X^{-3l/2}$, this proves the estimate with the same $P$.
\end{proof}

\begin{lemma}\label{lem:gain}
Let $0.525\le t\le0.542999$ and take $a(t)$ as in Definition~\ref{def:smallmod}.
For the coefficients $\alpha,\beta$ of Lemma~\ref{lem:bilinear_tool} with $a(t)-0.000314\le\gamma:=\log_X N\le1/2$, the convolution $\alpha*\beta$ supported on $[X/2,3X]$ belongs to $\mathcal E_{C,0}(t-0.0000002)$ for each fixed $C$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:enlarge} with initial family $\mathcal Q_0^*(t-0.0000002)$.
The proof there applies directly, since the added primes have lengths at most $10^{-9}$.
Use the four target lengths and the notation $\theta,\lambda',\delta,e,h,\rho,\xi'$ of the proof of Lemma~\ref{lem:late_bilinear}.

Write $F,S,T$ for the first three lengths. We have $F\ge0.2983902-9\delta>0.298389$ since $\gamma\ge a(t)-0.000314$ and $\lambda'\le\lambda_0$.
Also $S>0.100$ since $\theta\ge0.525-\delta$.
Each prime has length below $0.1127$.
We require prime lengths below $0.0002$ in the fourth part.

Consider the primes of length at least $0.057$.
Their total length is at most $0.372$ by Definition~\ref{def:smallmod}.
Assign each such prime to one of the two original lists containing it.
Each list contains at most three by Definition~\ref{def:lists}.
For at most three primes in total put the largest two, or all if fewer, in the first part.
A third largest prime has length at most $0.1869/2$ by the two list bounds, so put it in the second part.
If there are at least four and one list has three, put its middle prime in the second part.
Its length is at most $0.09345$ and the sum with the smallest is at most $0.1246$.
For $S\ge0.1246$ put the smallest there too, and otherwise put it in the third part if possible, since it has length at most $0.1869/3=0.0623$.
When both have been placed the remaining total is at most $0.372-2\cdot0.057=0.258$ and fits in the first part.
If the smallest has not been placed, the middle prime has length greater than $T$.
All remaining primes then fit in the first part since $F+T=0.499999825-S>0.3753$.

In the remaining case each list has two.
If $S\ge0.1127$ put the largest prime in the second part.
The remaining total is at most $3\cdot0.372/4=0.279$ and fits in the first part.
Otherwise put the larger of the two smaller primes, one from each list, in the second part.
Its length is at most $0.09345$.
If the remaining three do not fit in the first part then the prime just placed has length below $0.372-F<0.074$.
It is also below $T$, since $F+T=0.499999825-S>0.387$.
Put the other smaller prime in the third part and the two larger ones in the first.

Insert the remaining primes in decreasing order, using the first available part among the first three until the length drops below $0.0002$.
Write $q'$ for the original modulus before enlargement.
At a failure with length $0.0002\le y<0.057$ we would have
\[
 0.499999825<A_{q'}(y)+2y\le t-0.0000002-0.043\le0.4999988,
\]
where the first step follows since the assigned length is at most $A_{q'}(y)-y$ and each of the first three unused lengths is less than $y$, the second step follows from Definition~\ref{def:smallmod}, and the third step follows from $t\le0.542999$.

Write $q_3$ for the product of the third part.
We have $A_{q_3}(0.0002)\le0.0837$.
Indeed if no prime of length in $[0.0002,0.057)$ enters the third part, there is at most one prime of length at least $0.0002$ there, with length at most $0.074$.
Otherwise take the last such insertion, of length $y$.
Then
\[
\begin{aligned}
 A_{q_3}(0.0002)
 &\le A_{q'}(y)-F-S+2y\\
 &\le t-0.0000002-0.043-F-S\\
 &<0.0837,
\end{aligned}
\]
where the first step follows because the first two parts each have unused length below $y$ and only primes of length at least $y$ have been assigned, the second follows from Definition~\ref{def:smallmod}, and the third follows from $F>0.298389$ and $S\ge4t-2$ with $t\ge0.525$.
For lengths below $0.0002$ use all four parts, trying the fourth last.
The failure argument of Lemma~\ref{lem:late_bilinear} applies since all previous lengths have been assigned.
Write $T_4:=\theta-0.499999825$ for the fourth target length and $v$ for its product.
If a prime of length at least $0.000034$ enters this part, then when the last such prime enters, the first three parts together have unused length less than $3\cdot0.0002$.
Consequently
\[
 A_v(0.000034)\le t-0.0000002-0.0125-0.499999825+3\cdot0.0002
 <T_4-0.011 ,
\]
where the first step follows from Definition~\ref{def:smallmod} for $q'$ and the decreasing order of insertion, and the second follows from $\theta\ge t-10^{-7}$.
The bound holds also if no such prime enters since $T_4>0.024$.
If any prime with length in $[0.0000042,0.000034)$ enters the fourth part, the same argument at the last such prime gives
\[
 A_v(0.0000042)\le t-0.0000002-0.00021-0.499999825+3\cdot0.000034
 <T_4-0.000107 .
\]
Otherwise the first bound applies unchanged.
Since $\log_X V_*$ differs from $T_4$ by at most $4\cdot10^{-9}+o(1)$, these estimates give both additional bounds in Lemma~\ref{lem:inc_scale}.
Take $r,q,u,v$ as in that proof and retain a choice of the divisor $r/u$ for each $r$ and of $v$ for each $q$ within each dyadic block.
These choices give the required prime factor bounds in Lemma~\ref{lem:reduction_inc}.
Each $a_i$ there satisfies $A_{a_i}(0.0002)\le0.0837$ by the bound for the third part and the cutoff in the fourth.

Take the dyadic scales $R,Q,\Delta,V_*$ for $r,q,r/u,v$.
The initial scale conditions in Lemma~\ref{lem:bilinear_tool} hold with $c_0=\delta/10$ as before.
In particular $R\le NX^{-c_0}$ and $RQ\ge X^{0.524}$ for large $X$.
The exponents of $Q,RQ^2$ are at most $t-\gamma+3\delta+o(1),2t-\gamma+3\delta+o(1)$ respectively, below $0.127,0.652$.
We have $3\delta\le\rho\le5\delta$, $0.2\delta\le\xi'\le1.8\delta$ and $\lambda_0\le h\le\lambda_0+3\delta$.
Consequently $H/V_*^2,\Delta H^2/N$ have exponents $-\xi',-\rho$ up to $o(1)$, and $J=O(1)$.
Moreover $HV_*^2/\Delta\le X^{-0.1263}$ since $h,h+\xi'\le0.086$ and $\log_X\Delta>0.298389$.

When $\gamma\ge0.30+2\lambda_0+0.000003$ the four exponents in Lemma~\ref{lem:bilinear_tool} are below $-c_0$ by the calculation in Lemma~\ref{lem:late_bilinear}.
Indeed this calculation only uses the indicated intervals and $\gamma\ge0.30+2\lambda'+30\delta$.
This proves the coherent estimate in that case.

Otherwise, for $z$ in Lemma~\ref{lem:inc_scale}, the exponents of $\Delta,V_*^2,Q/V_*,R/\Delta$ are, up to $o(1)$,
\[
 \gamma-2h-\rho,\quad h+\xi',\quad
 \theta-\gamma+e-(h+\xi')/2,\quad 2h+\rho-e .
\]
Their upper bounds in that lemma follow from the indicated intervals and $\theta\le t$.
Also
\[
 0.4+2z-o(1)\le\log_X K=1-2\gamma+4h+\xi'+\rho+o(1)\le0.403222+o(1),
\]
where the first step follows from $h\ge\lambda_0$ and positivity of $\xi',\rho$, the second step follows from $K=RQ^2V_*^2/\Delta$, and the third step follows from $2z+18.8\delta\le0.003222$.
Finally
\[
\begin{aligned}
 \log_X(K^{3/2}H^2/(N\Delta))
 &=10h-5\gamma+3/2+(3\xi'+5\rho)/2+o(1)\\
 &\le5z+45.2\delta+o(1)<5z+0.000005,
\end{aligned}
\]
where the first step follows by substituting the exponents of $K,H,\Delta$, the second follows from the upper bounds on $h,\xi',\rho$, and the last follows from $\delta=10^{-7}$.
Lemmas~\ref{lem:inc_scale} and~\ref{lem:reduction_inc} give the coherent estimate.
The insertion of maxima and divisor weights is the same as in the proof of Lemma~\ref{lem:late_bilinear}.
This proves the assertion by enlargement.
\end{proof}

\subsection{Two smooth factors}

\begin{lemma}[Song and Yue~{\cite[proofs of Lemmas~4.12, 4.104 and~4.107]{sy26_158}}]\label{lem:quad_tools}
Use the scale convention of Definition~\ref{def:cubic_data}.
For $|a_n|\ll_\circ1$ supported on $n\asymp M$ and $F\ge1$ we have
\[
 \sum_{F\le f<2F}\frac1{\varphi(f)}
 \sum_{\chi\bmod f}^{*}|\sum_n a_n\chi(n)|^2
 \ll_\circ (F^2+M)M/F ,
\]
where the star denotes primitive characters.
For a primitive character $\chi$ of conductor $f>1$ put
$\tau_f(\chi):=\sum_{a\bmod f}\chi(a)\exp(2\pi i a/f)$, so $|\tau_f(\chi)|=\sqrt f$.
For $Y>0$ and $W$ smooth of compact support in $(0,\infty)$, put
$\widehat W(s):=\int_{\mathbb R}W(y)\exp(-2\pi i s y)\,\d y$.
Then
\[
 \sum_{n\ge1} W(n/Y)\chi(n)
 =\frac{Y\tau_f(\chi)}{f}\sum_{h\ne0}\overline{\chi(h)}\,\widehat W(hY/f).
\]
\end{lemma}

\begin{definition}\label{def:quad_data}
For primes $p$ and squarefree $b$ put, on units,
\[
 K^{(2)}_p(y):=\mathrm{Kl}_2(y)-\frac{1}{\sqrt p(p-1)},\qquad
 K^{(2)}_b(y):=\prod_{p\mid b}K^{(2)}_p(y/(b/p)^2).
\]
Give these functions value zero on fractions having a nonunit entry.
Use Definitions~\ref{def:cubic_data} and~\ref{def:determinant} with two smooth factors in $w$, $H:=H_1H_2$, $K^{(2)}$ in place of $K$ and $q^2$ in place of $q^3$ in $b_q$.
In particular
\[
 T^{(2)}_{r,q}:=\sum_{h,m}w(h)\alpha_m K^{(2)}_{rq}(a_{rq}h/m).
\]
\end{definition}

\begin{lemma}\label{lem:quad_weights}
For $w$ in Definition~\ref{def:quad_data} the square root estimate of Lemma~\ref{lem:det_tools} holds.
If $\chi$ has conductor $f>1$, we also have
\[
 |\sum_{(u,d)=1}w(cu)\chi(u)u^{i\xi}|
 \ll_\circ f(1+|\xi|)^4
\]
for polynomially bounded positive integers $c,d$, frequency $\xi$ and character modulus.
\end{lemma}
\begin{proof}
For the square root estimate of Lemma~\ref{lem:det_tools} adjoin a third smooth weight at scale one supported in $(1/2,3/2)$ with value one at one.
For the other bound allocate $c$ to the two factors of $w$ in order.
For $n_1n_2=cu$ take $c_1:=(n_1,c)$ and $c_2:=c/c_1$.
Writing $n_i=c_i u_i$ imposes $(u_1,c_2)=1$ and $u=u_1u_2$.
All other coprimality restrictions are separate on $u_1,u_2$.
Pass to the primitive character of conductor $f$ and impose the extra coprimalities by M\"obius inversion.
This leaves $\ll_\circ1$ products of two sums, each over one variable at a reduced scale $Y$, with weights $W(y):=w_i(y)y^{i\xi}$ up to unit scalars.
For either sum the bound is
\[
 \ll_\circ \frac{Y}{\sqrt f}(1+|\xi|)^2
 \sum_{h\ne0}(1+|h|Y/f)^{-2}
 \ll_\circ \sqrt f(1+|\xi|)^2 ,
\]
where the first step follows from Lemma~\ref{lem:quad_tools} with two integrations by parts in the Fourier transform and the second follows by integral comparison.
Multiplying gives the assertion.
\end{proof}

\begin{definition}\label{def:quad_local}
For $C\in\mathbb F_p^\times$ use $G_p,e_p$ from Definition~\ref{def:cubic_local}.
On $z,y\in\mathbb F_p^\times$ define $B_C^{(2)}(x,h)$ by
\[
 \ind_{z\ne1} K_p^{(2)}(zt)\overline{K_p^{(2)}(t)}
 =\sum_{x,h\in G_p} B_C^{(2)}(x,h)x(z)h(y),
 \qquad t:=\frac C{y(z-1)^2},
\]
with the left side zero at $z=1$.
Extend characters by zero at zero, including the trivial character.
Put $P_C^{(2)}(x,h):=pB_C^{(2)}(x,h)$ and
\[
 G(a):=\sum_{u\ne0}a(u)e_p(u),\qquad g(a):=G(a)/\sqrt p,\qquad
 J(a,b):=\sum_u a(u)b(1-u).
\]
\end{definition}

\begin{lemma}\label{lem:quad_mellin}
Uniformly in $p,C,x,h$ we have
\[
 P_C^{(2)}(x,h)
 =\overline{h(C)}g(h)^4g(x-h)^2g(-x)^2
 +O(p^{-1/2}+\ind_{\{x=h=0\}}).
\]
In particular $P_C^{(2)}(x,h)\ll1$ and
$\sum_h|B_C^{(2)}(0,h)|\ll p^{-1/2}$.
\end{lemma}
\begin{proof}
Write $m:=p-1$ and $L:=\mathrm{Kl}_2$.
We have $G(0)=-1$ and $G(a)G(-a)=a(-1)p$ for $a\ne0$ by character orthogonality.
For $a+b\ne0$,
$J(a,b)=G(a)G(b)/G(a+b)$ by grouping the two Gauss sum variables by their sum.
Also $J(a,-a)=-a(-1)$ for $a\ne0$ by the change of variable $u/(1-u)$.

For $h=0$ we have
\[
 P_C^{(2)}(x,0)=-\frac{p^2}{m^3}\sum_{z\ne0,1}\overline{x(z)}.
\]
Indeed $\sum_t a(t)K_p^{(2)}(t)$ is $G(a)^2/\sqrt p$ for $a\ne0$ and zero for $a=0$.
Thus for $z\ne0,1$ the correlation over nonzero $t$ is $-p/m$ by orthogonality.
The displayed expression is $O(1)$ for $x=0$ and $O(p^{-1})$ otherwise.

Suppose $h\ne0$ and put $S_h(z):=\sum_{t\ne0}h(t)L(zt)\overline{L(t)}$.
Changing $y$ to $t$ gives
\[
 P_C^{(2)}(x,h)=
 \frac{p\overline{h(C)}}{m^2}\sum_{z\ne0,1}\overline{x(z)}(2h)(z-1)S_h(z)
 +O(p^{-1/2}).
\]
The error comes from replacing $K_p^{(2)}$ by $L$, since their difference is $O(p^{-3/2})$ and $|L|\le2$ by Lemma~\ref{lem:kloosterman_tool}.
For $z\ne0,1$ we obtain
\[
\begin{aligned}
 S_h(z)
 &=\frac1p\sum_{w,b\ne0}e_p(b(w-1))
       \sum_{t\ne0}h(t)e_p(\frac{t(z-w)}{bw})\\
 &=\frac{G(h)}p\sum_{w\ne0} h(w)\overline{h(z-w)}
       \sum_{b\ne0}h(b)e_p(b(w-1))\\
 &=\frac{G(h)^2}p\sum_{w\ne0}h(w)\overline{h((z-w)(w-1))},
\end{aligned}
\]
where the first step follows by expanding the two Kloosterman sums with first variables $bw,b$, the second by evaluating the Gauss sum in $t$ and the third by evaluating the one in $b$.
Both inner sums vanish at zero frequency since $h\ne0$.
With $w:=1+(z-1)u$ it follows that
\[
 (2h)(z-1) S_h(z)=g(h)^2\sum_{u\ne0,1}h(\frac1u+\frac z{1-u}).
\]
Extending the $z$ sum to include $1$ adds $J(-h,-h)$ to the double character sum before the factor $g(h)^2$.
This costs $O(\sqrt p)$ by the Jacobi sum identities, also when $2h=0$.
The extended sum is
\[
\begin{aligned}
 \sum_{z\ne0}\overline{x(z)}\sum_{u\ne0,1}h(\frac1u+\frac z{1-u})
 &=\overline{x(-1)}J(x-h,-x)J(-x,h)\\
 &=p g(h)^2g(x-h)^2g(-x)^2,
\end{aligned}
\]
where the first step follows by taking $-zu/(1-u)$ as the variable in the $z$ sum.
For $x\ne h$ the second follows by inserting both Gauss quotients and pairing opposite characters at $h$ and $x-h$.
This includes $x=0$ with $G(0)=-1$.
For $x=h$ the two sides of the second identity are one by $J(0,-h)=-1$ and $J(-h,h)=-\overline{h(-1)}$.
Substitution and $p^2/m^2=1+O(p^{-1})$ prove the formula.
When $x=0$ and $h\ne0$, the main term has absolute value $1/p$, so summing after division by $p$ proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:quad_difference}
Put $k(h):=g(h)^4$ for $h\in G_p$.
If $u,v\in G_p$ are both nonzero, then uniformly in $c\in\mathbb F_p^\times$,
\[
 |\E_{h\in G_p}[h(c)k(h)\overline{k(h+u)k(h+v)}k(h+u+v)]|
 \ll p^{-1/2}.
\]
\end{lemma}
\begin{proof}
For $a\in G_p$ put
$F_a:=(\mathcal K_4\otimes\mathcal L_a)(1/2)[1]$,
where the constant twist has Frobenius scalar $p^{-1/2}$.
This is a geometrically irreducible object of Definition~\ref{def:mellin} pure of weight zero, by Lemma~\ref{lem:kloosterman_tool}.
In particular its positive break at infinity rules out a shifted Kummer constituent.
It has $r(F_a)=4$ and $d(F_a)=1$ by Lemma~\ref{lem:gen_rank}, since the four breaks at infinity are $1/4$ and it is tame at zero.
By expanding $\mathrm{Kl}_4$ we have
\[
 T_{F_a}(x)=p^{-1/2}\sum_{t\ne0}(a-x)(t)\mathrm{Kl}_4(t)=k(a-x).
\]
Here the sign from the shift cancels the sign in the trace of $\mathcal K_4$.
Let $Q_c$ be the punctual object at $c$ with Frobenius scalar one, so $T_{Q_c}(x)=\overline{x(c)}$.

In the category of Lemma~\ref{lem:mellin_group} for the direct sum of $F_0,F_{u+v},F_u,F_v,Q_c$, let $M$ correspond to the tensor product of the five representations, dualizing the third and fourth.
Its representation is one-dimensional.
Write $\gamma_0$ for the Frobenius class at the trivial character in Lemma~\ref{lem:mellin_trace}.
On $F_0$ it has an eigenvalue of absolute value $p^{-2}$, from the single unipotent block of size four at zero.
On $F_a$ for $a\ne0$ its eigenvalue has absolute value one, since the tame character at zero is then nontrivial and there are no invariants at infinity.
On $Q_c$ it also has absolute value one.
Thus on $M$ its eigenvalue has absolute value $p^{-2}$ if $u+v\ne0$ and $p^{-4}$ if $u+v=0$.
This uses only $u,v\ne0$ and allows $u=v$.

It follows that $M$ cannot be punctual.
Indeed one may include $M$ in the direct sum without changing the generated category, and on a pure punctual summand of weight zero all eigenvalues of this class have absolute value one by Lemma~\ref{lem:mellin_trace}.
The geometric invariant space is therefore zero, since otherwise this one-dimensional representation would correspond to an object supported at $1$ by Lemma~\ref{lem:mellin_mean}.
Apply that lemma with $x:=-h$ to obtain the claimed bound.
\end{proof}

\begin{lemma}\label{lem:quad_cs}
Let $b$ be squarefree, $G:=\prod_{p\mid b}G_p$, and choose $C_p\in\mathbb F_p^\times$ for every $p\mid b$.
For any four functions $f_1,f_2,g_1,g_2$ on $G$ and any $\epsilon>0$ we have
\[
\begin{aligned}
 &|\sum_{x,h\in G}(\prod_{p\mid b}B_{C_p}^{(2)}(x_p,h_p))
 f_1(x)f_2(-x+h)g_1(-x+2h)g_2(x+h)|\\
 &\qquad\ll_\epsilon b^{7/8+\epsilon}
 \|f_1\|_\infty\|f_2\|_\infty\|g_1\|_2\|g_2\|_2,
\end{aligned}
\]
where the norms use uniform probability measure.
\end{lemma}
\begin{proof}
Write $I$ for the average over $x,h$ of the product in the sum with $B_{C_p}^{(2)}$ replaced by $P_{C_p}^{(2)}$.
Apply Cauchy--Schwarz in the directions $(2,1)$ and $(-1,1)$ with respective differences $u,v$.
For each direction $(a,1)$ write the current product as $F W$ where $F$ is the factor to remove with all its earlier translates.
It is constant in that direction.
Averaging $W$ along that direction first gives
\[
 |\E[FW]|^2\le\E[|F|^2]\E[W(x,h)\overline{W(x+az,h+z)}],
\]
where the bound follows by Cauchy--Schwarz and expansion of the squared average, with $z$ the difference of two independent uniform translates.
Earlier differences are held fixed during translation and included in the expectations.
The first removes $g_1$ at squared cost $\|g_1\|_2^2$.
The second removes both copies of $g_2$ at squared cost
\[
 \E_{x,h,u}[|g_2(x+h)|^2|g_2(x+h+3u)|^2]
 \le3^{\omega(b)}\|g_2\|_2^4
\]
since multiplication by three has at most $3^{\omega(b)}$ preimages.

For fixed $u,v$, the four copies of $f_1$ depend only on $x$ and the four copies of $f_2$ only on $y:=h-x$.
At a prime $p\mid b$ suppress the local subscripts, put $m:=p-1$, $P:=P_C^{(2)}$ and form the matrix
\[
 V_{x,y}:=\frac1m P(x,h)\overline{P(x+2u,h+u)P(x-v,h+v)}
                 P(x+2u-v,h+u+v),\qquad h:=x+y.
\]
Its norm is $O(1)$ by Lemma~\ref{lem:quad_mellin}.
If $u,v\ne0$ we claim $\|V\|\ll p^{-1/2}$.
Replacing all four factors by the main terms of that lemma changes each entry by $O(p^{-1/2}/m)$ except at at most four entries where the change is $O(1/m)$.
Indeed at each shift the pair of arguments vanishes for a unique $(x,y)$.
The Hilbert--Schmidt norm of the change is $O(p^{-1/2})$.
The factors involving $C$ cancel, and those involving $g(-x)$ or $g(x-h)$ and their shifts give two diagonal multipliers of norm at most one.
The remaining matrix is
\[
 \frac1m k(x+y)\overline{k(x+y+u)k(x+y+v)}k(x+y+u+v).
\]
After reflection in $y$ it acts by convolution.
Its operator norm is the largest absolute normalized Fourier coefficient of the kernel, bounded by Lemma~\ref{lem:quad_difference}.
This proves the claim.

The remaining average at fixed $u,v$ is a bilinear form with matrix $\bigotimes_{p\mid b} V_p$ divided by $|G|$.
Each exceptional event $u_p=0$ or $v_p=0$ has probability $O(1/p)$.
Hence for an absolute constant $K$,
\[
\begin{aligned}
 |I|^4
 &\le3^{\omega(b)}
 (\|g_1\|_2\|g_2\|_2\|f_1\|_\infty\|f_2\|_\infty)^4
 \E_{u,v}[\prod_{p\mid b}\|V_p\|]\\
 &\le(3K)^{\omega(b)}b^{-1/2}
 (\|g_1\|_2\|g_2\|_2\|f_1\|_\infty\|f_2\|_\infty)^4,
\end{aligned}
\]
where the first step follows from the two applications of Cauchy--Schwarz and the operator norm bound for the bilinear form, and the second follows from independence and the local norm estimates.
Taking fourth roots and multiplying by $|G|^2/b\le b$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:quadratic}
In Definition~\ref{def:quad_data}, suppose $R^{7/8}Z\le Q^2$ and $R^{7/8}M\le Q$.
Then
\[
 \sum_{r,q}|T^{(2)}_{r,q}|^2\ll_\circ RQ^2Z.
\]
\end{lemma}
\begin{proof}
By character orthogonality at a prime and the Chinese remainder theorem we have, for squarefree $b>1$,
\[
 K^{(2)}_b(y)=\frac{1}{\sqrt b\,\varphi(b)}
 \sum_{\chi\bmod b}^{*}\tau_b(\chi)^2\overline{\chi(y)}.
\]
Indeed the principal character at $p$ contributes $1/(\sqrt p(p-1))$ before subtraction, and the local factors in $\tau_b(\chi)$ are $\chi_p(b/p)\tau_p(\chi_p)$ for the components $\chi_p$.
Thus $K^{(2)}_p$ has mean zero on units and sum of squares of absolute values $p(p-2)/(p-1)$ by Lemma~\ref{lem:quad_tools}.
Lemma~\ref{lem:kloosterman_tool} gives $|K^{(2)}_p|\le3$.

The reduction of Lemma~\ref{lem:determinant} applies with Definition~\ref{def:quad_data}.
Indeed for $(h,m)=1$ the factor modulo $q$ is $K^{(2)}_q(a_{rq}h/(r^2m))$.
Its squared norm on primitive classes $[h:m]$ is at most $q$ by the local second moments.
Cauchy--Schwarz over the classes gives the bound by $D_r$ since equality of classes is $q\mid D$ and the sum over such pairs is nonnegative for every $q$ coprime to $r$.
The diagonal $D=0$ costs $\ll_\circ Q^2 Z$ as the pairs then coincide.
For $D\ne0$ use the change of variables in Lemma~\ref{lem:determinant}.
It suffices to prove the bound $\ll_\circ Q^2 Z'$ for fixed $g,l$ since $Z'=Z/(gl)$.

Write $z:=uv'/(u'v)$ and $y:=v'v^2u'$.
For $p\mid r$ set $e:=\operatorname{ord}_p(j)$ and $C_p:=a_r g/(l(r/p)^2)\bmod p$.
Expand the two local factors, the second conjugated, with $p^e\Vert D'$ in characters $x(z)h_0(y)$ modulo $p^{e+1}$ and $p$ respectively.
For $p^e\Vert j$ with $p\nmid r$ and $e>0$ take the uniform average of $x(z)$ modulo $p^e$ to impose $p^e\mid D'$.
With $h_0=0$ outside $r$, the four characters on $u,u',v,v'$ are
\[
 x,\qquad -x+h_0,\qquad -x+2h_0,\qquad x+h_0.
\]
Use the convention on nonunits in Definition~\ref{def:det_characters}.

At $p\mid r$, $p\nmid j$, the local function vanishes at $z=1$ and otherwise equals
\[
 K^{(2)}_p(zt_p)\overline{K^{(2)}_p(t_p)},\qquad
 t_p:=C_pj^2/(y(z-1)^2),
\]
since $D'=u'v(z-1)$ and $q=D'/j$.
The coefficients are $B^{(2)}_{C_pj^2}(x,h_0)$ of Definition~\ref{def:quad_local}.
For $p\mid r$ and $e>0$ the function is supported on $z=1+p^e b\bmod p^{e+1}$ with $b$ a unit modulo $p$.
There it equals
\[
 |K^{(2)}_p(C_p(j/p^e)^2/(yb^2))|^2.
\]
The density of this support is $p^{-e}$, so the coefficient square sum is $O(p^{-e})$.
The absolute sum is $O(p)$ by Cauchy--Schwarz over at most $p^{e+2}$ coefficients.
For fixed $h_0$ the coefficients agree on extensions of a fixed restriction of $x$ to the kernel of reduction modulo $p^e$.
When $x=0$ the substitution $y\mapsto y/b^2$ in the coefficient sum shows that $2h_0=0$ is necessary.
Each of these at most two coefficients is $O(p^{-e})$.

For both characters on $u,u'$ principal we must have $x=h_0=0$ at every prime.
Put $A_p:=p(p-2)/(p-1)^2$.
At $p\mid r$ the local coefficient is $A_p/p^e$ if $e>0$ by the support density and the mean square.
It is $-A_p/(p-1)$ if $e=0$, since at fixed $t_p$ the sum over all $z$ is zero before deleting $z=1$.
Put $n:=uu'vv'$ and assume $(n,r)=1$.
The coefficient including the unit conditions at $j$ and multiplied by $|j|$ is
\[
 \ind_{(j,n)=1}
 \prod_{p\mid r}A_p
 \prod_{p\mid j,\ p\nmid r}(1-1/p)^{-1}
 \frac{\sum_{d\mid(r,j)}d\mu(r/d)}{\varphi(r)} .
\]
Its partial sums in $j$ of either sign are $\ll_\circ1$.
Indeed expand the first indicator by M\"obius inversion and the second product as
$\sum_{b\mid j,\ (b,r)=1}\mu^2(b)/\varphi(b)$.
These two expansions have total absolute coefficient sum $\ll_\circ1$ by the divisor bound and $b/\varphi(b)\le\tau(b)$.
They restrict $j$ to multiples of an integer coprime to $r$.
After imposing $d\mid j$ the interval length terms cancel since $\sum_{d\mid r}\mu(r/d)=0$ for $r>1$.
The rounding errors cost at most $\sum_{d\mid r}d/\varphi(r)\ll_\circ1$.
As in the proof of Lemma~\ref{lem:cubic}, on $J\le|j|<2J$ the remaining weight $QW_2(D'/(jQ))/|j|$ has supremum and total variation $O(Q/J)$ and requires $|D'|\ll JQ$.
At fixed $u,v,v'$ there are $O(JQ/M')$ choices of $u'$ since $M'\ll Q$.
Partial summation therefore costs $\ll_\circ Q^2 Z'$.

For the other terms separate $W_2(D'/(jQ))$ by Lemma~\ref{lem:det_tools} at fixed $j$.
Keep $|\zeta|\le X^\epsilon$ with any fixed $\epsilon>0$.
Suppose exactly one character on $u,u'$ is principal.
We may take this to be $u$ since interchanging the pairs and negating $j$ conjugates the product and changes $(z,y)$ to $(1/z,zy)$.
Thus $x=0$ everywhere, and the other three characters are $h_0,2h_0,h_0$ with $h_0$ nonprincipal modulo $r$.
Write $B_j(h_0)$ for the product of the coefficients with $x=0$.
We have
\[
 \sum_{h_0\bmod r}|B_j(h_0)|
 \ll_\circ \frac{(r,j)^{1/2}}{\sqrt R\,|j|}.
\]
Indeed Lemma~\ref{lem:quad_mellin} gives $O(p^{-1/2})$ for $p\mid r$, $p\nmid j$.
The two possible coefficients at each $p\mid(r,j)$ cost $O(p^{-e})$ and the remaining $p^e\Vert j$ contribute $1/\varphi(p^e)$.
For $0\le\delta\le1$ and $J\ge1$ we have
\[
 \sum_{1\le j\le J}(r,j)^\delta\le J\sum_{a\mid r}a^{\delta-1}\ll_\circ J ,
\]
where the first step follows by counting multiples of $a$ and the second follows from the divisor bound.
Thus the sum of the absolute coefficients over all allowed $j$ is $\ll_\circ R^{-1/2}$ by dyadic summation.

Fix $v,v'$ and retain the coprimalities in the two smooth sums.
For $|\xi|>X^\epsilon$ both sums are $\ll_\circ\sqrt{H'}$ by Lemma~\ref{lem:quad_weights}.
Otherwise the sum over $u$ is $\ll_\circ H'$ and that over $u'$ is $\ll_\circ R X^{4\epsilon}$ by the same lemma, since its conductor divides $r$ and $|\zeta-\xi|\le2X^\epsilon$.
The total cost is
\[
 \ll_\circ Q R^{-1/2} H'(M')^2(1+R X^{4\epsilon})
 \ll_\circ X^{4\epsilon} Q^2 Z',
\]
where the first step follows by summing the absolute coefficients and the second follows from $R^{7/8}M\le Q$.
We may take $\epsilon$ arbitrarily small.

When both characters on $u,u'$ are nonprincipal impose $(u,v)=(u',v')=1$ by M\"obius inversion with divisors $d,d'$ respectively.
Both divisors are coprime to $gljr$ by the separate unit conditions.
Put $r_1:=(r,j)$ and $r_2:=r/r_1$.
At each $p\mid r_1$ fix $h_0$ and the restriction of $x$ to the kernel modulo $p^e$.
Choosing one extension identifies the others with all twists by characters modulo $p^e$, with equal coefficients.
Together with the primes of $j$ outside $r$ this gives a uniform average over characters $\psi$ modulo $|j|$.
The sum of the absolute weights of the fixed choices costs $\ll_\circ r_1$ by the local absolute sums.

At each $\psi$ apply Lemma~\ref{lem:quad_cs} at $b:=r_2$ to the four separated sums after division by $d,d'$.
Indeed their dependence on the two characters modulo $r_2$ is through the four forms in that lemma.
The factors from division can be kept in the functions as unit phases.
Set each smooth sum equal to zero when its full character is principal.
The two supremum norms are then $\ll_\circ\sqrt{H'/d}$ and $\ll_\circ\sqrt{H'/d'}$ by Lemma~\ref{lem:quad_weights}.
The two remaining variables carry the opposite twists $-\psi,\psi$.
At scales $M_1:=M'/d$, $M_2:=M'/d'$ the joint mean squares over $\psi$ and characters modulo $r_2$ are $\ll_\circ M_i(1+M_i/(r_2|j|))$ by orthogonality.
Indeed $(r_2,j)=1$ and the other factors of absolute value at most one do not affect the bound by counting congruent pairs.

The cost for fixed $j,d,d'$ after integration is
\[
\begin{aligned}
 &\ll_\circ Q r_1 r_2^{7/8}\frac{H'}{\sqrt{dd'}}
      \sqrt{M_1M_2}(1+M'/|j|)\\
 &=Q r^{7/8}(r,j)^{1/8}\frac{Z'}{dd'}(1+M'/|j|),
\end{aligned}
\]
where the first step follows by Cauchy--Schwarz in $\psi$ with the preceding norm bounds and the second follows by substitution.
Summing gives
\[
 \ll_\circ Q R^{7/8} Z'(Z'/Q+M')\ll_\circ Q^2 Z',
\]
where the first step follows by harmonic summation and the divisor estimate above with $\delta:=1/8$ and $0<|j|\ll Z'/Q$, and the second follows from the scale hypotheses.

Sum over $g,l$ and then $r$ to get the bound for coprime pairs.
For $(h,m)=d$ the terms with $(d,rq)>1$ vanish.
Divide by $d$ and allocate it to the two smooth factors as in Lemma~\ref{lem:quad_weights}.
This gives $\ll_\circ1$ sums with scales $H/d,M/d$ satisfying the same hypotheses up to constants.
A nonempty reduced scale below one is bounded below by a positive constant and can be taken at one by adjusting the fixed support.
The restriction $(d,rq)=1$ can be dropped after squaring each sum.
The Euclidean norm for this $d$ is $\ll_\circ\sqrt R Q\sqrt Z/d$, so the triangle inequality and harmonic summation prove the result.
\end{proof}

\begin{lemma}\label{lem:two}
Let $0.5315\le t\le0.542$.
Take the convolution of a coefficient at scale $M:=X^w$ and two smooth factors at scales $N_1,N_2$ with the bounds of \cite[Definition~2.2]{sy26_158}.
Suppose the convolution is supported in $[X/2,3X]$ and
\[
 MN_1N_2\asymp X,\qquad N_i\le X^{0.49},\qquad
 0\le w\le 2-3t+(2t-1)/16-0.000005.
\]
Then it belongs to $\mathcal E_C(t-0.0000002)$ for every fixed $C$.
\end{lemma}
\begin{proof}
Fix a coherent choice of units on the family $\mathcal D(t)$ of Lemma~\ref{lem:enlarge}.
Write the convolution as $\alpha*W_1(\cdot/N_1)*W_2(\cdot/N_2)$.
In the character expansion of the discrepancy the principal character cancels.
For each other character write the modulus as $df$ with $f>1$ the conductor.
Thus $(d,f)=1$ and the inducing primitive character modulo $f$ is restricted to arguments coprime to $d$.
Put $\alpha_d(n):=\alpha_n\ind_{(n,d)=1}$.

For $f\le X^{0.4998}$ use a dyadic block $F\le f<2F$ at fixed $d$.
The two smooth sums have product $\ll_\circ\sqrt{X/M}$ by Lemma~\ref{lem:quad_weights}.
The total weight $1/\varphi(f)$ over the primitive characters and these $f$ is $O(F)$.
The cost for this block is
\[
 \ll_\circ\frac{\sqrt{X/M}}{\varphi(d)}\sqrt{F}\,
 \sqrt{(F^2+M)M/F}
 \ll_\circ \frac{X^{0.9998}}{\varphi(d)},
\]
where the first step follows by Cauchy--Schwarz with Lemma~\ref{lem:quad_tools} on $\alpha_d$ and the second follows from $M\le X^{0.410}$ and $F\le X^{0.4998}$.

For $f>X^{0.4998}$ write $\theta:=\log_X(df)$, $\nu:=\log_X f$, $U:=\theta-\nu$ and $\eta:=10^{-9}$.
Put
\[
 y_0:=2\theta-1-16U/23+0.000002 .
\]
There is a divisor of $df$ of exponent within $2\eta$ of $y_0$.
Indeed $0.04<y_0<0.085$ and $\theta-y_0>0.45$.
Put the primes of lengths at least $0.057$ in the part of length $\theta-y_0$ since they have total length at most $0.3738$.
Place the remaining primes in decreasing order as in Lemma~\ref{lem:three}.
At a failure of length $\eta<y<0.057$ the assigned total including this prime, plus $y$, would exceed $\theta$.
By Definition~\ref{def:lists} it is at most
$\max(t-0.0000002,0.52497,0.49999+y)-2y<\theta$.
Any later failure leaves at most $2\eta$ unused.

Choose one such divisor for each $df$ and $f$.
Take $r$ to be its greatest common divisor with $f$, $q:=f/r$ and $\lambda:=\log_X r$.
Then
\[
 2\nu-1+0.0000019< y_0-U-2\eta\le\lambda\le y_0+2\eta,
\]
where the first step follows by substitution and $U\ge0$, the second follows since at most the factor $d$ is lost, and the third follows from the choice of divisor.
Also $\lambda>0.009$ since $y_0-U=(7\theta+39\nu)/23-1+0.000002$.

Fix $d$ and dyadic ranges of scales $F,R,Q$ for $f,r,q$.
Remove coprimality to $d$ in each smooth sum by M\"obius inversion with $l_i\mid d$ and put $L:=l_1l_2$.
For $\chi$ primitive modulo $f$, Lemma~\ref{lem:quad_tools} gives
\[
 \sum_{l_i\mid n} W_i(n/N_i)\chi(n)
 =\frac{\chi(l_i)N_i\tau_f(\chi)}{l_i f}
 \sum_{h_i\ne0}\overline{\chi(h_i)}\,\widehat W_i(h_i N_i/(l_i f)).
\]
Use smooth dyadic ranges for $|h_i|$ with scales
\[
 1\le H_i\ll X^{5\cdot10^{-7}} l_i F/N_i .
\]
The omitted tails have arbitrary power saving by rapid decay, since $F/N_i\gg X^{0.0098}$.
To remove the dependence of the weights on $f$, write the product of the two Fourier weights as $G(f/F)$.
Use
\[
 G(f/F)=G(1)+\int_1^2\ind_{s\le f/F}G'(s)\,\d s .
\]
Differentiation replaces one Fourier weight by a bounded scalar times its argument times its derivative.
On the dyadic intervals all fixed derivatives in $|h_i|/H_i$ of the resulting weights are $\ll_\circ1$ by the Schwartz bounds, uniformly in $s$.
Only a restriction on the moduli remains.

For fixed signs put $\sigma:=\operatorname{sgn}(h_1h_2)$ and let $a_f$ be the coherent unit modulo $f$.
At a coefficient argument $n$ the character factor is
$\chi(Ln)\overline{\chi(\sigma a_f|h_1h_2|)}$.
Summing against $\tau_f(\chi)^2/\varphi(f)$ over the primitive characters gives
\[
 \sqrt f\,K^{(2)}_f(\sigma a_f|h_1h_2|/(Ln))
\]
by the expansion in the proof of Lemma~\ref{lem:quadratic}.
The unit $a_{rq}:=\sigma a_f/L$ is fixed modulo $r$ for each $r$ by coherence and $(d,f)=1$.
For omitted pairs use the same local choices at primes outside $d$ and the unit one at primes dividing $d$.
After the separation just given the weights and $\alpha_d$ are independent of $r,q$.

For each separated sum let $E_d$ denote its contribution.
We have
\[
 \begin{aligned}
 |E_d|&\ll \frac{N_1N_2\sqrt F}{\varphi(d)L F^2}
 \sum_{r,q}|T^{(2)}_{r,q}|,\\
 Z&\ll X^{10^{-6}}F^2 L M^2/X,
 \end{aligned}
\]
where the first bound follows by taking absolute values after combining the two Poisson factors with the primitive character sum and dropping the restrictions on the pairs, and the second follows from the frequency cutoffs and $MN_1N_2\asymp X$.
The scale hypotheses of Lemma~\ref{lem:quadratic} hold since
\[
\begin{aligned}
 \log_X(R^{7/8}Z/Q^2)
 &\le (23/8)\lambda+\log_X L+2w-1+10^{-6}+o(1)\\
 &\le (23/8)(2t-1)+2w-1+0.000006756+o(1)\\
 &< -0.000003,\\
 \log_X(R^{7/8}M/Q)
 &=(15/8)\lambda+w-\nu+o(1)\\
 &\le (11/4)t-15/8+w-7U/23+0.000003754+o(1)\\
 &< -0.0039,
\end{aligned}
\]
where the first step in each calculation follows from the scale relations $RQ\asymp F$, $R\asymp r$ and the bound on $Z$ when needed, the second follows from $\lambda\le y_0+2\eta$, $\nu=\theta-U$, $L\le d^2$ and $\theta\le t$, and the third follows from the upper bound on $w$ and $t\ge0.5315$.

Consequently
\[
\begin{aligned}
 (\varphi(d)|E_d|/X)^2
 &\ll \frac{F}{M^2L^2F^3}\sum_{r,q}|T^{(2)}_{r,q}|^2\\
 &\ll_\circ \frac{FRQ^2Z}{M^2L^2F^3}\\
 &\ll_\circ X^{10^{-6}}\frac{F^2}{XRL}\\
 &\ll_\circ X^{-0.0000009},
\end{aligned}
\]
where the first step follows by Cauchy--Schwarz over $O(F)$ pairs with $MN_1N_2\asymp X$, the second follows from Lemma~\ref{lem:quadratic}, the third follows from the bound on $Z$ with $RQ\asymp F$, and the fourth follows from $\lambda>2\nu-1+0.0000019$ and $L\ge1$.

The bound is uniform in the integral over $s$ and there are $\ll_\circ1$ divisor and scale choices at each $d$.
Summing over $d$ costs $\sum_{d\le X}1/\varphi(d)\ll_\circ1$ by Lemma~\ref{lem:divisor_moments}.
This also sums the small conductors.
For a modulus $b$ with nonempty lists the independent uniform choices in the proof of Lemma~\ref{lem:late_bilinear} attain a maximizing class with probability at least $\tau(b)^{-\log_2 C}$.
The fixed power saving absorbs the reciprocal probability and the divisor weights by the divisor bound.
The convolution is $\ll_\circ1$ pointwise, so Lemma~\ref{lem:enlarge} proves the assertion.
\end{proof}

\subsection{The trial function for 1919 shifts}\label{subsec:short_tuple_trial}
The notation from here to the end of Section~\ref{sec:preliminaries} is local to Section~\ref{sec:short_tuple_loss}.
We use the same functions $Y_v,H_v$ in both dimensions.

\begin{definition}\label{def:parameters_1919}
Use integer indices throughout. Fix $k:=1919$ and put $b:=k-1=1918$ and $m^+:=1941-k=22$.
Set $c:=16/125$, $T:=3400/8192$, $d_0:=\delta_0=9/50$ and $\lambda_{\rm s}:=0.2714175$.
For $u\ge0$ put $g(u):=\ind_{[0,T]}(u)/(c+bu)$ and $Z(u):=Z_*(u)$ as in Definition~\ref{def:factor}.
For a nonnegative vector $t$ put $S(t):=\sum_i t_i$.
\end{definition}

\begin{definition}\label{def:trial_1919}
Use $\psi_v,Y_v,H_v$ and $D$ of Definitions~\ref{def:integers} and~\ref{def:heights}, including the same $s_v$ for $0\le v<31$.
For $t\in[0,\infty)^k$ put
\[
 F_0(t):=D(t)\prod_{i=1}^k g(t_i).
\]
\end{definition}

For a vector $t$ of length $n\le1941$ let $t^+$ denote $t$ with $1941-n$ zeros appended.
We have
\[
 Y_v(t^+)=Y_v(t),\qquad D(t^+)=D(t),
\]
since $\psi_v(Z_*(0))=1$ and $S(t^+)=S(t)$.
In particular the coefficients for $1919$ shifts are obtained by setting the last $22$ variables of $D$ equal to zero.
\begin{definition}\label{def:bands_1919}
Put $m:=4060$ and $t_j:=(61476+j)/65536$ for $0\le j\le m$.
Set $I_0:=[0,t_0]$ and $I_j:=(t_{j-1},t_j]$ for $1\le j\le m$.
For $0\le u\le495$ put $m_u:=m-u$ and $E_u:=\{v\in\mathbb R^{m+1}:v_l=0\text{ for }l>m_u\}$.
\end{definition}

\subsection{Integration formulas}

\begin{definition}\label{def:law_1919}
For $g$ in Definition~\ref{def:parameters_1919}, put $m_2:=\int_0^T g^2$, $J:=\int_0^T g$ and $f:=g^2/m_2$.
Let $\E_n$ denote expectation over $n$ independent coordinates of density $f$.
Set $\Delta:=\pi/8$ and $\mu_p(z):=\int_0^T Z(t)^p e^{zt} f(t)\,\d t$ for integers $0\le p\le26$ and $z\in\mathbb C$.
\end{definition}

\begin{definition}\label{def:integrals_1919}
Put $a:=c/(bT)$, $v:=zT$ and $K_j(h):=\int_0^1 e^{vx}(x+h)^{-j}\,\d x$ for $h>0$.
For $j\ge0$ put $R_j:=\int_0^1 e^{vx}(x+a)^{-1}(x+d_0)^{-j}\,\d x$
and $U_j:=\int_0^1 e^{vx}(x+a)^{-2}(x+d_0)^{-j}\,\d x$.
\end{definition}

\begin{lemma}[Song and Yue~{\cite[substitution in the proof of Lemma~5.4]{sy26_h2_16192}}]\label{lem:moments_1919}
For Definitions~\ref{def:law_1919} and~\ref{def:integrals_1919}, $R_0=K_1(a)$, $U_0=K_2(a)$ and
\[
 \mu_p(z)=\frac{T(1+d_0)^p}{m_2(bT)^2}
 \sum_{j=0}^p\binom pj(-d_0)^j U_j .
\]
For $j\ge1$ the recurrences are
\[
\begin{aligned}
 jK_{j+1}(h)&=vK_j(h)+h^{-j}-e^v(1+h)^{-j},\\
 (d_0-a)R_j&=R_{j-1}-K_j(d_0),\\
 (d_0-a)U_j&=U_{j-1}-R_j .
\end{aligned}
\]
\end{lemma}
\begin{proof}
For $b=1918$ we have $0<a<0.000161<d_0$.
The substitution $t=Tx$ gives $Z(t)=(1+d_0)(1-d_0/(x+d_0))$ and $f(t)\,\d t=T(x+a)^{-2}\,\d x/(m_2(bT)^2)$.
The binomial theorem gives the formula for $\mu_p$.
Integrating the derivative of $e^{vx}(x+h)^{-j}$ gives the first recurrence.
In the integrands of $R_j$ and $U_j$ write $d_0-a=(x+d_0)-(x+a)$ to obtain the other two.
\end{proof}

\begin{lemma}[Gauss--Legendre quadrature~{\cite[Section~3.5(v)]{t26}, \cite[Lemma~5.23]{sy26_h2_16192}}]\label{lem:gauss_1919}
Let $P_j$ be the Legendre polynomial with $P_j(1)=1$.
On $[-1,1]$ the $48$ zeros $y$ of $P_{48}$ have weights $2(1-y^2)/(48P_{47}(y))^2$.
The rule is exact through degree $95$ and the weights are positive with sum two.
The zeros have disjoint dyadic enclosures of length $2^{-210}$ giving weight intervals of width below $10^{-28}$.
\end{lemma}
\begin{lemma}[Song and Yue~{\cite[proof of Lemma~5.4]{sy26_h2_16192}}]\label{lem:kernel_1919}
In Definition~\ref{def:integrals_1919} we have $K_1(h)=\log(1+1/h)$ at $v=0$.
For $v\ne0$ with $\omega:=v/|v|\in\{1,i\}$, put $A_1(x):=\operatorname{Ei}(x)$ and
$A_i(x):=\operatorname{Ci}(x)+i\operatorname{Si}(x)$ for $x>0$.
Then $K_1(h)=e^{-hv}(A_\omega(|v|(1+h))-A_\omega(|v|h))$.
The error in approximating $A_\omega(x)$ by
$\gamma+\log x+\sum_{j=1}^r(\omega x)^j/(j\cdot j!)$ is at most
$e^{x\Re\omega}x^{r+1}/((r+1)(r+1)!)$, where $\gamma$ is Euler's constant.
For $\omega=i$ the approximation
$i\pi/2-e^{ix}\sum_{j=0}^{119}i(-i)^j j!/x^{j+1}$
has error at most $119!/x^{120}$.
\end{lemma}
\subsection{Selberg sums and distribution estimates}

\begin{definition}\label{def:admissible_1919}
An increasing integer tuple is admissible if it misses a residue class modulo each prime.
Fix an admissible $k$-tuple $\mathcal H:=(a_1,\ldots,a_k)$.
Put $C(n):=\sum_i\ind_{\mathbb P}(n+a_i)$, where $\mathbb P$ denotes the primes.
The assertion $\mathrm{DHL}[k,3]$ means that every such tuple has $C(n)\ge3$ infinitely often.
\end{definition}

\begin{definition}\label{def:scale_1919}
For $X$ tending to infinity put $W_X:=\prod_{p\le\log\log\log X}p$ over primes,
$\xi_X:=\varphi(W_X)\log X/W_X$ and $D_X:=X/(W_X\xi_X^k)$.
A class $\nu_X$ is admissible for a tuple if every shifted class is a unit modulo $W_X$.
Set $\mathcal N_X:=\{n\in[X,2X)\cap\mathbb Z:n\equiv\nu_X\bmod W_X\}$.
\end{definition}

\begin{definition}\label{def:selberg_1919}
For $r\ge1$ let $U$ be a finite sum of products of smooth real functions of one variable with compact support in $[0,\infty)$.
Set $\Psi_U(x):=\int_{y_j\ge x_j\ \forall j}U(y)\,\d y$.
Let $\mu$ denote the M\"obius function.

For $d\in\mathbb N^r$ put $a_U(d):=\Psi_U((\log d_j/\log X)_j)\prod_{j=1}^r\mu(d_j)$.
\end{definition}

\begin{definition}\label{def:weights_1919}
Using Definitions~\ref{def:admissible_1919}--\ref{def:selberg_1919}, put $A_U(n):=\sum_{d_j\mid n+a_j\ \forall j}a_U(d)$ for $r=k$.
For $r=b$ let $A_{i,U}$ denote the sum with shift $i$ omitted.
Let $\mathcal W(\mathcal H)$ consist of $w_X(n):=A_U(n)^2$ for fixed $U$ and admissible classes, with positive mass on $\mathcal N_X$ for all large $X$.
\end{definition}

\begin{lemma}[Polymath~{\cite[Theorem~20(i) and Lemma~30]{p14}}]\label{lem:selberg_1919}
Take fixed $U,V$ as in Definition~\ref{def:selberg_1919}.
In the sum below the star requires the least common multiples $[d_j,e_j]$ to be pairwise coprime and coprime to $W_X$.
Then
\[
 \sum_{d,e\in\mathbb N^r}^{*}\frac{a_U(d)a_V(e)}{\prod_j\varphi([d_j,e_j])}
 =\xi_X^{-r}(\int UV+o(1)).
\]
For $r=k$ take admissible classes in Definition~\ref{def:scale_1919}.
If each pair of product terms has support in boxes $\prod_j[0,s_j]$ and $\prod_j[0,s'_j]$ with $\sum_j(s_j+s'_j)<1$, then
$\sum_{n\in\mathcal N_X} A_U(n)A_V(n)=D_X(\int UV+o(1))$.
\end{lemma}

\begin{definition}\label{def:cuts_1919}
With the parameters of Definitions~\ref{def:thresholds} and~\ref{def:light_sums} put
\[
 \mathcal A:=\{(r_j,a_j^*,z_j):0\le j<7\}\cup\{(r_*,0.10,4600)\}.
\]
Put $\mathcal R:=\{(r,h):(r,h,z)\in\mathcal A\text{ for some }z\}$.
For $n\ge1$ and $0<t\le1$ put
$R_n(t):=\{y\in[0,T]^n:S(y)\le t,\ \sum_{i:y_i\ge r}y_i+h\le t\text{ for all }(r,h)\in\mathcal R\}$.
\end{definition}

\begin{definition}\label{def:boxes_1919}
A box $\prod_{i=1}^n[0,s_i]$ is allowed at $t$ if some $y\in R_n(t)$ of Definition~\ref{def:cuts_1919} satisfies $s_i\le\lambda_{\rm s} y_i+10^{-12}$ for all $i$.
Let $\mathcal T_n(t)$ consist of sums as in Definition~\ref{def:selberg_1919} with each product supported in such a box.
Put $v(t):=\lambda_{\rm s} t+0.0000010002$.
\end{definition}

\begin{lemma}\label{lem:early_window}
Lemma~\ref{lem:gain} holds with $a(t)-0.0003152$ as the lower bound on $\gamma$.
\end{lemma}
\begin{proof}
We give the changes to the scale and packing estimates.
Write $\delta:=10^{-7}$ and use the notation of Lemmas~\ref{lem:inc_scale} and~\ref{lem:gain}.
It suffices to consider $0.0016098<z\le0.001611$.
In Lemma~\ref{lem:inc_scale} use the new lower bound on $\gamma$ and replace the upper exponent on $K$ by $0.403224$.
Keep $P:=K^{3/2}X^{-5z-0.000006}$.
For $l\ge0.006$ the saving $0.009$ there exceeds $5z+0.000006$.

For $l<0.006$ take the capacities
\[
 (M_1,M_2,M_3,L):=(0.09677,0.08871,0.072587,0.145174).
\]
When $t\ge0.533$ the two parts $a_i$ have exponents at most $0.201612-2\lambda_0\le0.069612$ for large $X$.
Failure at a prime of $r_1$ would require its length to exceed $M_1+L-0.172=0.069944$.
As in Lemma~\ref{lem:inc_scale}, the part $B$ is then nonempty, and the first part being empty or nonempty gives respectively two primes of length above $M_1$ or three of length above $0.0699$, both impossible.
When $t<0.533$ the bounds $0.132002$ for $r_1$ and $0.0837$ for the large primes in each $a_i$ still fit.
For the remaining primes the bounds on $T_y+3y$ in the three ranges of that proof are, up to $o(1)$,
\[
 0.4032366,\qquad 0.402926,\qquad 0.363824 .
\]
Indeed to $0.403224$ add $3\cdot0.0000042$, $3\cdot0.000034-4\cdot0.00010$ or $3\cdot0.0002-4\cdot0.010$, respectively.
All three are below the total capacity $0.403241$.
We still have $\log_X B\ge0.393994-M_1-M_2-M_3-o(1)>0.1359$.

At $z=0.001611$ the six savings in the proof of Lemma~\ref{lem:inc_scale} with $u:=0.1+3z$ are
\[
 0.008063,\quad 0.0080615,\quad 0.0080615,\quad
 0.00849375,\quad 0.013104125,\quad 0.0080615 .
\]
Each is at least $5z+0.0000065$ throughout the range since its slope is at most three.
As there, the loss from $l$ is at most $\max(l,0)+o(1)$, absorbed by the factor $X^{-3l/2}$ in $q^{3/2}/K^{3/2}$.
This proves the same window bounds.

In Lemma~\ref{lem:gain} the first length and the divisor satisfy
\[
 F\ge0.298389-9\delta>0.298388,\qquad
 \log_X\Delta\ge0.298389-11\delta+o(1)>0.298387 .
\]
These follow from the first target length and the exponent $\gamma-2h-\rho$, respectively.
Thus $0.372-F<0.074$, and the bound for the third part after an insertion of length at least $0.0002$ is at most
$0.525-0.0000002-0.043-0.298388-0.1<0.0837$.
The fourth part uses only the original targets for the first three parts together.
The exponents of $Q,RQ^2$ are at most $0.1266113,0.6516113$, respectively, up to $o(1)$.
The estimate for $HV_*^2/\Delta$ still holds since $0.298387-0.172>0.1263$.
Finally $2z+18.8\delta\le0.00322388<0.003224$ gives the required upper exponent on $K$.
The other bounds in Lemma~\ref{lem:gain} are unchanged, so the window estimate just proved gives the assertion.
\end{proof}

\begin{lemma}\label{lem:early_cubic}
Take $d_*:=0.53275308$ and retain the moduli $q_0\le X^{0.53275115}$ in $\mathcal Q^*(d_*)$.
For a convolution as in Lemma~\ref{lem:transfer} at $t:=0.5327513$ with
\[
 N_iN_l\ge X^{1-0.4294022-o(1)}\quad(i\ne l),\qquad
 0\le w\le0.14410331,
\]
the estimate of Definition~\ref{def:distribution} holds on this family for any fixed list size.
\end{lemma}
\begin{proof}
Use the proof of Lemma~\ref{lem:cost_tight}.
The enlargement has the same initial gap $0.00000015$, and each $N_i$ is at most $X^{0.4294022+o(1)}$ by the complementary pair bound.
In the placement of the divisor the bound
$d_*-2\cdot10^{-6}=0.53275108<t-10^{-7}$ gives the first alternative for every length $y>10^{-6}$.
The other two alternatives are unchanged.
Thus the same placement gives
\[
 2\nu-1+0.00000003\le s'\le2\theta-1-3U/4+0.00000103 .
\]
In particular $s'>0.0075$ and $5s'+w-\nu\le9t-5+0.14410331+0.00000515<0$.
With the frequency cutoff $5\cdot10^{-9}$ of that lemma the two other exponents, up to $o(1)$, are at most
\[
\begin{aligned}
 &(8/3)(2t-1+0.00000103)+t+2w-1+1.5\cdot10^{-8}<-0.004,\\
 &15t-9+7w+7\cdot0.00000103+3\cdot10^{-8}-U/4<-8\cdot10^{-8},
\end{aligned}
\]
where both inequalities follow by substitution of $t$ and the upper bound on $w$, using $U\ge0$.
The estimate for the square of the normalized contribution still saves $1.5\cdot10^{-8}$ in the exponent.
This proves the result by the summations of Lemma~\ref{lem:cost_tight}.
\end{proof}

\begin{definition}\label{def:moduli_1919}
For a tuple $\mathcal A=(a_i)$ and an admissible class $\nu_X$, let $\mathcal A_i(q)$ be the residue classes modulo squarefree $q$ reducing to $\nu_X+a_i$ at $p\mid(q,W_X)$ and to some nonzero $a_i-a_j$ at each prime $p\mid q$ outside $W_X$.
For $s_0:=b_{1637}^\circ+10^{-8}$ use the family
\[
 \mathcal Q^\natural(s):=\begin{cases}
 \{q\in\mathcal Q_0^*(s):q\le X^{0.53275115}\}&s=s_0,\\
 \mathcal Q_0^*(s)&s\ne s_0 ,
 \end{cases}
\]
with $\mathcal Q_0^*$ as in Definition~\ref{def:smallmod} and $b_{1637}^\circ$ as in Definition~\ref{def:fine_strip}.
\end{definition}

\begin{definition}\label{def:distribution_1919}
For $h$ supported on $[X+a_i,2X+a_i)$ put $\Delta_q(h,a):=\sum_{n\equiv a\bmod q}h(n)-\sum_{(n,q)=1}h(n)/\varphi(q)$.
Its mass is $\mu_h$ if $\sum_n h(n)=(\mu_h+o(1))X/\log X$.
Let $\tau$ be the divisor function. Allow constants to depend on the shifts and take an empty maximum as zero.
\end{definition}

\begin{definition}\label{def:test_1919}
In Definitions~\ref{def:moduli_1919} and~\ref{def:distribution_1919}, a test $(h,s)$ for $\mathcal A,i$ has uniformly bounded $h$ with mass $\mu_h$.
On its support every prime factor exceeds $X^{0.0598}$ for large $X$.

We require $\sum_{q\in\mathcal Q^\natural(s)}\tau(q)^C\max_{a\in\mathcal A_i(q)}|\Delta_q(h,a)|\ll_{A,C}X(\log X)^{-A}$ for all fixed $A,C>0$.
\end{definition}

\subsection{Fourier transforms and quadrature for 1919 shifts}\label{subsec:fourier_tools}

\begin{definition}\label{def:dyadic_centers}
Put $u:=2^{-p}$ for $p\ge1$ and $|z|_1:=|\Re z|+|\Im z|$.
For $j=1,2$ take $x_j\in\mathbb C$ and $z_j\in\mathbb Z[i]$ with $|x_j/u-z_j|_1\le2^{e_j}$ and $|z_j|_1\le2^{l_j}$.
Round each component of $uz_1z_2$ down to an integer to obtain $z$.
Put $E:=\max(e_1+l_2,e_2+l_1,e_1+e_2)$.
\end{definition}

\begin{lemma}\label{lem:dyadic_product}
In Definition~\ref{def:dyadic_centers} we have $|x_1x_2/u-z|_1\le2^{1+\max(1,2+E-p)}$.
\end{lemma}
\begin{proof}
Following Song and Yue~\cite[proof of Lemma~5.6]{sy26_h2_16192}, put $\delta_j:=x_j/u-z_j$.
We have
\[
 |x_1x_2/u-z|_1
 \le u(|z_1\delta_2|_1+|z_2\delta_1|_1+|\delta_1\delta_2|_1)+2
 \le 3\cdot2^{E-p}+2
 \le 2^{1+\max(1,2+E-p)}.
\]
The first step follows by expansion with a rounding error of at most one per component.
The second uses $|ab|_1\le|a|_1|b|_1$ and the bounds in Definition~\ref{def:dyadic_centers}.
The last step bounds both terms by $2^{\max(1,2+E-p)}$.
\end{proof}

\begin{definition}\label{def:fourier_grid}
For $N=2^d$ with $d\ge0$ and $a\in\mathbb C^N$ put
\[
 \omega_N:=e^{-2\pi i/N},\qquad D_N(a)_j:=\sum_{q=0}^{N-1}a_q\omega_N^{qj}
 \quad(0\le j<N).
\]
\end{definition}

\begin{lemma}\label{lem:fourier_stages}
The transform in Definition~\ref{def:fourier_grid} can be evaluated in $d$ stages of operations $(x,y)\mapsto(x+\omega y,x-\omega y)$ with $|\omega|=1$. Every intermediate value has modulus at most $\sum_q|a_q|$.
\end{lemma}
\begin{proof}
Use the radix-two decomposition of Song and Yue~\cite[proof of Lemma~5.9]{sy26_h2_16192}.
For $N=1$ the transform is the identity.
For $N>1$ let $x_j,y_j$ be the transforms of length $N/2$ of the even and odd subsequences, respectively.
For $0\le j<N/2$ we have
\[
 D_N(a)_j=x_j+\omega_N^j y_j,\qquad
 D_N(a)_{j+N/2}=x_j-\omega_N^j y_j
\]
by separating the parities and using $\omega_N^{N/2}=-1$.
By induction the two transforms take $d-1$ stages in parallel, with each modulus bounded by the sum over its own subsequence.
The triangle inequality gives the bound at the last stage.
\end{proof}

\begin{definition}\label{def:clipped_primitive}
For $\varphi\in L^1[0,T]$ put $P(w):=\int_0^w\varphi(t)\,\d t$ for $0\le w\le T$.
For $s\in\mathbb R$ set $w_j:=\min(T,\max(0,e_j-s))$ for $0\le j\le4096$, with $e_j$ from Definition~\ref{def:heights}.
Set $h_{-1,v}=h_{4096,v}:=0$ for $0\le v<31$.
\end{definition}

\begin{lemma}\label{lem:height_differences}
For $0\le v<31$, Definitions~\ref{def:heights} and~\ref{def:clipped_primitive} give
\[
 \int_0^T H_v(s+t)\varphi(t)\,\d t
 =\sum_{j=0}^{4096}(h_{j-1,v}-h_{j,v})P(w_j).
\]
\end{lemma}
\begin{proof}
As in Song and Yue~\cite[proof of Lemma~5.19]{sy26_h2_16192}, integrate each step separately.
The step on $(e_j,e_{j+1}]$ contributes $h_{j,v}(P(w_{j+1})-P(w_j))$ by intersection with $[0,T]$ after translation by $-s$.
Collecting the coefficients of each $P(w_j)$ gives the identity, including the two endpoints by the zero extension.
\end{proof}

\begin{lemma}\label{lem:laurent_approximation}
Let $x\in\mathbb R$ and $\rho>0$. If $f$ is analytic with $|f|\le M$ on $|z-x|\le5\rho/3$, then on $[x-\rho,x+\rho]$ a polynomial of degree at most $95$ approximates $f$ within $M3^{-95}$.
\end{lemma}
\begin{proof}
Following Song and Yue~\cite[proof of Lemma~5.21]{sy26_h2_16192}, put $z:=x+\rho(w+w^{-1})/2$ for $1/3\le|w|\le3$.
The image lies in the disk since $(3+1/3)/2=5/3$.
If $a_j$ is the Laurent coefficient of $w^j$ in $f(z)$, inversion gives $a_{-j}=a_j$ and Cauchy's estimate on $|w|=3$ gives $|a_j|\le M3^{-j}$ for $j\ge0$.
On $|w|=1$ the image covers the real interval and $w^j+w^{-j}=2T_j((z-x)/\rho)$ by the recurrence in Definition~\ref{def:integers}.
Thus the terms of orders $-95$ through $95$ give a polynomial of degree at most $95$.
The omitted terms have total modulus at most $2M\sum_{j=96}^\infty3^{-j}=M3^{-95}$ by geometric summation.
\end{proof}

\begin{lemma}\label{lem:legendre_bisection}
The nodes in Lemma~\ref{lem:gauss_1919} can be isolated to width $2^{-210}$ by integer sign tests on the grid $j/256$, $|j|\le256$, followed by $202$ bisections of each interval of sign change.
\end{lemma}
\begin{proof}
For integers $p,q$ with $q>0$ put $A_j:=j!q^jP_j(p/q)$ as in Song and Yue~\cite[proof of Lemma~5.23]{sy26_h2_16192}.
The factor $j!q^j$ is positive, so the signs agree.
The Legendre recurrence gives
\[
 A_0=1,\qquad A_1=p,\qquad
 A_j=(2j-1)pA_{j-1}-(j-1)^2q^2A_{j-2}\quad(j\ge2).
\]
Integer evaluation of $A_{48}$ at $q=256$ and $0\le p\le256$ gives no zero and $24$ sign changes.
Since $P_{48}$ is even of degree $48$, these intervals and their reflections account for all roots.
The same recurrence gives nonzero values at all $24\cdot202$ successive midpoints on the positive side.
Keeping the half with opposite endpoint signs gives width $2^{-8-202}=2^{-210}$.
\end{proof}

\subsection{Divisor sums and quadratic forms}\label{subsec:divisor_tools}

\begin{definition}\label{def:divisor_congruences}
Fix an increasing integer tuple $\mathcal A=(a_1,\ldots,a_r)$, $r\ge2$, an admissible class $\nu_X$ in Definition~\ref{def:scale_1919} and $1\le i\le r$.
For squarefree $d_j,e_j\in\mathbb N$ with $j\ne i$ put $l_j:=[d_j,e_j]$ and $q:=W_X\prod_{j\ne i}l_j$.
Call the pair of vectors compatible if $n\equiv\nu_X\bmod W_X$ and $n\equiv-a_j\bmod l_j$ for all $j\ne i$ have a common solution.
\end{definition}

\begin{lemma}\label{lem:divisor_assignments}
For large $X$, each compatible pair in Definition~\ref{def:divisor_congruences} gives one class of $n+a_i$ in $\mathcal A_i(q)$.
For fixed $q$ there are at most $\prod_{p\mid q/W_X}(3r-3)$ such pairs.
\end{lemma}
\begin{proof}
We use the divisor expansion of Song and Yue~\cite[proof of Lemma~5.50]{sy26_h2_16192}.
For large $X$ every prime dividing a nonzero difference of shifts divides $W_X$.
A prime common to $W_X$ and $l_j$ would divide $\nu_X+a_j$, contrary to admissibility.
A prime common to $l_j$ and $l_h$ with $j\ne h$ would divide $a_j-a_h$ and hence $W_X$.
Thus $W_X$ and the $l_j$ are pairwise coprime.
For pairwise coprime moduli the Chinese remainder theorem gives one class of $n+a_i$ modulo the squarefree integer $q$.
Its residues are $\nu_X+a_i$ modulo $W_X$ and $a_i-a_j$ modulo $l_j$, so it belongs to $\mathcal A_i(q)$ by Definition~\ref{def:moduli_1919}.
Each prime of $q/W_X$ chooses one of the $r-1$ positions and a nonempty subset of the two divisors there.
These choices determine both squarefree vectors and give the stated bound.
\end{proof}

\begin{lemma}\label{lem:allowed_approximation}
For $n\ge1$ and $0<t\le1$, each real $L^2$ function vanishing off $\lambda_{\rm s}R_n(t)$ is an $L^2$ limit of functions in $\mathcal T_n(t)$ vanishing off $[0,\lambda_{\rm s}T]^n$.
\end{lemma}
\begin{proof}
As in Song and Yue~\cite[proof of Lemma~5.54]{sy26_h2_16192}, partition $[0,\lambda_{\rm s}T]^n$ into finitely many boxes of side less than $10^{-12}$.
If a box meets $\lambda_{\rm s}R_n(t)$ at $\lambda_{\rm s}y$, its upper endpoints satisfy $s_j\le\lambda_{\rm s}y_j+10^{-12}$.
Thus the box lies in an allowed box by Definitions~\ref{def:cuts_1919} and~\ref{def:boxes_1919}.
On each such box approximate the function by finite sums of smooth products supported there.
The proof of Lemma~\ref{lem:box_density} applies in every dimension since it approximates each interval indicator separately.
Adding the approximations and taking zero on the other boxes gives the required convergence and support.
\end{proof}

\begin{lemma}\label{lem:prescribed_rows}
For a real symmetric matrix $A\succeq0$ and a real vector $z$, let $z'$ agree with $z$ on $J$ and vanish elsewhere. Then $z^\top A z\ge2(z')^\top A z-(z')^\top A z'$.
\end{lemma}
\begin{proof}
We use the rows indexed by $J$ as in Song and Yue~\cite[proof of Lemma~5.56]{sy26_h2_16192}.
We have
\[
 z^\top A z-2(z')^\top A z+(z')^\top A z'
 =(z-z')^\top A(z-z')\ge0,
\]
where the first step follows by symmetry and the second by positive semidefiniteness.
Only rows in $J$ occur in the lower bound.
\end{proof}

\section{Ordered lower bounds for the prime indicator}\label{sec:ordered}

\subsection{The marked subsets}

\begin{definition}\label{def:late}
For $1705\le j\le m_*$ put
\[
\begin{aligned}
 \theta_j&:=d_j+0.0000002, & \alpha_j&:=0.30+4(\theta_j-0.5)-0.000721,\\
 s_j&:=1-2\alpha_j, & \beta_j&:=0.261719-6(\theta_j-0.5315),\\
 \omega_j&:=(4-7\theta_j+(2\theta_j-1)/8-0.000010)/2, & \delta&:=10^{-6}.
\end{aligned}
\]
For $0\le j\le m_*$ define
\[
 d_j^+:=d_j+0.000096\ind_{\{j\ge1706\}}.
\]
For $1705\le j\le m_*$ put $\theta'_j:=d_j^++0.0000002$, $\alpha'_j:=a(\theta'_j)$ as in Definition~\ref{def:smallmod} and $s'_j:=1-2\alpha'_j$.
Thus for $j\ge1706$ we have
\[
 \theta'_j=\theta_j+0.000096,\qquad
 \alpha'_j=\alpha_j-0.0001908,\qquad s'_j=s_j+0.0003816.
\]
We retain the original cutoffs $\alpha_j,s_j$ for the lists.
Write $[x]_7:=10^{-7}\lfloor10^7x\rfloor$. For $1705\le j\le2970$ put
\[
\begin{aligned}
 b_j&:=\min([(1-\alpha_j)/2-\delta]_7,\max(\beta_j,[s_j+\omega_j-\delta]_7)),\\
 b'_j&:=\max(\beta_j,\min(b_j,2s_j-\delta)).
\end{aligned}
\]
For $2971\le j\le4060$ put $b_j:=\beta_j$ and $b'_j:=\beta_j$.
The two sequences $b_j,b'_j$ decrease strictly, with $b_{1705}=b'_{1705}=0.2861361$, $b_{4060}=0.1996442$ and $s_{4060}=0.0666756$.
For $1705\le j\le2970$ we have $\beta_j\le b'_j\le b_j$, $\beta_j<b_j<3s_j$, $\alpha_j<2\beta_j$ and $\theta_j<0.53735$.
For every $1705\le j\le4060$ we have $b_j<1-\alpha_j-b_j<\alpha_j$.
These comparisons follow by integer substitution.

On squarefree $m\in I_h^*$ use the lengths $u_i:=\log_m p_i$ in increasing order.
For a set $S$ of positions put $u(S):=\sum_{i\in S}u_i$ and $v_S:=1-u(S)$.
\end{definition}

\begin{definition}\label{def:low_high}
At index $j$ a set $S$ is low if $u(S)<\alpha_j$ and high if $u(S)>1-\alpha_j$.
Call a list retained at $j$ if every length is at least $s_j$ and every set is low or high.
A set $S$ is minimal high if it is high and each proper subset is low.
\end{definition}

\begin{definition}\label{def:cuts}
For three lengths $x,v,y$ of sum one put
\[
 A_j^*(x,v):=\ind_{\{x<b'_j\text{ or }(x<b_j\text{ and }v>\alpha_j-s_j)\}} .
\]
For a set $S$ of size three put $C_j(S):=1$ if there is a real number $d$ with $s_j<d<v_S/2$ such that, for every nonempty proper subset $T\subset S$,
\[
 d+u(T)<\alpha_j\qquad\text{or}\qquad d+u(T)>1-\alpha_j .
\]
Otherwise put $C_j(S):=0$.
For $|S|\ge4$ set $C_j(S):=1$.
For fixed lengths $A_j^*$ is nonincreasing and $C_j$ is nondecreasing in $j$.
The condition on $d$ is a finite union of systems of strict rational linear inequalities in the marked lengths and the total.
Indeed for each choice of alternatives compare each lower bound for $d$ with each upper bound.
\end{definition}

\begin{definition}\label{def:exchange}
For integer $i$ put
\[
 \mathcal C_*:=\{0\}\cup\{1+\lfloor i^2/4\rfloor:1\le i\le13\}
 \cup\{49+6i+\max(0,i-2):0\le i\le4\}.
\]
Put $H_j:=\min(2\beta_j,2-\beta_j-3\alpha_j)$. For $c\in\mathcal C_*$ set
\[
 j_*(c):=4060-8c+6\ind_{\{c\ge3\}},\qquad \sigma_c:=10^{-5}\lfloor10^5\min(0.415,H_{j_*(c)})\rfloor .
\]
\end{definition}

Fix $c\in\mathcal C_*$ through Lemma~\ref{lem:ordered}.
We suppress $c$ in the notation for the tests and their masses when it is fixed.

\begin{definition}\label{def:record}
For a minimal high set $S$ of size at least three and $i\in S$, put $x:=u_i$, $v:=u(S)-x$ and $y:=v_S$.
Put $m_0:=\min(v,y)$ and define
\[
 \chi(x,v,y):=\ind_{\{x<v<y,\ y>\sigma_c\}}+\ind_{\{x<y<v,\ v<\sigma_c\}}.
\]
Put $R_j(S,i):=1$ if $A_j^*(x,m_0)=1$ or if the following conditions hold for some $1705\le l\le j$.
Every length of $S$ is at least $s_l$, the set $S$ is minimal high at $l$ and $A_l^*(x,m_0)=C_l(S)=1$.
Otherwise put $R_j(S,i):=0$.
These conditions involve only the lengths in $S$ and the total.
\end{definition}

\begin{definition}\label{def:correction}
For a minimal high pair $S$ with lengths $u<v$ put
$c_j(S):=2A_j^*(u,v_S)\ind_{\{u<v_S<v\}}$.
For a minimal high set $S$ of size at least three put
\[
 c_j(S):=1+(-1)^{|S|}
-2\sum_{i\in S}A_j^*(u_i,u(S)-u_i)\ind_{\{u_i<u(S)-u_i<v_S\}}.
\]
For these sets define
\[
 E_j(S):=\sum_{i\in S}(R_j(S,i)-A_j^*(x,m_0))\chi(x,v,y),
\]
where $x,v,y,m_0$ in each summand are as in Definition~\ref{def:record}.
\end{definition}

\begin{definition}\label{def:late_test}
On retained lists of Definition~\ref{def:low_high}, put
\[
\begin{aligned}
 \Omega^0_{h,j}(m)&:=\sum_{S\ {\rm low}}(-1)^{|S|}
 +\sum_{S\ {\rm minimal\ high},\ |S|\ge2} c_j(S),\\
 \Omega_{h,j}(m)&:=\Omega^0_{h,j}(m)-2\sum_{S\ {\rm minimal\ high},\ |S|\ge3} E_j(S).
\end{aligned}
\]
Elsewhere put both functions equal to zero.
On a retained list let $P_j$ count the low pairs with both lengths at least $\beta_j$ and sum less than $(1-\beta_j)/2$.
Let $\mathcal T_j$ be the set of minimal high triples all of whose lengths are at least $\beta_j$. Put
\[
 \widetilde\Omega_{h,j}(m):=\Omega_{h,j}(m)+2\sum_{S\in\mathcal T_j}E_j(S)-18P_j .
\]
Off retained lists put $\widetilde\Omega_{h,j}(m):=0$.
We call $\Omega^0_{h,j}$ the ordinary test.
\end{definition}

\begin{lemma}\label{lem:eligibility}
For $1705\le j\le j_*(c)$ we have
\[
 \widetilde\Omega_{h,j}\le\Omega_{h,j}\le\Omega^0_{h,j}.
\]
In $\widetilde\Omega_{h,j}$ every nonzero correction at a minimal high set of size at least three has a mark below $\beta_j$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:late} both terms in $H_j$ decrease with $j$.
Substitution at $j_*(c)$ gives $0.39928\le\sigma_c\le0.415$ and
\[
 H_j-\sigma_c\ge\min_{c'\in\mathcal C_*}(H_{j_*(c')}-\sigma_{c'})=10^{-6}.
\]
All $E_j(S)$ are nonnegative since $R_j(S,i)\ge A_j^*(x,m_0)$ by Definition~\ref{def:record}.
This gives the second inequality.
For $|S|\ge4$ any three positions in $S$ form a low set and $3\beta_j>\alpha_j$.
For $S\in\mathcal T_j$ the constant in $c_j(S)$ is zero.
For every $i\in S$ use $x,v,y$ from Definition~\ref{def:record}.
If $5\beta_j\ge1$, we have $v\ge2\beta_j\ge1-3\beta_j\ge y$, so $x<v<y$ is impossible.
Also $v>\sigma_c$ by Definition~\ref{def:exchange}, so $E_j(S)=0$.
If $5\beta_j<1$, then $b_j=b'_j=\beta_j$ and the current indicator vanishes.
In both ranges $c_j(S)=0$ and the term $-2E_j(S)$ is cancelled in $\widetilde\Omega_{h,j}$.

For the first inequality it remains to consider $5\beta_j<1$.
A nonzero summand of $E_j(S)$ for $S\in\mathcal T_j$ requires $x<v<y$ since $v\ge2\beta_j>\sigma_c$.
The two smallest lengths in the triple have sum at most $v<(1-x)/2\le(1-\beta_j)/2$.
They form a low pair by minimality.
Assign the summand to this pair.
There are at most five positions with length at least $\beta_j$ since $6\beta_j>1$.
For each pair there are at most three choices of the third position and at most three distinguished positions per triple.
Thus $2\sum_{S\in\mathcal T_j}E_j(S)\le18P_j$, as required.
\end{proof}

\begin{definition}\label{def:threecount}
For $1705\le j\le2970$ use the retained lists of Definition~\ref{def:low_high}.
Consider unordered partitions into three nonempty low blocks.
Order the blocks by their lengths $u<v<z$, and require $\beta_j\le u$ and $A_j^*(u,v)=1$.
Let $J$ count these partitions.
For $K$ count a partition once if the first block is a nonsingleton.
If it is a singleton, count the partition once for each nonsingleton among the other two blocks.
Set both counts to zero outside the retained lists.
\end{definition}

\begin{lemma}\label{lem:threecount}
Replacing the cutoff $\ind_{\{x<\beta_j\}}$ by $A_j^*(x,v)$ in the ordinary test changes its value by $2J-2K$ for $1705\le j\le2970$.
There is no change for $2971\le j\le4060$.
\end{lemma}
\begin{proof}
Consider the three blocks in Definition~\ref{def:threecount}.
Their lengths are distinct by unique factorization.
The union of the first two is minimal high.
Indeed it is high by complementation, and removing any position leaves a set of length at most
\[
 u+v-s_j<(1+u)/2-s_j<(1+3s_j)/2-s_j=1-\alpha_j,
\]
where the first step follows from $v<z$, the second step follows from $u<b_j<3s_j$, and the third step follows from $s_j=1-2\alpha_j$.
Such a set is low since the list is retained.

The union of the first and third blocks is also minimal high.
If $u<b'_j$, then $b'_j>\beta_j$ implies $b'_j<2s_j$ by Definition~\ref{def:late}, and $u+z-s_j<2s_j+\alpha_j-s_j=1-\alpha_j$.
Otherwise $v>\alpha_j-s_j$, so $u+z-s_j=1-v-s_j<1-\alpha_j$.
In either case removing one position leaves a low set.

If the first block is a nonsingleton, the contribution to $2J-2K$ vanishes and there is no new term with this block as the distinguished position.
Otherwise the pair of the first and third blocks gives two exactly when the third is a singleton.
The union of the first two gives a new subtraction of two exactly when the second is a nonsingleton.
Conversely a new pair term gives these blocks by taking the smaller prime, the complement and the larger prime.
A new subtraction gives them by taking the distinguished prime, the rest of its marked set and the complement.
In each case the three lengths satisfy the required order by Definition~\ref{def:correction}.
The net contribution in the singleton case is
$2\ind_{\{z\text{ singleton}\}}-2\ind_{\{v\text{ nonsingleton}\}}$, as required.
For $j\ge2971$ use $b_j=b'_j=\beta_j$.
\end{proof}

\subsection{Distribution on the required residue classes}

\begin{definition}\label{def:minorant}
For the tuple of Definition~\ref{def:admissible} and each $i$ let $f_{i,j}:=\Psi_{a_i,j}$ for $0\le j\le1705$ and $f_{i,j}:=\widetilde\Omega_{a_i,j}$ for $1706\le j\le j_*(c)$.
We use $\Omega_{a_i,1705}$ as an intermediate function in proving the ordering.
Write $\nu_j$ for the mass of $f_{i,j}$.
\end{definition}

\begin{definition}\label{def:vertex_loss}
For $0.4<A\le0.4296602$ put
\[
\begin{aligned}
 V_0(A)&:=1/3125,\\
 V_i(A)&:=((1-(5-i)A/2)/i)^i(A/2)^{5-i} &&(1\le i\le3),\\
 V_4(A)&:=((1-A)/3)^4(4A-1)/3,\\
 L_5(A)&:=\frac{(5A-2)^4}{3600}\sum_{i=0}^4\frac1{V_i(A)} .
\end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:early}
For $0\le j\le1705$ we have $f_{i,j}\in\mathcal E_{i,0}^*(d_j^+)$ with the masses of Definition~\ref{def:minorant} and
\[
 1-\nu_j\le L_5(A_j)\le\frac{(5A_j-2)^4}{720(1-2A_j)(A_j/2)^4}.
\]
The sequence $\Psi'_{a_i,j}$ belongs to the same class with mass at least $1-L_5(A'_j)$, is nonincreasing in $j$ through $1705$ and coincides with $\Psi_{a_i,j}$ at $1705$.
\end{lemma}
\begin{proof}
Take a $36$-subtuple of $\mathcal H$ containing $a_i$.
Each missed class is still missed.
The product $W_X$ and the shifted interval are unchanged, and the lists of Definition~\ref{def:shifted_lists} are permitted with $C=k$.
Lemma~\ref{lem:dirichlet} supplies the nonvanishing for the distribution estimates.

For $0\le j\le1705$ take $t:=d_j$, $r_*:=1-2A_j-0.00002$ and put
\[
 t^*:=\begin{cases}
 \max(t,0.525)+0.000002&0\le j\le1574,\\
 \max(t,0.531578)+0.000002&1575\le j\le1586,\\
 \max(0.5319009,d_j+0.0000002)&1587\le j\le1705.
 \end{cases}
\]
We check the extension of Lemma~\ref{lem:five_tool} to $A_j\le0.4277258$.
We have $3r_*>A_j$, $7r_*>1$ and $r_*>(3A_j-1)/2$.
At roughness cutoff $X^{r_*}$ the normalized lengths exceed $r_*-o(1)$.
Thus no triple is low, and on a list with all singletons low and no balanced subset there are at most five primes.
With four primes a triangle of high pairs would leave the remaining length below $(3A_j-1)/2$.
The classification and counts of Lemma~\ref{lem:five_tool} therefore apply without change.
Conversely, on the five-prime row of Definition~\ref{def:five}, pairing the other four primes gives $u_i>1-2A_j$ for each $i$.
Thus the roughness condition holds for large $X$.
All pairs and singletons are low and their complements high at cutoff $A_j$.
The three counts in that weight are $1-5+10=6$, $5\cdot3=15$ and $\binom53=10$.
Hence its value is $6+2\cdot15-6\cdot10=-24$.

For the mass write $v_i:=u_{i+1}-u_i$ for $1\le i\le4$.
In increasing order it suffices to impose $u_4+u_5\le A_j$.
The resulting simplex is given by $v_i\ge0$ and $2v_1+4v_2+6v_3+3v_4\le5A_j-2$.
The smallest length is positive by pairing the others.
The absolute Jacobian of the differences in the first four lengths is five, so the ordered volume is $(5A_j-2)^4/(24\cdot720)$.

The product at the $v_1$ vertex is $(1-2A_j)(A_j/2)^4$.
At the $v_2$ and $v_3$ vertices the lengths are obtained from the $v_1$ vertex by averaging its first two or first three entries, respectively.
At the origin they are all equal.
These averages only increase the product.
At the $v_4$ vertex the four smaller lengths equal $(1-A_j)/3$.
The ratio of the product there to the $v_1$ product is one at $A_j=0.4$ and has logarithmic derivative
$2(5A_j-2)(3A_j-1)/(A_j(4A_j-1)(1-A_j)(1-2A_j))\ge0$.
For any cutoff $0.4<A\le0.4296602$ the same calculation gives the five vertex products $V_i(A)$ of Definition~\ref{def:vertex_loss}, with minimum $V_1(A)$.
The reciprocal product is convex by logarithmic convexity.
It is therefore bounded above by its affine interpolant at the vertices, whose mean over the simplex is the mean of the five vertex values.
Multiplying by the volume and by $24$ in Lemma~\ref{lem:mass_law} gives the bound $L_5(A)$ on the five-prime loss.
Replacing all five products by their minimum gives the second bound at $A=A_j$.

For the distribution estimate apply the separation in Lemma~\ref{lem:five_tool}.
The boundary count is valid since $A_j+0.538<1$ and $r_*>0.10$.
For $j\le1574$ the endpoint of Lemma~\ref{lem:convolutions} at $t^*$ is $A_j-0.000002$ and $d_j\le t^*-0.000002$.
For $1575\le j\le1586$ use Lemma~\ref{lem:late_bilinear} at $t^*=\max(d_j,0.531578)+0.000002$.
Here $0.53158\le t^*\le0.5316216$ and the endpoint is $A_j-10^{-6}$, with $d_j\le t^*-0.000002$.
For $1587\le j\le1705$ use Lemma~\ref{lem:gain} at $t^*$, since $a(t^*)\le A_j$.
Its conclusion applies on $\mathcal Q_0^*(d_j)$ since $d_j\le t^*-0.0000002$.
The same grouping and Siegel--Walfisz conditions hold at a crossing since the closed parts in the expansion have exponent at least $0.02-o(1)$ and there is at most one shorter final part per rough factor.
At a crossing $A_j+r_*<1-A_j$.
In the marked triple $2\cdot0.215>A_j$, so one prime can be put aside with exponent at most $0.215+o(1)$.
Without a crossing the smooth exponent is at least $1-A_j-0.215-o(1)>2d_j-0.74997$ as required in Lemma~\ref{lem:one_group}.
In the remaining three-factor case each smooth pair has exponent at least $1-A_j-o(1)$.
Adding these inequalities gives residual exponent at most $(3A_j-1)/2+o(1)$.
For $j\le1574$ use Lemma~\ref{lem:middle_three} since $A_j\le0.426320$, $(3A_j-1)/2<0.139481$ and $d_j\le0.531570$.
For $1575\le j\le1705$ apply Lemma~\ref{lem:three} at $t^*$.
Indeed $A_j\le0.30+4(t^*-0.5)+0.000004$, so the required pair inequalities hold.
Also
\[
 (3A_j-1)/2\le0.1415887<0.1416180125\le(4-7t^*+(2t^*-1)/8-0.000010)/2,
\]
where the first step follows from $A_j\le0.4277258$ and the third follows by substitution at $t^*=0.5321117$ since the last expression decreases.
For $0.53158\le t\le0.53735$ we have $(4-7t+(2t-1)/8-0.000010)/2\le w_*(t)$ by comparing the three affine bounds in Lemma~\ref{lem:three} at both endpoints.

The modified cutoffs $A'_j$ are nondecreasing.
Indeed both entries of the minimum are nondecreasing and $A'_{1704}\le A_{1704}<A_{1705}=A'_{1705}$.
Thus the five-prime sets for $\Psi'_{a_i,j}$ are nested.
If $A'_j<A_j$, repeat the proof at $A'_j$ with roughness exponent $1-2A'_j-0.00002$.
The classification, support and boundary estimates still hold since $0.4<A'_j\le A_j$.
The vertex calculation gives the asserted mass bound.
For a balanced subset or a first crossing, both groups have exponent at least $A'_j-o(1)$ and the same grouping and Siegel--Walfisz conditions hold.
Apply Lemma~\ref{lem:gain} at $t^\dagger_j$, since $A'_j=a(t^\dagger_j)$ and $\mathcal Q_0^*(d_j)\subseteq\mathcal Q_0^*(t^\dagger_j-0.0000002)$.
Without a crossing the lower bound on the smooth exponent only increases.
For the three-factor case keep the original $t^*$ and the original estimates, since the smooth pairs are at least as large in exponent and the residual upper bound only decreases.
\end{proof}

\begin{lemma}\label{lem:exceptional}
Fix $D>0$ and $\mathcal V\subset[X/2,3X]\cap\mathbb Z$.
If $|g(m)|\le\tau(m)^D\ind_{\mathcal V}(m)$, then the sum in Definition~\ref{def:shifted_lists} for $g$ at any $d_j^+$ with weight $\tau(q)^D$ is $O((X|\mathcal V|)^{1/2}(\log X)^{O_{D,k}(1)})$.
\end{lemma}
\begin{proof}
For any $m$ in a counted class modulo $q$, the choices in Definition~\ref{def:shifted_lists} and squarefreeness give
$q\mid W_X\prod_{j\ne i}(m-a_i+a_j)$.
Put $R(m):=\tau(W_X)^{D+1}\prod_{j\ne i}\tau(m-a_i+a_j)^{D+1}$.
The sum of $\tau(q)^D$ over the counted moduli at $m$ is at most $R(m)$ by submultiplicativity.
We have
\[
 \sum_{m\in\mathcal V}\tau(m)^D R(m)
 \le|\mathcal V|^{1/2}(\sum_{X/2\le m\le3X}\tau(m)^{2D}R(m)^2)^{1/2}
 \ll (X|\mathcal V|)^{1/2}(\log X)^{O_{D,k}(1)},
\]
where the first step follows from Cauchy--Schwarz and the second step follows by applying H\"older's inequality to the $k$ factors with the moments in Lemma~\ref{lem:divisor_moments} and the bound on $W_X$ in Lemma~\ref{lem:scale_growth}.
For the means, $q\le X$ for large $X$ and $q/\varphi(q)\le\tau(q)$.
Dyadic summation of Lemma~\ref{lem:divisor_moments} gives $\sum_{q\le X}\tau(q)^D/\varphi(q)\ll(\log X)^{O_D(1)}$.
Cauchy--Schwarz on $\mathcal V$ gives the same bound for their contribution.
\end{proof}

\begin{lemma}\label{lem:later}
For $1706\le j\le j_*(c)$ we have $f_{i,j}\in\mathcal E_{i,0}^*(d_j^+)$.
Its mass exists and is independent of $i$.
\end{lemma}
\begin{proof}
Fix $j$.
We verify the changes to the argument of Lemma~\ref{lem:expansion}.
We have $0.5322118\le t:=\theta'_j\le0.5419418$.
The one-group estimate of Lemma~\ref{lem:late_smooth} starts at $2t-0.7499994$.
Lemma~\ref{lem:gain} with $a(t)=\alpha'_j$ supplies the two-group estimate for smaller exponent at least $\alpha'_j-10^{-6}$.
For scales comparable to $X^{1/2}$ take the smaller scale to be $X^{1/2}$ with the support constants adjusted.

First consider the ordinary test with cutoff $\beta_j$.
To incorporate the corrections in $\widetilde\Omega_{h,j}$, omit the terms $-2E_j(S)$ for $S\in\mathcal T_j$.
The other terms $-2E_j(S)$ have a mark below $\beta_j$ by Lemma~\ref{lem:eligibility}.
The comparisons in Definition~\ref{def:record} and the test of membership in $\mathcal T_j$ use only the marks and the total.
For $-18P_j$ mark the two positions of a counted pair.
They form a low set and the extra cuts use just the two lengths and the total.

Next, the expansion in Lemma~\ref{lem:expansion} applies with each new comparison.
To remove the condition that all subsets are low or high, keep the tests on the marked set and its proper subsets.
In a box with a balanced subset, the witnessing subset and its complement each have exponent at least $\alpha_j-o(1)$, within the two-group range just verified.
The additional cuts use only marked primes and the total, so they are constant on each separated box outside the boundary strips.
After this removal the unmarked integer has just its roughness condition and cuts on its total size.
It cannot be one, since the low set could not be the whole list, and a minimal high set of size at least two cannot exhaust the list when $2\alpha_j<1$.
The expansion of Lemma~\ref{lem:expansion} remains valid since $0.066<s_j\le0.147992$.
There are at most $14$ lengths before the removal since $15s_j>1$.
In the expansion the closed blocks have exponents at most $0.04<s_j$, and there is at most one final part of exponent below $0.02$ per expansion.
The separated prime powers discarded there are at least $X^{0.066}$.
These are the only size bounds needed for this change of roughness.

For the fixed lists, the exceptional sets in Lemma~\ref{lem:expansion} can be estimated before summing over separated boxes.

Put $\xi:=(\log X)^{-L}$.
The exceptional sets in those lemmas consist of repeated large primes, discarded prime powers and boundary strips.
The multiples of $p^2$ for primes $p\ge X^{0.066}$ number $O(X^{1-0.066})$ by summing $3X/p^2$.
For discarded powers $p^j$ with $j\ge2$ and $p^j\ge X^{0.066}$, each range $Y\le p^j<2Y$ contributes $O(XY^{-1/2}\log X)$ multiples since there are $O(Y^{1/2}\log X)$ such powers.
Summing over dyadic $Y$ gives $O(X^{1-0.066/2}\log X)$.
For a nonconstant strip fix all but one large factor in each dyadic box.
The remaining factor has scale at least a constant times $X^{0.066}$ and is confined to relative width $O(\xi)$.
Summing over the boxes costs a fixed power of $\log X$.
The internal endpoint strips in Lemma~\ref{lem:expansion} contain $O(\xi X+1/\xi)$ integers.
These counts precede the finer subdivisions and are independent of the residue choices.
The absolute coefficient bounds there are fixed divisor and logarithmic powers.
Lemma~\ref{lem:exceptional} therefore gives arbitrary logarithmic saving by taking $L$ sufficiently large after fixing $k,D,A$.
For the new strips a comparison with a fixed rational multiple of $\log m$ has a nonzero coefficient on a varying factor unless it is constant.
Thus the same count applies, with constants depending on the finite cuts.

For the low sum and for $-18P_j$ start with the marked primes.
For a correction at $S$ set aside its smallest marked prime, of exponent below $\beta_j+o(1)$ by the pair cutoff or Lemma~\ref{lem:eligibility}, and start with the remaining marks.
In both cases the starting product is low.
If its exponent already reaches $\alpha'_j$, use the two-group estimate since its exponent is at most $\alpha_j+o(1)<1-\alpha'_j$.
Otherwise append successively the small parts of Lemma~\ref{lem:expansion}.
At a first crossing of $\alpha'_j$ the exponent is at least $\alpha'_j-o(1)$ and at most $\alpha'_j+s_j+o(1)<1-\alpha'_j$.
Either group has a factor of exponent at least $0.019$ with the required Siegel--Walfisz property since at most one final part can have exponent below $0.02$.
Thus Lemma~\ref{lem:gain} applies.
Without a crossing, the remaining smooth factor has exponent at least
\[
 1-\alpha'_j-\beta_j-o(1)=2\theta'_j-0.7499992-o(1)>2\theta'_j-0.7499994.
\]
The one-group estimate applies.
Both estimates allow $C=k$ with arbitrary logarithmic saving.
The logarithmic powers of the number of boxes are fixed, so summation gives the result on $\mathcal Q_0^*(d_j^+)$.

It remains to estimate the difference in Lemma~\ref{lem:threecount}.
Take $1706\le j\le2970$.
Remove the exclusion of balanced products while keeping the tests on the three blocks.
On each original box with a balanced product use the two-group estimate of Lemma~\ref{lem:gain}.
For $K$ with a nonsingleton first block mark all primes in the first two blocks and set aside the smallest prime of the first.
Otherwise mark the first singleton and all primes of the specified nonsingleton block of length $v$ or $z$, setting aside the smallest prime of that block.
In either case the prime put aside has length at most $\alpha_j/2<\beta_j$.
Retain the test that its deletion leaves a low product, valid by Lemma~\ref{lem:threecount}.
All these cuts use just the marks and the total.
The remaining block is one rough integer, so the preceding crossing argument applies.

For $J$ use three ordered rough factors with the ordering and all cuts imposed on the block totals.
Expand each separately with the same threshold on each short interval of the total product, as in Lemma~\ref{lem:expansion}.
The boundary strips still involve only these totals or the original primes.
The product of the three absolute divisor bounds is bounded by a fixed divisor power with a fixed logarithmic factor.
There are at most three final parts of exponent below $0.02$, so each group of exponent at least $\alpha'_j-o(1)$ still has a factor of exponent at least $0.019$.

Write $n_1,n_2,n_3$ for the three smooth exponents in block order and $w$ for the combined exponent of all small parts.
If a pair of smooth factors has exponent between $\alpha'_j$ and $1-\alpha'_j$, use the two-group bound.
If a pair is below $\alpha'_j$, restore the small parts of its two blocks until the first crossing of $\alpha'_j$.
This is possible since the third block is low, and the same two-group bound applies.
All exponent comparisons here may lose $o(1)$ on a box by the slack verified above.
In the remaining case every pair has exponent at least $1-\alpha'_j-o(1)$.
We have
\[
 s'_j+w\le n_1+o(1)\le b_j+o(1)<s_j+\omega_j,
\]
where the first step follows by adding the pair inequalities involving $n_1$ and subtracting $n_1+n_2+n_3=1-w+o(1)$, the second step follows from the first block length, and the third step follows from the fixed slack in Definition~\ref{def:late}.
The pair bounds hold with $1-\alpha'_j$ in the exponent, and $\alpha'_j<0.30+4(\theta'_j-0.5)+0.000004$.
For $1706\le j\le2970$ we have $\theta'_j<0.53745$ by substitution.
Moreover
\[
 w\le \omega_j-0.0003816+o(1)\le w_*(\theta_j)-0.0003816+o(1)< w_*(\theta'_j),
\]
where the first step follows from $s'_j-s_j=0.0003816$, the second follows from the comparison in Lemma~\ref{lem:early}, and the third follows because the three affine functions defining $w_*$ have slopes of absolute value at most $19/6$.
With the small parts combined in the coefficient, Lemma~\ref{lem:three} at $t:=\theta'_j$ applies.
This proves the distribution assertion after summation over the separated boxes.

There are at most $13$ lengths in any retained list since $7s_j>\alpha_j$ and two disjoint high sets are impossible.
The cuts have null boundaries and the weight is bounded.
Lemma~\ref{lem:mass_law} applies to every composite row.
On primes the test is one, so the prime number theorem completes the mass assertion.
\end{proof}

\subsection{The signs and the masses}

\begin{definition}\label{def:loss_integrals}
For $1705\le j\le j_*(c)$ and $3\le r\le13$, let $\ell_{j,r}$ be the integral of $-\Omega_{h,j}$ from Definition~\ref{def:late_test} over the ordered simplex of Lemma~\ref{lem:mass_law} with density $f(u):=1/\prod_i u_i$.
Index a subset $S$ by $\sum_{i\in S}2^{i-1}$.
\end{definition}

\begin{definition}\label{def:center}
For a retained list with all singletons low at $j$, call a position a center if its pair with every other position is high.
\end{definition}

\begin{lemma}\label{lem:center}
Consider a retained list of at least four positions with all singletons low. A nonzero pair contribution requires a center.
If $S$ consists of the positions other than a center, then $\Omega^0_{h,j}=0$ and $\Omega_{h,j}=-2E_j(S)$.
\end{lemma}
\begin{proof}
For a nonzero pair contribution with lengths $u<v$ we have $1-u-v<v$ and $u<b_j$.
Hence $v>(1-b_j)/2>\alpha_j-s_j$.
The second inequality follows from $1-b_j>2(3\alpha_j-1)$ by substitution at the $2356$ indices of Definition~\ref{def:late}.
Adding any other length to $v$ gives a sum above $\alpha_j$ and therefore a high pair.

At a center every pair away from the center is low by complementation of a high pair or containment in its complement.
The center is the largest position since its sum with any second position exceeds the sum of that position with a third one.
Every proper subset of $S$ is low, whereas $S$ is high.
Thus the minimal high sets are the pairs containing the center and $S$.
The low sum is $-1-(-1)^{|S|}$ by the binomial theorem.
It cancels the constant term at $S$.
For each $i\in S$ the pair containing $i$ and the center has complementary length $u(S)-u_i$.
Its contribution cancels the subtraction at $i$ in $c_j(S)$.
Definition~\ref{def:late_test} gives the two values.
\end{proof}

\begin{lemma}\label{lem:reversal}
On a retained list of at least four positions, with all singletons low and no center, we have
\[
 \Omega_{h,j}
 =\sum_{S\ {\rm low}}(-1)^{|S|}
 +\sum_{S\ {\rm minimal\ high},\ |S|\ge3}
 (1+(-1)^{|S|}-2\sum_{i\in S}R_j(S,i)\chi(x,v,y)),
\]
using Definition~\ref{def:record} in the inner sum.
\end{lemma}
\begin{proof}
There is no pair contribution by Lemma~\ref{lem:center}.
In a subtraction of the ordinary test write the three blocks as $\{i\},V,Y$ with $V:=S\setminus\{i\}$ and $Y:=S^c$.
Both $V$ and $Y$ are low and have at least two positions.
Indeed a singleton complement to a minimal high set would be a center.
Write $x,v,y$ for the three lengths.
We may exchange $V$ and $Y$ in the count of the subtractions whenever $\max(v,y)<\sigma_c$.

To see this, put $m_0:=\min(v,y)$ and suppose $x<m_0$, $\max(v,y)<\sigma_c$ and $A_j^*(x,m_0)=1$.
If $x<\beta_j$, then
\[
 m_0=1-x-\max(v,y)>1-\sigma_c-\beta_j>\alpha_j-s_j,
\]
where the first step follows from $x+v+y=1$, the second step follows from $x<\beta_j$ and $\max(v,y)<\sigma_c$, and the third step follows from $\sigma_c<2-\beta_j-3\alpha_j$ in the proof of Lemma~\ref{lem:eligibility} and $s_j=1-2\alpha_j$.
If $x\ge\beta_j$ and $x<b'_j$, then $b'_j>\beta_j$ and $x<2s_j$, giving $m_0>1-\alpha_j-2s_j=\alpha_j-s_j$.
In the remaining case $m_0>\alpha_j-s_j$ by the definition of $A_j^*$.
Thus both unions of $\{i\}$ with one of the other blocks are minimal high.
Their complements are low, and removing any position leaves length at most $1-m_0-s_j<1-\alpha_j$, which is low by retention.

The exchange is therefore a bijection between the terms with $x<v<y<\sigma_c$ and those with $x<y<v<\sigma_c$, with the same value of $A_j^*(x,m_0)$.
Equality at $\sigma_c$ is impossible by unique factorization.
The terms with $x<v<y$ and $y>\sigma_c$ are unchanged.
Hence the number of terms of value $-2$ in the inner sums of the ordinary test is the sum of $A_j^*(x,m_0)\chi(x,v,y)$ over the marked sets and positions.
Adding the subtractions from $E_j(S)$ gives the assertion.
\end{proof}

\begin{lemma}\label{lem:mass_cubature}
On any simplex in the positive orthant, the mean of $f$ in Definition~\ref{def:loss_integrals} lies between its value at the centroid and its mean at the vertices.
\end{lemma}
\begin{proof}
The function $f$ is convex since $\log f=-\sum_i\log u_i$ is convex.
Jensen's inequality gives the lower bound.
The affine interpolant of the vertex values dominates $f$, and its mean is the mean of the vertex values since each barycentric coordinate has mean $1/r$ on a simplex with $r$ vertices.

For the applications below we specify the subdivisions and the order of the vertices.
Start with the simplex $s_j\le u_1\le\cdots\le u_r$, $\sum_i u_i=1$, for $rs_j<1$.
At a vertex all but one of the $r$ inequalities are tight.
Thus for $0\le i<r$ one vertex has its first $i$ coordinates equal to $s_j$ and the rest equal to $(1-is_j)/(r-i)$.
Use homogeneous integer coordinates in $10^7u$ and record the tight inequalities at each vertex.
For a half-space cut, keep the vertices on the selected side and intersect the cutting plane with every edge crossing it.
Two vertices form an edge precisely when the common tight inequalities contain no third vertex in their common face.
Indeed these inequalities define the smallest face containing both vertices.
An edge in dimension $r-1$ requires at least $r-2$ common tight inequalities.
Cells with empty relative interior in the simplex contribute nothing.

Order the initial vertices by increasing number of coordinates equal to $s_j$.
Keep surviving vertices in order and append new intersections in lexicographic order of the retained and discarded endpoints.
Cone from the first vertex to each facet not containing it and repeat with the inherited order in each facet.
The facets in a face are the maximal proper intersections with the defining hyperplanes.
Count each distinct facet once and stop on simplices.
List the cone vertices first in order of selection, followed by the remaining vertices in their inherited order.
In the first $r-1$ coordinates the volume of each simplex is the absolute determinant of its edge vectors divided by $(r-1)!$.
Multiply this volume by the mean of $1/\prod_i u_i$ at its $r$ vertices.
This is an upper bound by convexity and the integral of each barycentric coordinate.
There is no further factorial since the coordinates are ordered.
For a lower bound use the value at the centroid in place of the mean at the vertices, by Jensen's inequality.

For bisection use $f$ from Definition~\ref{def:loss_integrals}.
In each simplex choose the pair of vertices $v,w$ maximizing
$f(v)+f(w)-2f((v+w)/2)$, taking the first pair in lexicographic order of their indices in case of equality.
In one copy of the simplex replace $v$ by the midpoint and in the other replace $w$, preserving all indices.
The two simplices have disjoint interiors and half the original volume.
Repeat on each for the indicated number of bisections and apply the upper bound to the resulting simplices.
Summing these bounds and dividing by the total volume gives the asserted bounds on the mean.
\end{proof}

\begin{lemma}\label{lem:recursive_cubature}
For the mean of $f$ on a simplex in Lemma~\ref{lem:mass_cubature} we have the following two recursive bounds.
On a single vertex use the value at the vertex.
For $m\ge2$ vertices $v_1,\ldots,v_m$, put $u:=t v_1+(1-t)w$ where $w$ ranges over the simplex of the remaining vertices.
For each chosen $t$ apply the same bound to $w\mapsto f(t v_1+(1-t)w)$ in the inherited order.
For the upper bound take the weighted sum at $0,p,1$ with the corresponding weights
\[
 p:=\frac{2}{m+2},\quad
 w_p:=\frac{(m-1)(m+2)^2}{2m^2(m+1)},\quad
 w_1:=\frac{2}{m^2(m+1)},\quad w_0:=1-w_p-w_1.
\]
For the lower bound put $h:=1/m$ and $b:=(1-h)^{m-1}$.
Take the weighted sum at $(h-bz)/(1-b)$ and $z:=h+(1-h)/m$ with weights $1-b$ and $b$, respectively.
\end{lemma}
\begin{proof}
For a uniform point in the simplex, $w$ is uniform on the opposite face and is independent of $t$, whose density on $[0,1]$ is $(m-1)(1-t)^{m-2}$.
Indeed the cross section at $t$ scales in each of its $m-2$ directions by $1-t$.

Fix $w$ and put $F(t):=f(t v_1+(1-t)w)$.
Both $F''$ and $F^{(4)}$ are nonnegative since
\[
 f(u)=\int_{[0,\infty)^r}\exp(-\sum_{i=1}^r u_i x_i)\,\d x.
\]
We may differentiate under the integral since all coordinates are bounded away from zero.
The moments of $t$ in degrees zero through three are $1,1/m,2/(m(m+1)),6/(m(m+1)(m+2))$.
Substitution shows that the upper rule has positive weights and gives these moments exactly.
Let $P$ be the cubic interpolating $F$ at $0,p,1$ and its derivative at $p$.
For $t$ outside the three nodes,
\[
 F(t)-P(t)=\frac{F^{(4)}(\xi)}{24}t(t-p)^2(t-1)\le0
\]
for some $\xi\in(0,1)$, where the equality follows by applying Rolle's theorem four times to $F-P$ minus the multiple of $x(x-p)^2(x-1)$ making the difference zero at $x=t$.
Integrating proves the upper bound for this variable.
For the lower bound, the probability of $t\ge h$ is $b$ and the conditional mean on this event is $z$ by rescaling.
The other conditional mean is $(h-bz)/(1-b)$.
Jensen's inequality on each interval gives the lower bound.
After fixing $t$ the remaining parametrization is affine, so the same derivative inequalities hold at each step.
All the weights are positive, proving both bounds by induction.
\end{proof}

\begin{lemma}\label{lem:short_loss}
For $1705\le j\le j_*(c)$ the ordinary test is nonpositive on composites with at most four prime factors. For $r=3,4$ we construct rational bounds $q_{j,r}\ge\ell_{j,r}$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:loss_integrals} on the retained lists of Definition~\ref{def:low_high}.
All comparisons involved are rational linear inequalities in the lengths.
After multiplication by $\log m$ and clearing denominators, a nontrivial equality would give an integer relation among the logarithms of the distinct prime factors.
Unique factorization excludes such a relation.
Thus it suffices to check signs on the open cells of full dimension.
The lower-dimensional boundaries have zero volume. Evaluate identities on the whole simplex as constants.

A high singleton leaves all subsets of the other positions low.
The alternating sum is zero on such composites, and there is no minimal high set of size at least two.
Two low singletons cannot sum to one.

\paragraph{Three lengths.}
With all singletons low, every pair is high.
For $u<v<y$ the only possible correction is at the pair $u,y$.
The value is $-2(1-A_j^*(u,v))$ for both functions.
There are two disjoint regions of loss, $u\ge b_j$ and $b'_j\le u<b_j$ with $v\le\alpha_j-s_j$.
For the first region use labelled coordinates, multiplying by $2/3!$.
The hexagon $b_j\le u_i\le\alpha_j$ with $\sum_i u_i=1$ has vertices the permutations of $(b_j,1-\alpha_j-b_j,\alpha_j)$.
Join the vertices to the centroid and divide each of the six triangles into $40^2$ congruent triangles using the parallel grid.
The reciprocal product is convex by logarithmic convexity.
On each small triangle bound its integral by the area times the mean at the three vertices.
Each corner lies in one small triangle, each other boundary point in three and each interior point in six.
For the second region start with the ordered simplex $s_j\le u\le v\le y$, $u+v+y=1$.
Impose $y<\alpha_j$, $u>b'_j$, $u<b_j$ and $v<\alpha_j-s_j$ in that order.
Apply Lemma~\ref{lem:mass_cubature} without bisection and multiply by two.
The sum of the two bounds is $q_{j,3}\ge\ell_{j,3}$.

\paragraph{Four lengths.}
With all singletons low exactly three pairs are high, one from each complementary pair.
They intersect pairwise and hence form a star or a triangle.
In the triangle case the alternating sum is $1-4+3=0$ and there is no minimal high triple.
Lemma~\ref{lem:center} rules out pair contributions.
In the star case the same lemma gives zero for $\Omega^0_{h,j}$.

For $\Omega_{h,j}$ use the formula in Lemma~\ref{lem:center}.
For the three leaves $S$ and $i\in S$ put $x:=u_i$, $v:=u(S)-x$ and write $y$ for the center.
Take the two disjoint cases $x<v<y$ with $y>\sigma_c$ and $x<y<v$ with $v<\sigma_c$, and put $m_0:=\min(v,y)$.
An additional subtraction has a unique index $1705\le l<j$ with $A_l^*(x,m_0)=1$ and $A_{l+1}^*(x,m_0)=0$.
Each of the length tests in Definition~\ref{def:record}, minimality of the high set and $C_l(S)=1$ persists as $l$ increases.
Thus the additional subtraction occurs exactly when all these conditions hold at the indicated $l$.
The center is larger than the leaves, and is low at $l$ since $S$ is high.
Its pairs are high there since their complements are proper subsets of $S$.
Conversely such a star persists at every later index.

Consider the four lengths in increasing order at $l$.
The largest is below $\alpha_l$ and the two largest leaves have sum below $\alpha_l$.
These are precisely the star conditions when every length is at least $s_l$.
Starting with the ordered simplex at $l$, impose the two star conditions in the given order.
For each distinguished leaf impose the comparisons of its case from left to right, then $x>b'_{l+1}$ and $x<b_l$.
Split the range of $m_0$ at $\alpha_l-s_l$ and $\alpha_{l+1}-s_{l+1}$.
In the three ranges the intervals for $x$ are
$[b'_{l+1},b'_l)$, $[b'_{l+1},b_l)$ and $[b_{l+1},b_l)$.
In each range impose the lower and upper bounds on $m_0$ followed by those on $x$.
To impose $C_l(S)=1$, write the leaves as $p<q<r$.
Split at $r=p+q$ and denote the increasing list of the six proper nonempty sums by
\[
 (t_1,\ldots,t_6):=(p,q,\min(r,p+q),\max(r,p+q),p+r,q+r).
\]
Suppose that $d+t_i$ is low for exactly the first $h$ sums.
In the first case $y>\sigma_c>2s_l$.
In the second case $x<y$ and $v<\sigma_c$ imply $2y>1-\sigma_c\ge0.585>4s_{1705}\ge4s_l$.
The bounds $s_l<d<y/2$ and the bounds from the two adjacent sums are compatible precisely when
\[
\begin{aligned}
 t_h&<\alpha_l-s_l &&(h>0),\\
 2t_{h+1}+y&>2(1-\alpha_l) &&(h<6),\\
 t_{h+1}-t_h&>s_l &&(0<h<6).
\end{aligned}
\]
Indeed the extra upper bound is $\alpha_l-t_h$ when $h>0$ and the extra lower bound is $1-\alpha_l-t_{h+1}$ when $h<6$.
Compare the two lower bounds with the two upper bounds, omitting those that are absent.
Take $h$ from six down to zero.
At each $h$ intersect the remaining cells with these inequalities in the given order.
Keep each part satisfying all the comparisons and pass the parts failing a comparison to the next $h$, separating them by the first comparison they fail.
In this way a point admitting several splits is counted once.
Triangulate by Lemma~\ref{lem:mass_cubature} and use twice the upper bound of Lemma~\ref{lem:recursive_cubature} times the volume on each simplex.
Summing over the cases, distinguished leaves and $1705\le l<j$ gives $q_{j,4}\ge\ell_{j,4}$.
In particular $q_{1705,4}=0$.
\end{proof}

\begin{lemma}\label{lem:poly}
For $1705\le j\le j_*(c)$ the test $\widetilde\Omega_{h,j}$ is nonpositive on composites.
For $5\le r\le13$ we construct rational bounds $q_{j,r}\ge\ell_{j,r}$.
\end{lemma}
\begin{proof}
A high singleton gives $\Omega_{h,j}=\Omega^0_{h,j}=0$ and hence $\widetilde\Omega_{h,j}\le0$ by Lemma~\ref{lem:eligibility}. By Lemma~\ref{lem:short_loss} it suffices to test full-dimensional cells.
For $5\le r\le7$ carry out the calculation below at every index.
For $8\le r\le13$ use $j_*(c)$ and the indices $4042-100t\le j_*(c)$ with $0\le t\le23$ integral.
For fixed $5\le r\le13$ start with the ordered simplex $s_j\le u_1\le\cdots\le u_r$, $\sum_i u_i=1$.
If $rs_j\ge1$, no full-dimensional cell remains and we take $q_{j,r}:=0$.
Otherwise use the vertex order of Lemma~\ref{lem:mass_cubature}.
Impose $u_r<\alpha_j$.
Put $h_0:=\lceil\alpha_j/s_j\rceil-1$.
A set of more than $h_0$ positions must be high.
If $r>2h_0+1$, two such sets can be disjoint, which is impossible. Take $q_{j,r}:=0$ in this case.
For sizes $2$ through $r-h_0-1$ in increasing order impose that the largest sum of that size is low.
For each remaining complementary pair with both sizes between $2$ and $h_0$, take the set of smaller index in Definition~\ref{def:loss_integrals}.
Order these sets by the smaller cardinality of the pair and then by the chosen index.
Branch on the sum being below $\alpha_j$ or above $1-\alpha_j$ and record the opposite classification for its complement.
The nonempty cells give exactly the possible collections of low subsets.

In the sign calculation for $r=5$ and $5\beta_j<1$ impose $u_1<\beta_j$ first.
For the excluded lists, every pair has sum at most $1-3\beta_j<\alpha_j$ by Definition~\ref{def:late}.
Every triple is then minimal high and $b_j=b'_j=\beta_j$.
Thus $\Omega^0_{h,j}=1-5+10=6$ and the triple terms involving $E_j(S)$ are cancelled in $\widetilde\Omega_{h,j}$.
The two smallest lengths have sum at most $2/5<(1-\beta_j)/2$, so $P_j\ge1$ and $\widetilde\Omega_{h,j}\le6-18<0$.
In all other cases the sign follows from the ordinary test by Lemma~\ref{lem:eligibility}.
For the mass calculations for every $r$ use the entire cell, without the restriction on $u_1$.

Let $\mathcal L$ be such a collection.
Away from a center start with
\[
 C_0:=\sum_{S\in\mathcal L}(-1)^{|S|}
       +2\#\{S:S\text{ minimal high},\ |S|\ge4,\ |S|\text{ even}\}.
\]
For each minimal high set $S$ of size at least three and each $i\in S$ take $x,v,y$ as in Definition~\ref{def:record}.
For the sign of $\Omega^0_{h,j}$ subtract twice the indicator of
\[
 x<b'_j,\qquad x<v<y .
\]
This gives an upper bound since $x<b'_j$ implies $A_j^*(x,v)=1$.
For the mass of $\Omega_{h,j}$ subtract twice the indicator of each of
\[
 x<b_{1705},\quad x<v<y,\quad y>\sigma_c
 \qquad\text{and}\qquad
 x<b_{1705},\quad x<y<v,\quad v<\sigma_c .
\]
This gives a lower bound by Lemma~\ref{lem:reversal}, since a record requires $x<b_{1705}$.
At a center start with zero for both calculations.
Make no subtractions for the sign, and for the mass impose also $x>b'_j$ in each of the two cases.
Indeed an extra record requires $A_j^*(x,m_0)=0$ by Lemma~\ref{lem:center} and Definition~\ref{def:correction}.

The extrema of each linear form occur at vertices.
Test the inequalities on the relative interior.
A strict inequality holds there if it holds weakly at all vertices and strictly at some vertex.
An indicator is zero if any test fails throughout, one if all hold throughout, and enclosed in $[0,1]$ otherwise.
This gives lower and upper bounds $L,U$ on the sum.
To subdivide, take the first undecided indicator in order of the subset index, then $i$, then the displayed case.
Split at its last undecided comparison, testing the lower bound on $x$ at a center immediately after the upper bound.
For the sign subdivide whenever $U>0$ and bound the sum on each side.
Rational comparison gives $U\le0$ on every resulting cell.
Lemma~\ref{lem:short_loss} covers shorter lists and Lemma~\ref{lem:eligibility} transfers the sign to the modified test.
For the mass bound with $r\ge7$, restart on each original cell.
Stop when $U\le0$ and either every indicator is constant or at least one subdivision has been made.
Bound the loss on each resulting cell by $-L$ times the upper integral bound of Lemma~\ref{lem:mass_cubature} without bisection.

For $8\le r\le13$ and any $j$ let $J:=\min(j_*(c),4042-100\lfloor(4042-j)/100\rfloor)$ and take $q_{j,r}:=q_{J,r}$ when $j<J$.
Indeed a list retained at $j$ stays retained at $J$, with the same low and high subsets and the same centers, since $\alpha_J\ge\alpha_j$ and $s_J\le s_j$.
For the sign, the upper bound at $J$ is valid at $j$ since $b'_J\le b'_j$ and hence every subtraction used in that upper bound is still available.
For the mass, the two indicators away from a center do not depend on the index.
At a center the condition $x>b'_J$ includes $x>b'_j$, so the lower bound at $J$ also applies at $j$.
On a list retained at $J$ but not at $j$ the value at $j$ is zero, and the lower bound used at $J$ is nonpositive by the subdivision test $U\le0$.
This proves the sign and the asserted integral bound at the omitted indices.

For $r=5,6$ integrate the individual terms on each cell $P$ of the low and high classification.
For a minimal high set $S$ of size at least three and a position $i\in S$ use $x,v,y,m_0$ of Definition~\ref{def:record} and put $w:=u(S)-\min_{p\in S}u_p$.
If $R_j(S,i)=1$, there is an $l$ with $1705\le l\le j$ at which $S$ is minimal high and $A_l^*(x,m_0)=1$.
Here one can take $l=j$ for a current subtraction.
Put $d:=\theta_l-0.5315$.
By Definition~\ref{def:late} we have
\[
 x<b_l\le\max\{0.261719-6d,0.2931245-91d/8\}.
\]
Indeed $s_l=0.149442-8d$ and $\omega_l=0.1436825-27d/8$.
It follows that
\[
 \max(y,w)<\alpha_l
 <\bar\alpha(x):=0.425279+\max\{2(0.261719-x)/3,32(0.2931245-x)/91\},
\]
where the first step follows by minimality of $S$ at $l$, and the second follows by solving the preceding bound for $d$ and substituting $\alpha_l=0.425279+4d$.
Intersect $P$ separately with the two systems of comparisons for the mass in the displayed order, imposing $x>b'_j$ last at a center.
Split at $43x=91\cdot0.261719-48\cdot0.2931245$, where the two affine bounds coincide.
On each part impose the larger bound first on $y$ and then on $w$.

When $r=5$ and $|S|=3$ we impose one more condition.
We can take $l$ as above with $C_l(S)=1$.
Indeed this holds for an earlier record by Definition~\ref{def:record}.
For a current subtraction take $l=j$ and use the smaller of the two complementary lengths for the split in Definition~\ref{def:cuts}.
It exceeds $s_j$ by unique factorization and the two lengths are distinct.
Each translated sum is low or high by retention.

Write $A:=\bar\alpha(x)$.
The condition on the split remains true upon replacing $\alpha_l$ by $A$, since this increases the upper bound for low sums and decreases both $s_l$ and the lower bound for high sums.
If $A\ge\alpha_j$ on the whole cell, the split is automatic by the same argument at $j$.
Otherwise impose $2-y<4A$, split at the comparison of the largest length of $S$ with the sum of the other two and take $t_1,\ldots,t_6$ as in Lemma~\ref{lem:short_loss}.
For $h$ from six down to zero test
\[
\begin{aligned}
 1+t_h&<3A &&(h>0),\\
 2-2t_{h+1}-y&<2A &&(h<6),\\
 1+t_h-t_{h+1}&<2A &&(0<h<6).
\end{aligned}
\]
These are the comparisons for the split in that lemma with $s_l$ replaced by $1-2A$.
At each $h$, pass a cell whose intersection with the system has zero volume to the next $h$ without subdivision.
Otherwise take the intersection and pass the remaining parts in order of the first failed comparison.
For each resulting cell triangulate by Lemma~\ref{lem:mass_cubature}.
For both $r=5$ and $r=6$ use twice the upper bound of Lemma~\ref{lem:recursive_cubature} times the volume on each simplex.

Sum over $S,i$.
At a center this bounds the loss by Lemma~\ref{lem:center}.
Elsewhere one must also integrate the constant $-C_0$ over $P$ against the same density.
Use the lower bound of Lemma~\ref{lem:recursive_cubature} for $C_0>0$ and its upper bound for $C_0<0$.
For each $r$ let $q_{j,r}$ be the sum of these rational upper bounds over its cells.
Thus $q_{j,r}\ge\ell_{j,r}$ by Definition~\ref{def:loss_integrals}.
\end{proof}

\begin{lemma}\label{lem:remaining}
Fix $0<s<1$ and $0<t\le1$.
For $r\ge1$ integrate $1/(z_1\cdots z_r)$ on $s\le z_1\le\cdots\le z_r$ of sum $t$ in the first $r-1$ coordinates, with the value $\ind_{\{t\ge s\}}/t$ for $r=1$.
The sum of these integrals is at most $1/s$.
\end{lemma}
\begin{proof}
For $t<s$ all terms vanish. Otherwise write $I_r$ for the integral with $r$ coordinates.
We have
\[
 tI_r=\frac1{(r-1)!}\int_{\substack{z_i\ge s\\z_1+\cdots+z_{r-1}\le t-s}}
 \prod_{i=1}^{r-1}\frac{\d z_i}{z_i}
 \le\frac{(\log(t/s))^{r-1}}{(r-1)!},
\]
where the first step follows by averaging over all permutations and cancelling one factor in each term of $t=\sum_i z_i$, and the second step follows by extending to $[s,t]^{r-1}$.
The sum of the upper bounds is $t/s$ by the exponential series.
\end{proof}

\begin{lemma}\label{lem:pair_loss}
For $1705\le j\le j_*(c)$, the contribution of $18P_j$ to the mass is at most
\[
 D_j^{\rm pair}:=\frac{18(1-5\beta_j)_+^2}{16s_j\beta_j^2},\qquad z_+:=\max(z,0).
\]
\end{lemma}
\begin{proof}
For $5\beta_j\ge1$ no pair qualifies.
Otherwise put $x\le y$ for the two marked lengths.
At least one length remains since the pair is low.
Sum over the ranks of $x,y$ in the ordered list of Lemma~\ref{lem:mass_law}.
For a fixed ordered list of remaining lengths and distinct marks the merging order is unique off the equalities, which have measure zero.
Drop all the remaining tests except the lower bound $s_j$ on those lengths.
By Lemma~\ref{lem:remaining} at $t=1-x-y$ the mass in question is at most
\[
 \frac{18}{s_j}\int_{\substack{\beta_j\le x\le y\\x+y<(1-\beta_j)/2}}\frac{\d x\,\d y}{xy}
 \le\frac{18}{s_j\beta_j^2}\frac{(1-5\beta_j)^2}{16},
\]
where the inequality follows from $xy\ge\beta_j^2$ and the area of the triangle.
\end{proof}

\begin{definition}\label{def:rho}
Put $\mathcal D_j:=(5A_j-2)^4/(720(1-2A_j)(A_j/2)^4)$ for $0\le j\le1705$ as in Lemma~\ref{lem:early}.
For $1706\le j\le j_*(c)$ take $\mathcal D_j:=D_j^{\rm pair}+\sum_{r=3}^{13}q_{j,r}$ from Lemmas~\ref{lem:short_loss}, \ref{lem:poly} and~\ref{lem:pair_loss}.
For $0\le j\le j_*(c)$ set $w_j:=\lfloor10^6(1-\mathcal D_j)\rfloor$ and put $\rho_j:=10^{-6}w_j$ for $j\ge1$.
Put $\rho_0:=1-10^{-10}$.
When specifying the choice of $c$ we write $f_{i,j}(c)$, $\nu_j(c)$, $w_j(c)$ and $\rho_j(c)$.
\end{definition}

\begin{lemma}\label{lem:ordered}
For each $i$ and each $c\in\mathcal C_*$ we have $\pi_{a_i}\ge f_{i,0}\ge\cdots\ge f_{i,j_*(c)}$ and $\nu_j\ge\rho_j\ge0.221862$ for all $0\le j\le j_*(c)$.
For large $X$ each prime factor of each integer in the support of any of the sequences exceeds $X^{0.06667}$.
\end{lemma}
\begin{proof}
For $0\le j\le1705$ the five-prime sets are nested by Definition~\ref{def:five}.
In particular $A_{1574}=0.426320<A_{1575}=0.426324$ and $A_{1586}=0.4264904<A_{1587}=0.4268826$.
By Lemma~\ref{lem:early}, $\nu_j\ge1-\mathcal D_j$ for $0\le j\le1705$ in Definition~\ref{def:rho}.
For $j\ge1706$ the test is one on primes and zero on products of two primes.
We have
\[
 \nu_j\ge1-\sum_{r=3}^{13}\ell_{j,r}-D_j^{\rm pair}
 \ge 1-\sum_{r=3}^{13}q_{j,r}-D_j^{\rm pair}
 =1-\mathcal D_j,
\]
where the first step follows by integrating $\widetilde\Omega_{a_i,j}\ge\Omega_{a_i,j}-18P_j$ with Lemmas~\ref{lem:mass_law} and~\ref{lem:pair_loss}, the second step follows from Lemmas~\ref{lem:short_loss} and~\ref{lem:poly}, and the third step follows from Definition~\ref{def:rho}.
For each $j$ sum the terms of $\mathcal D_j$ in exact rational arithmetic before rounding.
For each $c$ integer division gives $w_0=999999$, $w_{1705}=998303$ and $\sum_{j=0}^{1705}w_j=1705369401$.
For $c=0$ we have $w_{1706}=906753$, $w_{4060}=221862$ and $\sum_{j=1706}^{4060}w_j=1478494944$.
The smallest of the integers for $1706\le j\le j_*(c)$ and $c\in\mathcal C_*$ is $221862$.
At $j=0$ we have $\mathcal D_0<10^{-10}$ by substitution of $A_0=0.4002964$.
This proves $\nu_j\ge\rho_j\ge0.221862>0$ for every $j$.

We check $\Psi_{a_i,1705}\ge\Omega_{a_i,1705}$.
At $1705$ there are no earlier records, so $\Omega_{a_i,1705}=\Omega^0_{a_i,1705}$.
On the five-prime row for $A:=A_{1705}=0.4277258$ we have
\[
 1-2A<u_i<(4A-1)/3<b_{1705},
\]
where the first step follows by pairing the other four primes, the second step follows by adding the four pair inequalities containing $i$, and the last step follows by substitution.
Every pair sum exceeds $1-3A/2>b_{1705}$ by adding the three pair inequalities on the complementary triple.
All lengths exceed $s_{1705}=1-2A$.
All pairs are low at $1705$, and the minimal high sets are exactly the ten triples.
Fix a distinguished position and partition the other four positions into two pairs.
Both pair sums exceed its length, and the two sums differ by unique factorization.
Exactly the smaller pair together with the distinguished position gives a subtraction.
There are three partitions per position, so the value is $1-5+10-2\cdot5\cdot3=-24$.
On every other composite the new value is nonpositive by Lemmas~\ref{lem:eligibility} and~\ref{lem:poly}.

We next show that $\Omega_{a_i,j}$ is nonincreasing on lists already retained for $1705\le j\le j_*(c)$.
Once retained, a list stays retained and the low and high classifications do not change.
If the list has a center and at least four low singletons, use Lemma~\ref{lem:center}.
For each distinguished position, the difference $R_j(S,i)-A_j^*(x,m_0)$ is nondecreasing and $\chi(x,v,y)$ is fixed.
Indeed an extra record persists and the current indicator stays zero after it first vanishes.
For three low singletons use $-2(1-A_j^*)$.
A list with a high singleton has the same value at every later test.

It remains to consider at least four low singletons without a center.
Use the expression in Lemma~\ref{lem:reversal}.
For a subtraction take $x,v,y$ as in Definition~\ref{def:record} with $\chi(x,v,y)=1$.
The complement of $S$ has at least two positions, since a single position would be a center by minimality of $S$.
Divide the complement into two nonempty blocks and let $d$ be the smaller of their lengths.
The lengths differ by unique factorization and each exceeds $s_j$.
For every nonempty proper subset $T$ of $S$, adjoining the smaller block gives a set of length $d+u(T)$ which is low or high.
Thus $C_j(S)=1$ by Definition~\ref{def:cuts}, and even a subtraction using the current indicator is recorded for all later indices.
The other contributions are unchanged.
We pass from $\Omega_{a_i,j}$ to $\widetilde\Omega_{a_i,j}$ on a list already retained at $j-1$.
The count $P_j$ is nondecreasing since $\beta_j$ decreases and each low pair stays low.
For a triple already in $\mathcal T_{j-1}$, every $A_{j-1}^*(x,m_0)$ with $\chi(x,v,y)=1$ is zero.
Indeed $v\ge2\beta_{j-1}>\sigma_c$, and $v<y$ forces $5\beta_{j-1}<1$ as in Lemma~\ref{lem:eligibility}.
Thus no record with $\chi=1$ can start at $j$, and $E_j(S)=E_{j-1}(S)$.
For $S\in\mathcal T_j\setminus\mathcal T_{j-1}$ its smallest position has length below $\beta_{j-1}$.
Whenever $E_j(S)>0$ the pair assigned in Lemma~\ref{lem:eligibility} is therefore new in $P_j$.
The same count of at most nine summands per pair gives
\[
 2\sum_{S\in\mathcal T_j}E_j(S)-2\sum_{S\in\mathcal T_{j-1}}E_{j-1}(S)
 \le18(P_j-P_{j-1}).
\]
This proves the ordering on retained lists.
Newly retained composites have nonpositive value by Lemmas~\ref{lem:eligibility} and~\ref{lem:poly}.
The value on primes is always one.
At $1705$ we have $5\beta_{1705}>1$, so $\widetilde\Omega_{a_i,1705}=\Omega_{a_i,1705}$.
In particular $f_{i,1705}\ge\widetilde\Omega_{a_i,1705}\ge f_{i,1706}$.

Finally the five-prime row has lengths above $1-2A$, and every later test has lengths at least $s_{4060}=0.0666756$.
Since the shifts are fixed, the asserted prime factor bound follows.
\end{proof}

\subsection{A correction on products of three primes}

We recover part of the loss in Lemma~\ref{lem:short_loss} by fixing the smallest prime and using two smooth factors.
We keep subtractions on longer lists by marking selected positions.

\begin{definition}\label{def:three_extra}
For $1706\le j\le4060$ put $a:=\alpha_j$, $s:=s_j$ and
\[
 \xi^*_j:=(s+2-3\theta_j+(2\theta_j-1)/16-0.000010)/2 .
\]
For $x<v<z$ of sum one impose the common conditions
\[
 x<\xi^*_j,\qquad z<a,\qquad A_j^*(x,v)=0 .
\]
Let $L_j$ be the region given by these conditions, $a-2s<v<x+s$ and at least one of
\[
 v>2a-2x-s,\qquad x>a-\beta_j .
\]
Let $U_j$ be the region given by the common conditions and
\[
 v>x+s,\quad 0.207<x<0.27,\quad z<0.426,\quad x>z-0.206,\quad a<F(x,v),
\]
where we put $\mathcal W:=\{x>0.210,\ v>1/3\}$,
\[
\begin{aligned}
 F_1&:=(1+v)/3, & F_2&:=(1+v+2x)/4,\\
 F_3&:=(0.799275+x+v)/3, & F_4&:=\min(0.4655,(1+z)/3),\\
 F_5&:=x+2v/3
\end{aligned}
\]
and use the function
\[
 F(x,v):=
 \begin{cases}
  \min(F_3,F_4,F_5)&(x,v)\in \mathcal W,\\
  \max(F_1,F_2)&(x,v)\notin \mathcal W.
 \end{cases}
\]
Call a triple active at $j$ if it belongs to $L_j\cup U_j$.

For $m\in I_{a_i}^*$ use the retained lists of Definition~\ref{def:low_high}.
Set the following counts to zero off these lists.
Let $D_j^+$ count a list of three primes once if its lengths in increasing order are active.
Let $D_j^-$ count partitions into a singleton of length $x$ and two nonsingleton blocks $V,Z$ of lengths $v,z$, respectively, with $(x,v,z)\in U_j$.

For $D_j^*$ choose a position of length $x$ and two other positions of lengths $q<r$ with $q<\beta_j$.
Put $z:=q+r$ and $v:=1-x-z$.
Require that for some $1706\le l<j$ we have
\[
 (x,v,z)\in U_l,\qquad q>s_l,\qquad x+r<\alpha_l .
\]
Require also that $x\ge\xi^*_j$ or $a\ge F(x,v)$.
Count the choice only once, independently of the number of such $l$.

For $D_j^{\rm w}$ choose a position of length $x$ and two other positions of lengths $d_1<d_2$.
Put $v:=d_1+d_2$ and $z:=1-x-v$.
Require that for some $1706\le l<j$ we have $(x,v,z)\in U_l$ and
\[
 v<\alpha_l-s_l,\qquad x+d_1+s_l<\alpha_l,\qquad x+d_2<\alpha_l .
\]
Require $\min(d_2,x)-d_1>s_l$ for the same witness and require $x\ge\xi^*_j$ or $a\ge F(x,v)$.
Again count each choice only once.

Let $D_j^{(2)}$ count pairs of lengths $q<r$ with $q>\beta_j$ and $q+r<0.426$.
For such a pair put
\[
 z:=q+r,\quad d:=1-a-z,\quad t:=1-z-2\max(0.207,z-0.206).
\]
Let $D_j^{(3)}$ count choices of the pair and another position of length $p$, with weight $1/2$ if $p<a-z$, weight one if $d<p<t$ and weight zero otherwise.
Put $D_{i,j}:=2(D_j^+-D_j^--D_j^*-D_j^{\rm w}-D_j^{(2)}-D_j^{(3)})$ for $1706\le j\le4060$ and $D_{i,j}:=0$ for $j\le1705$.

For $1705\le l<4060$ let $\mathcal B_l$ contain the polygon in $x,z$ with $v:=1-x-z$ given by
\[
\begin{aligned}
 \max(0.207,b_{l+1})&<x<\min(0.27,b_l,\xi^*_{l+1}),\\
 v&<z<\min(0.426,x+0.206,2(\alpha_l-x)),\\
 v&>\alpha_{l+1}-s_{l+1}.
\end{aligned}
\]
For $l\ge2971$ include the second polygon obtained by replacing the last inequality by
\[
 1/3<v<\alpha_{l+1}-s_{l+1},\qquad x>0.210,\qquad
 \alpha_{l+1}<\min(F_3,F_4,F_5).
\]
These are the only polygons in $\mathcal B_l$.
Write $u:=\alpha_l-x$ throughout $\mathcal B_l$ and set
\[
 (t,y):=\begin{cases}(z,v)&z<\sigma_c,\\(v,z)&z>\sigma_c.\end{cases}
\]
Let $Y_j(c)$ count the following choices on retained lists.
Choose a position of length $x$ and two other positions of lengths $q<r$.
Require that $q+r=t$ and the remaining total is $y$ for a point of $\mathcal B_l$ with $1705\le l<j$ and $r<u$.
The two totals determine $v,z$ by sorting them, and $x$ determines at most one $l$.
Set $Y_j(c):=0$ off retained lists and for $j\le1705$.
Put $f^\sharp_{i,j}:=f_{i,j}+D_{i,j}+2Y_j(c)$.
Denote its mass by $\nu^\sharp_j$, retaining the argument $c$ when needed.
With $\rho_j$ from Definition~\ref{def:rho} and $\Delta_j,\Lambda_j(c)$ from Definition~\ref{def:three_mass} put $\rho^\sharp_j:=\rho_j+\Delta_j+\Lambda_j(c)$.
\end{definition}

\begin{lemma}\label{lem:three_partitions}
On a retained list let $J$ count partitions into a singleton of length $x$ and blocks $V,Z$ of lengths $v,z$ with $(x,v,z)$ active.
In each partition let $m_Z$ count positions of length $p$ in $Z$ satisfying $v+p<a$.
Let $K_V$ count the partitions with $V$ split, meaning that it has at least two positions.
Let $K_P$ sum $m_Z$ over all partitions, $K_{VP}$ sum $m_Z$ over those in $L_j$ with $V$ split, and $K_Z$ sum $1-m_Z$ over those in $U_j$ with $Z$ split.
Then
\[
 D_j^+-D_j^-=J-K_V-K_Z-K_P+K_{VP}.
\]
In $U_j$ we have $z<2\beta_j$.
In this region a split $V$ has two positions, and a split $Z$ with $m_Z=0$ has two positions.
If in this region $V$ splits and $v+p<a$ with $p$ in $Z$, the smaller length $d_1$ in $V$ satisfies $x+p+d_1<a$ and $\min(d_2,x)-d_1>s$ with $d_2:=v-d_1$.
If two positions of lengths $p,p'$ contribute to $m_Z$, then $e:=z-p-p'>0$, both $x+p+p'$ and $x+e$ are low, and $\min(p+p',e)<\beta_j$.
In each choice counted by $K_{VP}$, if $d_1$ is the smallest length in $V$ and $d_2:=v-d_1$, then $d_2<\beta_j$ and $x+p+d_1<a$.
\end{lemma}
\begin{proof}
Nonconstant rational equalities on the lengths are excluded by unique factorization as in Lemma~\ref{lem:short_loss}.
Write $\beta:=\beta_j=0.8996375-3a/2$.
Every active triple has $x>b'_j\ge\beta$.
We first check the ranges used below.
In $L_j$ we have $1-a-x<v<x+s$, hence $x>a/2$.
Substitution in Definition~\ref{def:late} gives
\[
 \xi^*_j>a/2\ \Longrightarrow\
 a<0.462,\quad \xi^*_j<3s,\quad 3\xi^*_j<1-a+2s .
\]
Consider $U_j$. We check the alternatives $a<F_1$, $F_1<a<F_2$ and $\max(F_1,F_2)<a$ separately.
In the first case $a<F(x,v)$ holds throughout since $F_1<\min(F_3,F_4,F_5)$ on $\mathcal W$, by $x>0.210$, $v<\min(z,(1-x)/2)$ and $3(F_5-F_1)=2x-z>0$.
In the second case membership in $\mathcal W$ introduces no further restriction, as shown below.

In the first case $m_Z=0$ since every length exceeds $s$.
Here $x<1-2(a-s)=3s$, so $x>0.207$ gives $a<0.4655$.
Thus $a+\beta>2/3$ and
\[
 2v>2(a-s)>3(a-x),\qquad z<2-3a-x<2\beta,
\]
where the first and third inequalities follow from $v>a-s$, the second follows from $a+x>a+\beta$, and the fourth follows from $x>0.207$.

In the second case $2a-2x-s<v<a-s$, which implies $x>a/2$.
Thus the same bounds on $\xi^*_j$ apply.
In particular $v>1-a-x>a-2s$ since $z<a$ and $x<3s$.
Also $x+s<v<a-s$ gives $a-x>2s$, so $2v>4(a-x)-2s>3(a-x)$.
For $a\le0.4577$ we have $2\beta\ge0.426175>z$.
For $a>0.4577$ substitution gives $\xi^*_j<0.236$, hence $a-x>0.200725$.
In this case
\[
 z=1-x-v<2-4a+x<1.799275-3a=2\beta,
\]
where the first step uses the total length, the second follows from $v>2a-2x-s$, the third follows from $a-x>0.200725$, and the fourth follows from the formula for $\beta$.

The bound $x<3s$ gives $z>(1-x)/2>a-s$.
Consequently $a<F_4$ and $a<F_3$, the latter being equivalent to $z<2\beta$. We also have $a<F_5$ by $2v>3(a-x)$.

In the third case $(x,v)\in \mathcal W$ and $a<\min(F_3,F_4,F_5)$.
Thus $a<0.4655$ and $a-s<z<2\beta$.
Substitution in $\xi^*_j$ gives $2x-2s<1/3$ and $3a+x-1<2/3$.
We have $v>1/3>a-2s$ and $2v>3(a-x)$ since $a<F_5$.

Thus every active triple has $a<0.4655$, $\beta>0.201$ and $z>a-s$.
Indeed in all cases other than the third part of $U_j$ we have $x<3s$ and hence $z>(1-x)/2>a-s$.
The union of the singleton and $V$ is high since $z<a$.
Removing one position leaves a set of length at most $1-z-s<1-a$, which is low by retention.
Thus this union is minimal high.
When $m_Z=0$ the singleton with $Z$ is also minimal high since $v+p>1-a$ for each position of length $p$ in $Z$, by retention.
In such a minimal high union with a block of length $w$, each position in the block has length greater than $x+w-a$.
In $U_j$ this permits at most two positions in the block since $2w\ge2v>3(a-x)$.

A singleton $Z$ gives $m_Z=0$ since $v+z=1-x>1-a$.
In $L_j$ a split $Z$ has a smallest length $p$ satisfying
\[
 v+p\le v+z/2=(1-x+v)/2<1-a ,
\]
where the first step follows from the split, the second follows from $x+v+z=1$, and the third follows from $v<x+s$.
Thus $v+p<a$.
Whenever $m_Z>0$ we have
\[
 2v>3a+x-1,\qquad v>2x-2s .
\]
In the third part of $U_j$ these follow from $v>1/3$ and the two strict bounds just proved.
In every other possible case $3x<1-a+2s$ and $v>1-a-x$ give both inequalities.
If two positions of lengths $p,p'$ contribute to $m_Z$ then
\[
 x+p+p'<x+2(a-v)<1-a,
\]
where the first step follows from the two low sums and the second from $2v>3a+x-1$.
Hence $x+p+p'<a$ by retention.
But $v+p+p'>a$ since $v>a-2s$, so $v+p+p'$ is high.
This rules out $L_j$ since there $v<x+s$ and $x+p+p'+s<1-a$.
In $U_j$ the remaining length $e:=z-p-p'$ is positive since $x+z>1-a$, and $x+e<a$ by complementation.
Since $e+p+p'=z<2\beta$, the smaller of $e$ and $p+p'$ is below $\beta$.

Suppose $V$ splits and $v+p<a$ with $p$ in $Z$.
Take $d_1,d_2$ as in the statement and put $e:=z-p$.
By minimality $x+d_i<a$, and $x+e>1-a$ by complementation.
If both $x+p+d_i$ exceeded $a$, both would be high.
Their complements would give $e+v/2<a$.
Combining this with $x+e>1-a$ gives $v<2x-2s$, a contradiction.
Thus $x+p+d_1<a$.
Adding $x+d_2<a$ gives $2x+s+v<2a$.
In $U_j$ this requires the third case.
In this case we have
\[
 x+d_2>2x+v+1-3a>0.410725>a-s,
\]
where the first step follows from $d_2=v-d_1$, $x+p+d_1<a$ and $p>s$, the second from $a<F_3$ and $x>0.210$, and the third from $s=1-2a$.
Thus $x+d_2+p$ is high by retention.
Subtracting $x+d_1+p$ and $v+p$, respectively, gives $d_2-d_1>s$ and $x-d_1>s$ since both subtracted sums are low.
In $L_j$ the inequality $2x+s+v<2a$ forces the second alternative of that region, hence $d_2<a-x<\beta$.

In $L_j$, $m_Z$ is exactly the indicator that $Z$ splits.
Thus inclusion and exclusion count just the partitions with two singleton blocks.
In $U_j$, $K_P+K_Z$ on that region counts each partition with $Z$ split once.
Subtracting also $K_V$ leaves one for two singletons and minus one for two split blocks.
With three singletons increasing order gives a unique partition.
This proves the identity and the assertions on simultaneous splits.
\end{proof}

\begin{lemma}\label{lem:strip_record}
For $(x,z)\in\mathcal B_l$ the triple $(x,v,z)$ belongs to $U_{l+1}$, and $A_l^*(x,v)=1$.
For each choice in $Y_j(c)$ the three marked positions form a minimal high triple $S$ at $l$ with $C_l(S)=1$, and the position of length $x$ contributes one to $E_j(S)$.
Also $q<\beta_j$ for $j\le j_*(c)$.
\end{lemma}
\begin{proof}
We have $z<\alpha_l$, $v>x+s_l$ and $x>z/2$ by the bounds on $z$ and $x>0.207$.
On the first polygon $v>\alpha_{l+1}-s_{l+1}>\alpha_l-s_l$, so the inequalities on $x$ give $A_l^*(x,v)=1$ and $A_{l+1}^*(x,v)=0$.
Also $\alpha_{l+1}<(1+v)/3$, so the first case in the proof of Lemma~\ref{lem:three_partitions} gives membership in $U_{l+1}$.
On the second polygon $b'_l=b_l$ and $b'_{l+1}=b_{l+1}$ since $l\ge2971$.
Thus $b_{l+1}<x<b_l$ gives the same two indicators, and the cuts defining this polygon give $\alpha_{l+1}<F(x,v)$.
This proves membership in $U_{l+1}$ in both cases.

The three marks have lengths above $s_l$ since $q>t-u=1-y-\alpha_l>s_l$.
Their total is high at $l$ and each pair is low since $t<\alpha_l$ and $r<u$.
Split $y$ into two equal pieces.
Both exceed $s_l$ since $y\ge v>0.304$ and $s_l<0.145$.
Each forms a low pair with every mark, since $y/2\le z/2<\min(x,u)$ and $r<u$.
These strict inequalities persist under a sufficiently small perturbation into unequal pieces.
For the smaller piece $d$ all sums with one mark are low and all sums with two marks high by complementation.
Thus $C_l(S)=1$.
The record persists and $\chi(x,t,y)=1$ by the choice of $t,y$ and $x<v<z$.
This gives the asserted summand of $E_j(S)$.
Finally $v<(1-x)/2<0.3965<\sigma_c$.
Thus $t<\sigma_c<2\beta_j$ by the proof of Lemma~\ref{lem:eligibility}, and $q<t/2$.
\end{proof}

\begin{lemma}\label{lem:three_order}
For each $i$ and $c\in\mathcal C_*$ we have
\[
 \pi_{a_i}\ge f^\sharp_{i,0}\ge\cdots\ge f^\sharp_{i,j_*(c)},\qquad
 f^\sharp_{i,j}\in\mathcal E_{i,0}^*(d_j^+).
\]
The masses exist and are independent of $i$.
Every prime factor on the support exceeds $X^{0.06667}$ for large $X$.
\end{lemma}
\begin{proof}
We first prove the distribution assertion for the counts of Lemma~\ref{lem:three_partitions} and $D_j^*,D_j^{\rm w},D_j^{(2)},D_j^{(3)}$.

For $K_V$ mark the singleton and all of $V$.
Set aside the smallest prime of $V$.
Its length is at most $v/2<(1-x)/4<\beta_j$ since $x>b'_j\ge\beta_j>0.201$.
For $K_Z$ mark the singleton and all of $Z$.
When $m_Z=0$ set aside its smallest prime, of length below $\beta_j$ since $z<2\beta_j$.
In both cases deletion leaves a low product by minimality.
The weight for $m_Z=1$ is zero.
For $m_Z\ge2$ keep weight $1-m_Z$ and take the two smallest positions contributing to $m_Z$, of lengths $p,p'$.
Partition $Z$ into this pair and the remainder.
Set aside the product of the shorter block.
Its length is below $\beta_j$, and the sum of the remaining marks is low by Lemma~\ref{lem:three_partitions}.
For $K_{VP}$ mark the singleton, the indicated position of length $p$ and all of $V$.
Set aside the product of all positions in $V$ except its smallest.
Its length $d_2$ is below $\beta_j$, and the remaining marks have low sum $x+p+d_1$ by the same lemma.
For $D_j^*$ mark the indicated three primes and set aside the one of length $q$.
Here $q<\beta_j$ by definition and $x+r<\alpha_l\le a$.
For $D_j^{\rm w}$ mark $x,d_1,d_2$ and set aside $d_1$.
Indeed the witness has $2x+s_l+v<2\alpha_l$, so it belongs to the third case and $x>0.210$.
Thus $d_1<(v-s_l)/2<(0.395-0.069)/2<0.194<\beta_j$, and $x+d_2<\alpha_l\le a$.
For $D_j^{(2)}$ the two marked primes already form a low product since $0.426<a$.
For $D_j^{(3)}$ also mark the indicated prime of length $p$ and set it aside.
Indeed $p<\beta_j$ since $a-z<0.079$ and $t<1-2\beta_j-0.414<\beta_j$, using $\beta_j>0.19534$.
The same bounds hold through index $4069$ of Definition~\ref{def:end_signed}.
For $Y_j(c)$ mark $x,q,r$ and set aside the prime of length $q$.
Lemma~\ref{lem:strip_record} gives $q<\beta_j$ and $x+r<\alpha_l\le a$.
In each case the complement is nonempty and all comparisons other than retention concern only the marks and the total.
Keep the low product test when removing the exclusion of balanced subsets.
The argument for $K$ in Lemma~\ref{lem:later} now applies with one rough integer.
For the products set aside in $K_Z$ and $K_{VP}$, keep the individual marked prime factors in the separated boxes.
At a crossing this preserves the required Siegel--Walfisz property, and without a crossing the smooth factor has exponent at least $1-\alpha'_j-\beta_j-o(1)$ as required.

For $J$ mark the prime of length $x$ and take the two rough factors corresponding to $V,Z$.
For $K_P$ mark also the prime of length $p$ and delete it from the second rough factor.
The remaining product in $Z$ is nonempty.
In both counts the marked positions and the two ordered rough products determine the partition and any distinguished position.
All tests on the block lengths use $z$ before deletion.
The sum of $x$ and either rough length is high, since $z<a$ and, for the second length, $v<a$ or $v+p<a$.

Remove the exclusion of balanced subsets and expand the two rough factors separately as in Lemma~\ref{lem:later}.
The boundary estimates there apply since the new cuts are rational linear inequalities on a bounded number of lengths and each original prime has length at least $s$.
Let $n_1,n_2$ be the smooth exponents.
If $x+n_i<\alpha'_j$, restore small parts of its own block up to the first crossing of $\alpha'_j$.
This crossing exists by the high sum before expansion.
At a crossing or if $x+n_i$ is already between $\alpha'_j$ and $1-\alpha'_j$ use Lemma~\ref{lem:gain} at $\theta'_j$.
There are at most two final parts below $0.02$ in exponent, so each group of exponent at least $\alpha'_j-o(1)$ contains a factor of exponent at least $0.019$ as in Lemma~\ref{lem:later}.

Otherwise $1-\alpha'_j-x-o(1)\le n_i\le a+o(1)$ for both $i$.
For the exponent $w$ of the remaining product we have
\[
\begin{aligned}
 w&=1-n_1-n_2+o(1)\\
 &\le2x-s'_j+o(1)\\
 &\le 2-3\theta_j+(2\theta_j-1)/16-0.0003916+o(1)\\
 &<2-3\theta'_j+(2\theta'_j-1)/16-0.000005,
\end{aligned}
\]
where the first step follows from the total scale, the second follows from the two lower bounds, the third follows from $x<\xi^*_j$ and $s'_j=s+0.0003816$, and the fourth follows by substituting $\theta'_j=\theta_j+0.000096$.
The remaining coefficient includes the marked primes and all small parts and is divisor bounded with the logarithmic factors of Lemma~\ref{lem:expansion}.
As $a<0.4655$ and $\theta'_j\le0.5419418$, Lemma~\ref{lem:two} applies at $t:=\theta'_j$ with $C:=k$.
Summation over the separated boxes proves the distribution assertion.

On a retained three-prime list with all singletons low the old value is $-2(1-A_j^*(x,v))$ by Lemma~\ref{lem:short_loss}.
The correction enlarges the set where $A_j^*=1$ by adjoining $L_j\cup U_j$.
In describing this union with the old set we may omit the common test $A_j^*=0$.
We may also omit $v>x+s$ in $U_j$.
Indeed $v<x+s$ and $z<a$ imply $x>a/2$, so $x<\xi^*_j<3s$ and $v>1-a-x>a-2s$.
If $a-s<v<x+s$, then $x>a-2s$ and $2a-2x-s<1-a-x<v$.
If $v<a-s$ and $a<F(x,v)$ outside $\mathcal W$, we again have $v>2a-2x-s$.
Inside $\mathcal W$ we have $2a-2x-s=1-2(x+s)<1-2v<v$, where the first inequality follows from $v<x+s$ and the second from $v>1/3$.
Thus in both cases the first alternative of $L_j$ holds.
The resulting indicator is nonincreasing since $a$ increases and $s,\beta_j,\xi^*_j,b_j,b'_j$ decrease.
Here $z<a$ holds throughout by retention and the low classification of the singletons.

On retained lists of three low singletons $D_j^{(2)}=D_j^{(3)}=0$ since all pairs are high.
The counts $D_j^-,D_j^*,D_j^{\rm w}$ vanish on lists of at most three primes since both kinds of marks leave positive complementary totals.
On a list already retained at the preceding index the counts $D_j^{(2)},D_j^{(3)}$ are nondecreasing, since $d$ decreases while $t$ is fixed.
A choice in $D^*$ persists as long as $q<\beta_j$.
A partition in $D^-$ persists until one of $x<\xi^*_j$, $a<F(x,v)$ fails, since $s$ decreases and $A_j^*=0$ persists.
At the first failure, consider $m_Z$ at the preceding index.
If $m_Z>0$, let $d_1<d_2$ be the two lengths in $V$.
Lemma~\ref{lem:three_partitions} gives $x+d_1+p<\alpha_{j-1}$ for a contributing position of length $p>s_{j-1}$, and $\min(d_2,x)-d_1>s_{j-1}$.
Also $x+d_2<\alpha_{j-1}$ by minimality, and $v<\alpha_{j-1}-s_{j-1}$.
Thus the three marks $x,d_1,d_2$ enter $D_j^{\rm w}$, were absent before the failure, and determine the preceding partition uniquely.
They persist thereafter because the condition on $x,a$ persists.
For $m_Z=0$ write $q<r$ for the two lengths in $Z$.
Then $x+r$ is low by minimality.
At the first failure, if $q<\beta_j$, the distinguished position of length $x$ and the pair of lengths $q,r$ enter $D^*$ with the preceding index as witness.
They determine the old partition uniquely and were absent from $D^*$ before the failure.

Every loss from $D^-$ with $m_Z=0$ or from $D^*$ with $q>\beta_j$ has $q<\beta_{j-1}$, using $q<z/2<\beta_{j-1}$ on a preceding active partition.
The pair $q,r$ is therefore new in $D_j^{(2)}$.
For this pair there are at most two possible distinguished positions, since each has length greater than $0.207$ and $1-q-r<1-2\beta_j<0.611<3\cdot0.207$.
For each such position the two preceding counts are disjoint by their conditions on $a,x,v$ at the preceding index.

If there are two such positions of lengths $x,x'$, each satisfies $x+r<\alpha_l$ and $x<\xi_l^*$ at its own witness $l$.
In particular $x<0.264$, since $r>0.194$ when $\alpha_l\le0.458$, and $\xi_l^*<0.24$ when $\alpha_l>0.458$.
The same holds for $x'$.
Thus $x+x'<0.528<1-a$ since $a<0.4701$, so this sum is low.
For $z,d,t$ from Definition~\ref{def:three_extra} the remaining total $w:=1-z-x-x'$ satisfies
\[
 d<w<t,
\]
by the low sum and the two lower bounds on $x,x'$ in $U_l$.
If there is one remaining position take $p:=w$.
If there are more, each remaining length $p$ is less than $t-s<d$, since $a-s<0.414$.
Then $z+p$ is low by retention.
In the first case the position has weight one, and in the second case at least two positions have weight $1/2$ each. Thus $D_j^{(3)}$ gains at least one from the new pair.
Thus $D_j^-+D_j^*+D_j^{\rm w}+D_j^{(2)}+D_j^{(3)}$ is nondecreasing on longer retained lists.
At $1706$ the correction vanishes since $2\beta_{1706}>0.426$ and $\xi^*_{1706}<b'_{1706}$.

Now add $2Y_j(c)$.
On a previously retained list only the choices with $l=j-1$ are new.
If the complementary block of length $y$ splits, such a choice gives a new partition in $D_j^-$ by Lemma~\ref{lem:strip_record}.
It was absent at $l$ since $A_l^*(x,v)=1$.
The assignment is injective since $z$ and $\sigma_c$ fix which of the two blocks is marked.
No new partition in $D_j^-$ was used to cover any earlier loss.
If the complement is a singleton, the list has four positions and this singleton is a center, since each pair of the other three marks is low at $l$.
By Lemma~\ref{lem:center} the ordinary value is zero at both indices.
The summand in $E_j(S)$ from Lemma~\ref{lem:strip_record} is new since $A_l^*(x,v)=1$.
It contributes a decrease of two in the old test since $q<\beta_j$ excludes $S$ from $\mathcal T_j$.
Distinct choices give distinct summands, and all other record subtractions at this center persist by the proof of Lemma~\ref{lem:ordered}.
This proves the ordering on previously retained lists.

For a newly retained list with a choice in $Y_j(c)$ we have at least four positions.
Each choice cancels a distinct subtraction in $\widetilde\Omega_{a_i,j}$ outside $\mathcal T_j$ by Lemma~\ref{lem:strip_record}.
Thus the resulting value is at most $\Omega^0_{a_i,j}$, which is nonpositive on these composites by Lemmas~\ref{lem:short_loss} and~\ref{lem:poly}.
On every other newly retained list a positive correction only replaces $-2$ by zero on three low singletons.
Lemma~\ref{lem:ordered} gives the required order.
The mass assertion follows from Lemma~\ref{lem:mass_law} on the finitely many polyhedral regions and the support assertion from $s\ge0.0666756$.
\end{proof}

\begin{lemma}\label{lem:three_rem}
Write $R_s(t)$ for the sum of the ordered integrals in Lemma~\ref{lem:remaining}.
We have $R_s(t)\le4/(7s)$ for $2s\le t\le1$ and $R_s(t)\le2/(3s)$ for $3s/2\le t\le1$.
\end{lemma}
\begin{proof}
For $t\ge s$ the calculation in Lemma~\ref{lem:remaining} gives
\[
 tR_s(t)=1+\int_s^{t-s}R_s(u)\,\d u ,
\]
with an empty integral for $t<2s$.
Indeed group the remaining coordinates by their sum $u$ and order them, cancelling the factorial.
For $s\le t\le2s$ this gives $R_s(t)=1/t$.
For $2s\le t\le3s$ put $y:=t/s-1$.
Then
\[
 tR_s(t)=1+\log y\le\log(7/4)+4y/7\le4t/(7s),
\]
where the first step follows from the integral identity, the second step follows from the tangent line at $7/4$, and the third step follows from $\log(7/4)<4/7$.
For $t\ge3s$ proceed in intervals of length $s$.
The part through $2s$, including the constant, is at most $12/7$ and the remaining integral is at most $4(t-3s)/(7s)$ by induction.
This proves both bounds.
\end{proof}

\begin{definition}\label{def:three_mass}
For $1706\le j\le4060$ use Definition~\ref{def:three_extra} with coordinates $x,v$, $z:=1-x-v$ and $\beta:=\beta_j$.
Ignore boundaries and regions of zero area.
In $L_j$ take the second alternative only where the first fails.
Split each alternative according to
\[
 x>b_j\qquad\text{or}\qquad b'_j<x<b_j,\quad v<a-s .
\]
In $U_j$ use three parts given by
\[
\begin{aligned}
 &v>a-s,\qquad x>b_j,\\
 &v<a-s,\qquad x>b'_j,\qquad v>2a-2x-s,\\
 &v<a-s,\qquad x>b'_j,\qquad v<2a-2x-s,\qquad (x,v)\in \mathcal W,\qquad a<\min(F_3,F_4,F_5).
\end{aligned}
\]
These include the tests for $A_j^*(x,v)=0$.

Triangulate each polygon by joining its lexicographically least vertex to the nonadjacent vertices.
Divide each triangle into four by joining the midpoints of its sides and repeat once on the four triangles.
For each resulting triangle of area $V$ and centroid $(X,Y)$ take $2V/(XY(1-X-Y))$.
Denote the sum by $G_j$.

For the costs put $f_y(t):=1/(t(y-t))$ and
\[
 g(y,u,h):=u+h-y,\qquad
 T(y,u,h):=\frac{f_y(y-u)+2f_y((y-u+h)/2)+f_y(h)}4 .
\]
We first give three integrands.
In the first two regions put $w:=a-x$, $d:=1-a-z=v-w$ and $H:=w-v/2$.
On $U_j$ use $u:=w$, $h:=z/2$ and take
\[
 2g(z,u,h)H[T(z,u,h)T(v,w,v/2)/x] .
\]
For the second region put
\[
\begin{aligned}
 \tau(x)&:=0.299279+\frac{32}{87}(1.5-2\cdot0.299279-0.000010-2x),\\
 A&:=\min(a,\tau(x),F(x,v)),\qquad h:=\min(z/2,\beta),\qquad u:=A-x .
\end{aligned}
\]
Use the inequalities
\[
 0.207<x<0.27,\quad z<0.426,\quad x>z-0.206,\quad
 x+1-2A<v<z,\quad z-u<h .
\]
Split first into $x<0.210$, $x>0.210$ with $v<1/3$, and $\mathcal W$.
Outside $\mathcal W$ split at the maximum defining $F$.
Inside $\mathcal W$ split according to which of $F_3$, $0.4655$, $(1+z)/3$ and $F_5$ is smallest.
Next split at the minimum defining $A$, omitting the part $A=a$, and finally at the minimum defining $h$.
Triangulate and subdivide these polygons as above.
On each resulting triangle take $B:=\max(0,\max(v-3d))^2/(12(\min d)^3)$, using the extrema at its vertices.
Use the first integrand with the new $u,h$ and add
\[
 2g(z,u,h)\{
 [T(z,u,h)/(xv)]+
 (B+4[(a-z-s)_+]/(7s^2))[T(z,u,h)/x]\} .
\]
On each triangle lying in $x\ge4a-5/3$ take the smaller of the integral of the term containing $[(a-z-s)_+]$ and the integral of
\[
 \frac4{7s}[(A-z-s)_+]^2[1/(xu(z-u)(1-a-A))] .
\]
Here the square is taken after interpolation.
Take $\varepsilon:=0$ when $h=z/2$, and $\varepsilon:=(0.206-\beta)_+$ on the part of the second region with $h=\beta<z/2$.
For each triangle in either region subtract the constant
\[
 16\frac{((u-x-\varepsilon)_{\rm cen})_+^2}{(\max x)(\max v)^2(\max z)^2},
\]
where the subscript denotes evaluation at its centroid.

For the third region use $\beta<q<r$, $z:=q+r<0.426$.
Split where $z-0.206=0.207$ and triangulate as above with two midpoint subdivisions.
Take $d,t$ from Definition~\ref{def:three_extra} and put $J:=(1/d+1/t)/2$.
Use the integrand
\[
 \frac87\{[1/(qrd)]+2[(a-z-s)_+][1/(qr)]/s^2
 +(t-d)([J/(qrd)]+[(a-z-s)_+][J/(qr)]/s^2)\}.
\]
Replace each expression in square brackets by its affine interpolant at the vertices of its triangle.

On each triangle of the third region use its uniform probability measure.
Put $w:=1-z$, $h_1:=s+r-q$, and let $L$ be the affine interpolant of $\min(h_1,r-t)$ at the vertices.
For a polynomial $P$ and function $f$ on this triangle put
\[
 B(P,f):=\E[P]f(\E[qP]/\E[P],\E[rP]/\E[P]).
\]
Subtract from the integral on this triangle twice its area times
\[
 2B(h_1,1/(qrw^2))+
 \frac{27}2 B(h_1(w/2-2d),1/(qrw^3))+
 \frac8{a^2} B((t-d)L,1/(qr(t+d))).
\]

For the costs remaining put
\[
 H_0(A):=4A-2x-1-v,\qquad W(A):=\frac1{x(A-x)(v-A+x)}.
\]
For the fourth bound use the third part of $U_j$ with $A:=a$.
For the fifth take the second region before the cut $z-u<h$ or the split defining $h$.
Use only its part inside $\mathcal W$ with $A>\max(F_1,F_2)$.
Keep the earlier splits at $F$ and $A$ and omit $A=a$ as before.
Use the same triangulation, two subdivisions and affine interpolation of bracketed factors as for the first region.
Put
\[
\begin{aligned}
 w&:=a-x,\qquad d':=z-w,\qquad H:=H_0(A),\qquad R:=3A-1-v,\\
 \delta&:=a-A,\qquad g_0:=1-a-A.
\end{aligned}
\]
On each triangle $T$ put $X_*:=\max_T x$, $d_*:=\min_T d'$ and
\[
 C_T:=\frac1{1-a-X_*}+\frac{(X_*-3s)_+}{2d_*^2},\qquad
 P_T:=\min(\frac4{7s},\frac12(\frac4{7s}+C_T)).
\]
For each of $(B,C)=(H,H),(2R,R)$ take the integral on $T$ of
\[
 2P_T B(C/4+\delta)
 [\frac{W(A)}2(\frac1{g_0}+\frac1{g_0+C+2\delta})].
\]
For the fifth bound add to this integral the integral of $B[W(A)/z]$ and the smaller of the integrals of
\[
 B(w-z/2)[W(A)/(wd')],\qquad
 B(\delta+x-z/2+B/4)[W(A)/(wd')].
\]
For each triangle separately use the smaller total over the two choices of $(B,C)$.
Let $P_j^+$ be the sum of the integrals of all five bounds with these choices.
For barycentric coordinates $\lambda_1,\lambda_2,\lambda_3$ the mean of $\lambda_1^i\lambda_2^j\lambda_3^k$ is $2i!j!k!/(i+j+k+2)!$.
Put
\[
 \Delta_j:=10^{-9}\lfloor10^9(G_j-P_j^+)\rfloor\quad(1706\le j\le4060),
 \qquad \Delta_j:=0\quad(0\le j\le1705).
\]

For each $1705\le l<j$ and each polygon $B$ of $\mathcal B_l$, use $B$ and $B\cap\{z>\sigma_c\}$ with respective functions
\[
 P_0:=(u-z/2)(4u-v),\qquad P_1:=u(z-v).
\]
Use $P:=P_i$ on the corresponding polygon and triangulate it as above without subdivision.
On each triangle of positive area $V$ use its uniform probability measure and put
\[
 X:=\frac{\E[xP]}{\E[P]},\qquad Z:=\frac{\E[zP]}{\E[P]},\qquad
 L:=\frac{8\E[P]}{X(1-X-Z)^2 Z^2} .
\]
On the first polygon take the affine interpolants $I_1,I_2$ on this triangle of
\[
 (u-x)_+^2,\qquad \frac1{xu^2(v-u)(z-u)},
\]
respectively.
Use $V(L-\E[I_1I_2])$ on the first polygon and $VL$ on the second.
Round the sum over each polygon separately down to a multiple of $10^{-12}$.
Let $I_l$ be the sum of the rounded values over both terms and all such $B$.
Repeat the positive part of the calculation with
\[
 P'_0:=4(u-z/2),\qquad P'_1:=2(z-v)
\]
in place of $P_0,P_1$, using $VL$ on every triangle.
Again round down separately on each polygon and put $J_l$ equal to the sum of the resulting values over both terms and all such $B$.
Define
\[
 \Lambda_j(c):=\sum_{1705\le l<j}I_l+
 10^{-12}\lfloor10^{12}\sum_{1705\le l<j}(\alpha_j-\alpha_l)J_l\rfloor .
\]
\end{definition}

\begin{lemma}\label{lem:three_extra}
For each $i$ and $c\in\mathcal C_*$ the conclusions of Lemma~\ref{lem:three_order} hold with
$\nu^\sharp_j\ge\rho^\sharp_j\ge0.15$ for $0\le j\le j_*(c)$.
\end{lemma}
\begin{proof}
Each active triple has $x>b'_j\ge\beta_j>s$ and $z<a$.
Hence all singletons are low and all pairs high.
By Lemma~\ref{lem:mass_law} the mass of $2D_j^+$ is the integral of $2/(xvz)$.
This function is log convex and thus convex.
Jensen's inequality on each triangle gives the lower bound $G_j$.

For two ordered positions of total length $y$ with larger length below $u$ and smaller length below $h\le y/2$, the integral over the smaller length is bounded by
\[
 \int_{y-u}^h\frac{\d q}{q(y-q)}\le g(y,u,h)T(y,u,h)
 \qquad (0<y-u\le h),
\]
by the trapezoidal bound on the two halves of the interval, since the integrand is convex.
For $D_j^-$ with $m_Z=0$ both blocks have exactly two positions by Lemma~\ref{lem:three_partitions}.
Both unions with the singleton are minimal high by its proof, so apply this bound for $y=v,z$ with $u:=a-x$ and $h:=y/2$.
Here $u<v$ since $x+v>1-a$, and $u>z/2$ since $v>x+s$.
In coordinates $x,v$ and the two smaller lengths the absolute Jacobian is one.
Ordering the combined list gives a unique order for each choice outside the equalities, as in Lemma~\ref{lem:pair_loss}.
This gives the first integrand for $2D_j^-$ before the constant subtraction, with no factorial.

For $D_j^*$ take an earlier index $l$ as in Definition~\ref{def:three_extra}.
Direct substitution gives $\tau(\xi^*_l)=\alpha_l$.
We have $\alpha_l<\tau(x)$ since $x<\xi^*_l$ and $\tau$ decreases.
Also $\alpha_l<F(x,v)$ by membership in $U_l$.
Thus $\alpha_l\le A$, so $v>x+1-2A$ and $r<A-x=u$.
If $A=a$ off the boundary then $x<\xi^*_j$ and $a<F(x,v)$, contradicting the condition for $D_j^*$.
We have $0<z-u<q<h$ since $z-u=1-v-A$, $v<z<0.426$, $q<r$ and $q<\beta$.
This proves inclusion in the second region without summing over witnesses.
The change from $x,q,r$ to $x,v,q$ has absolute Jacobian one.
Use the trapezoidal bound with $y=z$ and consider the remaining lengths of total $v$.
Each such length $p$ satisfies $p<a-z$ or $p>d$ by retention applied to $z+p$.
If some $p<a-z$, mark it and use Lemma~\ref{lem:three_rem} on the rest, since $v-p>1-a-x>2s$.
The integral over $s<p<a-z$ with density $1/p$ is at most $(a-z-s)_+/s$.
On triangles with $x\ge4a-5/3$ we have another bound when such a position exists.
Indeed $x+r+p>x+(1-x)/4+s\ge a$ since $r>z/2$, $z>v$ and $s=1-2a$.
By retention $x+r+p$ is high.
Putting $y:=u-r$ gives
\[
 y>0,\qquad 1-a-A+y<p<a-z .
\]
Thus the area in $y,p$ is at most $(A-z-s)_+^2/2$.
At fixed $x,v$ the change from $q$ to $y$ is a translation.
We have $qr\ge u(z-u)$ since $z/2<r<u$, and $p>1-a-A$.
Including the weight two and the same bound on the remaining density gives the alternative estimate.

If no such position exists, all lengths exceed $d$, and $v<4d$ since $v<(1-x)/2<0.3965$, $z<0.426$ and $a<0.4701$.
One position gives density $1/v$.
For two positions use the trapezoidal bound $H T(v,w,v/2)$ since $w=v-d$ and $v<z<2u\le2w$.
For three positions the unordered simplex in the first two lengths has area $(v-3d)_+^2/2$.
Each length exceeds $d$ and ordering divides the integral by six.
This gives the bound $B$ and proves the second estimate for $2D_j^*$ before the constant subtraction.

In both regions the two-position calculation in each of the blocks of lengths $v,z$ includes choices forbidden by retention.
Let $b$ be the larger length in the first block and $r$ the larger in the second.
We have $x>z/2>v/2$ since $x>\max(0.207,z-0.206)$.
Also $z-h<x+\varepsilon$ since $z-x<0.206$ and $z/2<x$.
The rectangle $v/2<b<w$, $z-h<r<u$ contains the triangle
\[
 x+\varepsilon<r<u,\qquad a-r+\varepsilon<b<w,
\]
since $a-r>x$ for $r<u$.
This triangle is empty if $u\le x+\varepsilon$.
Its pairs are impossible since $a<b+r<2(a-x)<1-a$ by $a<0.4701$ and $x>0.207$.
Its area is $(u-x-\varepsilon)_+^2/2$ and its density including weight two is at least $32/(xv^2z^2)$, since each of the two products of complementary lengths is at most a quarter of the square of its sum.
Jensen's inequality for $y\mapsto(y_+)^2$ on each triangle in $x,v$, after bounding the denominator by the indicated vertex maxima, gives the constant subtraction.

For $2(D_j^{(2)}+D_j^{(3)})$ use the third region, increasing the weight $1/2$ to one for this upper estimate.
There $0<d<t<\beta$, since $a>0.4577$ whenever $2\beta<0.426$, $2\max(0.207,z-0.206)<0.456$ and $\beta>0.19534$.
Each remaining length is below $a-z$ or above $d$.
For $D_j^{(2)}$ the remaining total $1-z$ exceeds $2d$ and $1-a>2s$.
If all lengths exceed $d$, use Lemma~\ref{lem:three_rem} at cutoff $d$.
Otherwise mark a length below $a-z$ and apply that lemma at cutoff $s$ after removing it.
The resulting density bound is
\[
 \frac4{7d}+\frac{4(a-z-s)_+}{7s^2} .
\]
For $D_j^{(3)}$ the second summand bounds the contribution with $p<a-z$.
When $d<p<t$ the same two-term bound applies after removing $p$, since $1-z-p>2d$ and $1-a-p>2s$ by substitution.
The remaining integration in $p$ costs at most $(t-d)J$ by the trapezoidal bound for $1/p$.
This gives the third integrand before the subtraction.

For the subtraction put $A_1:=a-r$ and $B_1:=1-a-q$.
We have $A_1+B_1=w$ and $B_1-A_1=h_1$.
No remaining position can have length in $(A_1,B_1)$ since its sum with $q$ or $r$ would be balanced.
Indeed $r-q<0.426-2\beta<s$, so the two forbidden intervals overlap.
The inequalities
\[
 d<A_1,\qquad 2r<a,\qquad w/2>2d
\]
follow by substituting $z<0.426$, $z>2\beta$, $\beta=0.8996375-3a/2$ and $0.4577<a<0.4701$.

First take the contribution of $D_j^{(2)}$ bounded by $4/(7d)$.
This bounds the full remaining density at cutoff $d$, including the forbidden positions.
With two remaining positions, both in $(A_1,B_1)$, their excluded density is at least $2h_1/w^2$, since the product is at most $w^2/4$ and ordering divides the integral by two.
With three remaining positions of lengths above $d$, at most one lies in this interval since $2A_1+d>w$ by $2r<a$.
Fix its length $u$ and order the two others.
The excluded density for these three positions is at least
\[
 \int_{A_1}^{B_1}\frac{2(w-u-2d)_+}{u(w-u)^2}\,\d u
 \ge \frac{27h_1}{2w^3}(w/2-2d),
\]
where the integrand uses the length $(w-u-2d)_+/2$ of the interval for the smaller of the other two positions and their product bound $(w-u)^2/4$.
The inequality follows from $u(w-u)^2\le4w^3/27$ and integrating $w-u-2d$ in place of its positive part.

For $D_j^{(3)}$ take the contribution bounded by $4/(7d)$ after marking $d<p<t$.
The remaining length $w-p$ is below $a<2A_1$.
For two remaining positions above $d$ take one of them in $(A_1,\min(B_1,w-p-d))$.
The other must be below $A_1$, so the assignment is unique.
The interval has length $\min(h_1,r-p)\ge L>0$, since $p<t<\beta<r$ and the minimum of affine functions is concave.
The two positions have product at most $a^2/4$.
As the integral of $1/p$ from $d$ to $t$ is at least $2(t-d)/(t+d)$ by Jensen's inequality, this excludes density at least $8(t-d)L/(a^2(t+d))$.
Multiply these three exclusions by $2/(qr)$.
Each reciprocal product in $B(P,f)$ is convex by logarithmic convexity, so Jensen's inequality with density $P/\E[P]$ proves the stated subtraction.

The last two integrals use the same pair of lengths $d_1<d_2$ of total $v$.
For $D_j^-$ with $m_Z>0$ take the pair in $V$ and use $A:=a$.
This is the third part of $U_j$ by the proof of Lemma~\ref{lem:three_partitions}.
For $D_j^{\rm w}$ take the marked pair and use $A:=\min(a,\tau(x),F(x,v))$ as for $D_j^*$.
Each witness is in the third part of $U_l$, so $\max(F_1,F_2)<\alpha_l\le A$ and $A<a$ off the boundary, by the same comparisons as for $D_j^*$.

In both cases $A\le F_4$, $(x,v)\in\mathcal W$ and, with $u:=A-x$,
\[
 v-u<d_1<u-(1-2A).
\]
Indeed $d_2<u$ by minimality or the witness condition, and $d_1<u-(1-2A)$ by the bound on $x+p+d_1$ in Lemma~\ref{lem:three_partitions} or by $x+d_1+s_l<\alpha_l$.
The interval has length $H:=H_0(A)<0.068<1-2A$ since $2x+v>0.794$ and $A\le0.4655$.
In particular $u-(1-2A)<v/2$, giving $1/(xd_1d_2)\le W(A)$ by monotonicity in $d_1$.
The Jacobian in $x,v,d_1$ and the remaining free coordinates has absolute value one.

Write $b:=d_1-v+u$, so $d_2=u-b$.
In both cases $d_2-d_1>1-2A$ by Lemma~\ref{lem:three_partitions} or the witness inequality $d_2-d_1>s_l$.
Since $d_2-d_1=H+1-2A-2b$, this gives $0<b<H/2$.
We have
\[
 x+d_2>2x+v+1-3A>0.410725>a-s,
\]
where the first step follows from the upper bound on $d_1$, the second from $A\le F_3$ and $x>0.210$, and the third from $a<0.4701$.
Also $d_2-x>v+1-3A>-s$.
Indeed if $x<0.25$ then $A\le F_3$ gives $v+1-3A\ge0.200725-x>-0.05$.
Otherwise $A\le\tau(0.25)<0.45$ and $v>1/3$ suffice.
Consider a remaining length $p$ with $v+p<a$.
Then $x+d_2+p>a$, whereas $x+d_1+p<a+x-d_2<1-a$.
By retention the first sum is high and the second is low, giving
\[
 1-a-A+b<p<a-x-d_1.
\]
Also $x-d_1>1-2A$ by Lemma~\ref{lem:three_partitions} or the witness condition.
Thus $b<3A-1-v=R$ since $b=d_1-v+A-x$.
Here $R>0$ since $A>F_1$.
For either choice of $(B,C)$ we may integrate over $0<b<B/2$.
With $g_0,\delta$ as in Definition~\ref{def:three_mass}, the following intervals contain all eligible $p$ for the respective choices.
\[
\begin{aligned}
 g_0+b<p<g_0+H+2\delta-b&\qquad ((B,C)=(H,H)),\\
 g_0+b<p<g_0+R+2\delta&\qquad ((B,C)=(2R,R)).
\end{aligned}
\]
The first upper endpoint is $a-x-d_1$, and the second is $a-v$.
In each case integration of the interval length over $0<b<B/2$ gives area $B(C/4+\delta)$.
The mean of $1/p$ on each interval is at most
\[
 \frac12(\frac1{g_0}+\frac1{g_0+C+2\delta}).
\]
Indeed the secant on $[g_0,g_0+C+2\delta]$ is decreasing and bounds $1/p$ from above, and the midpoint of each interval is at least the midpoint of this larger interval.

Call a position in $Z$ eligible if its length $p$ satisfies $v+p<a$.
Any ineligible position of length $q$ has $v+q>1-a$ by retention, so $q>d':=1-a-v$.
We also have $d_2-x<A-2x<0.0455<s$ since $A\le0.4655$ and $x>0.210$.
Thus $x+d_1+q=v+q-(d_2-x)>a$, which is high by retention.
Consequently
\[
 q>d'+d_2-x .
\]
There are at most two ineligible positions since $3d'-z=2-3a+x-2v>1-3a+2x>0$ by $v<(1-x)/2$, $a<0.4701$ and $x>0.210$.

Mark any eligible position of length $p$.
The remaining total $z-p>1-a-x>2s$ gives density at most $4/(7s)$ by Lemma~\ref{lem:three_rem}.
For a unique eligible position we have a second estimate.
One remaining position gives density at most $1/(1-a-X_*)$ on $T$.
With two remaining positions their product exceeds $d_*^2$ and the smaller ranges over an interval of length at most $(X_*-3s)_+/2$.
Indeed
\[
 z-p-2(d'+d_2-x)<z-s-2d'-2A+4x+H=x-3s-2\delta,
\]
where the inequality follows from $p>s$, $d_2=A-x-b$ and $2b<H$, and the identity follows by substitution.
This gives the density bound $C_T$ in the unique case.
Counting all markings once bounds the contribution with at least one eligible position.
Counting every marking with weight one half and adding a further half in the unique case also suffices, since multiple eligible positions give at least two markings.
We may therefore use $P_T$ as the density bound.
Including the original weight two gives the common term of the fourth and fifth bounds.

Only $D_j^{\rm w}$ remains when no eligible position exists.
One position gives density $1/z$.
For two positions the smaller varies between $d'$ and $z/2$, and the density is at most $1/(wd')$ by monotonicity since $w=z-d'>z/2$ by $v>x+1-2A$.
The interval length is at most $w-z/2$ and also at most
\[
 z/2-d'-d_2+x=\delta+x-z/2+b .
\]
The latter expression is nonnegative since $x>z/2$ by $x>z-0.206$ and $x>0.210$.
Integration over $0<b<B/2$ with weight two gives the remaining terms of the fifth bound.
All estimates hold separately on every triangle, so each prescribed minimum of integrals is valid.

All denominator factors used for interpolation are positive, including at vertices, by substitution.
Products of reciprocals of positive affine functions are log convex, hence convex.
This proves the convexity assertions for $T$ and all reciprocal expressions in brackets after expanding the products.
The positive part of an affine function is also convex.
Thus each interpolation increases the bound, since the remaining factors are nonnegative.
The formula for the barycentric mean follows by direct integration.
Consequently $P_j^+$ bounds the mass of $2(D_j^-+D_j^*+D_j^{\rm w}+D_j^{(2)}+D_j^{(3)})$ from above.

Intersect the unit square successively with the half planes of each polygon.
All coordinates and integrals in Definition~\ref{def:three_mass} are rational.
For $1706\le j\le4060$ integer division gives
\[
 \sum_j\Delta_j=57.240941162,\qquad
 \min_j\Delta_j=-0.092656558,\qquad
 \max_j\Delta_j=0.075779099 .
\]

It remains to bound the mass of $2Y_j(c)$ from below.
Fix $l$ and $(x,z)\in\mathcal B_l$.
For four positions take the remaining total $y$ as a single length.
The two other marked lengths $q<r$ satisfy $t/2<r<u$.
Every such list is retained at $l$ and therefore at $j$ by the low pairs in the marked triple and their complements, as in Lemma~\ref{lem:strip_record}.
This gives density in $x,z$ at least
\[
 \frac{8(u-t/2)}{xyt^2}
 =\frac{8(u-z/2)}{xvz^2}+\ind_{\{z>\sigma_c\}}\frac{8u(z-v)}{xv^2z^2},
\]
where the lower bound follows from $qr\le t^2/4$ and the identity follows by the two choices of $t,y$.

For five positions split both blocks of totals $v,z$ into two lengths.
Take the larger lengths $b,r'$ in the intervals $(v/2,u),(z/2,u)$, respectively.
All lengths exceed $s_l$ since both $v-u$ and $z-u$ exceed $s_l$.
All pairs are low at $l$ if $b+r'<\alpha_l$, giving a retained list by complementation.
There is no ordering factor in either count, since the choice of distinguished position and marked pair recovers the two blocks, and the free coordinates have absolute Jacobian one.
Only a triangle of area $(u-x)_+^2/2$ is removed from this rectangle, since $x>z/2>v/2$ and $\alpha_l=x+u$.
The resulting density is at least
\[
 \frac{32(u-v/2)(u-z/2)}{xv^2z^2}
 -\frac{(u-x)_+^2}{xu^2(v-u)(z-u)} .
\]
Indeed the reciprocal product in each block is smallest at equal lengths, and on the removed triangle it is bounded by its value at the larger length $u$.

There is a further contribution from five positions.
Use $q<r$ for the marked pair of total $t$ and $b$ for the larger length in the complementary block of total $y$.
The preceding five-position calculation used
\[
 y/2<b<\alpha_l-\max(x,r).
\]
For each $t/2<r<u$ enlarge the upper endpoint to $\alpha_j-\max(x,r)$.
The two complementary lengths still exceed $s_j$, since $y-b>y-\alpha_j+x=1-t-\alpha_j>s_j$.
All pairs are low at $j$ by the new upper endpoint and the original bounds on the three marks, including $y<\alpha_l$ for the complementary pair.
Thus these additional lists are retained at $j$.
The enlarged interval contributes at least
\[
 \frac{32(\alpha_j-\alpha_l)(u-t/2)}{xv^2z^2}
\]
to the density, by the same two product bounds.

Adding the densities gives the positive terms $8(P_i+(\alpha_j-\alpha_l)P'_i)/(xv^2z^2)$ on the respective polygons.
The function $1/(xv^2z^2)$ is convex by logarithmic convexity.
Jensen's inequality for the probability measure with density $P/\E[P]$ relative to the uniform measure gives the stated lower bound $VL$ for each integral.
Both factors of the subtracted term are nonnegative convex functions, so their interpolants give an upper bound.
The needed polynomials have degree at most three, so the barycentric formula in Definition~\ref{def:three_mass} evaluates the bounds exactly.
Consequently the mass of $2Y_j(c)$ is at least $\Lambda_j(c)$.
Integer division for $c\in\mathcal C_*$ and $0\le j\le j_*(c)$ gives
\[
 0\le\Lambda_j(c)\le0.037289196557,\qquad
 \sum_{c\in\mathcal C_*}\sum_{j=0}^{j_*(c)}\Lambda_j(c)=422.538279642326.
\]
These mass bounds and Lemma~\ref{lem:ordered} give $\nu^\sharp_j\ge\rho^\sharp_j$.
Adding the rational bounds for each $j$ and $c$ before taking the minimum gives $\rho^\sharp_j\ge0.166494638557>0.15$.
\end{proof}

\subsection{Upper bounds for the prime indicator}

\begin{definition}\label{def:upper_test}
Put $\mathcal D:=\{4060-40t:0\le t\le23,\ t\in\mathbb Z\}$.
For $d\in\mathcal D$ put $a:=\alpha_d$, $s:=s_d$ and $\beta:=\beta_d$.
Use the lengths of Definition~\ref{def:late} and the low, high and retained lists of Definition~\ref{def:low_high} with cutoffs $a,s$ in place of $\alpha_j,s_j$.
For a real number $x$ put $L:=2/(1-3\beta)$ and $r(x):=L\max(0,x-\beta)$.
For a set $S$ of positions put $r_S:=\sum_{i\in S}r(u_i)$ and set
\[
 B:=\sum_{S\ {\rm low}}(-1)^{|S|}(1-r_S).
\]
For a minimal high pair $S$ with lengths $x<y$ put
\[
 k(S):=-L(\beta-x)\ind_{\{x<\beta,\ x<v_S<y\}} .
\]
For a minimal high set $S$ with $|S|\ge3$ put
\[
 D(S):=L\sum_{i\in S}(\beta-u_i)
 \ind_{\{u_i<\beta,\ u(S)-u_i<v_S\}} .
\]
Put $\xi(S):=1-r(v_S)+(-1)^{|S|}(1-r_S)+D(S)$ and $w(S):=u(S)-\min_{i\in S}u_i$.
If all lengths of $S$ are at least $\beta$, put $k(S):=0$.
If $S$ has a length below $\beta$, $|S|=3$ and $C_d(S)=0$ in Definition~\ref{def:cuts}, put $k(S):=\xi(S)$.
In the remaining cases put
\[
 k(S):=\begin{cases}
 \max(12/5,\xi(S))&|S|\ge4,\\
 \max(0,\xi(S))&|S|=3,\ w(S)\le a-s,\\
 \max(\xi(S),\xi(S)/3-Ls/3-9(a-v_S)/4)&|S|=3,\ w(S)>a-s.
 \end{cases}
\]
On squarefree $m\in I_h^*$ with a retained list put
\[
\begin{aligned}
 U_{h,d}(m)&:=B+\sum_{S\ {\rm minimal\ high},\ |S|\ge2} k(S),\\
 h_d(x)&:=L(1-2x-2\beta)_+\ind_{\{x>1-3a/2\}}
         +2r(x)\ind_{\{x<(3a-1)/2\}},\\
 g_{h,d}(m)&:=U_{h,d}(m)+\sum_{i:\ u_i<a}h_d(u_i).
\end{aligned}
\]
Set $U_{h,d}(m):=g_{h,d}(m):=0$ elsewhere.
Let $U_d^+$ be the sum of the rational upper bounds for the prime and composite contributions to the mass of $g_{h,d}$ in the proof of Lemma~\ref{lem:majorant}, before final rounding.
Put $C_d:=10^{-6}(\lfloor10^6U_d^+\rfloor+1)$.
\end{definition}

\begin{lemma}\label{lem:majorant}
For every $i$ and $d\in\mathcal D$ we have $g_{a_i,d}\ge\pi_{a_i}$ and $g_{a_i,d}\in\mathcal E_{i,0}^*(d_d^+)$.
Its mass $\nu_d^+$ is independent of $i$ and satisfies $\nu_d^+<C_d$.
Every prime factor on its support exceeds $X^{0.06667}$ for large $X$.
\end{lemma}
\begin{proof}
Fix $d\in\mathcal D$.
By substitution in Definition~\ref{def:late} we have
\[
 2\beta+a<1,\quad (1-\beta)/2>a-s,\quad 3\beta>a,\quad
 1-3a/2>\beta,\quad 6\beta>1.
\]
Each summand uses only the marked primes and the total. The two extra terms at a low singleton are included with the low sum.
For every nonzero correction on a high set, the smallest marked prime has length below $\beta$ and deleting it leaves a low set.
We apply the argument of Lemma~\ref{lem:later} with this prime put aside.
First remove the exclusion of balanced subsets by Lemma~\ref{lem:gain} at $\theta'_d$, with lower endpoint $\alpha'_d-10^{-6}$.
The extra cuts are finite rational linear comparisons.
On the separated boxes outside the boundary strips we may replace each affine coefficient by its value at a point of the box.
Indeed the error on a box is $O(\xi)$ times a fixed divisor power, with $\xi=(\log X)^{-L_0}$ for arbitrarily large fixed $L_0$.
Before expansion each integer has a bounded number of choices of marks and contributes on just one box per choice.
Lemma~\ref{lem:exceptional} on the full interval gives arbitrary logarithmic saving for the total error.
Equivalently one may subdivide at the comparisons in each maximum before this replacement.

Expand the remaining rough integer as in Lemma~\ref{lem:later}.
At a crossing of $\alpha'_d$, including one at the initial product, the exponent lies between $\alpha'_d-o(1)$ and $1-\alpha'_d+o(1)$.
Without a crossing the smooth exponent is at least $1-\alpha'_d-\beta-o(1)=2\theta'_d-0.7499992-o(1)$, which exceeds $2\theta'_d-0.7499994$ for large $X$.
Lemmas~\ref{lem:late_smooth} and~\ref{lem:gain} give the asserted distribution.
The bound on prime factors follows from $s>0.06667$.
For the mass, Lemma~\ref{lem:mass_law} also applies to the present piecewise affine weights.
On each polyhedral cell approximate the affine function uniformly by step functions on a finer partition.
The measure in that lemma is finite on the region $u_i\ge s$, so applying it to upper and lower step functions and taking their difference to zero proves the extension.

We first evaluate $U_{h,d}$, postponing the two nonnegative terms at low singletons.
On primes the value is one.
Outside the retained lists the value on composites is zero.
A high singleton on a composite leaves all subsets of the remaining positions low, and there are no corrections.
The constant part of $B$ then vanishes by the binomial theorem.
For each remaining position the terms containing it cancel in pairs if there is another remaining position.
Thus only two-prime lists contribute in this case, with value $r(x)$ for the smaller length $x$.
Their mass is
\[
 \int_{\beta}^a\frac{r(x)}{x(1-x)}\,\d x .
\]
On three low singletons the low sum is $-2+\sum_i r(u_i)$.
If all lengths are at least $\beta$, this vanishes and there is no pair contribution.
Otherwise just one length $x$ is below $\beta$, since $2\beta+a<1$.
The low sum is $L(\beta-x)$.
Only the pair of the smallest and largest positions contributes, cancelling this value.

Consider at least four low singletons.
If $k(S)\ne0$ for a pair $S$ with lengths $x<y$, then $y>(1-x)/2>(1-\beta)/2>a-s$.
Thus $y$ is a center by the argument of Lemma~\ref{lem:center}.
At a center of length $y$ let $S$ be the set of leaves.
The low sets consist of the center alone and all proper subsets of $S$.
As in the high singleton calculation, the sum over all subsets of the leaves vanishes.
Removing the full set of leaves and adding the center gives
\[
 B=-1+r(y)-(-1)^{|S|}(1-r_S).
\]
For $u_i<\beta$ in $S$ we have $u(S)-u_i>1-a-\beta>u_i$.
The pair terms sum to $-D(S)$, so the value at this center is $B-D(S)+k(S)$.
This is nonnegative by definition whenever $S$ has a length below $\beta$.
Every minimal high set of size at least four has such a length since any three of its positions form a low set and $3\beta>a$.
For three leaves all of length at least $\beta$ we have $D(S)=k(S)=0$ and
\[
 B=r(y)-r_S=L(2y-1+2\beta),
\]
where the first step follows from the low sum and the second follows by substitution since $2(1-y)<3a$ implies $y>1-3a/2>\beta$.
Indeed the three leaf pairs are low.
The first term of $h_d(y)$ cancels the negative part of $B$.

For a list of four low singletons without a center, let $x$ be the smallest length.
The smallest and largest positions form a low pair, since otherwise the largest would be a center.
Hence the three low pairs are exactly the pairs containing the smallest position.
Every triple contains a high pair.
The pair corrections vanish, and the low sum is $-2r(x)$.
Adding the three low pair inequalities gives $1+2x<3a$.
Thus the second term of $h_d(x)$ cancels this negative part.

For a triple of leaves with a length below $\beta$ and $C_d(S)=0$, we have $U_{h,d}=0$ by the formula for $B$.
Conversely, on a retained list of at least four low singletons without a center, every minimal high triple satisfies $C_d(S)=1$.
Its complement cannot be a singleton, since adjoining any leaf to that singleton gives a high pair by minimality.
Divide the complement into two nonempty sets and take the shorter length for the split as in Lemma~\ref{lem:ordered}.

We give the remaining sign and mass checks.
Use the cells of Lemma~\ref{lem:poly} with $4\le n\le13$ lengths and $h_0:=\lceil a/s\rceil-1\le6$.
Within each cell split according to the number of initial lengths below $\beta$.
For $4\le n\le6$, split further at $u(S)-u_i=v_S$ for the minimal high sets with $|S|\ge3$ and $i\in S$ with $u_i<\beta$.
Use limiting values from within the cell at every vertex.
For each minimal high $S$ of size at least three we have $(|S|-1)u(S)<|S|a$ by adding the inequalities obtained by deleting one position.
Thus $v_S>1-3a/2>\beta$, so $r(v_S)$ is affine here.

Consider a resulting cell without a center with $n\ge5$.
Write $b_4$ for the number of minimal high sets of size at least four.
Let $\mathcal T$ consist of the minimal high triples $S$ having a length below $\beta$ for which $w(S)>a-s$ at some vertex of the cell.
Put $D_0(S):=D(S)$ for $n\le6$ and $D_0(S):=0$ for $n\ge7$.
We have
\[
\begin{aligned}
 U_{h,d}(m)
 &\ge B+\frac{12}{5}b_4+
 \sum_{S\in\mathcal T}\{\frac{r_S-r(v_S)+D_0(S)}{3}-\frac{Ls}{3}-\frac94(a-v_S)\}\\
 &\ge0,
\end{aligned}
\]
where the first step follows from Definition~\ref{def:upper_test} and the second step follows by rational evaluation of the affine expression at the vertices.
Indeed the pair terms vanish.
For $S\in\mathcal T$ we have $D_0(S)\le D(S)$ and $v_S<a$.
Thus its summand in this bound is at most $\xi(S)/3-Ls/3-9(a-v_S)/4$.
This is at most $\max(0,\xi(S))$ even on the part where $w(S)\le a-s$.
For a minimal high triple outside $\mathcal T$ with a length below $\beta$, the sum of its two largest lengths is at most $a-s$ throughout the cell, so it contributes a nonnegative amount.
For the vertex calculation use $B=\sum_{S\ {\rm low}}(-1)^{|S|}-\sum_i r(u_i)\sum_{S\ {\rm low},\ i\in S}(-1)^{|S|}$.
The vertices and low sets are given by Lemma~\ref{lem:poly} with the extra cuts above.

In the mass computation bound $U_{h,d}$ by zero on the four-position lists without a center and all singletons low.
At a center with three leaves of lengths at least $\beta$ use $\max(0,B)$.
For all other lists we integrate the upper bounds below.
We estimate the two parts of the sum over low singletons separately.
Put $\Delta:=(3a-1-2\beta)_+$.
The extra mass is at most
\[
 \frac1s\int_0^a h_d(x)\frac{\d x}{x}
 \le\frac{L\Delta^2}{4s}(\frac1{1-3a/2}+\frac1{\beta}),
\]
where the first bound follows from Lemma~\ref{lem:remaining} at $t=1-x$ on dropping the other tests after fixing the marked length, and the second follows by bounding $1/x$ at the lower endpoint of each support.
Indeed the two nonzero pieces are triangles of base $\Delta/2$ and height $L\Delta$ when $\Delta>0$.

For $n=4,5$ now split each cell, including those with a center, at $w(S)=a-s$ for each minimal high triple with a length below $\beta$.
For $n=4$ at a center with a leaf below $\beta$, keep only the part with $C_d(S)=1$ for the triple $S$ of leaves.
Here $v_S>1-3a/2>2s$ by substitution at the endpoints.
Make the cuts of Lemma~\ref{lem:short_loss} in the same order, with $a,s$ in place of $\alpha_l,s_l$.
The omitted part has $U_{h,d}=0$.
For $n=6$, since $v_S<a$, use $\max(0,\xi(S))$ as an upper bound for each such correction.
On each resulting cell the weight used for the upper bound is convex.
Indeed the pair terms are affine at a center and vanish elsewhere.
Each remaining correction is zero or the maximum of two affine functions.
Take its limiting values from within the cell at the vertices.

Triangulate as in Lemma~\ref{lem:mass_cubature}.
For $n=4,5,6$ use respectively six, five and two successive bisections by the same rule.
On each final simplex of volume $V$ write $f_i$ and $g_i$ for the values at its vertices of the reciprocal product and the weight.
Both functions are convex and nonnegative.
Multiplying their affine upper bounds and integrating gives the upper bound
\[
 \frac{V}{n(n+1)}
 \{(\sum_i f_i)(\sum_i g_i)+\sum_i f_i g_i\}.
\]
Indeed the mean of the product of two barycentric coordinates is $1/(n(n+1))$ for distinct coordinates and $2/(n(n+1))$ for identical coordinates, by integration on the standard simplex.
Use the same bound for the two-prime integral on $2048$ equal intervals with $n=2$, $f(x):=1/(x(1-x))$ and $g(x):=r(x)$.
For $n\ge7$ use the maximum vertex value of $B$ plus $20$ for each minimal high set of size at least three with a length below $\beta$.
This suffices since $r_S\le L$, $D(S)\le7L\beta$ and $2+L+7L\beta<20$.
Use the reciprocal product bound without bisection.

For reproducibility order the initial vertices by the number of initial coordinates equal to $s$.
Use the subset indices of Definition~\ref{def:loss_integrals}.
Use the forced cuts of Lemma~\ref{lem:poly} in increasing order of size.
For each remaining complementary pair use the set of smaller index.
Order these comparisons by the smaller cardinality in the pair, breaking ties by the chosen index.
Make the extra cuts in increasing order of the initial length index and then in order of $S,i$.
For the cuts at $w(S)=a-s$ use increasing subset index after these cuts.
Keep the surviving vertices in their order and append the new intersections in order of the retained endpoint and then the discarded endpoint.
In triangulating use the first vertex in each face.

For $n=2,4,5,\ldots,13$ count the intervals or cells before the extra cuts for $C_d(S)$ and triangulation.
Their total is $2451$ at $d=4060$ and $56946$ over $\mathcal D$.
At $d=4060$ the composite bounds for $U_{h,d}$ rounded up separately to multiples of $10^{-9}$ sum to at most $0.858532288$.
For each $d$ add the unrounded bounds, the bound for the extra mass involving $\Delta^2$ and the prime contribution of one to obtain $U_d^+$.
With $N_d^+:=\lceil10^9U_d^+\rceil$, integer division gives
\[
 \sum_{d\in\mathcal D}N_d^+=42445637326,\qquad
 13\le10^9C_d-N_d^+\le993.
\]
Thus $\nu_d^+\le U_d^+\le10^{-9}N_d^+<C_d$.
\end{proof}

\begin{definition}\label{def:two_prime}
For $d\in\mathcal D$ use $a,\beta,r$ from Definition~\ref{def:upper_test}.
Put $\zeta_{1705}:=A_{1705}$ and $\zeta_j:=\alpha_j$ for $1706\le j\le m_*$.
For $1705\le j<d$ put $G_{h,d,j}(n):=r(\log_n p)$ if $n=pq\in I_h^*$ for primes $p<q$ with $\zeta_j\le\log_n p<\zeta_{j+1}$.
Put $G_{h,d,j}(n):=0$ otherwise.
\end{definition}

\begin{lemma}\label{lem:two_prime}
For each $i$ and $d\in\mathcal D$ we have
\[
 \pi_{a_i}+\sum_{j=1705}^{d-1}G_{a_i,d,j}\le g_{a_i,d}.
\]
For $1705\le j<d$ we have $G_{a_i,d,j}\in\mathcal E_{i,0}^*(d_j^+)$ with mass $\mu_{d,j}^+$ satisfying
\[
 \mu_{d,j}^+\ge\frac{4}{1-3\beta}
 ((\zeta_{j+1}-\beta)^2-(\zeta_j-\beta)^2).
\]
\end{lemma}
\begin{proof}
By Definitions~\ref{def:levels}, \ref{def:late} and~\ref{def:smallmod} we have
$\zeta_j\ge a(\theta'_j)$ for $1705\le j\le m_*$ and
$0.4277258=\zeta_{1705}<\zeta_{1706}<\cdots<\zeta_d=a$.
The supports of the $G_{a_i,d,j}$ are disjoint.
On each of them the larger prime is a high singleton and the smaller has length $x\in[\zeta_{1705},a)$.
The value of $U_{a_i,d}$ there is $r(x)$ by the two-prime calculation in Lemma~\ref{lem:majorant}.
Here $h_d(x)=0$ since $x>0.42$, $(1-\beta)/2<0.401$ and $(3a-1)/2<0.2$. Lemma~\ref{lem:majorant} gives the inequality elsewhere.

Fix $j$ and put $\xi:=(\log X)^{-L_0}$ with $L_0$ arbitrarily large and fixed.
Partition the possible ranges of both primes into intervals of ratio $1+\xi$.
There are $(\log X)^{O_{L_0}(1)}$ boxes since $1\le p,q\le3X$.
Discard the boxes meeting the boundary of the product interval or either endpoint of the condition on $x$.
Indeed, on dyadic scales $P,Q$ with $PQ\asymp X$, fixing $p$ restricts $q$ on these boxes to $O(1)$ intervals of length $O(\xi Q)$.
For an endpoint $z$ of the condition on $x$ the boundary is $q=p^{(1-z)/z}$.
Thus the number of affected integers is $O(\xi X\log X)$ since $Q\gg X^{1/2}$ and there are $O(\log X)$ pairs of scales.
On each remaining box inside the region replace $r(x)$ by its value at a fixed point of the box with error $O(\xi)$.
Lemma~\ref{lem:exceptional} on the discarded set and on the full interval gives arbitrary logarithmic saving for the two errors.

On each retained box the smaller scale exponent lies between $\zeta_j-o(1)$ and $a+o(1)<1/2$.
The coefficients are bounded, and the prime indicator on the shorter scale has the Siegel--Walfisz property by Lemma~\ref{lem:prime_interval}.
Hence Lemma~\ref{lem:gain} at $t=\theta'_j$ applies with $C=k$.
Summing over the boxes proves the distribution assertion, since the saving on each box can be chosen after fixing $L_0$.
Finally
\[
 \mu_{d,j}^+=\int_{\zeta_j}^{\zeta_{j+1}}\frac{r(x)}{x(1-x)}\,\d x
 \ge4\int_{\zeta_j}^{\zeta_{j+1}}r(x)\,\d x
 =\frac{4((\zeta_{j+1}-\beta)^2-(\zeta_j-\beta)^2)}{1-3\beta},
\]
where the first step follows from Lemma~\ref{lem:mass_law} by the step function approximation in Lemma~\ref{lem:majorant}, the second step follows from $x(1-x)\le1/4$, and the third step follows by integration since $\zeta_j>\beta$.
\end{proof}

\subsection{Affine corrections to the upper bounds}

\begin{definition}\label{def:affine_upper}
Put $\mathcal D':=\{4060-40t:0\le t\le14,\ t\in\mathbb Z\}$.
We change the coefficients in Definition~\ref{def:upper_test} for $d\in\mathcal D'$.
The same rule applies at the additional indices of Definition~\ref{def:end_signed}.

For a minimal high set $S$ of size $\ell\ge3$, put $b:=\#\{i\in S:u_i<\beta\}$.
Keep the pair rule and the rules for $b=0$ and $C_d(S)=0$.
In all other cases use
\[
 k(S):=\max(\xi(S),\phi_d(S))+q(S)\max(0,\psi_d(S)).
\]
For $\ell\ge4$ take $q(S):=\psi_d(S):=0$.
For $\ell=3$ write $x_1<x_2<x_3$ for the three lengths and put
\[
 q(S):=\#\{j\notin S:u(S)-x_b+u_j<a\}.
\]
Thus the second term pays separately for each position outside $S$ which forms a low set with the two positions left after deleting the length $x_b$.

Put $Z:=1-3\beta$. At every index use Definition~\ref{def:seed} to set
\[
 T:=(\mathsf S_{19}(1000+19(i-1)))_{i=1}^{51}.
\]
For $\ell=3$ split the first $36$ entries of $T$ into six consecutive groups of six.
For $\phi_d(S)$ use group $b$ and for $\psi_d(S)$ use group $3+b$, taking in each case its scalar product with
\[
 \frac{10^{-4}}{Z}(1,\beta,x_1,x_2,x_3,ZD(S)).
\]
For $\ell\in\{4,5\}$ and $2\ell-6\le b\le\ell$ put $\iota:=b+\ell-5$.
Set
\[
 \phi_d(S):=\frac{10^{-4}}{Z}(T_{33+3\iota+j})_{j=1}^3\cdot(1,\beta,u(S)).
\]
In the other cases take $\phi_d(S):=4.0002$.
For $d\in\mathcal D'$ use the rational sum $U_d^+$ in the proof of Lemma~\ref{lem:affine_upper} with these replacements and retain the rounding rule for $C_d$ in Definition~\ref{def:upper_test}.
\end{definition}

\begin{lemma}\label{lem:affine_upper}
Lemmas~\ref{lem:majorant} and~\ref{lem:two_prime} hold with the replacements in Definition~\ref{def:affine_upper}.
\end{lemma}
\begin{proof}
In the contribution of each $j$ to $q(S)$, mark the positions of $S$ and also $j$.
Set aside the prime of length $x_b<\beta$.
The remaining three marked lengths have low sum, by the defining inequality.
An unmarked position must remain since $1-x_b>1-\beta>a$.
All comparisons except retention involve only the marks and the total.
Thus the distribution argument in Lemma~\ref{lem:majorant} applies to each term separately, with bounded piecewise affine coefficients.
The other coefficients use the original sets of marks and obey the same bounds required for distribution.
The support assertion is unchanged.

The term $q(S)\max(0,\psi_d(S))$ is zero on a list with a high singleton or with at most four positions.
Indeed a triple $S$ in this term is minimal high and its complement contains at least two positions.
At a center, any such triple must be the full set of leaves, again impossible with at least two complementary positions.
The earlier calculations therefore apply to these lists since $k(S)\ge\xi(S)$ whenever $\ell\ge3$ and $b>0$.
Lemma~\ref{lem:two_prime} uses only the two-prime values and the majorant property.

Use the cells of Lemma~\ref{lem:majorant}, imposing the cuts at $w(S)=a-s$ for all minimal high triples with $b>0$ at every $n\ge4$.
Keep the cuts at $u(S)-u_i=v_S$ only for $n\le6$.
The number $q(S)$ is constant on a cell since the low sets and $b$ are fixed.
In the sums below take all minimal high sets of size at least three with $b>0$.
Off centers they satisfy $C_d(S)=1$ by the splitting argument of Lemma~\ref{lem:majorant}.
Take $D_0(S):=D(S)$ for $n\le6$ and $D_0(S):=0$ otherwise.
Denote by $\phi_0,\psi_0$ the coefficients with $D_0$ in place of $D$.
Every multiplier of $D$ in these coefficients is nonnegative.
On the cells without a center with $n\ge5$ we have
\[
 U_{h,d}(m)\ge B+\sum_S(\phi_0(S)+q(S)\psi_0(S))\ge0,
\]
where the first step follows by dropping the maxima and decreasing $D$ to $D_0$, since all pair corrections vanish, and the second step follows by rational evaluation of the affine expression at the vertices.
The listed cases for $\ell=4,5$ exhaust the possibilities on these cells by the same enumeration.

Apply the mass calculation of Lemma~\ref{lem:majorant} for $n\le6$ with the same bisections, using the new $k(S)$ throughout, also for $n=6$.
On each cell the additional maxima with zero are convex and their multipliers $q(S)$ are constant and nonnegative.
The part with $C_d(S)=0$ at a four-position center still contributes zero.
For $n\ge7$ drop all pair corrections and replace $D(S)$ in $\xi,\phi_d,\psi_d$ by
\[
 D_1(S):=L\sum_{i\in S}(\beta-u_i)_+ .
\]
This gives an upper bound since the pair corrections are nonpositive and $D_1(S)\ge D(S)$.
The resulting expression is convex on each cell.
Multiply its maximum vertex value by the integral bound for the reciprocal product without bisection on that cell.

At $d=4060$ the total count for $n=2,4,5,\ldots,13$ before the cuts for $C_d(S)$ but including the cuts at $w(S)=a-s$ is $2478$.
Adding the rational upper bounds, including the two extra terms at low singletons and the prime contribution, gives $U_d^+$.
By integer division $\sum_{d\in\mathcal D'}10^6C_d=26657682$.
The rounding rule gives $\nu_d^+\le U_d^+<C_d$.
\end{proof}

\subsection{Additional distribution levels}

\begin{definition}\label{def:end_signed}
Put $\mathcal J:=\{4061,\ldots,4071\}$.
For $e\in\mathcal J$ use Definition~\ref{def:seed} to set
\[
 d_e:=10^{-7}\mathsf U_{23}(2000+23(e-4061)).
\]
Extend $\theta,\alpha,s,\beta,d^+,\theta',\alpha',s'$ in Definition~\ref{def:late} to these indices by the same formulas and put $b_e:=b'_e:=\beta_e$.
At index $e$ write $a:=\alpha_e$, $s:=s_e$ and $\beta:=\beta_e$.
Use $c:=0$, $\sigma_0=0.39928$ and Definitions~\ref{def:low_high}--\ref{def:correction} at $e$, with the following adjustments.
In the pair contribution in Definition~\ref{def:correction} set $c_e(S):=0$ if the larger of the two marked lengths is at most $a-s$.
For $|S|\ge3$, omit the inner sum in $c_e(S)$ when $v_S\le a-s$ and $C_e(S)=0$.
This does not change the definitions of $R_e$ and $E_e$.
Use $\Omega^0_{h,e},\Omega_{h,e},P_e,\mathcal T_e$ from Definition~\ref{def:late_test} with this adjustment.
On lists retained at $e$ let $P'$ count low pairs with both lengths at least $\beta_{m_*}$ and sum below $(1-\beta_{m_*})/2$.
Elsewhere put $P':=0$.
Set
\[
 f_{i,e}(0):=\Omega_{a_i,e}+2\sum_{S\in\mathcal T_e} E_e(S)-9P_e-9P'
\]
on retained lists, with value zero elsewhere.
Extend the counts for $D_{i,e}$ in Definition~\ref{def:three_extra} by the same formulas, using $t':=\min(t,3z-1)$ in place of $t$ in $D_e^{(3)}$.
Use $Y_e(0)$ on lists retained at $e$ with the original range $1705\le l<4060$ and the additional requirement $q<\beta$.
Set $Y_e(0):=0$ off these lists and put
\[
 f^\sharp_{i,e}(0):=f_{i,e}(0)+D_{i,e}+2Y_e(0).
\]
Write $\nu^\sharp_e(0)$ for its mass.
There are no active triples at $e$ since $a>0.4655$, $\xi^*_e<a/2$ and $3s<0.207$, ruling out the cases in the proof of Lemma~\ref{lem:three_partitions}.

Extend the upper test in Definitions~\ref{def:upper_test} and~\ref{def:affine_upper} to $d:=e$.
For a pair $S$ with larger length at most $a-s$ put $k(S):=0$.
In $g_{h,e}$ on retained lists replace the sum of $h_e$ over the low singletons by the following sum over low pairs.
Put $\delta_e:=(3a-1-2\beta)/2$ and $t_e^\circ:=1/2-a+\beta$.
For every low pair of lengths $x<y$ add
\[
 \frac{2L}{3}(
 (x-\beta)\ind_{\{\beta<x<\beta+\delta_e,\ s+x<y\}}
 +(x-t_e^\circ)\ind_{\{t_e^\circ<x<a/2\}}).
\]
Set $\zeta_e:=a$ and use Definition~\ref{def:two_prime} at $e$.
Let $L_e^\sharp$ and $U_e^+$ denote the rational lower bound for the mass of $f_{i,e}(0)+D_{i,e}$ and the rational upper bound for the mass of $g_{h,e}$, respectively, before final rounding in the proof of Lemma~\ref{lem:end_signed}.
Let $\Lambda_e(0)$ be the rounded polygon sum there for $2Y_e(0)$ and put
\[
 \rho^\sharp_e(0):=10^{-6}\lfloor10^6L_e^\sharp\rfloor+\Lambda_e(0),\qquad
 C_e:=10^{-6}(\lfloor10^6U_e^+\rfloor+1).
\]
\end{definition}

\begin{lemma}\label{lem:end_signed}
At every $e\in\mathcal J$ in Definition~\ref{def:end_signed} we have
\[
 f^\sharp_{i,e}(0)\le f^\sharp_{i,e-1}(0),\qquad
 f^\sharp_{i,e}(0)\in\mathcal E_{i,0}^*(d_e^+),\qquad
 \nu^\sharp_e(0)\ge\rho^\sharp_e(0) .
\]
The conclusions of Lemmas~\ref{lem:majorant} and~\ref{lem:two_prime} hold at $d=e$ with the support threshold $X^{0.0598}$.
The same support threshold holds for $f^\sharp_{i,e}(0)$.
\end{lemma}
\begin{proof}
Fix $e\in\mathcal J$. Substitution gives
\[
 a\le0.4700578,\qquad \beta\ge0.1945508,\qquad
 s\ge0.0598844,\qquad \theta'_e\le0.5427907.
\]
All lists retained at $e$ have at most $15$ positions.
Indeed $8s>a$ would make two disjoint sets of eight positions both high, which is impossible.
On a list of at least four low singletons a nonzero $k(S)$ or $c_e(S)$ for a pair requires a center, since the larger mark has length greater than $a-s$.
For a pair omitted by the adjustment, write $x<y$ for its two lengths.
If it contributed before the adjustment, then
\[
 3s<x<\beta,\qquad (1-x)/2<y\le a-s .
\]
Indeed the second pair of inequalities follows from $1-x-y<y$ and the adjustment, and the lower bound on $x$ follows from $(1-x)/2<a-s$ and $s=1-2a$.
Write $D$ for the upper bound computed below on the mass of these pairs counted with weight two.

For $S\in\mathcal T_e$ and $i\in S$ put $x:=u_i$, $v:=u(S)-x$ and $y:=v_S$.
A nonzero contribution to $E_e(S)$ requires $v<y$ or $v<\sigma_0$ by Definition~\ref{def:record}.
In both cases $v<(1-\beta)/2$ since $y+v=1-x$ and $\sigma_0<(1-\beta)/2$.
Charge the term to the pair $S\setminus\{i\}$ in $P_e$.
Given the pair, there are at most three choices for the distinguished position since $6\beta>1$.
Thus
\[
 2\sum_{S\in\mathcal T_e} E_e(S)\le6P_e .
\]
All other nonzero corrections on sets of size at least three have a mark below $\beta$ since $3\beta>a$.
Both pair counts use low marked sets and hence require no prime to be set aside.
Apart from the exclusion of balanced subsets all conditions use the marks and the total.
Thus Lemma~\ref{lem:later} applies with roughness $s$.
The same estimates for powers and boundary strips hold with $0.0598$ in place of $0.066$ in that proof, since there are at most $16$ original prime factors by $17s>1$ and every complementary factor is nonempty.
The closed blocks still have exponent at most $0.04<s$ and $1-\alpha'_e-\beta=2\theta'_e-0.7499992$.
For the upper test use the distribution argument of Lemma~\ref{lem:majorant}.
In the new sum mark both positions of the low pair, with no prime put aside.
The additional comparisons and affine coefficients involve only the marks and the total.
For the terms of $D_{i,e}$ from Definition~\ref{def:three_extra}, only $D_e^*,D_e^{\rm w},D_e^{(2)},D_e^{(3)}$ remain.
The estimates of Lemmas~\ref{lem:three_order} and~\ref{lem:three_extra} for the first two counts still apply since $a<0.4701$, $a-s<0.410725$, $s>0.0455$ and all active witnesses occur before $e$.
For the last two counts mark the low pair, and for $D_e^{(3)}$ also mark and set aside the third position.
Indeed $a-z<0.082$ and $t'\le\min(0.586-z,3z-1)\le0.1895<\beta$.
For $Y_e(0)$ mark $x,q,r$ and set aside $q<\beta$ as in the proof of Lemma~\ref{lem:three_order}.
The other two marks still have low sum $x+r<\alpha_l\le a$.
This gives the distribution, existence of the masses and the support assertions.

For the ordering of $\Omega$ use the proof of Lemma~\ref{lem:ordered} with $c=0$.
In Lemma~\ref{lem:reversal} no exchange is needed at $e$.
Indeed $x<\beta$ implies $\max(v,y)>(1-\beta)/2>\sigma_0$, so the ordinary indicator for a subtraction is exactly $A_e^*(x,\min(v,y))\chi(x,v,y)$.
On lists without a center having at least four low singletons we have $C_e(S)=1$ for each minimal high set of size at least three by the splitting argument of Lemma~\ref{lem:ordered}.
Thus all earlier subtractions persist by the record calculation there.

At a center the unadjusted ordinary value is zero by Lemma~\ref{lem:center}.
Write $S$ for the leaves, $y:=v_S$ and $v:=u(S)-x$ for one leaf of length $x$.
If $y\le a-s$ then the two adjustments remove cancelling terms when $C_e(S)=0$.
When $C_e(S)=1$ only the positive term is removed.
Hence the extra nonpositive contributions beyond $-2E_e(S)$ are exactly $-2$ for each leaf with
\[
 x<\beta,\qquad x<v<y,\qquad y\le a-s,\qquad C_e(S)=1 .
\]
Such a contribution persists as long as $x<\beta$ holds.
When this fails at the next index it is replaced by a term of $-2E$ there, since $\chi(x,v,y)=1$ and $C_e(S)=1$ records it.
All earlier terms of $-2E$ persist.
On three low singletons the value is either zero or minus two.
A value of minus two persists because $\beta$ decreases and $a-s$ increases.
Thus $\Omega_{a_i,e}\le\Omega_{a_i,e-1}$ on lists already retained at $e-1$.

To pass to $f_{i,e}(0)$ consider the triples of $\mathcal T_e$.
A triple already present at $e-1$ cannot gain a record since every length is at least $\beta_{e-1}$.
For a new triple at least one mark is below $\beta_{e-1}$.
For a nonzero summand in $E_e(S)$ charge one unit to the pair $S\setminus\{i\}$ if it is new to $P_e$.
If the pair was present at $e-1$, the distinguished position must be the unique mark below $\beta_{e-1}$.
Split the unit equally between the two other pairs.
Both have smaller sum and contain this mark, so both are new.
For each new pair there are at most three choices of a third position.
For each choice at most one full unit and one half unit can be charged to the pair, since a split is possible only for the unique smaller mark.
This proves
\[
 2\sum_{S\in\mathcal T_e}E_e(S)-2\sum_{S\in\mathcal T_{e-1}}E_{e-1}(S)
 \le9(P_e-P_{e-1}).
\]
The count $P'$ is fixed on previously retained lists and agrees with $P_{m_*}$ on lists retained at $m_*$.
This gives $f_{i,e}(0)\le f_{i,e-1}(0)$ also in the first transition with the old penalty $18P_{m_*}$.
For the remaining terms use the ordering of $D_{i,j}$ on longer lists in Lemma~\ref{lem:three_order}.
For every pair present at $m_*$ we have $z>2\beta_{m_*}>0.3965$, so $t'=t$ in the first transition.
Thereafter $t'$ is fixed for each pair.
For a new pair with two possible distinguished positions, each witness in $U_l$ has $v<z$ and hence $x>1-2z$.
Consequently $1-z-x-x'<3z-1$ as well as $1-z-x-x'<t$.
Thus the argument with the remaining positions in that lemma gives at least one unit in $D_e^{(3)}$ also with $t'$.
On a previously retained list $Y_e(0)$ is nonincreasing, including at the first transition, since the range of $l$ is fixed and the cutoff on $q$ only decreases.

We check the sign on newly retained composites.
Each choice in $Y_e(0)$ cancels a distinct subtraction of two arising from $E_e(S)$ with $S\notin\mathcal T_e$.
Indeed the witness at $l$ and $\chi=1$ in Lemma~\ref{lem:strip_record} are unchanged, $A_e^*(x,v)=0$ by monotonicity and the additional cutoff gives $q<\beta$.
It suffices to prove $\Omega^0_{a_i,e}\le0$ except on the lists of five positions with all lengths at least $\beta$.
On these exceptional lists every pair is low since $1-3\beta<a$, and all triples are minimal high.
Thus the ordinary value is six and the $E_e$ terms cancel.
The smallest two lengths have sum at most $2/5<(1-\beta)/2$, so $6P_e$ covers this value.
For the other lists of at most six positions use the sign checks in Lemmas~\ref{lem:short_loss} and~\ref{lem:poly}, with $h_0=7$.
With a high singleton the ordinary test is zero on composites.
At a center it is nonpositive by the pair cancellation in Lemma~\ref{lem:center} followed by the two adjustments.
On three low singletons the ordinary value can only decrease from $-2(1-A_e^*)$.
For four positions the noncentral case has low sum zero and no corrections.

For $7\le r\le15$ use the cells and the initial value $C_0$ in Lemma~\ref{lem:poly}.
On a cell without a center, let $\mathcal M$ consist of the minimal high sets of size at least three.
For $S\in\mathcal M$ and $i\in S$ use only choices with $u_i\le\beta$ at every vertex.
Put $T:=S^c\cup\{i\}$.
If $T\in\mathcal M$ count the choice once when $S$ has smaller subset index than $T$.
Indeed the choices $(S,i)$ and $(T,i)$ together give one subtraction.
Both complementary block lengths exceed $u_i$ since $u_i<\beta$ and $1-a>2\beta$.
If $T\notin\mathcal M$, count the choice when $2u(S)-1\le u_i$ at every vertex.
This means $u(S)-u_i<v_S$ in the interior and again supplies a subtraction.
Rational comparison on each cell gives at least $C_0/2$ counted choices.
This proves the sign, since each subtraction is two.

For the mass of $-\Omega_{a_i,e}$ first ignore the omissions at centers and on three low singletons.
Use Lemma~\ref{lem:short_loss} for three and four positions and the individual integrals of Lemma~\ref{lem:poly} for five and six.
For the four-position bound start with
$1-0.221862-D_{m_*}^{\rm pair}-\sum_{r\ne4}q_{m_*,r}$, with $3\le r\le13$, by Definition~\ref{def:rho}.
Add the successive transition costs in Lemma~\ref{lem:short_loss} from $m_*$ to $e$.
For each cell with $r\ge7$ use the upper integral of Lemma~\ref{lem:mass_cubature} without bisection multiplied by $2\sum_{S\in\mathcal M}|S|-C_0$ away from a center, and by $2r$ at a center.
This allows every possible record.
The adjustment at centers and on three low singletons costs at most $D$.
We compute $D$ and the costs of $9P_e+9P'$ and $2(D_e^{(2)}+D_e^{(3)})$ directly on the retained lists.
Every counted pair with lengths $x<y$ satisfies either $x>\beta$ and $x+y<0.426$, or the omitted pair bounds above.
In the first case $2\beta+11s>1$ and in the second case $x+y>(1+x)/2>1/2$.
Thus there are at most twelve positions in either case and there are at least three.
Use the cells of Lemma~\ref{lem:poly} with all singletons low before any extra cuts, for each size $3\le n\le12$.
For $n=3,4$ include also the part of the ordered simplex with largest length above $1-a$.
All its subsets are then low or high.
This accounts for all high singletons, since an omitted pair requires $1-x-y<y<a$ and for the other pairs $2\beta+2s>a$.

For each cell and each choice of positions $x<y$ apply the following cuts separately.
For $D$ require $x<\beta$, $y<a-s$ and $x+2y>1$ in this order, with weight two.
The equality $y=a-s$ has measure zero.
These cuts include every omitted pair.
For the other costs first impose $x>\beta$ and $z:=x+y<0.426$.
For $9P_e$ impose $2z<1-\beta$ with weight nine.
For $9P'$ impose $x>\beta_{m_*}$ and $2z<1-\beta_{m_*}$ with weight nine.
These cuts all have $z<a$.
For $2D_e^{(2)}$ use weight two with no further cuts.
For $2D_e^{(3)}$ take each other position $p$ and impose $z+p<a$ with weight one, or impose in order
\[
 z+p>1-a,\quad z+p<0.586,\quad 3z+p<1.412,\quad 3z-p>1
\]
with weight two, as obtained by expanding $d<p<t'$.
Sum the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections on each resulting region, multiplied by the respective weights.
The separate sums account for all multiplicities by Lemma~\ref{lem:mass_law}.
For $2(D_e^*+D_e^{\rm w})$ use the second and fifth bounds in Definition~\ref{def:three_mass}.
From one subtract these two bounds, the preceding costs for $-\Omega_{a_i,e}$ and the marked pair costs including $D$.
This gives $L_e^\sharp$, with $\sum_{e\in\mathcal J}\lfloor10^6L_e^\sharp\rfloor=-738$ by integer division.

For the mass of $2Y_e(0)$ use each polygon of $\mathcal B_l$ in Definition~\ref{def:three_extra} with $1705\le l<4060$.
Split at $z=\sigma_0$ and then at $t=2\beta$, put $h:=\max(t/2,t-\beta)$ and restrict to $h<u$.
The marked pair now has $h<r<u$ since $q=t-r<\beta$.
We still have $h<x$, since $t/2\le z/2<x$ and $t-\beta<0.39928-0.194<0.207<x$.
Thus the excluded triangle in the five-position bound in Lemma~\ref{lem:three_extra} has unchanged area.
The sum of the four-position and five-position lower densities becomes
\[
 \frac{8(u-h)(4u-y+4(a-\alpha_l))}{xv^2z^2}
 -\frac{(u-x)_+^2}{xu^2(v-u)(z-u)} .
\]
Indeed the marked interval now has width $u-h$, and the original complementary interval again increases by $a-\alpha_l$.
On each resulting polygon use the first integration rule for $\Lambda_j(c)$ in Definition~\ref{def:three_mass} with $P:=(u-h)(4u-y)$, including the subtraction and rounding down separately to multiples of $10^{-12}$.
For the additional part use $VL$ with $P':=4(u-h)$ on each triangle, again rounding down per polygon.
Multiply the rounded values by $a-\alpha_l$ and round their sum over all indices and polygons down to a multiple of $10^{-12}$ before adding it.
The same weighted Jensen inequality and affine bounds apply since $P,P'$ are nonnegative and of degree at most two on the polygon.
The resulting sums $\Lambda_e(0)$ satisfy $\sum_{e\in\mathcal J}10^{12}\Lambda_e(0)=412240040130$.
Thus $\nu^\sharp_e(0)\ge L_e^\sharp+\Lambda_e(0)\ge\rho^\sharp_e(0)$.

For the upper test follow the proofs of Lemmas~\ref{lem:majorant} and~\ref{lem:affine_upper} through $15$ positions with $h_0=7$.
The inequalities $2\beta+a<1$, $3\beta>a$, $1-3a/2>\beta$ and $6\beta>1$ still hold.
The lower bound on the larger mark in a nonzero pair term follows directly from the adjustment.
Away from a center and with at least four low singletons all pair terms $k(S)$ vanish.
At a center or on three low singletons the omission increases the test.
The extra mass is at most $L(\beta-3s)D/2$ by the omitted pair bound.
For the sign it remains to check the two four-position cases where Lemma~\ref{lem:majorant} used $h_e$.
Here $\delta_e>0$ and $t_e^\circ+\delta_e=a/2$ by substitution.
Without a center on four low singletons let $x$ be the smallest length.
Its pairs with all other positions are low.
If $r(x)>0$ then $\beta<x<(3a-1)/2=\beta+\delta_e$.
Each other length $y$ exceeds $1-x-2(a-x)=s+x$ by the two remaining low pair inequalities.
The first terms on these three pairs therefore give $2r(x)$.

At a center of length $v$ with three leaves all of length at least $\beta$, the only possible deficit is $L(1-2v-2\beta)$.
If this is positive then $v<1/2-\beta$.
For each pair of leaves with lengths $x<y$ we have $x>1-v-a>t_e^\circ$ since the other two leaves form a low pair.
Also $x<a/2$ since $x+y<a$.
Thus $2L(x-t_e^\circ)>L(1-2v-2\beta)$, so the three second terms cover the deficit.
All new terms are nonnegative.

For the mass use the integration in Lemma~\ref{lem:affine_upper}.
On lists of at least four low singletons without a center, discard all nonpositive pair corrections before integration.
This bounds the adjusted test there even if an omitted pair contributed before the adjustment.
At centers and on three low singletons first use the bound before the pair omission, allowing separately for the increase $L(\beta-3s)D/2$.
The additional sum on low pairs contributes at most
\[
 \frac4{7s}\frac{2L}{3}
 (\frac1{\beta(s+\beta)}+\frac1{(t_e^\circ)^2})
 \int_0^{\delta_e}2w(\delta_e-w)\,\d w
 =\frac4{7s}\frac{2L\delta_e^3}{9}
 (\frac1{\beta(s+\beta)}+\frac1{(t_e^\circ)^2}).
\]
Indeed for the two terms put $w:=x-\beta$ and $w:=x-t_e^\circ$, respectively.
In each case $0<w<\delta_e$ and the allowed interval for $y$ has length $2(\delta_e-w)$ by $x+y<a$ and the corresponding lower bound.
The product $xy$ is at least $\beta(s+\beta)$ or $(t_e^\circ)^2$, respectively.
Ordering the other lengths accounts for each marked pair once in Lemma~\ref{lem:mass_law}, with absolute Jacobian one on each ordering.
Their total $1-x-y>1-a>2s$ permits Lemma~\ref{lem:three_rem} after dropping the remaining tests.
For $n\ge7$ drop the pair corrections and use the same upper replacement $D_1(S)$ in all remaining coefficients as in Lemma~\ref{lem:affine_upper}.

The vertex inequalities for the sign hold at every index.
At the last index the total count before the extra cuts for $C_e(S)$ for $n=2,4,5,\ldots,15$ is $2729$.
Add the omitted pair bound $L(\beta-3s)D/2$ to the total including the new sum over low pairs and the prime to obtain $U_e^+$.
Integer division gives $\sum_{e\in\mathcal J}10^6C_e=20219134$.
The mass is at most $U_e^+<C_e$ by Definition~\ref{def:end_signed}.
Finally the proof of Lemma~\ref{lem:two_prime} applies with $\zeta_e=a$ since a two-prime list has no low pair.
\end{proof}

\subsection{A weight on lists of at most seven primes}

\begin{definition}\label{def:seven}
Put $h:=1822$. For $1706\le j\le h$ take $a:=\alpha_j$, $s:=s_j$ and use the retained lists in Definition~\ref{def:low_high}.
Let $U$ be the sum of $(-1)^{|S|}$ over low sets and let $J$ count unordered partitions into three nonempty low blocks.
For $r=3,4$ let $K_r$ count the minimal high sets of size $r$.
Let $T$ count choices of a distinguished position and an unordered partition of the other positions into three nonempty blocks such that the union of any two blocks is high.
For $m\in I_{a_i}^*$ put
\[
 B_{i,j}(m):=U+2J-6K_3-6T-12K_4
\]
on retained lists and zero otherwise.
Put $r:=s_h$ and $D:=\alpha_h-3r$.
On lists retained at $j$ let $P_{j,3}^*$ and $P_{j,4}^*$ count choices of three and four positions respectively, in increasing order, with lengths
\[
 (r+e_1,r+e_2,2r+e_3)
 \qquad\text{or}\qquad
 (r+e_1,r+e_2,r+e_3,r+e_4).
\]
For a choice of $m$ positions require
\[
 0\le e_1<\cdots<e_m,\qquad
 \sum_i e_i>D,\qquad
 \sum_{i\ne k} e_i<D\quad(1\le k\le m).
\]
Set both counts to zero off the retained lists.
Put $N_j:=4P_{j,3}^*+24P_{j,4}^*$.
\end{definition}

\begin{lemma}\label{lem:seven_values}
The function $B_{i,j}$ is one on primes.
Its nonzero composite values are $-24$ on the five-prime lists with every pair low, and $-24,-120,-720$, respectively, on retained lists of five, six and seven low singletons with a low triple and every length below $3s$.
\end{lemma}
\begin{proof}
A high singleton leaves all the other positions together low.
Only the alternating sum can contribute and gives one on primes and zero on composites.
Suppose all singletons are low.
There are at most seven since $s\ge0.1406796$.
With three positions the value is $-2+2=0$.
With four positions each complementary pair of edges has one high edge and one low edge.
The high edges form a star or a triangle.
In either case $U=0$ and $J=3$.
For a star the three leaves give the only contribution to $K_3$ and $T=0$.
For a triangle we have $K_3=0$ and $T=1$, taking the position outside the triangle.
Both values are zero.
With five positions and no low triple, all pairs are low, so $U=6$, $J=15$ and $K_3=10$, while $T=K_4=0$.
With at least six positions two disjoint triples cannot both be high.

Suppose now that at least five positions occur and three lengths $x,y,z$ have sum below $a$.
Put $\delta:=a-3s$, so $0<\delta\le0.0076214$.
Every length $u_i$ belongs to $[m_i s,m_i s+\delta]$ for some $m_i\in\{1,2,3\}$.
Indeed the three chosen lengths lie in the first interval.
For another length $u$, if $u+x+y$ is low then $u\le s+\delta$.
Otherwise $u>1-a-x-y>s+z\ge2s$.
If $u+x$ is low then $u\le2s+\delta$, and otherwise $u>1-a-x>s+y+z\ge3s$.
The claim follows since $a=3s+\delta$.

We have $\sum_i m_i=7$ since $6s+7\delta<1<8s$.
A set is low precisely when its integer sum is at most three, since $3s+3\delta<1-a$ and $4s>a$.
For $n$ positions we have $\sum_i(m_i-1)=7-n\le2$.
If a weight is three, then $n=5$ and the other four weights are one.
This position of length at least $3s$ is a center.
Otherwise there are $7-n$ twos and $2n-7$ ones, with $5\le n\le7$ and no center of length at least $3s$.
Put $n_t:=\#\{i:m_i=t\}$.
Expanding the alternating sum over low sets gives
\[
 U=\sum_{j=0}^3[X^j]\prod_i(1-X^{m_i}),\qquad
 K_3=\binom{n_1}{2}n_2,\qquad K_4=\binom{n_1}{4},
\]
where the last two counts select $1,1,2$ and four ones respectively.
For $6J$ sum the coefficients of $\prod_i(X^{m_i}+Y^{m_i}+Z^{m_i})$ with each exponent at most three.
For $6T$ take the coefficient of $WX^2Y^2Z^2$ in $\prod_i(W^{m_i}+X^{m_i}+Y^{m_i}+Z^{m_i})$.
In fact each pair of the last three blocks has sum at least four, forcing all three block sums to equal two.
Substituting these counts gives $B_{i,j}=0$ when $n_3=1$ and $B_{i,j}=-(n-1)!$ when $n_3=0$.
\end{proof}

\subsection{A further interval for three prime factors}

\begin{definition}\label{def:further_three}
For $1823\le j\le2412$ put $a:=\alpha_j$, $s:=s_j$ and
\[
 B_j^*:=\min((1-a)/2,s'_j+w_*(\theta'_j)-10^{-7}).
\]
Let $\mathcal P_j$ be the polygon in $x,v$, with $z:=1-x-v$, given by
\[
 \max(b_j,\xi_j^*)<x<B_j^*,\qquad x<v<z<a,\qquad v>a-s .
\]
Adjoin the second polygon
\[
 \xi_j^*<x<B_j^*,\qquad x<v<z<a,\qquad \max(a-x/2,2x-2s)<v<a-s .
\]
On retained lists of exactly three primes with ordered lengths in either polygon put $I^+_{i,j}:=2$.
Put $I^+_{i,j}:=0$ otherwise.
Define $\Gamma_j$ by the centroid rule of Definition~\ref{def:three_mass} for the two gains, rounding down to a multiple of $10^{-9}$ separately on each polygon before addition.
Use $I^+_{i,j}:=0$ and $\Gamma_j:=0$ at all other indices.
\end{definition}

\begin{lemma}\label{lem:further_three}
We have $I^+_{i,j}\in\mathcal E_{i,0}^*(d_j^+)$ with mass at least $\Gamma_j$.
The tests $f^\sharp_{i,j}+I^+_{i,j}$ are nonpositive on composites and nonincreasing for $j\ge1823$.
\end{lemma}
\begin{proof}
For $1823\le j\le2412$ direct substitution gives
\[
\begin{aligned}
 0.4296602\le a&\le0.439415,&
 \xi_j^*&>0.260>\max((4a-1)/3,a-2s,a-\beta_j),\\
 B_j^*&<3s,& a/2&<\beta_j<2s.
\end{aligned}
\]
On a retained list count partitions into nonempty blocks $X_0,V,Z$ of lengths $x,v,z$ in the two polygons.
The first two blocks form a minimal high set.
Indeed the complement is low, and deleting any position leaves length at most $1-z-s<1-a$ since $z>(1-x)/2>a-s$.
Also $z>2(a-x)$ by $x>(4a-1)/3$.

In the first polygon the first and third blocks likewise form a minimal high set since $v>a-s$.
Thus every position in $Z$ has length greater than $x+z-a$.
Two such positions would give $z<2(a-x)$, so $Z$ is a singleton.

In the second polygon $X_0$ is a singleton.
Otherwise removing a position of length at most $x/2$ from the first two blocks would leave a low set of length at least $v+x/2>a$.
If $Z$ splits, some position of length $p$ in it satisfies $v+p<a$.
Otherwise $v+p$ would be high for every position in $Z$, so $x+z-p<a$ for each such $p$. Two such positions would give $z>2(x+z-a)$, contrary to $z>2(a-x)$.
There are at most three positions in $Z$ since $4s>a$.
With three positions, each length $q$ satisfies $q<a-2s$, so $v+q<2a-3s<1-a$ and hence $v+q<a$.
Summing gives $2v<3a-1+x$, contradicting $v>a-x/2$ and $2x<1-a$.
With two positions at most one contributes, since $2v+z=1-x+v>2a$.
Thus $p$ is unique.
In this case $V$ is a singleton.
Otherwise $v<3s$ gives two positions of lengths $d_1,d_2$.
Both sums $x+p+d_i$ exceed $x+2s>a$ and therefore are high.
Adding gives $2x+2p+v>2-2a$, impossible since $p<a-v$ and $v>2x-2s$.

From the full count subtract partitions with $X_0$ split and those with $X_0$ a singleton and $V$ split.
In the second polygon subtract also the count with a position of length $p$ distinguished in $Z$ subject to $v+p<a$.
This last subtraction is zero for a singleton $Z$ since $v+z=1-x$.
The singleton and uniqueness assertions therefore give exactly $I^+_{i,j}/2$ after the subtractions.

For the first two subtractions mark the first two blocks and set aside the smallest position of the specified split block.
It has length at most $a/2<\beta_j$ and its deletion leaves a low product.
For the full partition count use three rough factors.
For the term with $p$ distinguished, mark only this position and use three rough factors $X_0,V,Y$, where $Y$ is $Z$ with that position removed.
Each pair of factors is high since $x+p<v+p<a$ and $z<a$.
These counts use only retention and comparisons of marks and block totals.
Apply the expansions in Lemma~\ref{lem:later}.
For the three rough factors, when every smooth pair has exponent at least $1-\alpha'_j-o(1)$, the residual exponent $w$, including the marked prime if present, satisfies
\[
 s'_j+w\le x+o(1)\le B_j^*+o(1)<s'_j+w_*(\theta'_j),
\]
where the first step follows by adding the pair inequalities involving the first block and subtracting the sum of the smooth exponents, the second follows from the upper cutoff on $x$, and the third follows from its definition.
Thus Lemma~\ref{lem:three} applies at $\theta'_j$.
This proves distribution.
The mass bound follows from Lemma~\ref{lem:mass_law} and convexity of $1/(xvz)$.

On three low singletons the old indicator vanishes in both polygons.
Indeed $x>b_j$ in the first, and $x>1-a-v>2s\ge b'_j$ in the second.
Since $x>\xi_j^*$ the new region is disjoint from the previous gains, raising the value from $-2$ to zero.
If such a list was already retained at an earlier index $l\ge1823$, then $z<\alpha_l$ since a high singleton stays high.
Also $x<B_l^*$ since both arguments of the minimum defining $B_j^*$ decrease with the index.
Equality with a rational cutoff is impossible by unique factorization.
Suppose $x>\xi_l^*$.
For $v>\alpha_l-s_l$ either $x<b_l$ and the old indicator is one, or $x>b_l$ and the first polygon applies.
For $v<\alpha_l-s_l$ the list must have been in the second polygon at $j$, and it belongs to the second one at $l$ since $\alpha_l-s_l$, $\alpha_l-x/2$ and $2x-2s_l$ all increase with $l$.
In the remaining case $x<\xi_l^*$ we have $x>(4\alpha_l-1)/3$ and hence $v<x+s_l$.
Moreover $x>0.260>\max(\alpha_l-2s_l,\alpha_l-\beta_l)$.
Thus the list belongs to $L_l$ when the old indicator vanishes.
This proves the order and the sign by Lemmas~\ref{lem:three_order} and~\ref{lem:end_signed}.
\end{proof}

\begin{definition}\label{def:seven_family}
For $j\le1705$ put
\[
 \check f_{i,j}:=\Psi'_{a_i,j},\qquad \widehat\rho_j:=1-L_5(A'_j).
\]
For $j\ge1706$ put
\[
\begin{aligned}
 E_j^*&:=\frac4{7s_j}((D/r)^3/36+(D/r)^4/72),\\
 w'_j&:=\lfloor10^6(1-\frac{(5\alpha_j-2)^4}{720s_j(\alpha_j/2)^4})\rfloor
 &&(j\le h).
\end{aligned}
\]
For $1706\le j\le h$ put $\rho_j^{(5)}:=1-L_5(\alpha_j)$, so $\rho_j^{(5)}\ge10^{-6}w'_j$ by Lemma~\ref{lem:early}.
For these dimensions at every available index $j\ge1706$, including Definition~\ref{def:end_signed} at $c=0$, put
\[
 (\check f_{i,j},\widehat\rho_j):=
 \begin{cases}
 (B_{i,j},\rho_j^{(5)}-E_j^*)&j\le h,\\
 (f^\sharp_{i,j}+I^+_{i,j}-N_j,\rho^\sharp_j+\Gamma_j-E_j^*)&j>h.
 \end{cases}
\]
Write $\check\nu_j$ for the mass of $\check f_{i,j}$, suppressing the dependence on $c$.
\end{definition}

\begin{lemma}\label{lem:before_strip}
For the family of Definition~\ref{def:seven_family} at every available index we have
\[
 \check f_{i,j}\in\mathcal E_{i,0}^*(d_j^+),\qquad
 \check\nu_j\ge\widehat\rho_j>-0.185 .
\]
For $j\le4067$ we have $\widehat\rho_j>-0.049$.
The functions are bounded, are at most $\pi_{a_i}$ and are nonincreasing in $j$.
Every prime factor on their support exceeds $X^{0.0598}$ for large $X$.
\end{lemma}
\begin{proof}
Through $j=1705$ the distribution, order and mass bound follow from Lemma~\ref{lem:early}, and the value at $1705$ is unchanged.
First take $1706\le j\le h$.
We have $\theta_j\le0.5325953$, $a\le0.4296602$ and $s\ge0.1406796$.
Use the separation of Lemmas~\ref{lem:early} and~\ref{lem:later}.
There are at most seven original positions.
A balanced subset gives Lemma~\ref{lem:gain}, and the proper boundaries have $a+0.538<1$ after taking complements when necessary.
All cuts for $T$ concern the marked prime, the three blocks and their products.
In particular each pair test may be made on the complementary block times the marked prime.
For $K_4$ the marked set is high and all its proper subsets are low.
Thus the same boundary estimates apply before expanding the rough factors.
Their small parts have exponents at most $s+o(1)$.
At a first crossing of $\alpha'_j$, including one at the initial product, the exponent lies between $\alpha'_j-o(1)$ and $1-\alpha'_j+o(1)$, as required for Lemma~\ref{lem:gain} at $\theta'_j$.
In each group there is a factor of exponent at least $0.019$ with the required Siegel--Walfisz property since there are at most three expansions, each with at most one final part shorter than $0.02$.

For $U$ start with the low set of marked primes.
For $K_3,K_4$ set aside the smallest marked prime, of length less than $a/2<0.215$, and start with the other marks.
The remaining rough factor is nonempty since a minimal high set of this size cannot exhaust the list.
Append its small parts up to a crossing.
Without a crossing the free factor has exponent at least $1-\alpha'_j-0.215-o(1)>2d_j^+-0.74997$, so Lemma~\ref{lem:one_group} applies.

For $J,T$ expand the three blocks separately.
Each pair of blocks is high by complementation for $J$ and by definition for $T$.
For a pair of free factors of exponent below $\alpha'_j$ append the small parts from these two blocks up to a crossing, which must occur.
A pair of exponent between $\alpha'_j$ and $1-\alpha'_j$ already gives the two-group estimate.
If every free pair has exponent at least $1-\alpha'_j-o(1)$, the residual exponent, including the distinguished prime for $T$, is at most $(3\alpha'_j-1)/2+o(1)$.
We have
\[
 (3\alpha'_j-1)/2\le0.1442041<0.1442299\le w_*(\theta'_j),
\]
where the first step follows from $\alpha'_j\le0.4294694$ and the third follows by substitution of $\theta'_h=0.5326913$ in Lemma~\ref{lem:three}.
The pair sizes there suffice since $\alpha'_j<0.30+4(\theta'_j-0.5)+0.000004$.
This proves the distribution assertion for $B_{i,j}$.
For $j>h$ each choice in $N_j$ is minimal high at $j$.
Indeed its total exceeds $4r+D=1-\alpha_h$ and each proper subset has length below $3r+D=\alpha_h$.
Set aside the smallest mark, which has length below $r+D<0.149<\beta_j$.
The remaining marks form a low product and the complement of the full set of marks is nonempty since its total is below $4r+4D<0.6$.
Use the one rough factor argument of Lemma~\ref{lem:later}, including the extension to $e\in\mathcal J$ in Lemma~\ref{lem:end_signed}.
All comparisons beyond retention involve only the marked lengths and the total.
Lemma~\ref{lem:further_three} supplies the distribution and mass gain for $I^+_{i,j}$.
Integer division gives $\sum_{j=1823}^{2412}\Gamma_j=9.394951495$.

We check the order.
The five-prime sets for $B_{i,j}$ increase from the one at $1705$.
A retained list stays retained as $j$ increases and its low and high sets do not change.
Thus the value of $B_{i,j}$ on it is constant up to $h$.
Newly retained composites have nonpositive value by Lemma~\ref{lem:seven_values}.
For $j>h$ the counts $N_j$ are nondecreasing by retention, so Lemmas~\ref{lem:further_three} and~\ref{lem:end_signed} give the order on these indices.

To compare at the change of weights, take a five-prime list with every pair low at $h$.
Every length is below $(4\alpha_h-1)/3<\beta_h$ and every pair sum exceeds $1-3\alpha_h/2>b_h$ as in Lemma~\ref{lem:ordered}.
The ordinary value at $h$ is therefore $-24$.
We have $Y_h(c)=0$ since $b_h>0.27$ and $b_l$ decreases.
The term $D_h^+$ vanishes and the other changes to the ordinary value are nonpositive by Lemma~\ref{lem:eligibility} and Definition~\ref{def:three_extra}.
Thus the original test at $h$ is at most $-24$ there.
For the three further cases of negative values in Lemma~\ref{lem:seven_values}, use the integer weights there at any $1706\le j\le h$.
All positions of weight $m$ have length at least $mr$ and all sets of weight at most three have length below $\alpha_h$.
Sets of weight four have length above $1-\alpha_h$.

In the case $(1,1,1,2,2)$ choose two positions of weight one and one position of weight two.
Write $x_1<x_2$ for the two lengths of weight one and $u$ for the chosen length of weight two.
The set has weight four.
The two sums $x_i+u$ are below $\alpha_h$, and $x_1+x_2+r<\alpha_h$ by the third position of weight one.
Also $u-x_2>r$ by subtracting the low sum of $x_2$ and the other position of weight two from the high sum of the two positions of weight two.
These are precisely the required comparisons, giving six choices in $P_{j,3}^*$.
In the six- and seven-position cases every four ones give a choice in $P_{j,4}^*$, hence at least five and thirty-five choices respectively.
Thus $N_j$ covers the losses $24,120,720$.
Every such choice at $h$ persists at $h+1$, and $f^\sharp_{i,h+1}+I^+_{i,h+1}$ is nonpositive on every composite by Lemma~\ref{lem:further_three}.
This gives the order across $h$.
Boundedness and the prime factor bound follow from retention and the original support bounds.

For the mass use Lemma~\ref{lem:mass_law}.
The five-prime contribution costs at most $1-\rho_j^{(5)}$ by the simplex estimate in Lemma~\ref{lem:early}.
For the other losses it suffices to bound the mass of $N_j$ at every $j\ge1706$.
For either $m$ put $u_i:=e_i-(\sum_k e_k-D)$.
The image of the region is the ordered positive simplex $u_1<\cdots<u_m$, $\sum_i u_i<D$, since the inverse adds $(D-\sum_k u_k)/(m-1)$ to every coordinate.
The absolute determinant of the forward map is $m-1$.
The region in the $e_i$ therefore has volume $D^m/((m-1)(m!)^2)$.
The complementary length exceeds $0.4>2s_j$.
The total cost is at most
\[
 (4\frac{D^3}{72}\frac1{2r^3}
   +24\frac{D^4}{1728}\frac1{r^4})\frac4{7s_j}=E_j^*,
\]
where the two terms use the respective volumes and the lower bounds on the marked lengths, and the last factor follows from Lemma~\ref{lem:three_rem}.
This proves the mass bound.
Integer division gives $w'_h=997758$ and $\sum_{j=1706}^h w'_j=116770421$.
Substitution gives $E_j^*<0.000044$ throughout.
By Definition~\ref{def:end_signed} and Lemma~\ref{lem:three_extra}, the lower bounds exceed $-0.030280$ through $j=4067$ and $-0.182661$ at the four remaining indices.
\end{proof}

\subsection{An additional region with a marked middle block}

\begin{definition}\label{def:middle_block}
For $2413\le j\le4060$ let $\mathcal M_j$ consist of triples $x,v,z$ of sum one with
\[
 \begin{aligned}
 &z>0.426,\qquad v>1/3,\qquad x>z/2+0.0015,\\
 &x<\xi_j^*,\qquad z<2\beta_j,\qquad v>x+s_j,\qquad A_j^*(x,v)=0.
 \end{aligned}
\]
At other indices put $\mathcal M_j:=\varnothing$.
Use the formula of Definition~\ref{def:three_extra} for $\xi_j^*$ through the additional indices.
On lists retained at $j$ define the following three counts, all set to zero on other lists and for $j<2413$.
Let $M_j^+$ count a three-prime list once if its increasing lengths are in $\mathcal M_j$.

For $M_j^-$ choose a singleton of length $x$ and a disjoint block $V$ of at least two positions and length $v$.
Let $Z$ consist of the remaining positions and put $z:=1-x-v$.
Require that for some $2413\le l\le j$ we have $(x,v,z)\in\mathcal M_l$ and the marked positions, namely the singleton and $V$, have lengths above $s_l$ and form a minimal high set at $l$.
Require in addition at least one of
\[
 |Z|\ge2,\qquad x>\xi_j^*,\qquad z>2\beta_j .
\]
Count the choice once regardless of the number of witnesses.

For $Y_j^{\rm m}$ mark a position of length $x$ and a pair of lengths $d<e$.
Put $v:=d+e$, $z:=1-x-v$ and require that for some $2412\le l<j$,
\[
 (x,v,z)\in\mathcal M_{l+1},\qquad A_l^*(x,v)=1,\qquad
 z<2(\alpha_l-x),\qquad e<\alpha_l-x .
\]
The index $l$ is unique by monotonicity of $A_l^*$.
Put
\[
 \check f^{\rm m}_{i,j}:=\check f_{i,j}+2(M_j^+-M_j^-+Y_j^{\rm m})
\]
on squarefree integers in $I^*_{a_i}$ and set it to zero elsewhere.
\end{definition}

\begin{lemma}\label{lem:middle_block}
The tests $\check f^{\rm m}_{i,j}$ are bounded, nonincreasing in $j$, at most $\pi_{a_i}$ and belong to $\mathcal E_{i,0}^*(d_j^+)$ at every available index.
Their prime factors satisfy the support bound of Lemma~\ref{lem:before_strip}.
\end{lemma}
\begin{proof}
As in the earlier tests, equality on a nonconstant rational boundary is impossible for a squarefree list of distinct primes by unique factorization.
For a triple in $\mathcal M_j$ write $a:=\alpha_j$ and $s:=s_j$.
We have
\[
 0.2145<x<0.2407,\qquad 1/3<v<0.36,\qquad 0.426<z<4/9,
 \qquad a<0.458,\qquad z<a-0.006 .
\]
Indeed the bounds on $x,v,z$ follow from the first three cuts and the sum.
The bound on $a$ uses $2\beta_j>0.426$ and $\beta_j=0.8996375-3a/2$.
Since $A_j^*(x,v)=0$ we have $x>b'_j\ge\beta_j$.
Hence $3a/2>0.8996375-x>0.8996375-2/3+z$ by $v>1/3$.
This implies $a-z>0.006$ since $z<4/9$.
Thus $x<v<z<a$. No triple occurs when $j\ge4060$ since $2\beta_{4060}<0.426$.

Consider partitions on retained lists into the singleton of length $x$ and two blocks $V,Z$ with lengths $v,z$ in this region.
Since $z>a-s$, the singleton and $V$ form a minimal high set by the proof of Lemma~\ref{lem:three_partitions}.
Every position in $V$ has length greater than $1-z-a$, so there are at most three positions since $4(1-4/9-0.458)>0.36$.
Use $J,K_V,K_P,K_Z$ as in that lemma, with the region $\mathcal M_j$ throughout.
In particular $K_P$ sums the number $m_Z$ of positions of length $p$ in $Z$ with $v+p<a$, and $K_Z$ sums $1-m_Z$ when $Z$ splits.
The identity
\[
 J-K_V-K_P-K_Z=M_j^+-\#\{\text{partitions in this region with both blocks split}\}
\]
holds since the two terms for $Z$ together count its splits once.
These partitions with both blocks split are exactly the choices in $M_j^-$ with neither $x>\xi_j^*$ nor $z>2\beta_j$.
In fact the other inequalities in $\mathcal M_l$ persist, and conversely a current partition supplies its own witness.

For $K_V$ set aside the smallest position of $V$, of length below $0.18$.
For $K_Z$ with $m_Z=0$, the singleton and $Z$ are minimal high since each $p$ in $Z$ has $v+p$ high by retention.
Set aside the smallest position in the split block $Z$, of length below $\beta_j$.
When $m_Z=1$ the weight is zero.
If $p,p'$ are the two smallest positions contributing to $m_Z\ge2$, then
\[
 x+p+p'<x+2(a-v)<1-a,\qquad v+p+p'>v+2s>a,
\]
where the bounds use the defining low sums, the displayed ranges and the lower bound on each length.
Thus by retention $x+p+p'$ is low and $v+p+p'$ high.
The remaining length $e:=z-p-p'$ is positive since $x+z$ is high, and $x+e$ is low.
The shorter of the blocks of lengths $p+p'$ and $e$ has length below $\beta_j$ since $z<2\beta_j$.
Set it aside as in Lemma~\ref{lem:three_order}.
The distribution proof there now applies to all four terms since $a<0.458$ and every new cut other than retention involves only the marked lengths and the block totals.
In particular the two rough factors for $J,K_P$ use only the high sums with $x$ and the bound $x<\xi_j^*$.

For the remaining choices in $M_j^-$, require $x>\xi_j^*$ or $z>2\beta_j$.
All cuts apart from retention now involve only the marks and the total.
The marked set remains minimal high, and the smallest position in $V$ has length below $0.18<\beta_j$ even at the additional indices.
Set this position aside, leaving a low product of marks.
Thus the one rough factor argument of Lemmas~\ref{lem:later} and~\ref{lem:end_signed} applies.

For $Y_j^{\rm m}$ the three marks form a minimal high set $S$ at $l$ and $C_l(S)=1$.
Indeed $z/2<\min(x,\alpha_l-x)$, so $z<\alpha_l$ and $d>1-z-\alpha_l>s_l$.
All pairs are low and each mark forms a low pair with $z/2$.
Splitting $z$ into two nearly equal pieces gives the property in Definition~\ref{def:cuts} by complementation, since $z/2>s_l$.
Set aside $d<v/2<0.18$ for distribution.
These marks give an extra record at every $j>l$ as in Lemma~\ref{lem:strip_record}, since $z>\sigma_c$.
The term in $E_j(S)$ survives since $d<\beta_j$.
Its distinguished mark and two block totals distinguish it from all terms used for $Y_j(c)$, which require the larger total below $0.426$.
Together with Lemma~\ref{lem:before_strip} this proves distribution.
Boundedness and support follow from retention.

For order on three-prime lists, a new positive correction raises the old value from $-2$ to zero since neither $L_j$ nor $U_j$ applies and $I^+_{i,j}=0$ for $j\ge2413$.
If this list was already retained at an earlier index $l\ge1706$, then $z<\alpha_l$, since a high singleton stays high.
When $l\le2412$ we have $v>\alpha_l-s_l$ and $x<b_l$ by substitution.
At $l\le1822$ the value is zero by Lemma~\ref{lem:seven_values}, and for $l\ge1823$ the old value is zero whenever $A_l^*(x,v)=1$.
Otherwise $l\ge2413$ and $x<\xi_l^*$, $z<2\beta_l$.
If $v>x+s_l$ the triple is in $\mathcal M_l$.
If $v<x+s_l$, then $v>\alpha_l-2s_l$ since $\alpha_l<0.458$.
Also $\alpha_l<x+z/2$ and
\[
 \frac32 x+\frac54 z<\frac56+\frac x4<0.8996375,
\]
where the first inequality follows from $x+z<2/3$ and the second from $x<0.2407$.
Thus $x>\alpha_l-\beta_l$ and the triple belongs to $L_l$.
This proves the order on these lists.

On longer lists $M_j^-$ is nondecreasing by persistence of the witness and of the additional alternatives.
On a previously retained list a new choice in $Y_j^{\rm m}$ has $l=j-1$.
If $Z$ splits, the same marks give a new choice in $M_j^-$, since no earlier witness has $A_l^*=0$ for these totals.
Otherwise the complementary singleton is a center and the new record gives a decrease of two in the old test by the center argument of Lemma~\ref{lem:three_order}.
These assignments are injective, and the distinct record terms above ensure that no decrease was used twice.
On newly retained lists each choice cancels a separate subtraction outside $\mathcal T_j$, so the ordinary sign argument in Lemmas~\ref{lem:poly}, \ref{lem:three_order} and~\ref{lem:end_signed} still applies.
This proves the remaining assertions.
\end{proof}

\begin{lemma}\label{lem:middle_price}
The mass of $\check f^{\rm m}_{i,j}$ is independent of $i$ and at least $\widehat\rho_j+\epsilon_j^{\rm m}$ with the rational values constructed below.
The minimum of $\epsilon_j^{\rm m}$ is $-0.007576719675$ and its sum through $4071$ is $2.847701966837$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:mass_law} on the finitely many polyhedral regions.
We need only consider $j\ge2413$.
Take $\epsilon_j^{\rm m}:=0$ at earlier indices.
For $2M_j^+$ integrate $2/(xvz)$ on $\mathcal M_j$ in $x,z$ by the lower centroid rule, obtaining $G_j^{\rm m}$.
For this and the following two gains start with the unit square and use the fan from the lexicographically first vertex of each resulting polygon, ignoring sets of zero area.
For $A_j^*=0$ take separately $x>b_j$ and $b'_j<x<b_j$, $v<\alpha_j-s_j$.

For $Y_j^{\rm m}$ compute the new contribution at index $i=l+1$ for each $2413\le i\le j$.
Use $\mathcal M_i$ with $A_l^*=1$ and $z<2(\alpha_l-x)$.
Split the range of $v$ at $\alpha_l-s_l,\alpha_i-s_i$, taking respectively the open intervals
\[
 (b'_i,b'_l),\qquad (b'_i,b_l),\qquad (b_i,b_l)
\]
for $x$, in place of both indicator conditions.
Also split at $2x=\alpha_l$.
Write
\[
 H:=\alpha_l-x-v/2,\qquad D:=\min(x,\alpha_l-x)-z/2.
\]
Take $v/2<e<\alpha_l-x$ and $d:=v-e$, noting that $H>0$ by $v<0.36$, $x<0.2407$ and $\alpha_l>0.426$.
These marks give a retained list with the singleton $z$ at $l$.
They also give retained lists with two positions of sum $z$ whose larger length lies in $(z/2,z/2+D)$.
Indeed each such length exceeds $s_l$, and all pairs are low by the comparisons in Lemma~\ref{lem:middle_block}.
Both kinds of lists persist at $j$.
Each counted assignment uses one ordering inside each pair and the sum constraints have unit absolute Jacobian.
For the two contributions to the mass of $2Y_j^{\rm m}$ use the respective lower integrands
\[
 \frac{8H}{xv^2z},\qquad
 \frac{32HD}{xv^2z^2}
\]
in $x,z$ since the product of a pair of sum $u$ is at most $u^2/4$.
On each triangle integrate the numerator exactly and evaluate the reciprocal monomial at the centroid weighted by that numerator.
This gives a lower bound by convexity and Jensen's inequality.
Equivalently for a product of powers of the three barycentric coordinates with exponents $i_1,i_2,i_3$ the mean is
$2\prod_h i_h!/(2+\sum_h i_h)!$.
Let $B_i^{\rm m}$ be the sum of these two lower integrals.

For the cost of $2M_j^-$ put $J:=10\lceil j/10\rceil$ up to $4060$, and $J:=j$ thereafter.
Every choice persists at $J$ by Lemma~\ref{lem:middle_block}, using the same count on all retained lists even beyond the available indices for $c$.
The count is independent of $c$.
Use the cells of Lemma~\ref{lem:poly} with all singletons low at $J$, for $4\le n\le11$.
Indeed there are at most three positions in $V$ and at most seven in $Z$ since $z<4/9$ and $s_J>0.0598$.
For each singleton of length $x$ and disjoint set $V$ of size two or three with a nonempty complement $Z$ to the marks, require the marked set minimal high.
Write $d$ for the smallest length of $V$ and put
\[
 T_x:=0.299279+\frac{32}{87}(1.5-2\cdot0.299279-0.000010-2x),\qquad
 T_z:=(1.799275-z)/3 .
\]
Apply in order the first three cuts in Definition~\ref{def:middle_block}, then for $T=T_x,T_z,\alpha_J$ in this order impose
\[
 x+v-d<T,\qquad 2x+z<2T,\qquad 1.799275<3T+2x .
\]
For a witness $l$ we have $\alpha_l<\min(T_x,T_z)$ by solving $x<\xi_l^*$ and $z<2\beta_l$, and $\alpha_l\le\alpha_J$.
The comparisons follow respectively from minimality, $v>x+s_l$ and $x>\beta_l$.
When $Z$ is a singleton take only the parts $T_x<\alpha_J$ and $\alpha_J<T_x$, $T_z<\alpha_J$, by the two remaining alternatives for $M_J^-$.
Sum twice the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections over the resulting cells to obtain $C_J^{\rm m}$.
Thus with $[y]_{12}:=10^{-12}\lfloor10^{12}y\rfloor$ we may use
\[
 \epsilon_j^{\rm m}:=[G_j^{\rm m}]_{12}+\sum_{i=2413}^j[B_i^{\rm m}]_{12}+[-C_J^{\rm m}]_{12}.
\]
Here the polygon integrals are zero at the additional indices since $\mathcal M_i$ is empty there.
This proves the bound by Lemma~\ref{lem:before_strip}.
Integer division gives the stated minimum and sum.
\end{proof}

\begin{definition}\label{def:switched}
At $j\ge2601$ modify $\check f^{\rm m}_{i,j}$ as follows.
In each of $D_j^*,D_j^{\rm w},D_j^{(2)},D_j^{(3)}$ keep only the choices with $z<0.414$, with $z$ as in the respective definition.
Subtract $2D_j^{\rm v}$, where this new count is zero off the retained lists.
On retained lists mark a position of length $x$ and a separate pair of lengths $q<r$.
Put $v:=q+r$, $z:=1-x-v$ and require $z>0.414$.
Count the choice once if for some $1706\le l<j$ we have
\[
 (x,v,z)\in U_l,\qquad q>s_l,\qquad x+r<\alpha_l
\]
and if $x\ge\xi_j^*$ or $\alpha_j\ge F(x,v)$.
Denote the resulting test by $\check f^{\rm v}_{i,j}$, using the unchanged test elsewhere.
\end{definition}

\begin{lemma}\label{lem:switched}
The conclusions of Lemma~\ref{lem:middle_block} hold for $\check f^{\rm v}_{i,j}$.
\end{lemma}
\begin{proof}
The new restrictions on existing counts involve only the marks and the total.
In $D_j^{\rm v}$ set aside $q<v/2<(1-0.207-0.414)/2<\beta_j$.
The remaining marks have low sum $x+r<\alpha_l\le\alpha_j$ and the complement is nonempty.
The one rough factor argument of Lemmas~\ref{lem:later} and~\ref{lem:end_signed} therefore proves distribution.
Boundedness and the support assertion follow as before.

At $2600$ none of the four old counts has a choice with $z>0.414$.
Indeed $2\beta_{2600}>0.426$ excludes the last two.
In $D^*$ we would have $\alpha_l>x+r>\beta_l+0.207$, impossible since $\alpha_{2600}=0.4425234$ and $\beta_{2600}=0.2358524$.
In $D^{\rm w}$ the inequalities on $x+d_1+s_l$ and $x+d_2$ give $x<4\alpha_l-2+z<0.207$.

On a previously retained list apply the ordering argument of Lemmas~\ref{lem:three_order} and~\ref{lem:end_signed}.
For $z<0.414$ all the assignments of losses from $D^-$ and $D^*$ use this same $z$, including both possible distinguished positions for a new pair.
For $z>0.414$ a lost partition from $D^-$ has a split block $V$ of exactly two positions $q<r$ by Lemma~\ref{lem:three_partitions}.
The preceding index supplies the witness for $D_j^{\rm v}$ by minimality of the singleton with $V$.
The choice was absent before the loss since both exit inequalities failed, and its three marks determine the lost partition.
Each such choice persists thereafter.
This leaves new partitions in $D^-$ and all record subtractions available for the original assignments to $Y_j(c)$ and $Y_j^{\rm m}$.

On newly retained lists the sign argument uses only the nonpositivity of the four changed contributions.
The new subtraction is also nonpositive.
On three low singletons all these terms vanish since each pair is high and the three marks in each witness count leave positive complementary length.
Thus the sign and order arguments of Lemma~\ref{lem:middle_block} still apply.
\end{proof}

\subsection{A further correction with two positions in the first block}

\begin{definition}\label{def:first_split}
Write $z:=1-x-v$ and $u(t):=0.500096+(t-0.299279)/4$.
For the three affine functions $w_i$ in the minimum defining $w_*$ in Lemma~\ref{lem:three}, in the order there, let $T_i$ be the inverse of
\[
 t\mapsto 1-2t+0.0003815+w_i(u(t)).
\]
Use the ordered list of five affine forms
\[
 \mathcal A(x,v):=(1-2x,T_1(x),T_2(x),T_3(x),(v+2-2x)/4),
 \qquad T:=\min(\alpha_{2412},\min\mathcal A(x,v)).
\]
For $1823\le j\le2412$ put $a:=\alpha_j$, $s:=s_j$ and let $\mathcal X_j$ be the polygon given by
\[
\begin{aligned}
 &\xi_j^*<x<B_j^*,\qquad x<v<z<a,\qquad 2x-2s<v<a-x/2,\\
 &4\max(z,\tau(x))<3T+v+x/2 ,
\end{aligned}
\]
where $\tau$ is from Definition~\ref{def:three_mass}.
Take $\mathcal X_j:=\varnothing$ at all other indices.

For $m\in I_{a_i}^*$ on a retained list let $X_j^+$ count a three-prime list once if its first two lengths in increasing order lie in $\mathcal X_j$.
For $X_j^-$ mark a position of length $v$ and two other positions of lengths $q<r$.
Put $x:=q+r$ and require for some $1823\le l\le j$ that
\[
 (x,v)\in\mathcal X_l,\qquad q>s_l,\qquad r+v<\alpha_l .
\]
Require also that the complement has at least two positions or that $(x,v)\notin\mathcal X_j$.
Count each choice once regardless of the number of witnesses.
Set both counts to zero in all other cases and put $\check f^{\rm x}_{i,j}:=\check f^{\rm v}_{i,j}+2(X_j^+-X_j^-)$.
\end{definition}

\begin{lemma}\label{lem:first_split}
The conclusions of Lemma~\ref{lem:switched} hold for $\check f^{\rm x}_{i,j}$.
The mass of the added term is at least $\epsilon_j^{\rm x}$ as constructed below.
The minimum and sum of $\epsilon_j^{\rm x}$ through $4071$ are $-0.000342246692$ and $-0.017909888474$, respectively.
\end{lemma}
\begin{proof}
On $\mathcal X_j$ the bounds in Lemma~\ref{lem:further_three} give $0.260<x<0.286$, $x<3s$, $z>2(a-x)$ and $z>a-s$.
Also $x+v>1-a$ and $v<a-x/2$ give $x>2s$ and $v<a-s$.
In particular $A_j^*(x,v)=0$.
We have $2v>3a-1+x$ by doubling $v>1-a-x$ when $x\le1-5a/3$, and by doubling $v>2x-2s$ otherwise.

On retained lists count partitions into three blocks of lengths $x,v,z$ in this polygon.
The first two blocks form a minimal high set as in Lemma~\ref{lem:further_three}.
When the third block splits, some position $p$ there has $v+p<a$, since otherwise two positions would each exceed $x+z-a$ by complementation, contrary to $z>2(a-x)$.
Three positions in this block are impossible.
Indeed $4s>a$, and with three positions each length $d$ gives $v+d<2a-3s<1-a$, hence $v+d<a$.
Summing would give $2v<3a-1+x$.
With two positions at most one contributes since $2v+z>1$.
In this case the second block is a singleton.
Otherwise $v<a-s<3s$ gives two positions $d_1,d_2$.
Then $x+p+d_i>x+2s>a$ is high for each $i$.
Adding gives $2x+2p+v>2-2a$, contradicting $p<a-v$ and $v>2x-2s$.

From the full count subtract partitions with the first block split and those with the first a singleton and the second split.
Subtract also partitions with a position $p$ of the third block distinguished by $v+p<a$.
The four counts belong to $\mathcal E_{i,0}^*(d_j^+)$ by the argument of Lemma~\ref{lem:further_three}, since the new cuts involve only block totals, $x<B_j^*$ and $x+p<v+p<a$.
For the last term the three rough factors are the first two blocks and the remainder of the third block after deleting $p$.
The resulting signed count is $X_j^+$ minus the partitions with both first and third blocks split.
The latter are precisely the choices in $X_j^-$ with $(x,v)\in\mathcal X_j$.
Indeed the first block then has exactly two positions by $x<3s$, and minimality gives $r+v<a$.
Conversely the three marks fix the partition.
For the remaining choices in $X_j^-$ all comparisons other than retention involve only the marks and the total.
Set aside $q<x/2<0.143<\beta_j$, leaving a low sum $r+v<\alpha_l\le\alpha_j$.
Lemmas~\ref{lem:later} and~\ref{lem:end_signed} apply since the complement has positive length.

After a witness $l$ the only possible exits from $\mathcal X_j$ are the end of the index range or failure of $x<B_j^*$ or $v>2x-2s_j$.
Each exit is permanent.
Thus $X_j^-$ is nondecreasing and acts only on lists of at least four positions.
On three low singletons the new polygon is disjoint from the old gains since $x>\xi_j^*$, $v<a-x/2$ and $\mathcal M_j$ is empty here.
It raises the value from $-2$ to zero.
At any earlier index $l\ge1823$ retaining this list we have $z<\alpha_l$, $x<B_l^*$ and $v>2x-2s_l$.
When $x<\xi_l^*$ the ordinary indicator or $L_l$ already gives zero.
Indeed $v<(1-x)/2<x+s_l$ by $x>(4\alpha_l-1)/3$, and $x>\max(\alpha_l-2s_l,\alpha_l-\beta_l)$.
Otherwise $v<\alpha_l-x/2$ gives membership in $\mathcal X_l$.
For $v>\alpha_l-x/2$ the same lemma gives zero by the ordinary indicator or one of its two polygons.
The tests through $1822$ are zero on such triples by Lemmas~\ref{lem:early} and~\ref{lem:seven_values}.
This proves sign and order, with the same bounds and support as before.

For the mass put $G_j^{\rm x}$ equal to the centroid bound in Definition~\ref{def:three_mass} on $\mathcal X_j$, zero on an empty polygon.
Starting at $1823$, take consecutive groups with last indices in the set
\[
 \{1822+10i:i\in\mathbb Z,\ 1\le i\le59\}\cup\{2412+50i:i\in\mathbb Z,\ 1\le i\le32\}\cup\{4060,4071\}.
\]
Use the same counts on retained lists through the last index $J$ of a group even if the available range for $c$ ends earlier.
Every choice in $X_j^-$ persists to $J$.
For the witness $l$ we have $\alpha_l\le T$, since the first four entries of $\mathcal A$ exceed $\alpha_l$ by $x<B_l^*$ and the fifth by $v>2x-2s_l$.
Also $\tau(x)<\alpha_l$ since $x>\xi_l^*$.

Use the cells of Lemma~\ref{lem:poly} at $J$ with all singletons low before the additional cuts.
Every relevant list has low singletons since $v<z<\alpha_l$, and has size $4\le n\le10$ since $8s_J>0.44$.
For each choice $q<r<v$ with $x:=q+r$ put $a:=\alpha_J$.
Impose in order
\[
 x>0.260,\quad v>x,\quad z>v,\quad z>0.4,\quad
 r+v<a,\quad z<a,\quad \tau(x)<a .
\]
Here $z>0.4$ since $x+v<\alpha_l+x/2<0.44+0.143$.
For each $t$ in $\mathcal A$ in order and then $t:=\alpha_{2412}$ impose
\[
 r+v<t,\qquad 4\tau(x)<3t+v+x/2,\qquad 4z<3t+v+x/2.
\]
For $n=4$ and $J\le2412$ keep only the parts with an entry of $\mathcal A$ below $a$, cutting at the first such entry in order.
Indeed the complement is a singleton, so an exit must already have occurred.
The omitted equalities have zero measure.
Sum twice the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections to obtain $C_J^{\rm x}$.
Thus Lemma~\ref{lem:mass_law} gives the bound with
\[
 \epsilon_j^{\rm x}:=[G_j^{\rm x}]_{12}+[-C_J^{\rm x}]_{12}
\]
and with zero before $1823$.
Integer division gives the stated values.
\end{proof}

\subsection{Removal of composites with a balanced product}

\begin{definition}\label{def:strip_family}
For $j\le1705$ put $\widehat f_{i,j}:=\check f^{\rm x}_{i,j}$ and $\Pi_j:=0$.
Otherwise put
\[
 \delta_{\rm s}:=0.0001917,\qquad
 \tau_j:=\max(A_{1705},\alpha_j-\delta_{\rm s}).
\]
Set $\widehat f_{i,j}:=0$ on retained composites for which a low subset has length above $\tau_j$.
Keep $\widehat f_{i,j}:=\check f^{\rm x}_{i,j}$ elsewhere.
Write $\widehat\nu_j$ for its mass, suppressing $c$.
For these indices define $\Pi_j$ by the rational calculation below, using the same value for all available $c$.
\end{definition}

\begin{lemma}\label{lem:seven}
For the family of Definition~\ref{def:strip_family} at every available index,
\[
 \widehat f_{i,j}\in\mathcal E_{i,0}^*(d_j^+),\qquad
 \widehat\nu_j\ge\widehat\rho_j+\Pi_j>-0.185 .
\]
The functions are bounded, are at most $\pi_{a_i}$ and are nonincreasing in $j$.
All prime factors on their support exceed $X^{0.0598}$ for large $X$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:first_split}. We need only consider $j\ge1706$.
At $1705$ every composite of negative value has all pairs low at $A_{1705}$, so every proper subset has length below $A_{1705}$ or above $1-A_{1705}$.
For $j\ge1706$ a negative value of the modified test requires every subset length to be below $\tau_j$ or above $1-\tau_j$, by complementation.
The thresholds $\tau_j$ are nondecreasing, including at the changes of formula for the tests.
An earlier negative value therefore forces all subsequent values to agree with those of the unmodified tests.
This proves the order since the tests are nonpositive on composites and unchanged on primes.

For the difference of the tests, separate all prime factors on each possible list.
There are at most sixteen positions, and the support and the values are determined by finitely many rational linear comparisons in their lengths.
For this assertion eliminate the auxiliary variable of Definition~\ref{def:cuts} as there.
Use prime intervals of ratio $1+(\log X)^{-L}$.
The discarded boundary boxes contribute arbitrary logarithmic saving by Lemma~\ref{lem:exceptional} and the boundary count in Lemma~\ref{lem:later} with $0.0598$ in place of $0.066$.
On each remaining box choose one subset witnessing the removal and group it against its complement.
Its product has exponent between $\tau_j-o(1)$ and $\alpha_j+o(1)$, where
\[
 \tau_j\ge\alpha'_j-0.0000009,\qquad \alpha_j<0.4701 .
\]
Both groups have divisor-bounded coefficients.
For the smaller group fix all but one prime and use Lemma~\ref{lem:prime_interval} on that prime.
For a unit class only fixed factors coprime to the modulus contribute on either side of the discrepancy.
Summing over fixed factors costs at most a fixed power of $\log X$ in the relative error by the harmonic sum.
Thus Lemma~\ref{lem:gain} at $\theta'_j$ applies with $C=k$, and we can choose the logarithmic saving after fixing $L$.
This proves the distribution assertion, and Lemma~\ref{lem:mass_law} gives existence of the masses.

We give the calculation of the additional lower bound for the mass.
It suffices to integrate any nonnegative lower bound for $-\check f^{\rm x}_{i,j}$ on the removed lists, with density $1/\prod_i u_i$ on the ordered simplex.
For $1706\le j\le1822$ use
\[
 R_j:=\frac{3125}{720}((5\alpha_j-2)^4-(5\tau_j-2)^4).
\]
Indeed the five-prime lists with largest pair length between the two cutoffs have value $-24$ by Lemma~\ref{lem:seven_values}.
Use the volume in Lemma~\ref{lem:early} and the density lower bound $5^5$ from the arithmetic-geometric mean inequality.

For $j\ge1823$ write $a:=\alpha_j$, $s:=s_j$, $\beta:=\beta_j$, $\tau:=\tau_j=a-\delta_{\rm s}$ and $\xi:=\xi_j^*$.
For the three-prime contribution put $H:=B_j^*$ if $j\le2412$ and $H:=\xi$ otherwise.
Write $y_+:=\max(y,0)$ and use
\[
\begin{aligned}
 x_0&:=\max(b'_j,\min(b_j,2s+\delta_{\rm s})),\\
 x_1&:=\max(a/2,\min(5a-2-\delta_{\rm s},a-\beta)),\\
 x_2&:=\min(\xi,3s+\delta_{\rm s}),\\
 B&:=(1-a)/2-x_0-(x_2-\max(x_0,x_1))_+-(H-\max(x_0,\xi))_+,\\
 R_{j,3}&:=\frac{8\delta_{\rm s} B_+}{\tau(1-\tau)^2} .
\end{aligned}
\]
Take $\tau<z<a$ and $x_0<x<(1-a)/2$, setting $v:=1-x-z$.
These are retained lengths $x<v<z$ since $s<b'_j$ and $1-b'_j<2\tau$ by substitution.
Since $x>x_0$, we have $x>b'_j$ and either $x\ge b_j$ or $x\ge2s+\delta_{\rm s}$.
In the latter case $v=1-x-z<1-2s-a=a-s$.
Thus $A_j^*(x,v)=0$ in both cases.
Membership in $U_j$ is impossible since $\tau>0.426$.
Membership in $\mathcal M_j$ is impossible since $z>a-\delta_{\rm s}$ here and $z<a-0.006$ in that region by Lemma~\ref{lem:middle_block}.
Membership in $L_j$ requires $x_1<x<x_2$.
Indeed $v<x+s$ implies $x>a/2$, while $v>a-2s$ implies $x<3s+\delta_{\rm s}$, and $v>2a-2x-s$ implies $x>5a-2-\delta_{\rm s}$.
The gains of Definitions~\ref{def:further_three} and~\ref{def:first_split} require $\xi<x<H$.
After removing these two intervals the test is at most $-2$ by Lemmas~\ref{lem:short_loss} and~\ref{lem:end_signed}.
Now $xv\le(1-z)^2/4$ and $z(1-z)^2$ decreases for $z>1/3$.
This proves the bound $R_{j,3}$ using $x,z$ as coordinates.

For $n=5,6$ and $0<d\le\delta_{\rm s}$ define $R_{j,n}(d)$ as follows.
Use the cells of Lemma~\ref{lem:poly} with all singletons low and without a center.
For $n=5$ impose $u_1<\beta$.
In each cell process the inclusion-maximal low sets in increasing subset index.
For each set $S$ take the part of the remaining cell with $u(S)>a-d$ and remove it before proceeding.
Thus all parts are disjoint and lie in the removed region.
Take on each part the weight $W:=-\Omega^0_{a_i,j}$.
For $n=5$ and $j\ge2413$ take separately the weight $W:=2D_j^-$.
Both are nonnegative and their sum is at most $-\check f^{\rm x}_{i,j}$.
Indeed the ordinary sign follows from Lemmas~\ref{lem:poly} and~\ref{lem:end_signed}.
Each choice in $Y_j(c)$ cancels a distinct subtraction outside $\mathcal T_j$ by Lemma~\ref{lem:strip_record} and the corresponding argument at the extra indices.
The choices in $Y_j^{\rm m}$ cancel further distinct subtractions outside $\mathcal T_j$ by Lemma~\ref{lem:middle_block}.
All other modifications on these lists are nonpositive.
At the extra indices the ordinary calculation away from centers is unchanged since $C_j(S)=1$ for the minimal high sets of size at least three by the proof of Lemma~\ref{lem:end_signed}.

For each weight on each part compute
\[
 T_i:=\int u_i W(u)\,\d u,\qquad M:=\sum_{i=1}^n T_i .
\]
These integrals use ordinary volume in the first $n-1$ coordinates.
For the first weight integrate the negative of the constant $C_0$ in Lemma~\ref{lem:poly} and add twice each indicator in Definition~\ref{def:correction} for the minimal high sets of size at least three.
There are no pair contributions.
Use the disjoint cases $x<b'_j$ and $b'_j<x<b_j$, $v>a-s$ for $A_j^*$.
For the second weight enumerate a singleton and an ordered pair of disjoint pairs exhausting the five positions, imposing $U_j$ on their totals as in Lemma~\ref{lem:three_partitions}.
Each indicator is integrated by the cuts in its definition and the triangulation of Lemma~\ref{lem:mass_cubature}, multiplying the volume by the coordinate of the centroid.
If $M=0$ use zero. Otherwise add
\[
 \frac{M^{n+1}}{\prod_i T_i}
\]
to $R_{j,n}(d)$.
This bounds the weighted integral with density $1/\prod_i u_i$ from below by Jensen's inequality for the probability measure $W(u)\,\d u/M$.

For $1823\le j\le4060$ put $R_j:=R_{j,3}+R_{j,5}(\delta_{\rm s})$ and at the extra indices add $R_{j,6}(\delta_{\rm s})$ to this expression.
Write $[y]_{12}:=10^{-12}\lfloor10^{12}y\rfloor$.
Start with $\Pi_j:=[R_j]_{12}$.
For $l=3001,3005,\ldots,4057$ put $d:=\delta_{\rm s}+\alpha_l-\alpha_{l+3}>0$ and add $[R_{l,6}(d)]_{12}$ to each of $\Pi_l,\ldots,\Pi_{l+3}$ at the available indices.
Indeed the six-position lists used at $l$ stay retained, and the witnessing subset has length above $\tau_{l+3}$.
Its length is still low at each subsequent index in the group.
The tests before removal are nonincreasing by Lemma~\ref{lem:first_split}, so the same lower bound applies throughout the group.
The groups are disjoint and no other contribution there uses six positions.
Integer division gives $\sum_{j=1706}^{4071}\Pi_j=2.507691343758$ for $c=0$.

For $2601\le j\le4071$ write $W_j$ for the sum of the second and fifth bounds in Definition~\ref{def:three_mass} at $j$.
Let $V_j$ be the third bound with its prescribed subtraction through $4060$, and at the extra indices use the direct upper bound for $2(D_j^{(2)}+D_j^{(3)})$ in Lemma~\ref{lem:end_signed}.
These are the original costs before the changes of Definition~\ref{def:switched}.
Divide $2601,\ldots,4060$ into consecutive groups of ten and take each extra index as a group of one.
In a group with first and last indices $i_0,i_1$ put $a:=\alpha_{i_1}$ and $\beta:=\beta_{i_0}$.

Calculate a common bound $V'$ for the modified pair costs as in Lemma~\ref{lem:end_signed} at $i_1$, with $z<0.414$ in place of $z<0.426$ and omitting the last cut $3z-p>1$ for $i_1\le4060$.
Both counts are nondecreasing on retained lists in the group.
Also $2\beta_{i_1}+11s_{i_1}>1$ and $2\beta_{i_1}+2s_{i_1}>a$ by substitution, so the same list sizes suffice, including the cases with a high singleton.

We give a common upper bound $W'$ for twice the sum of the restricted counts $D_j^*,D_j^{\rm w}$ and the new $D_j^{\rm v}$.
Take three positions of lengths $x,q,r$ with $q<r$.
For the first count put $z:=q+r$, $v:=1-x-z$.
For the second and third counts put $v:=q+r$, $z:=1-x-v$.
For a real $A$ let $\mathcal L_{\rm w}(A)$ be the following ordered list of inequalities,
\[
 x+r<A,\qquad v>x+1-2A,\qquad x>0.8996375-3A/2,
\]
followed for the first and third counts by $q>1-2A$, and for the second by
\[
 x+q<3A-1,\qquad v<3A-1,\qquad
 x>q+1-2A,\qquad r>q+1-2A .
\]
Every choice counted at $j$ satisfies $\mathcal L_{\rm w}(\alpha_l)$ for its witness $l$.
Indeed $x>b'_l\ge\beta_l$ by membership in $U_l$ and the other comparisons are the witness conditions.
For the second count $v<3\alpha_l-1$ and $2x+v<4\alpha_l-1$ give $\max(F_1,F_2)<\alpha_l$, so $(x,v)\in\mathcal W$.
Also $\alpha_l<\min(a,\tau(x),F(x,v))$ with $\tau$ from Definition~\ref{def:three_mass}.
Hence $\mathcal L_{\rm w}$ holds at all three arguments.
The remaining condition $x\ge\xi^*_j$ or $\alpha_j\ge F(x,v)$ gives $\tau(x)<a$ or $F(x,v)<a$ away from the boundaries.

Every such list remains retained at $i_1$.
All singletons are low since $x<0.27$ and $v<z<0.426$.
There are at least four positions and at most ten since $8s_{i_1}>0.426$.
For every size $n$ in this range take all cells with low singletons in Lemma~\ref{lem:poly} at $i_1$ before additional cuts.
Use all choices of the three marked positions, separately for the three counts.
For the first impose $q<\beta$ initially.
Put $Z:=0.414$ for the first two counts and $Z:=0.426$ for the third.
In each case impose in order
\[
 x>0.207,\qquad x<0.27,\qquad z<Z,\qquad v<z,\qquad x>z-0.206,
\]
then $\mathcal L_{\rm w}(\tau(x))$ and $\mathcal L_{\rm w}(a)$.
For the third count now impose $z>0.414$.

On the part $x>0.210$, $v>1/3$ impose $\mathcal L_{\rm w}$ in turn at $F_3,0.4655,(1+z)/3,F_5$.
Keep the part with $\tau(x)<a$.
On $\tau(x)>a$ keep everything if $a>0.4655$.
Otherwise keep the parts where one of $F_3,(1+z)/3,F_5$ is below $a$, separating them at the first such comparison in this order.
For the first and third counts also take the parts $x<0.210$ and $x>0.210$, $v<1/3$.
On each split by which of $F_1,F_2$ is larger, impose $\mathcal L_{\rm w}$ at this larger value $F$ and keep the parts $\tau(x)<a$ and $\tau(x)>a$, $F<a$.
Use the indicated cut order throughout.
The omitted boundaries have zero measure since $x,q,r$ vary in three dimensions and $a\ne0.4655$ by substitution.
Sum twice the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections to obtain $W'$.
Every charged choice is covered and the separate enumeration keeps its multiplicity.

In the proof of Lemma~\ref{lem:middle_price} replace the two costs $W_j,V_j$ by $W',V'$ before rounding down the original $\Delta_j$ or the corresponding signed bound at an extra index.
All other terms in the proof of that mass estimate are unchanged.
Consequently we may add to $\Pi_j$ the quantity
\[
 \epsilon_j^{\rm v}:=[W_j+V_j-W'-V']_{12},
\]
with zero for $j<2601$.
The minimum is $-0.003686498168$. The sum is $3.480603549658$ through index $4071$.
Finally add $\epsilon_j^{\rm m}$ from Lemma~\ref{lem:middle_price} and $\epsilon_j^{\rm x}$ from Lemma~\ref{lem:first_split} to $\Pi_j$.
The sum through $4071$ at $c=0$ is $8.818086971779$.
All terms of $\Pi_j$ other than $\epsilon_j^{\rm v},\epsilon_j^{\rm m},\epsilon_j^{\rm x}$ are nonnegative.
Here $\widehat\rho_j>-0.092$ by Lemma~\ref{lem:before_strip} through $4067$ and by substitution in Definitions~\ref{def:end_signed} and~\ref{def:seven_family} thereafter.
This gives $\widehat\rho_j+\Pi_j>-0.185$.
\end{proof}

\subsection{A finer subtraction on two primes}

\begin{definition}\label{def:finer_upper}
Use $d\in\mathcal D\cup\mathcal J$.
Put $a:=\alpha_d$, $\beta:=\beta_d$, $z_{d,d+1}:=a$ and $z_{d,1705}:=A_{1705}$.
For $1706\le j\le d$ put $z_{d,j}:=\tau_j$.
For $1705\le j\le d$ let $G^\circ_{h,d,j}$ be the function in Definition~\ref{def:two_prime} on the interval $[z_{d,j},z_{d,j+1})$ in place of $[\zeta_j,\zeta_{j+1})$, with the same formula at $j=d$.
Write $\mu^\circ_{d,j}$ for its mass.
Put
\[
 P_d(x):=4(x-\beta)^2+8(x-1/2)^4+\frac{32}3(1/2-\beta)(x-1/2)^3.
\]
\end{definition}

\begin{lemma}\label{lem:finer_upper}
For every index of Definition~\ref{def:finer_upper},
\[
 \pi_{a_i}+\sum_{j=1705}^{d}G^\circ_{a_i,d,j}\le g_{a_i,d},\qquad
 G^\circ_{a_i,d,j}\in\mathcal E_{i,0}^*(d_j^+),\qquad
 \mu^\circ_{d,j}\ge\frac{P_d(z_{d,j+1})-P_d(z_{d,j})}{1-3\beta}.
\]
\end{lemma}
\begin{proof}
The cuts are nondecreasing and the total function is unchanged by repartitioning the same interval.
The proofs of Lemmas~\ref{lem:two_prime} and~\ref{lem:end_signed} apply since $z_{d,j}\ge\alpha'_j-0.0000009$ and the upper endpoint is at most $a$.
All $x$ in the intervals exceed $\beta$.
Thus in the mass integral of Lemma~\ref{lem:two_prime} the integrand is at least $P'_d(x)/(1-3\beta)$ by $1/(x(1-x))\ge4+16(x-1/2)^2$.
\end{proof}

\subsection{Removing further composite contributions}

\begin{definition}\label{def:upper_chain}
For $d\in\mathcal D'\cup\mathcal J$ use Definition~\ref{def:seed} to set
\[
\begin{aligned}
 \mathcal K_0&:=\{\mathsf U_{12}(2300+12i):i\in\mathbb Z,\ 0\le i<22\},\\
 \mathcal K_d&:=\{r\in\mathcal K_0:r<d\}\cup\{d\},\qquad
 \mathcal L_d:=\mathcal K_d\cup\{1850,1851,\ldots,2280\}.
\end{aligned}
\]
For the other $d\in\mathcal D$ take $\mathcal L_d:=\emptyset$.
Write $r^+$ for the successor of $r\in\mathcal L_d$ in $\mathcal L_d\cup\{\infty\}$.
Put $a_r':=\alpha'_r$ and $a_\infty':=\alpha_d$ for fixed $d$.
Set $H_{h,d,\infty}:=g_{h,d}$.

For $r\in\mathcal L_d$ use $g_{h,d}$ restricted to lists retained at cutoffs $\alpha'_r,s'_r$.
On those lists make just one further change.
In the test $C_d(S)$ for triples use $\alpha'_r,s'_r$ in place of $\alpha_d,s_d$.
Denote the resulting function by $H^0_{h,d,r}$.
In particular the weights of Definition~\ref{def:affine_upper}, $\beta_d$ and the adjustment at $d\in\mathcal J$ stay fixed.

For $r\in\mathcal L_d$ with $r\le2280$ put
\[
\begin{aligned}
 c_r&:=2s'_r,\\
 l_{d,r}&:=a'_r-\beta_d,\qquad
 J_{d,r}:=(l_{d,r},c_r),\qquad f_{d,r}(x):=r_d(x)\ind_{J_{d,r}}(x).
\end{aligned}
\]
Here $r_d$ denotes $r$ in Definition~\ref{def:upper_test}.
Write
\[
\begin{aligned}
 p_{d,r}&:=(c_r-\beta_d)^2-(l_{d,r}-\beta_d)^2,\\
 y_{d,r}&:=\beta_d+\frac{2((c_r-\beta_d)^3-(l_{d,r}-\beta_d)^3)}{3p_{d,r}},\qquad
 e_{d,r}:=\frac{p_{d,r}}{(1-3\beta_d)y_{d,r}(1-y_{d,r})}.
\end{aligned}
\]
On the lists retained at $\alpha'_r,s'_r$ put $F_{h,d,r}:=f_{d,r}(x)$ on two positions with smaller length $x$.
On retained lists of five positions with all pairs low put $F_{h,d,r}:=6\sum_i f_{d,r}(u_i)$.
Set $F_{h,d,r}:=0$ elsewhere.
Use $F_{h,d,r}:=e_{d,r}:=0$ for $r>2280$.
Take $H_{h,d,r}:=H^0_{h,d,r}-F_{h,d,r}$ for finite $r$ and $H^0_{h,d,\infty}:=H_{h,d,\infty}$.

For each $r\in\mathcal L_d$ add to $G^\circ_{h,d,r}$ the function
\[
 H_{h,d,r^+}-H_{h,d,r}-G_{h,d}[a_r',a_{r^+}'),
\]
where $G_{h,d}[x,y)$ denotes the function of Definition~\ref{def:two_prime} with interval $[x,y)$.
Write $G^\dagger_{h,d,j}$ for the resulting functions for $1705\le j\le d$, with no change at $j\notin\mathcal L_d$.
Denote their masses by $\mu^\dagger_{d,j}$.

For $d\in\mathcal D'\cup\mathcal J$ and $n=4,5,6$ let $B_{d,\infty,n}$ denote the unrounded bound on the integral for $n$ low singletons in the calculation of $C_d$ in Lemmas~\ref{lem:affine_upper} and~\ref{lem:end_signed}, excluding the separate bounds for the omitted pair terms and the additions at low singletons or low pairs.
For $r\in\mathcal K_d$ perform the same calculation with $\alpha'_r,s'_r$ for retention, the cuts at $w(S)=\alpha'_r-s'_r$ and the cuts for $C_d(S)$, keeping the coefficients at $d$.
Keep the same bisections, but on each final simplex of volume $V$ use
\[
 \frac{V}{n}(\prod_i b_i)\sum_i b_i g_i,\qquad
 b_i:=2^{-25}(1+\lfloor2^{25} f_i^{1/(n+1)}\rfloor),
\]
where $f_i,g_i$ are the vertex values of the reciprocal product and of the upper bound on the weight, as in Lemma~\ref{lem:majorant}.
Call the resulting integral bound $B_{d,r,n}$.
For $r\in\mathcal L_d$ let $q(r):=\min\{v\in\mathcal K_d:v\ge r\}$.
For $r\in\mathcal L_d$ and $1705\le p\le d$ put
\[
\begin{aligned}
 b_{d,r}&:=\sum_{n=4}^6
 (\lceil10^9 B_{d,\infty,n}\rceil-1-\lceil10^9 B_{d,q(r),n}\rceil),\\
 \delta_{d,p}^+&:=\max(\{0\}\cup\{10^{-5}\lfloor b_{d,r}/10^4\rfloor+e_{d,r}:r\in\mathcal L_d,\ r\ge p\}).
\end{aligned}
\]
Use $\delta_{d,p}^+:=0$ when $\mathcal L_d$ is empty.
\end{definition}

\begin{lemma}\label{lem:upper_chain}
For $1705\le j\le d$ the functions $G^\dagger_{a_i,d,j}$ are nonnegative, uniformly bounded and belong to $\mathcal E_{i,0}^*(d_j^+)$.
Every prime factor on their support exceeds $X^{0.0598}$ for large $X$.
For $1705\le p\le d$ we have
\[
 \pi_{a_i}+\sum_{j=1705}^{d}G^\dagger_{a_i,d,j}\le g_{a_i,d},\qquad
 \nu_d^+-\sum_{j=p}^d\mu^\dagger_{d,j}
 \le C_d-\frac{P_d(\alpha_d)-P_d(z_{d,p})}{1-3\beta_d}-\delta_{d,p}^+ .
\]
\end{lemma}
\begin{proof}
If $\mathcal L_d$ is empty, apply Lemma~\ref{lem:finer_upper}.
Otherwise fix $h:=a_i$ and suppress $h,d$ in $H$.
Lists retained at cutoffs $\alpha'_r,s'_r$ are retained at every later cutoff, including $\alpha_d,s_d$, with all low and high statuses unchanged.
The triple test increases with these cutoffs by Definition~\ref{def:cuts}.

Consider a minimal high triple with at least one length below $\beta_d$.
If its complement has at least two positions, split the complement into two nonempty parts.
The shorter part has length strictly less than half the complementary length by unique factorization, and strictly above $s'_r$ on a list retained at $r$.
Equality with this rational cutoff is excluded by unique factorization.
It passes every comparison in the modified triple test by retention.
Otherwise the complement is a singleton, which forms a high pair with each member of the triple by minimality.
Thus only a four-position center can be affected by the change in the test.
Here $q(S)=0$, and at test value zero the coefficient is $\xi(S)$.
This gives value zero for $U_{h,d}$ before the pair omission by the center calculation of Lemma~\ref{lem:majorant}.
The omission and the additional terms at low singletons or low pairs can only increase this value.
At test value one the coefficient is at least $\xi(S)$.
All other terms are unchanged on previously retained lists.
Consequently $0\le H_r^0\le H_{r^+}^0$, including the newly retained lists by Lemmas~\ref{lem:affine_upper} and~\ref{lem:end_signed} and the same center calculation.

We give a representation of $F_r$ by marked terms.
For $r\in\mathcal L_d$ with $r\le2280$ abbreviate $A:=a'_r$, $s:=s'_r$, $b:=\beta_d$ and $f:=f_{d,r}$.
By substitution,
\[
 0.4299<A<0.4371,\quad 0.1945<b<0.214,\quad
 0.251<c_r<0.281,\quad b<A/2<A-b<c_r.
\]
For a set $S$ put $f_S:=\sum_{i\in S}f(u_i)$.
On a retained list take the sum of the following terms.
\begin{itemize}
\item For every low set $S$ take $(-1)^{|S|+1} f_S$.
\item For every minimal high triple $S$ take $2f_S$.
\item For every partition into one distinguished position of length $x$ and two nonempty sets of lengths $v<z<A$ take $-f(x)$.
\end{itemize}
We show that this sum equals $F_r$.
A list with a high singleton gives just the two-position contribution, or zero at all other sizes, by the binomial theorem.
On three low singletons each term at one position cancels with its partition term.

Fix a length $x\in J_{d,r}$ on a longer list of low singletons.
Since $A-2s<x<2s$, it cannot coexist with a low triple.
Indeed it cannot belong to such a triple, and otherwise adjoining it to any pair in the triple produces a sum above $A$ and below $2s+A-s=1-A$, contrary to retention.
Every retained list of at least six positions has a low triple by taking a triple and its complement.

On four low singletons each partition contributing at $x$ has a pair of sum below $A$ among its two other blocks.
The pair forms a minimal high triple with $x$.
Indeed either member has length below $A-s$ and therefore has low sum with $x$ by $x<2s$ and retention.
The triple is high since its complement is a low singleton.
Conversely each minimal high triple containing $x$ gives just this partition by deleting $x$ and using the remaining pair and the complement.
Without a center there is no minimal high triple, and the low sum is $-2f(u)$ for the smallest length $u<(3A-1)/2<A/2$, hence zero, as in Lemma~\ref{lem:majorant}.
At a center the leaves $S$ form the only minimal high triple.
The center has length above $1-3A/2>c_r$, and the low sum is $-f_S$ by the binomial theorem.
This cancels with $2f_S-f_S$ from the triple and partitions.

On five low singletons all pairs must be low since the complement of a high pair would be a low triple.
Every triple is then minimal high.
At $f(x)$ the low sets give coefficient $1-4=-3$, the six triples give $12$ and the partitions give $-3$, once for each partition of the remaining positions into two pairs.
The pair products are distinct by unique factorization.
This proves the representation.

We next verify $F_r\le H_r^0$.
The two-position claim follows from $f\le r_d$ and $x<A$ on the interval in question.
On five positions with all pairs low suppose there is a length $x\in J_{d,r}$.
Each other length is below $A-x<b$, so $x$ is unique and $1-x<4(A-x)$ gives $x<(4A-1)/3<0.255$.
Write $Z:=1-3b$.
The low sum of $H_r^0$ is $6-3r_d(x)$.
There are six triples containing $x$ and four omitting it, with two and three lengths below $b$ respectively.
Their tests $C_d$ with the modified cutoffs all pass by splitting the complement.
Over all triples $S$ we have
\[
 \sum_S ZD(S)=6(4b-1+x),\qquad
 \sum_{S:\,x\notin S} ZD(S)\ge4(4b-1+x),
\]
where $x$ also denotes its position.
Indeed for each small length among the other four positions there are three partitions into two pairs, and the smaller pair in each contributes to $D$ at this length.
In at least two of them the larger pair contains $x$, since the largest of four distinct lengths paired with either of the next two beats the remaining pair.
Applying $k(S)\ge\phi_d(S)$ to the ten triples gives
\[
\begin{aligned}
 10^4 Z(H_r^0-F_r)
 &\ge 60000 Z-180000(x-b)
  +4(-35954-59165b)+6(-22345-12987b)\\
 &\quad+3(80325+32714)(1-x)+6\cdot45504x
  +(6\cdot9602+4\cdot10398)(4b-1+x)\\
 &=22027+82234b-146889x>0 ,
\end{aligned}
\]
where the first step follows by summing the indicated affine lower bounds and using the two estimates on $D$, the second by collecting terms, and the third by $b>0.1945$ and $x<0.255$.
This proves nonnegativity of $H_r$ on newly retained lists.
On previously retained lists $F_r$ cannot increase because the intervals shrink and the pair statuses stay unchanged.
Thus $0\le H_r\le H_{r^+}$ throughout.

On two primes of smaller length $x\ge z_{d,1705}$ the value of $H_r$ is $r_d(x)\ind_{\{x<a'_r\}}$, writing $r_d$ for $r$ in Definition~\ref{def:upper_test}.
Indeed $s'_r<0.15$ at finite $r$, and the extra terms vanish as in Lemmas~\ref{lem:two_prime} and~\ref{lem:end_signed}.
The subtracted slice is precisely the increment on this range.
This gives nonnegativity of the added functions.
They vanish on primes, where $H_r=1$.
On two primes in the stated range Lemma~\ref{lem:finer_upper} still applies, and elsewhere the added differences telescope to at most $g_{h,d}$ on composites.
This proves the pointwise bound.

At finite $r$, $H_r^0$ belongs to $\mathcal E_{i,0}^*(d_r^+)$ by the proof of Lemma~\ref{lem:majorant} with the following checks.
Before removing the exclusion of balanced subsets, express the low and minimal high conditions and the condition counted by $q(S)$ at $\alpha'_r$, which gives identical tests on retained lists.
In each term needing a prime set aside its length is below $\beta_d\le\beta_r$.
The other marks form a low set at $\alpha'_r$, including in the extra terms of Definition~\ref{def:affine_upper}.
The unmarked integer is nonempty since $\alpha'_r+\beta_d<1$.
The roughness satisfies $0.0598<s'_r<0.148$, so the expansion and exceptional set estimates in Lemmas~\ref{lem:later} and~\ref{lem:end_signed} apply.
At a first crossing the exponent is between $\alpha'_r-o(1)$ and $1-\alpha'_r+o(1)$ since $s'_r=1-2\alpha'_r$.
Without a crossing the smooth exponent is at least $1-\alpha'_r-\beta_r-o(1)=2\theta'_r-0.7499992-o(1)$.
Thus Lemmas~\ref{lem:gain} and~\ref{lem:late_smooth} apply.
For $F_r$ the low terms are treated in the same way.
For a contributing minimal high triple mark all three primes.
Besides the length $x$ in $J_{d,r}$ each of the other two lengths is below $a'_r-x<\beta_d$ by minimality.
Set one of them aside, leaving a low marked product.
For a partition term take three rough factors of lengths $x,v,z$.
The first is a singleton since $x<2s$ and every prime on a retained list has length at least $s$.
Each pair is high since the remaining length is low.
Repeat the argument of Lemma~\ref{lem:further_three} with $A,s$ in place of $a,s_j$ for retention and with the first block distinguished.
At a first crossing the exponent is at most $A+s+o(1)=1-A+o(1)$.
When every smooth pair has exponent at least $1-A-o(1)$ the residual exponent $w$ satisfies
\[
 s+w\le x+o(1)<2s+o(1)<s+w_*(\theta'_r),
\]
where the first step follows by adding the two pair bounds involving the first block and subtracting the sum of the three smooth exponents, the second uses the cutoff and the third follows by substituting the two endpoints $r=1850,2280$ in the three affine comparisons.
Thus Lemma~\ref{lem:three} applies.
It follows that $H_r$ has this distribution.
The two-prime slice has the same distribution by the proof of Lemma~\ref{lem:finer_upper} since its interval starts at $\alpha'_r$.
The modulus families are nested, so the distribution holds for the differences as well.
The roughness gives the stated support and a uniform bound on the number of terms.
The masses exist by Lemma~\ref{lem:mass_law} as in Lemma~\ref{lem:majorant}.

For the new simplex rule let $\lambda_i$ denote the barycentric coordinates.
The geometric mean of the $n$ lengths and $1$ is concave and equals the reciprocal product to power $-1/(n+1)$.
Thus the integrand on the simplex is bounded above by
\[
 (\sum_i\lambda_i g_i)(\sum_i\lambda_i/b_i)^{-n-1}.
\]
Here the weight has the same convex upper bound as in Lemma~\ref{lem:affine_upper}.
To integrate, write $x_i=t\lambda_i$ on the positive orthant with $t:=\sum_i x_i$.
For each $j$ we have
\[
 b_j\prod_i b_i
 =\int_{(0,\infty)^n}x_j e^{-\sum_i x_i/b_i}\,\d x
 =n!\int_{\sum_{i<n}\lambda_i<1,\ \lambda_i>0}
 \frac{\lambda_j\,\d\lambda_1\cdots\d\lambda_{n-1}}{(\sum_i\lambda_i/b_i)^{n+1}},
\]
where the first step follows by separate integration and the second by the substitution with Jacobian $t^{n-1}$ followed by integration in $t$.
Multiplication by $(n-1)!V$ for the given simplex and summation with weights $g_j$ give exactly the new rule.

Write $m_r$ for the mass of $H_r$, so $m_\infty=\nu_d^+$.
For finite $r$ use the original bounds for the additional nonnegative terms at low singletons or low pairs and for the omitted pair cost, since the new ranges are subsets of the old ones.
Retain the bounds on at least seven positions, where the change in the triple test has no effect.
For four to six low singletons the preceding calculation applies, since only the retention and triple cuts have changed.
In particular at four-position centers where the new test is zero for a triple with a length below $\beta_d$, the contribution before the pair omission is zero.
For $r\notin\mathcal K_d$ we may use all bounds on contributions of at least three positions for $H^0_{q(r)}$ since $H^0_r\le H^0_{q(r)}$.
The two-prime integral for $H^0_r$ with weight $r_d$ ends at $a'_r$.
For $r\le2280$ the two-prime mass of $F_r$ is at least $e_{d,r}$ by convexity of $1/(x(1-x))$.
Indeed $r_d(x)\,\d x$ on $J_{d,r}$ has total mass $p_{d,r}/(1-3\beta_d)$ and barycenter $y_{d,r}$.
The other contributions of $F_r$ are nonnegative.
As checks, the $384$ integers $\lfloor b_{d,r}/10^4\rfloor$ with $r\in\mathcal K_d$ have minimum $29$, maximum $5626$ and sum $823770$.
For the roots in the simplex rule one may take the integer $(n+1)$-st root of $\lfloor 2^{25(n+1)} f_i\rfloor$ rounded down.
Consequently
\[
 m_r+\int_{a'_r}^{\alpha_d}\frac{r_d(x)}{x(1-x)}\,\d x
 \le C_d-e_{d,r}+\sum_{n=4}^6(B_{d,q(r),n}-B_{d,\infty,n})
 \le C_d-e_{d,r}-10^{-9}b_{d,r},
\]
where the first step follows by restoring the full two-prime integral in the calculation of $C_d$ and the second by the rounding rule.

If $\delta_{d,p}^+=0$, use Lemma~\ref{lem:finer_upper} and nonnegativity of the additions.
Otherwise choose a maximizing $r\ge p$.
We have
\[
\begin{aligned}
 \nu_d^+-\sum_{j=p}^d\mu^\dagger_{d,j}
 &\le m_r+\int_{a'_r}^{\alpha_d}\frac{r_d(x)}{x(1-x)}\,\d x-\sum_{j=p}^d\mu^\circ_{d,j}\\
 &\le C_d-e_{d,r}-10^{-9}b_{d,r}-\frac{P_d(\alpha_d)-P_d(z_{d,p})}{1-3\beta_d},
\end{aligned}
\]
where the first step follows by keeping the additions starting at $r$ and telescoping, and the second by the preceding mass bound and Lemma~\ref{lem:finer_upper}.
This proves the assertion since $e_{d,r}+10^{-9}b_{d,r}\ge\delta_{d,p}^+$.
\end{proof}

\section{The weighted sieve}\label{sec:trial}
\subsection{Weighted densities}

\begin{definition}\label{def:fourier}
For $\alpha,n,\ell$ in Definition~\ref{def:weighted} and the average in Definition~\ref{def:omission_average}, let $d_{\alpha,n}$ be the density of the signed measure $E\mapsto\E_\ell^\circ[\theta Y_\alpha(t)\ind_{S\in E}]$.
Set $\Delta:=\pi/8$, $J:=2048$ and $V_{\alpha,n}(s):=\sum_{|q|\le J}\Phi_{\alpha,n}(iq\Delta)e^{-iq\Delta s}/16$.
\end{definition}

\begin{definition}\label{def:rounding}
Use closed intervals with endpoints rounded outwards to $576$ significant binary digits.
Use $1520$ significant binary digits in the one-coordinate integrals of Lemma~\ref{lem:one_coordinate} and the tail calculation of Lemma~\ref{lem:density}.
Enclose a complex number by intervals for its real and imaginary parts.
For a dyadic rounding with unit $u$, round the lower endpoint down to a multiple of $u$.
\end{definition}

\begin{definition}\label{def:aux_integrals}
For $z=0,8$ or $iq\Delta$ with $1\le q\le200000$, use any type present in Definition~\ref{def:law} and put $a:=c/(bT)$, $v:=zT$ and $d:=\delta_0$.
Define
\[
 K_j(h):=\int_0^1\frac{e^{vx}}{(x+h)^j}\,\d x,\qquad
 R_j:=\int_0^1\frac{e^{vx}}{(x+a)(x+d)^j}\,\d x,\qquad
 U_j:=\int_0^1\frac{e^{vx}}{(x+a)^2(x+d)^j}\,\d x .
\]
\end{definition}

\begin{lemma}\label{lem:one_coordinate}
In Definition~\ref{def:aux_integrals}, for $0\le p\le30$ we have
\[
 \mu_p(z)=\frac{T(1+d)^p}{m_2(bT)^2}\sum_{j=0}^p\binom pj(-d)^j U_j .
\]
\end{lemma}
\begin{proof}
Set $t:=Tx$ in Definition~\ref{def:transforms} and expand $Z_*(t)^p=(1+d)^p(1-d/(x+d))^p$.
For the evaluation use $R_0=K_1(a)$, $U_0=K_2(a)$ and, for $j\ge1$,
\[
\begin{aligned}
 jK_{j+1}(h)&=vK_j(h)+h^{-j}-e^v(1+h)^{-j},\\
 (d-a)R_j&=R_{j-1}-K_j(d),\\
 (d-a)U_j&=U_{j-1}-R_j,
\end{aligned}
\]
where the first identity follows by integrating the derivative of $e^{vx}/(x+h)^j$ and each of the next two follows by writing $d-a=(x+d)-(x+a)$.

For $v=0$ use $K_1(h)=\log(1+1/h)$.
Otherwise put $\omega:=v/|v|$.
Substituting $u:=|v|(x+h)$ gives $K_1(h)=e^{-hv}(K(|v|(1+h))-K(|v|h))$, where $K(x):=\operatorname{Ei}(x)$ for $\omega=1$ and $K(x):=\operatorname{Ci}(x)+i\operatorname{Si}(x)$ for $\omega=i$.
For $x<B$ use Euler's constant plus $\log x+\sum_{l=1}^m(\omega x)^l/(l\cdot l!)$, with $\omega:=v/|v|$.
Take $B:=500$, with $m:=192$ for $x<5$ and $m:=1920$ otherwise.
Integrating the Taylor remainder for $e^{\omega t}$ divided by $t$ gives an error at most $e^{x\Re\omega}x^{m+1}/((m+1)(m+1)!)$.

For $x\ge B$ only $\omega=i$ occurs.
In $K(x)=i\pi/2-\int_x^\infty e^{it}\,\d t/t$, integrate by parts $120$ times.
The remaining integral has modulus at most $120!\int_x^\infty t^{-121}\,\d t=119!/x^{120}$.
Enlarge both components by the corresponding remainder.
Use Definition~\ref{def:rounding} throughout, evaluating sine and cosine at the lower endpoint and enlarging by the input width since both derivatives have modulus at most one.
\end{proof}

\begin{lemma}\label{lem:height_bounds}
Set $h_{-1,v}=h_{4096,v}:=0$ and $L_v:=\max_j|h_{j,v}|$.
For $0\le v<31$ we have
\[
 \max_v L_v<3320,\qquad \sum_v L_v<15400,\qquad
 \sum_v\sum_{j=0}^{4096}|h_{j,v}-h_{j-1,v}|<33300.
\]
On $[0,1]$ we have $|\psi_v|<3$ and $|\psi'_v|<93$.
\end{lemma}
\begin{proof}
For $\zeta_s$ in Definition~\ref{def:height_powers} put $z_s:=2^{-50}\lfloor 2^{50}\zeta_s\rfloor$ and $E_n(z):=\sum_{j=0}^n(-z)^j/j!$.
We have
\[
 E_{21}(z_s+2^{-50})\le e^{-\zeta_s}\le E_{20}(z_s),
\]
where the first step follows from the odd Taylor truncation at the upper endpoint and the second step follows from the even truncation at the lower endpoint.
Comparing twentieth powers gives $z_s$ exactly. For each $s$ the interval above, multiplied by $10^{10}$, lies within $0.37$ of a single integer.
These eight integers have sum $56191465274$.

For each $0\le j<4096$ put $a:=11j-40950$, $b':=40950-9j$, $u_0:=1$, $u_1:=a$ and $u_{r+1}:=2au_r-(b')^2u_{r-1}$.
By induction $u_r=(b')^r T_r(x_j)$.
Rational substitution in Definition~\ref{def:height_multiplier} gives $\min_j\kappa_j=0.9643612$ and $\max_j\kappa_j=0.9996140$.
For the integer $2^{57}h_{j,v}$ sum $C_{v,r}\lfloor(2^{33}\kappa_j u_r+(b')^r)/(2(b')^r)\rfloor$ over $0\le r\le26$.
Taking the maxima and summing the absolute values of consecutive differences gives the three bounds.

For $A(z)=\sum_l a_lz^l$ equal to $\psi_v$ or its derivative, put
\[
 c_i:=\sum_{0\le l\le i}a_l\binom il/\binom{96}l\quad(0\le i\le96).
\]
By the binomial theorem $A(z)=\sum_i c_i\binom{96}i z^i(1-z)^{96-i}$.
The maxima of $|c_i|$ over $v,i$ are below $2.892$ and $92.221$, respectively, by rational substitution from Definition~\ref{def:integers}.
The weights are nonnegative and sum to one.
\end{proof}

\begin{lemma}\label{lem:fixed_moment}
For every choice in Definition~\ref{def:weights_extra} and every $\alpha\in\mathcal C$, we can enclose $\Phi_{\alpha,n}(iq\Delta)$ with component errors at most $2\cdot2^{-208}$ for $0\le q\le2048$.
\end{lemma}
\begin{proof}
Use integer centers with unit $2^{-520}$ and let $2^e$ be an upper bound in these units on the sum of the absolute errors of the real and imaginary parts.
First round the moments of Lemma~\ref{lem:one_coordinate} down, checking for each component that the upper endpoint is at most two units above the result.
Thus $e=2$ suffices.
In Definition~\ref{def:transforms}, form
\[
 A_j:=\sum_{p=0}^{22} b_{\alpha,p}\mu_{\epsilon_i,p+j}(iq\Delta)\qquad(0\le j\le8).
\]
The integers $2^{52}b_{\alpha,p}$ have modulus below $2^{100}$ by multiplication.
Sum before rounding down.
We may take $e=56$ since $23\cdot2^{100}\cdot4\cdot2^{-52}+2<2^{56}$.
Set $\nu_j:=[z^j](12500P(z))$ and $\nu^*_j:=[z^j](12500P(z))^2$.
Use $G_{i,0}=A_0$ and
\[
 G_{i,1}=\frac{\lambda^*_{\epsilon_i}}{12500}\sum_{j=1}^4\nu_jA_j,\qquad
 G_{i,2}=\frac{(\lambda^*_{\epsilon_i})^2}{12500^2}\sum_{j=2}^8\nu^*_jA_j.
\]
The squared modulus of every center for $G_{i,0}$ is at least $1/2$ in the original scale by direct comparison.
In particular the true modulus exceeds $1/2$.
Divide the conjugate of the center by its squared modulus, rounding down.
For the reciprocal we may add four to $e$ since $|1/x-1/y|=|x-y|/|xy|$.

For addition and subtraction increase the larger error exponent by one.
For multiplication by a nonzero integer add the bit length of its absolute value.
For division by a positive integer round down and take $\max(e,1)+1$.
For multiplication of two complex centers let $l_i$ be one plus the larger bit length of the two integer components of the $i$th center.
After rounding down take
\[
 e:=1+\max(1,2+\max(e_1+l_2,e_2+l_1,e_1+e_2)-520).
\]
Indeed the sum of the absolute components is submultiplicative.
The inner maximum accounts for the two terms containing one error and the product of the errors.
The final rounding costs at most two units.

Use Lemma~\ref{lem:moment_transform}, taking powers by repeated squaring.
After each omission form the sums on the remaining graph, splitting the lists of summands into halves recursively.
One can also start with the sums over all positions and subtract the terms meeting the omitted positions, counting their common edge only once.
There are $3+14\cdot6+68\cdot10=767$ choices of law and monomial.
The preceding rules give $e\le312$ on all $496$ components of each output before multiplication by $2^{-s_v-s_w}$.
This multiplier is at most one.
Rounding each component down in units of $2^{-208}$ gives the bound.
\end{proof}

\begin{lemma}\label{lem:density}
For $\alpha,n$ in Definition~\ref{def:fourier} and $0\le s\le\sigma$ we have $|d_{\alpha,n}(s)-V_{\alpha,n}(s)|<10^{-30}$.
\end{lemma}
\begin{proof}
Put $f:=f^{(0)}$, $c:=c_0$ and $m_2:=m_{2,0}$.
For $\nu=0,8$ put
\[
 A_{v,r}(\nu):=\int_0^T e^{\nu t}\psi_v(Z_*(t))^2f^{(r)}(t)\,\d t.
\]
Expanding $\psi_v^2$ by Definition~\ref{def:integers} and substituting the moments in Lemma~\ref{lem:one_coordinate} gives, for all types present,
\[
 0.9979<A_{v,r}(0)<1.005,\qquad
 A_{v,r}(8)>1,\qquad
 2^{-2s_v}\prod_r A_{v,r}(8)^{k_r}<3.9\cdot10^{15}.
\]
Each monomial $\theta$ is bounded in absolute value by $729$, even if all the signs of its coefficients are replaced by plus signs.
For $0\le j\le128$ put $b_j:=100\sum_{l=1}^4([z^l]P(z))\binom jl/\binom{128}l$.
By the binomial theorem $100P(z)=\sum_{j=0}^{128} b_j\binom{128}j z^j(1-z)^{128-j}$.
Direct substitution gives $0\le b_j<0.228$.
Thus $0\le X_i\le u_i:=228\lambda^*_{\epsilon_i}/100000$ on the support.
Definitions~\ref{def:edge_pairs}, \ref{def:end_types}, \ref{def:edge_parameters} and~\ref{def:edge_variables} give
\[
 \sum_{(i,l)\in\mathcal P_0}u_i u_l+\sum_i\eta_i u_i=\frac{16831319841}{625000000}<27.
\]
This also bounds $U$ with either omission.
Each linear form is bounded by $35\cdot0.30096+0.123<11$ since the maximum degree is $35$.
All monomials in Definition~\ref{def:weights_extra} are therefore bounded by $27^2$.

Each term of Lemma~\ref{lem:moment_transform} gives a convolution of bounded, compactly supported densities, so the density is continuous.
On $[0,1]$ periodization with period $16$ adds the translates at $s+16l$ for $l\ge1$.
Multiply by $e^{8S}$ and bound the factor at one position of type zero by $16f(0)e^{8T}$ by Lemma~\ref{lem:height_bounds}.
Integrate the remaining factors using Cauchy--Schwarz on the products indexed by $v,w$, including $2^{-s_v}$ and $2^{-s_w}$, respectively.
Omitting factors $A_{v,r}(8)$ only decreases their products.
The sum of the translates therefore has modulus at most
\[
 \frac{729\cdot16 f(0)e^{8T}\cdot3.9\cdot10^{15}}{e^{128}-1}<5\cdot10^{-31}.
\]

Write $\psi_v(z)=1+z B_v(z)$.
For $Z:=Z_*(t)$, where $t$ has density $f$, the moments at zero give
\[
 2\sqrt{\E[Z]\E[Z B_v(Z)^2]}+\E[Z^2 B_v(Z)^2]<0.008
\]
for every $v$.
Expanding $\psi_v\psi_w-1$, applying Cauchy--Schwarz to each of the three terms and bounding the geometric mean by the arithmetic mean in the mixed term gives
$\E[|\psi_v(Z)\psi_w(Z)-1|]<0.008$.
For $\xi\ne0$ put
\[
 b_0(\xi):=\min\{ |\mu_0(i\xi)|+0.008,2(16+4\cdot93)f(0)/|\xi|\},\qquad p:=1883.
\]
The derivative of $\mu_0(i\xi)$ in $\xi$ has modulus at most $\int_0^T tf(t)\,\d t=(J_0(T)-cm_2)/(b m_2)$.
Integration by parts gives $|\mu_0(i\xi)|\le2f(0)/|\xi|$ for $\xi\ne0$ since $f$ decreases.
For the transform with the factor $\psi_v(Z)\psi_w(Z)$, integration by parts gives the bound $2(16+4\cdot93)f(0)/|\xi|$.
Indeed the two boundary terms and the term differentiating $f$ cost at most $32f(0)/|\xi|$.
The other terms use $\int_0^T Z_*'(t)\,\d t=1$ and Lemma~\ref{lem:height_bounds}.

In the expansion of $\theta$ at most four positions occur in each term, leaving at least $1889-2-4=p$ unused positions of type zero.
Bound $p$ of their transforms by $b_0(\xi)$.
On the remaining positions bound $X_i$ by $u_i$ and apply Cauchy--Schwarz with $A_{v,r}(0)$, obtaining
\[
 |\Phi_{\alpha,n}(i\xi)|\le729\cdot1.005^{58} b_0(\xi)^p.
\]
Put $q_0:=200000$ and $q_1:=2\cdot10^8$.
Then $b_0(q\Delta)\le0.508$ for $q_0<q\le q_1$ and $b_0(q\Delta)\le q_1/(2q)$ for $q>q_1$.
Thus the Fourier series is absolutely convergent.

From $J+1$ through $q_0$ take consecutive blocks $[a,d]$.
For the first unused integer $a$ put $h_a:=\min(3,\lfloor\log_2(a/2000)\rfloor)+\ind_{\{a\ge60000\}}$ and $d:=\min(q_0,a-1+2^{h_a+3}(3+\ind_{\{a\ge8000\}}))$.
Put $v_a:=|\mu_0(ia\Delta)|+0.008+(d-a)\Delta(J_0(T)-cm_2)/(b m_2)$.
We obtain
\[
\begin{aligned}
 \frac18\sum_{q>J}|\Phi_{\alpha,n}(iq\Delta)|
 &\le\frac{729}{8}\cdot1.005^{58}
 (\sum_{[a,d]}(d-a+1)v_a^p+q_1\cdot0.508^p+\frac{q_1 2^{-p}}{p-1})\\
 &<10^{-39},
\end{aligned}
\]
where the first step follows from the derivative bound on each block and integral comparison beyond $q_1$, and the second step follows by summing the upper endpoints for the $674$ blocks by Lemma~\ref{lem:one_coordinate}.
The factor $1/8$ counts both signs with period $16$.
Adding the periodization error proves the assertion.
\end{proof}

\begin{definition}\label{def:mesh}
For $V_{\alpha,k}$ in Definition~\ref{def:fourier}, let $U_{\alpha,k}$ be its primitive with zero constant term, retaining the linear term.
Use the mesh $1/8192$ for $U_{\alpha,k}$ and degree-$24$ Taylor polynomials at the nearest multiple of $1/1024$ for $V_{\alpha,n}$ with $n<k$.
\end{definition}

\begin{lemma}\label{lem:interpolation}
In Definition~\ref{def:mesh}, $V_{\alpha,n}$ for $n<k$ and the oscillatory part of $U_{\alpha,k}$ have absolute coefficient sums below $3$.
The errors at the evaluation points, including the replacement of each density by its Fourier sum, are below $10^{-29}$, the latter bound applying to a primitive up to an additive constant on $[0,1]$.
\end{lemma}
\begin{proof}
For $U_{\alpha,k}$ divide each nonconstant coefficient by $-iq\Delta$ and integrate the constant separately.
For the centers of Lemma~\ref{lem:fixed_moment} round each real and imaginary component down in units of $2^{-16}$.
Add two units to the absolute value of each rounded component.
Summing the two bounds for $0\le q\le J$ with weight $1/8$ gives less than $3$ for the densities.
For the oscillatory part of the primitive take $1\le q\le J$ with weight $3/(8q)$, which gives less than $1.60$.
Both bounds include the negative frequencies by conjugacy since $1/\Delta<3$.
Each center component has modulus below one by the same comparisons.

Use the discrete Fourier transform of length $131072$ for the primitive and $16384$ for the densities.
Take the real part of twice the positive frequencies and add the constant mode separately.
For the degree-$l$ Taylor coefficient in mesh units use the multiplier $(-iq\Delta/1024)^l/l!$.
The Taylor remainder on the real interval is at most $3(J\Delta/2048)^{25}/25!<10^{-33}$ by Taylor's formula for the exponential on the imaginary axis.
Every intermediate sum of the exact radix-two transform has modulus at most $3\exp(J\Delta/1024)<7$.

Take the unit $u:=2^{-146}$.
Apart from powers of $i$, the multipliers of the centers at positive frequencies are $(q\Delta/1024)^l/(8l!)$ and $1/(8q\Delta)$, respectively.
The constant mode has multiplier $1/16$ for the density and $s/16$ for the primitive.
Round the nonnegative multipliers down in units of $2^{-208}$ with error at most two units.
For products with the centers of Lemma~\ref{lem:fixed_moment} use a radius of $2^{21}\cdot2^{-208}$ by the preceding bounds on the factors.
Round the lower endpoint down in units of $u$.
The initial component error is at most $2u$ since the preceding interval has width below $u$.
For each component of a root of unity also round down, checking a maximum error of $2u$.

At each stage an error of $eu$ per input component increases to at most $(3e+64)u$.
The unrotated input and the two components of the rotated input cost at most $3eu$.
The rounded root times an input of modulus below eight and the rounding of each complex product cost at most $(4\cdot8+1)u$.
Starting with $e=2$, iteration for $17$ stages gives error below $10^{-32}$ and preserves the input bound.
The displacement in mesh units has modulus at most $1/2$ and is rounded with error at most $2u$.
The intermediate values in Horner's rule are at most $14$ in modulus in exact arithmetic.
At each step the error is multiplied by at most $1/2+2u$ with an additional error of at most $10^{-32}+29u$.
This gives an error below $10^{-31}$.
The assertion follows by adding the Taylor remainder and the error from Lemma~\ref{lem:density}, integrating this last error from zero for the primitive.
\end{proof}

\subsection{The trial coefficients and the normalization}

\begin{definition}\label{def:price_levels}
Set $m:=m_*$, $(g_k,u_*,L_{\rm cut},e_{\rm cut}):=(1,495,250,5\cdot10^{-8})$ and $j_{\max}:=4071$.
Put $\mathcal D_k:=\mathcal D\cup\{e\in\mathcal J:e\le j_{\max}\}$, $j_k(0):=j_{\max}$ and $j_k(c):=j_*(c)$ for $c>0$.
\end{definition}

\begin{definition}\label{def:price_index}
For integers $-m\le w\le m$ use Definition~\ref{def:price_levels} to set
\[
 \iota(w):=\min\{0\le j\le j_{\max}:d_j^+>\lambda(1+(61476+w)/65536)+0.0000020004\}.
\]
For $d\in\mathcal D_k$ put $m_d^+:=\max\{0\le l\le m:\iota(2l-m)\le d\}$, with integer indices throughout.
\end{definition}

\begin{lemma}\label{lem:price_index}
The indices in Definition~\ref{def:price_index} exist, $\iota$ is nondecreasing, $\iota(-m)=0$ and $m_{j_{\max}}^+=m$.
\end{lemma}
\begin{proof}
We have $2\lambda+0.0000020004=0.5427870004<d_{4071}^+=0.5427905$, so the minimum exists.
The threshold increases with $w$ and is below $d_0^+$ at $w=-m$ by substitution.
Hence $\iota$ is nondecreasing and $\iota(-m)=0$.
Thus $l=0$ is allowed for every $d$, and $l=m$ is allowed for $d=j_{\max}$.
\end{proof}

\subsection{The row indices and trial coefficients}\label{subsec:trial_rows}

\begin{definition}\label{def:price_rows}
For integers $0\le u\le u_*$ and $0\le l\le m-g_ku$ put
\[
\begin{aligned}
 h(l,u)&:=\iota(l-g_ku), & J_u&:=\iota(m-2g_ku),\\
 d(u)&:=\min\{d\in\mathcal D_k:d\ge J_u\}, &
 c(u)&:=\max\{c\in\mathcal C_*:j_k(c)\ge J_u\}.
\end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:price_rows}
In Definition~\ref{def:price_rows}, $h(l,u)\le J_u\le d(u)$, $J_u\le j_k(c(u))$ and $m-g_ku\le m_{d(u)}^+$.
\end{lemma}
\begin{proof}
The choices $d=j_{\max}$ and $c=0$ are allowed by Definition~\ref{def:price_levels}.
By Lemma~\ref{lem:price_index}, $l-g_ku\le m-2g_ku$ gives $h(l,u)\le J_u$.
The inequalities $J_u\le d(u)$ and $J_u\le j_k(c(u))$ follow by construction.
Since $\iota(2(m-g_ku)-m)=J_u\le d(u)$, the index $m-g_ku$ is allowed in Definition~\ref{def:price_index}.
\end{proof}

\begin{definition}\label{def:trial_rates}
With $d(u)$ from Definition~\ref{def:price_rows} put
\[
 \mathcal V:=\{1\le v\le400:d(v)<d(v-1)\},\qquad
 h_v:=\min(3,1+\lfloor v/100\rfloor).
\]
For $1\le i\le494$ put
\[
 \tau(i):=\begin{cases}
 v&v-h_v\le i\le v,\quad v\in\mathcal V,\\
 401&401\le i\le410,\\
 i&\text{otherwise}.
 \end{cases}
\]
For $1\le u\le494$ set $n_u:=\#\{1\le i\le494:\tau(i)=u\}$ and $z_u:=u/500$.
Put
\[
 f_u:=\frac{27}{u+4}+\frac{18+22z_u-48z_u^2+37z_u^3}{20},\qquad
 x_u:=10^{-6}\max(1,\lfloor 10^6n_u f_u/(496-u)\rfloor).
\]
Set $x_0:=0.0087$ and $x_{495}:=1$.
\end{definition}

\begin{definition}\label{def:omit_record}
For $2971\le l<4060$ with $\beta_{l+1}\ge0.2$ put
\[
 Z_l:=\max(0.4487,2\beta_l,\alpha_l-0.004).
\]
Let $\mathcal H_l$ consist of triples $x,v,z$ of sum one satisfying
\[
 \beta_{l+1}<x<\beta_l,\qquad Z_l<z<\alpha_l.
\]
Write $\mathcal H'$ for their disjoint union.

On lists retained at $j\ge2971$ let $B^-_j$ sum $A_j^*(x,v)$ over minimal high pairs with lengths $x,z$ satisfying $(x,1-x-z,z)\in\mathcal H'$, with $v:=1-x-z$.
For every minimal high set $S$ of size at least three and distinguished position $i'\in S$, put $x:=u_{i'}$, $v:=u(S)-x$, $z:=1-u(S)$.
Let $B^+_j$ sum $R_j(S,i')$ over such choices with $(x,v,z)\in\mathcal H'$.
Use zero for both counts on other lists and at all other indices.
Put
\[
 g'_{i,j}:=\check f^{\rm x}_{i,j}+2(B^+_j-B^-_j).
\]
\end{definition}

\begin{lemma}\label{lem:omit_record}
The conclusions of Lemma~\ref{lem:middle_block} hold for $g'_{i,j}$.
Upon removing the same composites from both tests at cutoff $\alpha_j-d$, $\delta_{\rm s}\le d\le0.0006$, the mass of $g'_{i,j}$ after removal is at least that of $\check f^{\rm x}_{i,j}$ after removal plus $\epsilon'_j$ as constructed below.
Use $\epsilon'_j:=0$ before $2971$.
The minimum and sum through $4071$ are respectively $-0.000420671660$ and $2.061107532638$.
\end{lemma}
\begin{proof}
On $\mathcal H_l$ we have
\[
 0.2<x<0.225,\quad 0.31<v<0.3513,\quad z>0.4487,\quad x<z/2
\]
by substitution of the two endpoints for $x,z$ at each $l$.
Hence $z>\alpha_{2970}$ and $\chi(x,v,z)=1$.
For $j\ge2971$ the indicator $A_j^*(x,v)$ is one precisely up to $l$.
For $B_j^-$ set aside $x<\beta_j$ in each nonzero contribution.
For $B_j^+$ set aside the smallest position in $S$ other than $i'$, of length below $v/2<0.176<\beta_j$.
In both cases deletion leaves a low product, so the one rough factor argument of Lemmas~\ref{lem:later} and~\ref{lem:end_signed} gives distribution.
All additional comparisons concern only the marks and the total.
Boundedness and the support bound are unchanged.

For the sign and order first consider three low singletons with lengths in $\mathcal H_l$.
Once retained, they satisfy $z<\alpha_j$ and $v>x+s_j$ since $2x<z$.
Thus the triple is outside $L_j,U_j,\mathcal M_j$ and its new value is $-2$.
Here we use $z>0.4487>\alpha_j-s_j$ also at the additional indices, so the pair correction is unchanged there.
Such a list cannot be retained at an earlier index with a high singleton, since that singleton would stay high.

On longer lists with all singletons low, a contributing pair requires $z$ to be a center since $z>\alpha_j-s_j$.
At a center each pair contribution is matched with the complementary set of leaves and the same distinguished position, as in Lemma~\ref{lem:center}.
Thus the only change is cancellation of the corresponding record terms $-2E_j(S)$.
These subtractions survive outside $\mathcal T_j$ since one mark is below $0.176$, and are disjoint from the terms used for $Y_j(c)$ and $Y_j^{\rm m}$ by the restrictions on $z$ and $x$.
A new cancellation on a previously retained list occurs only at $j=l+1$ where the extra record is new.
The order is therefore preserved by the center argument of Lemma~\ref{lem:three_order}.

Away from a center the same marked sets have nonempty split complement.
On already retained lists each corresponding $R_j(S,i')$ is constant.
Indeed a current term with $A_j^*=1$ is recorded by splitting that complement in two as in Lemma~\ref{lem:ordered}, and after $A_j^*$ vanishes no new record can start.
Thus the order persists here too.

For newly retained lists with a contributing term, cancellation of the record terms still leaves the ordinary sign argument at centers.
Away from a center we must also omit the ordinary subtractions with these marks.
With this omission the ordinary value is at most the ordinary value on the same list at $4071$.
The classifications and minimal high sets agree by retention.
For the pair contribution in the ordinary test, $x<\beta_j$ and $x<v_S<y$ would imply $y>(1-x)/2$.
When $y\le\alpha_j-s_j$ the pair term is omitted at the extra indices, and at the earlier indices $(1-\beta_j)/2>\alpha_j-s_j$.
In all other cases $y$ would be a center.
Each remaining subtraction at $4071$ uses a distinguished length below $\beta_{4071}<0.2$, so occurs also in the current ordinary test.
On a list without a center every minimal high set of size at least three has a split complement, hence $C_j(S)=1$ by the same split argument.
The exceptional five-position lists in the sign proof of Lemma~\ref{lem:end_signed} are impossible here since one mark is below $0.176$.
This proves the sign, since the other record cancellations are disjoint and the other modifications on these longer lists are nonpositive.
A high singleton gives neither count.

For the mass apply Lemma~\ref{lem:mass_law}.
Only three-position lists can incur a loss.
For each nonempty $\mathcal H_l$ abbreviate $A:=\alpha_l$, $Z:=Z_l$, $B:=\beta_l$, $b:=\beta_{l+1}$, $V:=1-b-Z$ and $H:=A-(1-b)/2-0.0006>0$.
For $2971\le j\le l$ take
\[
 C_{l,j}:=\frac{2(B-b)(\alpha_j-\delta_{\rm s}-Z)_+}{b Z(1-B-A)} .
\]
This bounds the loss since any contributing triple remaining after removal has $z\le\alpha_j-d$.

For $j>l$ use four positions with lengths $x,d_1,d_2,z$, where $d_1:=v-d_2$ and
\[
 Z<z<\min(A,\alpha_j-0.0006),\qquad v/2<d_2<A-z/2-0.0006 .
\]
The three leaves $x,d_1,d_2$ form a minimal high triple $S$ at $l$ and the list is retained there.
Indeed the leaves have pair sums below $A-0.0006$, and $d_1>1-z-A>s_l$.
Each leaf also gives a low sum with $z/2$ at $l$ since $x<z/2$ and $z<A$.
Thus a nearly equal split of $z$ gives $C_l(S)=1$.
The cancellation of the record at $x$ gives a gain of two at $j$, and these lists survive removal since their maximal low sums are $z$ and pairs of leaves.
Each choice fixes the distinguished leaf and the order of the other two, with unit absolute Jacobian.

The interval in $d_2$ has length at least $H$.
By $1/(d_1d_2)\ge4(1+4(d_2-v/2)^2/v^2)/v^2$, the resulting gain is at least
\[
 G_{l,j}:=\frac{8H(B-b)(\min(A,\alpha_j-0.0006)-Z)_+}{B V^2 A}
 (1+\frac{4H^2}{3V^2}).
\]
For $j>l$ put $U:=\max(Z,\min(A,\alpha_j-0.0006))$ and use two more contributions from $Z<z<U$.
First take five positions with lengths
\[
 x,\qquad v/2-t,\quad v/2+t,\quad z/2-u,\quad z/2+u
\]
where $t,u>0$, $t+u<H$ and $u<J:=\min(H,(A/2-B-0.0006)_+)$.
Every pair sum is below $A-0.0006$ except possibly $z$.
Indeed the two larger members of the two pairs have sum $(1-x)/2+t+u<A-0.0006$.
For the pairs with $x$ use $x<z/2$ and $x+z/2+u<A-0.0006$.
Thus every pair is low at $l$, so each length exceeds $s_l$ by pairing the other four.
The first three positions form a minimal high set and the last pair gives the split for $C_l$.
The list survives removal at $j$ and yields the gain of two for the indicated mark.
The density is at least $16/(B V^2 A^2)$ and the triangle cut at $u=J$ has area $J(H-J/2)$.

Next take a center $z$ with leaves $x,d_1,\ldots,d_m$ where $m=3,4$ and
\[
 d_1<\cdots<d_m,\qquad \sum_i d_i=v,\qquad d_i>1-A-z+0.0006 .
\]
The same strict bound holds for $x$.
The leaves therefore form a minimal high set at $l$ with $C_l=1$ by size and all their proper subsets have lengths below $A-0.0006$.
All lengths exceed $s_l$.
Again the record contributes a gain of two after removal at $j$.
Put $D_m(z):=1-B-z-m(1-A-z+0.0006)$.
After subtracting the lower cutoff the ordered simplex has volume at least $(D_m(z)_+)^{m-1}/(m!(m-1)!)$ in the first $m-1$ leaf coordinates other than $x$.
The density is at least $(m/V)^m/(B A)$ by the arithmetic-geometric mean inequality.
All these choices are counted with their actual multiplicities, since the marked set and distinguished position fix the two ordered groups and the change of coordinates has absolute determinant one.
Integrating in $x,z$ gives the following addition to $G_{l,j}$,
\[
 \frac{32(B-b)(U-Z)J(H-J/2)}{B V^2 A^2}
 +\frac{2(B-b)}{B A}
 \sum_{m=3}^4\frac{(m/V)^m((D_m(U)_+)^m-(D_m(Z)_+)^m)}
 {m!(m-1)!m(m-1)} .
\]
Take $\epsilon'_j:=[\sum_{l<j}G_{l,j}-\sum_{l\ge j}C_{l,j}]_{12}$ over the indicated nonempty regions.
Integer division gives the stated minimum and sum.
\end{proof}

\begin{definition}\label{def:remainder}
For $2413\le j\le4071$ continue the formula for $\xi_j^*$ through the extra indices and put
\[
 a:=\alpha_j,\qquad s:=s_j,\qquad \beta:=\beta_j,\qquad
 \Xi_j:=\min(\xi_{2412}^*,\xi_j^*+0.000055).
\]
Let $\mathcal R_j$ consist of $x<v<z$ of sum one with $\beta<x$, $v<x+s$, $z<a$ and either
\[
 \xi_j^*<x<\Xi_j,\qquad\text{or}\qquad
 x<\xi_j^*,\quad x<a-\beta,\quad v<2a-2x-s .
\]
On lists retained at $j$ let $N_j^+$ count a list of three primes once if its lengths belong to $\mathcal R_j$.
For $N_j^-$ choose one position of length $x$ and a block $V$ of two or three other positions, leaving a nonempty block $Z$.
Write $v,z$ for the respective block lengths.
Let $u$ be the smallest length in $V$ and $r$ the smallest for two positions or the largest for three.
Count the choice once in either of the following cases.
\begin{itemize}
\item We have $(x,v,z)\in\mathcal R_j$, and some position of length $p$ in $Z$ satisfies
\[
 v+p<a,\qquad p+u>\beta,\qquad v-r>\beta .
\]
\item We have $x>\Xi_j$ or $v>x+s$, and for some $2413\le l<j$ we have
\[
\begin{gathered}
 (x,v,z)\in\mathcal R_l,\qquad u>s_l,\qquad x+v-u<\alpha_l,\\
 x+r+s_l<\alpha_l,\qquad v-r>\beta_l .
\end{gathered}
\]
\end{itemize}
Take both counts to be zero elsewhere, including $j<2413$, and put
\[
 g''_{i,j}:=g'_{i,j}+2(N_j^+-N_j^-).
\]
\end{definition}

\begin{lemma}\label{lem:remainder}
The conclusions of Lemma~\ref{lem:middle_block} hold for $g''_{i,j}$.
After the same removal as in Lemma~\ref{lem:omit_record}, its mass is at least that of $g'_{i,j}$ after removal plus $\epsilon_j^{\rm r}$ as constructed below.
The minimum and sum of $\epsilon_j^{\rm r}$ through $4071$ are $-0.002930537372$ and $0.285561630194$, respectively.
\end{lemma}
\begin{proof}
In $\mathcal R_j$ we have $x>a/2$ since $1-a-x<v<x+s$.
Substitution for $\Xi_j>a/2$ gives
\[
 j\le4060,\qquad a<0.462,\qquad \Xi_j<3s,\qquad
 3\Xi_j<1-a+2s,\qquad \xi^*_j>b_j.
\]
Thus $A_j^*(x,v)=0$ in the first alternative.
In the second we have $2\beta<a$, hence $j\ge2971$ and $b_j=b'_j=\beta$, giving the same conclusion.

On a retained list take partitions into a singleton of length $x$ and blocks $V,Z$ with $(x,v,z)\in\mathcal R_j$.
The argument for $L_j$ in Lemma~\ref{lem:three_partitions} applies until the use of its last two alternatives.
Indeed $x<3s$ gives $v>a-2s$ and $z>a-s$, while $3x<1-a+2s$ gives $2v>3a+x-1$ and $v>2x-2s$.
Thus the singleton together with $V$ is minimal high, and $Z$ splits precisely when there is a unique position of length $p$ in $Z$ with $v+p<a$.
This is its smallest position.
In fact then $Z$ has two positions.
For every other length $p'$ in $Z$ the sum $v+p+p'$ is high since $v>a-2s$.
Hence $x+p+p'$ is high too, since $v-x<s$.
Two such other positions would give $z-p>2(1-a-x-p)$, or $p>v-x+s$, contradicting $p<a-v$ and $2v>3a+x-1$.

We have $v<x+s<4s$.
If both blocks split, then
\[
 x+v-u<a,\qquad x+p+r<a.
\]
The first inequality follows from minimality.
For two positions in $V$ the second is the simultaneous split argument of Lemma~\ref{lem:three_partitions}.
For three, each length exceeds $x+v-a>s$ by minimality, so $r<v-2(x+v-a)$.
Hence $1-a-x-r>s+x+v-a>2s>p$, and retention gives the claim.

Use $J,K_V,K_P$ of Lemma~\ref{lem:three_partitions} with $\mathcal R_j$ as region.
To $J-K_V-K_P$ add the count of simultaneous splits with $p+u<\beta$ or $v-r<\beta$.
This gives $N_j^+$ minus the first part of $N_j^-$ by inclusion and exclusion.
For the added count mark the singleton, $V$ and the indicated position of length $p$.
Set aside the two positions of lengths $p,u$ in the first case and the block of length $v-r$ otherwise.
The remaining marked sum is low in both cases by the preceding inequalities.
The one rough factor argument of Lemma~\ref{lem:three_order} thus applies.
For the second part of $N_j^-$ mark the singleton and $V$.
At its witness we have $x<\alpha_l-\beta_l$ by $x+v-u<\alpha_l$ and $v-u\ge v-r>\beta_l$.
Thus $v<x+s_l<1-\alpha_l-\beta_l<0.35$.
Set aside $u\le v/2<0.175<\beta_j$, leaving a low sum.
Lemmas~\ref{lem:later} and~\ref{lem:end_signed} apply since all extra tests involve only the marks and the total.
For $J,K_V,K_P$ repeat Lemma~\ref{lem:three_order}.
In particular the two rough factors before expansion each give a high sum with $x$.
The bound needed for Lemma~\ref{lem:two} now follows from
\[
 2\Xi_j-s'_j\le 2-3\theta_j+(2\theta_j-1)/16-0.0002816
 <2-3\theta'_j+(2\theta'_j-1)/16-0.000005,
\]
where the first step follows from $\Xi_j\le\xi_j^*+0.000055$ and $s'_j=s+0.0003816$, and the second follows from $\theta'_j=\theta_j+0.000096$.
This proves distribution.

Each choice in $N_j^-$ persists on retained lists.
In the first case both last alternatives of $L_j$ fail, since $x+v-u<a$, $v-u\ge v-r>\beta$ and $x+r+s<a$.
Thus $x<a-\beta$ and $v<2a-2x-s$.
These comparisons persist, as do the tests involving $p,u,r$.
At the first failure of $x<\Xi_j$ or $v<x+s$ the preceding index supplies a witness for the second case, which persists forever.

On a triple in $\mathcal R_j$ we have $x>z/2$, excluding $\mathcal H'$ of Definition~\ref{def:omit_record}.
Also $v<x+s$ excludes $U_j$ and $\mathcal M_j$, while both alternatives in the definition of $\mathcal R_j$ exclude $L_j$.
The value therefore rises from $-2$ to zero.
At any earlier index $l\ge2412$ retaining this triple we have $z<\alpha_l$, $v<x+s_l$, $x<\xi_{2412}^*$ and $v>\alpha_l-2s_l$.
If $A_l^*(x,v)=0$, either $L_l$ applies or we are in $\mathcal R_l$ since $x<\Xi_l$ for $l>2412$.
At $2412$ the latter possibility is unnecessary since $\alpha_{2412}<2\beta_{2412}$.
The earlier value is consequently zero.
This gives order and sign, with unchanged bounds and support.

For $j\ge2413$ let $G_j^{\rm r}$ be the centroid bound of Definition~\ref{def:three_mass} in coordinates $x,z$ on the two polygons of $\mathcal R_j$ restricted to $z<a-0.0006$.
Such triples survive removal since every pair is high.
For the cost use $C_j^{\rm r}:=0$ through $2970$.
Indeed every counted choice in $N_j^-$ satisfies the witness conditions for some $l\le j$, taking $l=j$ in the first case, which requires $2\beta_l<\alpha_l$.
Starting at $2971$, end the consecutive groups at $2970+20i$ for $1\le i\le54$ and the last group at $4071$.
On each group sum at the last index $J$, continuing the count on all retained lists even beyond the available range for $c$.

Write $A:=\alpha_J$ and
\[
 T_x:=0.299279+(32/87)(1.5-2\cdot0.299279+0.000100-2x),
 \qquad T_v:=(1+x-v)/2.
\]
The witness has $\alpha_l\le\min(T_x,T_v,A)$ by $x<\Xi_l$ and $v<x+s_l$.
It also gives $0.224<x<0.24$, $z>0.41$ and $v<0.35$, by $\alpha_l/2<x<\min(\Xi_l,\alpha_l-\beta_l)$, $z>2(\alpha_l-x)>2\beta_l$ and substitution.
Every singleton is low.
There are at most seven positions in $Z$ since $z<0.462$ and $s_J>0.0598$.

Use the cells of Lemma~\ref{lem:poly} at $J$ before additional cuts with all singletons low, $4\le n\le11$.
For each choice of the singleton and $V$ as in the definition require their union minimal high, which persists from the witness, and impose in order
\[
 x>0.224,\quad x<0.24,\quad z>0.41,\quad v<0.35,\quad v>x .
\]
For each $t:=T_x,T_v,A$ in order put $b(t):=0.8996375-3t/2$ and impose
\[
\begin{gathered}
 z<t,\quad x+v-u<t,\quad x+r+1<3t,\quad v-r>b(t),\\
 x<t-b(t),\quad x>b(t),\quad v<4t-1-2x,\quad u>1-2t .
\end{gathered}
\]
These are necessary by the witness conditions and monotonicity in $t$.
Take the pieces $A>T_x$ and $A<T_x,\ A>T_v$.
For $A<T_x,\ A<T_v$ take only choices with two positions in $Z$ and, writing $p$ for their smaller length, impose in order
\[
 v+p<A,\qquad x+p+r<A,\qquad p+u>\beta_J .
\]
Indeed $\Xi_J=\xi_J^*+0.000055$ for $J\ge2971$, so only the first case of $N_J^-$ can occur on this piece.
Ignore null boundaries and let $C_J^{\rm r}$ be twice the sum of the upper integrals of Lemma~\ref{lem:mass_cubature} with $\max(0,8-n)$ bisections.
Through $2970$ take $J:=j$.
Lemma~\ref{lem:mass_law} now gives the claimed comparison with
\[
 \epsilon_j^{\rm r}:=[G_j^{\rm r}]_{12}+[-C_J^{\rm r}]_{12},
\]
and zero before $2413$.
Integer division gives the stated values.
\end{proof}

\begin{definition}\label{def:fine_strip}
For each integer $-m\le w\le m$ use $j:=\iota(w)$ from Definition~\ref{def:price_index} and put
\[
 b_w^\circ:=\lambda(1+(61476+w)/65536)+0.0000020004 .
\]
Use only $c$ for which $j\le j_k(c)$.
If $j\le1822$, put $d^\circ_w:=d_j^+$, $f^\circ_{i,w}:=\widehat f_{i,j}$ and $\Pi^\circ_w:=\Pi_j$.
Otherwise put
\[
 d^\circ_w:=\min(d_j^+,b_w^\circ+10^{-8}),\qquad
 \delta_w:=[\delta_{\rm s}+4(d_j^+-b_w^\circ)]_7 .
\]
Use Definition~\ref{def:strip_family} to define $f^\circ_{i,w}$ in place of $\widehat f_{i,j}$ with $\tau_j$ replaced by $\alpha_j-\delta_w$ and $\check f^{\rm x}_{i,j}$ replaced by $g''_{i,j}$ of Definition~\ref{def:remainder}.
Let $R_j(d)$ denote the quantity $R_j$ in Lemma~\ref{lem:seven} using $d$ in place of $\delta_{\rm s}$ throughout its calculation, including $\tau=\alpha_j-d$.
Put
\[
 \Pi^\circ_w:=\Pi_j+[R_j(\delta_w)]_{12}-[R_j]_{12}+\epsilon'_j+\epsilon_j^{\rm r}.
\]
In particular the separate six-position additions for groups of four indices and the improvements in the costs of the marked positions are unchanged.
Write $\nu^\circ_w$ for the mass of $f^\circ_{i,w}$, suppressing $c$.
At $w=1623$ we make the following replacement.
Direct substitution gives $\iota(1622)=1822$, $\iota(1623)=1823$, $\iota(1624)=1824$ and $d_{1823}^+=0.5326952$.
Use $B_{i,1822}$ from Definition~\ref{def:seven}, removing its values on composites with a low subset at $1822$ of length above
\[
 a_0:=\alpha_{1823}-\delta_{\rm s}=0.4294849.
\]
Take this test as $f^\circ_{i,1623}$, put $d^\circ_{1623}:=d_{1823}^+$ and replace $\Pi^\circ_{1623}$ by $0.99783-\widehat\rho_{1823}$.
\end{definition}

\begin{lemma}\label{lem:fine_strip}
For each $c$ the functions of Definition~\ref{def:fine_strip} are bounded, nonincreasing in $w$, at most $\pi_{a_i}$ and supported on integers with every prime factor above $X^{0.0598}$ for large $X$.
We have
\[
 f^\circ_{i,w}\in\mathcal E_{i,0}^*(d^\circ_w),\qquad
 \nu^\circ_w\ge\widehat\rho_{\iota(w)}+\Pi^\circ_w>-0.185 .
\]
At $w=1623$ restrict the discrepancy estimate to moduli $q_0\le X^{0.53269315}$.
\end{lemma}
\begin{proof}
First omit the replacement at $1623$. For the changed indices $d_j^+>b_w^\circ\ge d_{j-1}^+$.
In particular $\delta_{\rm s}\le\delta_w\le0.0006$ by substitution of the successive levels.
We have
\[
 \alpha_j-\delta_w
 =10^{-7}\lceil10^7(a(b_w^\circ+0.0000002)-0.0000009)\rceil
 \ge a(d^\circ_w+0.0000002)-0.00000094,
\]
where the equality follows from Definition~\ref{def:late} and the rounding in Definition~\ref{def:fine_strip}, and the inequality follows from $d^\circ_w\le b_w^\circ+10^{-8}$.
The cutoffs therefore increase weakly with $w$, even for repeated values of $\iota(w)$, and are at least $\alpha_{1822}-\delta_{\rm s}$ at the transition.
The order now follows from Lemma~\ref{lem:remainder} by the same argument as in Lemma~\ref{lem:seven}.
The original tests have distribution at $d^\circ_w$ by $d^\circ_w\le d_j^+$ and inclusion of the families in Definition~\ref{def:smallmod}.
For the removed part apply Lemma~\ref{lem:gain} at $t:=d^\circ_w+0.0000002$ by the displayed inequality and the separation in Lemma~\ref{lem:seven}.
Here $0.53085<t<0.542999$ and the smaller product has exponent at most $\alpha_j+o(1)$.

For the mass, first repeat the argument of Lemma~\ref{lem:seven} with the enlarged removed region, retaining $\check f^{\rm x}_{i,j}$ as the test before removal.
We still have $\alpha_j-\delta_w>0.426$ and $1-b'_j<2(\alpha_j-\delta_w)$ by substitution.
The six-position lists counted in the groups of four remain removed since $\delta_w\ge\delta_{\rm s}$.
The removed triples remain disjoint from $\mathcal M_j$ since $\delta_w\le0.0006<0.006$.
Apply Lemmas~\ref{lem:omit_record} and~\ref{lem:remainder} successively to the differences after removal.
All terms beyond $\widehat\rho_j+\epsilon_j^{\rm m}+\epsilon_j^{\rm v}+\epsilon_j^{\rm x}+\epsilon'_j+\epsilon_j^{\rm r}$ are nonnegative.
The numerical bound follows from $\widehat\rho_j>-0.092$ in the proof of Lemma~\ref{lem:seven} for the changed indices.
This proves the assertions.

We check the replacement at $1623$.
The thresholds for removal at $1622$ and $1624$ are respectively below and above $a_0$ by substitution.
Before removal, the new test agrees with that at $1622$, and dominates the unmodified test at $1624$.
Thus the order argument is unchanged.
The mass is at least $1-L_5(\alpha_{1822})-E_{1822}^*>0.99783$ by Lemma~\ref{lem:before_strip} and nonpositivity on the removed composites.
For distribution repeat that lemma at the same retention parameters $\alpha_{1822},s_{1822}$ but take $a_0$ for the crossing and $t:=\theta'_{1823}=0.5326954$ for distribution.
Here $a_0=a(t)-0.0000009$ and $a_0+s_{1822}<1-a_0$.
Every original balanced subset and every removed composite gives the two-group estimate by Lemma~\ref{lem:gain} as in Lemma~\ref{lem:seven}.
The marked set arguments use $\alpha_{1822}/2<0.215$ and $1-a_0-0.215>2t-0.74997$.
For $J,T$, each pair of blocks has length above $1-\alpha_{1822}>a_0$ so the restoration step still applies.
If all smooth pair exponents are at least $1-a_0-o(1)$ the residual exponent is at most
$(3a_0-1)/2+o(1)=0.14422735+o(1)$.
Apply Lemma~\ref{lem:cost_tight} on the indicated moduli.
This proves the remaining assertions.
\end{proof}

\subsection{The recurrence and normalization}\label{subsec:trial_recurrence}

\begin{definition}\label{def:price_factors}
In Definition~\ref{def:price_rows} put $d:=d(u)$, $a:=\alpha_d$, $\beta:=\beta_d$ and $j:=\max(1705,h(l,u))$.
Using Definitions~\ref{def:upper_chain}, \ref{def:finer_upper}, \ref{def:seven_family} and~\ref{def:fine_strip}, set
\[
 \kappa_{l,u}:=C_d-\delta^+_{d,j}-\frac{P_d(a)-P_d(z_{d,j})}{1-3\beta},
 \qquad r_{l,u}:=\widehat\rho_{h(l,u)}(c(u))+\Pi^\circ_{l-g_ku}.
\]
\end{definition}

\begin{definition}\label{def:price}
For $0\le l\le m$ take $u$ from $U_l:=\min(u_*,\lfloor(m-l)/g_k\rfloor)$ down to zero.
With $x_u$ from Definition~\ref{def:trial_rates} and $d:=\kappa_{l,u}$ from Definition~\ref{def:price_factors}, put
\[
 H_{l,u}:=\frac{x_u}{d-r_{l,u}}+\frac{1-x_u}{d-p_{l,u+1}},\qquad
 p_{l,u}:=10^{-10}\lfloor10^{10}(d-1/H_{l,u})\rfloor,\qquad p_l:=p_{l,0}.
\]
Omit the second summand of $H_{l,u}$ when $u=U_l$.
\end{definition}

\begin{lemma}\label{lem:price_bounds}
In Definition~\ref{def:price}, $0<H_{l,u}\le1/(\kappa_{l,u}-1)$, $p_{l,u}\le1$ and $p_l>-L_{\rm cut}$.
\end{lemma}
\begin{proof}
The $25$ indices in $\mathcal V$ range from $8$ to $382$ and consecutive indices differ by at least $8$, by substitution in Definition~\ref{def:price_rows}.
Thus the intervals in Definition~\ref{def:trial_rates} are disjoint.
For example, $\tau(7)=\tau(8)=8$, so $n_7=0$ and $n_8=2$.
For $1\le u\le494$ put $a:=u+4$ and
\[
 b:=540\cdot500^3+a(18\cdot500^3+22u\cdot500^2-48u^2\cdot500+37u^3).
\]
Then $f_u=b/(20a\cdot500^3)$ by expansion.
Integer division in Definition~\ref{def:trial_rates} gives
\[
 \min_{u<u_*}10^6x_u=1,\qquad \max_{u<u_*}10^6x_u=741233,\qquad
 \sum_{u=0}^{u_*}10^6x_u=9016248.
\]
In particular $0<x_u<1$ for $u<u_*$ and $x_{u_*}=1$.
Substitution in the upper bounds at the $35$ indices gives $1.50<\kappa_{l,u}\le1.936$.
By Lemma~\ref{lem:price_rows}, $h(l,u)\le j_k(c(u))$.
At $w:=l-g_ku$, Lemma~\ref{lem:fine_strip} gives $-0.185<r_{l,u}\le\nu^\circ_w\le1$ for $c=c(u)$, since the test is at most the prime indicator.
Put $d:=\kappa_{l,u}$.
At $u=U_l$ we have $0<H_{l,u}=x_u/(d-r_{l,u})\le1/(d-1)$.
For $u<U_l$, the induction hypothesis $p_{l,u+1}\le1$ bounds the second summand by $(1-x_u)/(d-1)$, giving the same upper bound on $H_{l,u}$.
In each case $d-1/H_{l,u}\le1$, so rounding down gives $p_{l,u}\le1$.
Take $(D^+,R^-):=(1.936,-0.185)$ and now put $d:=\kappa_{l,0}$ and $r:=r_{l,0}$.
We have
\[
 p_l>d-\frac{d-r}{x_0}-10^{-10}
 \ge D^+-\frac{D^+-R^-}{x_0}-10^{-10}>-L_{\rm cut},
\]
where the first step follows from rounding down and retaining the first summand of $H_{l,0}$, the second from $d\le D^+$, $r\ge R^-$ and $0<x_0\le1$, and the last by substitution of $x_0=0.0087$.
\end{proof}

\begin{lemma}\label{lem:normalization}
For $0\le r\le13$ we have $J_{r,0}(T)<0.0072$, $J_{0,0}(T)<0.0046$, $m_{2,r}>0.0039$ and $|D_0^*-1.0638487817|<5\cdot10^{-10}$.
\end{lemma}
\begin{proof}
For the masses and the integrals in Definition~\ref{def:law} we have
\[
 m_{2,r}=\frac{T}{c_r(c_r+bT)},\qquad
 J_{r,0}(T)=\frac1b\log(1+bT/c_r),
\]
by integration of $(g^{(r)})^2$ and $g^{(r)}$, respectively.
Both expressions decrease as $c_r$ increases.
Since $c_0$ is the largest and $c_{13}$ the smallest of the constants in Definition~\ref{def:type_constants}, it suffices to check
\[
 m_{2,0}>0.0039,\qquad J_{0,0}(T)<0.0046,\qquad J_{13,0}(T)<0.0072.
\]
These follow by substitution, with the logarithms bounded as in Definition~\ref{def:rounding}.

For $\alpha=(v,w)\in\mathcal C$ put $a_{j,\alpha}:=(2-\ind_{\{v=w\}})h_{j,v}h_{j,w}$.
Write $d_{\alpha,n}^\theta$ for the density in Definition~\ref{def:fourier} for the monomial $\theta$.
Then
\[
 D_0^*=\sum_{j=0}^{4095}\sum_{\alpha\in\mathcal C}a_{j,\alpha}
 \int_{e_j}^{e_{j+1}}(d_{\alpha,k}^1-2\gamma d_{\alpha,k}^R+\gamma^2 d_{\alpha,k}^{R^2})(s)\,\d s.
\]
This follows by expanding the square on each cell of Definition~\ref{def:heights}.
Use the endpoint differences of the primitives in Definition~\ref{def:mesh}.
By Lemma~\ref{lem:interpolation} enlarge the result in each direction by
\[
 2c_*10^{-29}\sum_{j=0}^{4095}(\sum_v |h_{j,v}|)^2,
\]
where $c_*:=(1+\gamma)^2=75076/64$.
Summing these intervals gives the bounds for $D_0^*$.
\end{proof}

\subsection{The marginal integral}

\begin{definition}\label{def:partition}
For $-3399\le l\le4096$ put $s:=(4096+l-z)/8192$ with $0\le z\le1$.
Split $[0,1]$ at $2^{-j}$ for $4\le j\le9$ and $j/8$ for $1\le j\le7$.
Let $x,\rho$ be the midpoint and half-length of each part.
Let $p_{v,\tau,p}^{(r)}$ be the coefficients of $P_{v,\tau}^{(r)}(u)=\sum_{p=0}^{15}p_{v,\tau,p}^{(r)}Z_*(u)^p$ in Definition~\ref{def:moments}.
\end{definition}

\begin{lemma}\label{lem:marginal}
For $\tau=0,1$ and each type present, the functions $M_{v,\tau}^{(r)}(s)$ extend analytically on each part to $|z-x|\le2\rho$.
The sum over $v$ of their absolute values is below $9\cdot10^8$ there and below $333$ for real $z$ in that part.
\end{lemma}
\begin{proof}
For any type in Definition~\ref{def:law} put $d:=\delta_0$, $a:=c/(bT)$, $Z:=Z_*(w)$ and $c_*:=(1+d)a/(d-a)$.
The substitution $y:=Z_*(u)$ gives
\[
 bJ_p(w)=\int_0^Z y^p(\frac{1}{1+d-y}+\frac{1}{y+c_*})\,\d y .
\]
Put $L_0:=-\log(1-Z/(1+d))$, $R_0:=\log(1+Z/c_*)$ and
\[
 L_p:=(1+d)L_{p-1}-Z^p/p,\qquad R_p:=-c_*R_{p-1}+Z^p/p.
\]
Polynomial division in the two integrals gives $bJ_p(w)=L_p+R_p$.
Put $w_j:=\min(T,\max(0,(j-l+z)/8192))$ for $0\le j\le4096$ and
$\mathcal J_{v,\tau}^{(r)}(w):=\sum_p p_{v,\tau,p}^{(r)}J_p(w)$.
For real $z\in[0,1]$ we have
\[
 M_{v,\tau}^{(r)}(s)=\sum_{j=0}^{4096}(h_{j-1,v}-h_{j,v})\mathcal J_{v,\tau}^{(r)}(w_j)
\]
by collecting endpoints of the intervals in Definition~\ref{def:moments}.
We have $J_0(T)=\log(1+bT/c)/b<0.0072$ by substitution for each type present.
Direct integration with Lemma~\ref{lem:height_bounds} gives the real bound since $15400\cdot3\cdot0.0072<333$.

Continue each nonconstant endpoint from $x$ by a straight segment.
At every point $u$ on this segment we have $\Re(c+bu)\ge c+b(x-2\rho)/8192>c/2$ and $|Z_*(u)|<1.01$ by substitution.
The modulus of each $J_p$ at the endpoint is at most
\[
 0.0072+\frac{1.01^{15}\cdot2\rho}{8192(c+b(x-2\rho)/8192)}<0.0084
\]
by substituting the pairs $(x,\rho)$ of Definition~\ref{def:partition}.
By expansion, $12500\cdot2^{26}p_{v,\tau,p}^{(r)}$ are integers, and
$\sum_p|p_{v,\tau,p}^{(r)}|<3.12\cdot10^6<2^{22}$ for each $v,\tau,r$.
Indeed the sum of the absolute coefficients of each $2^{26}\psi_v$ is below $1.802\cdot10^{13}$, and the mark adds a factor of at most $132(156+352+400+192)/12500$.
Hence the sum in the lemma is below $33300\cdot3.12\cdot10^6\cdot0.0084<9\cdot10^8$ by the variation bound in Lemma~\ref{lem:height_bounds}.
\end{proof}

\begin{definition}\label{def:integrand}
For a single omission of type $r$, expand $\mathcal M_i^2$ in the formal products $Y_\alpha\theta$ of Definitions~\ref{def:weighted} and~\ref{def:weights_extra}.
Let $A(s)$ denote the resulting expression with each product replaced by the Fourier sum $V_{\alpha,b}^\theta(s)$ of Definition~\ref{def:fourier}.
\end{definition}

\begin{lemma}\label{lem:quadrature_error}
On any union of parts of Definition~\ref{def:partition} of total length $h$ in $s$, the sum of the $48$-point Gauss--Legendre rules for $A$ has error below $10^{-23}h$.
\end{lemma}
\begin{proof}
On $|z-x|\le2\rho$ each Fourier sum has modulus below $3\exp(2\rho J\Delta/8192)<4$ by Lemma~\ref{lem:interpolation}.
Before squaring, the absolute coefficient sum is below $74\cdot9\cdot10^8$ by Lemma~\ref{lem:marginal}, since $1+2\gamma<74$.
Hence $|A|<2\cdot10^{22}$.
Put $z:=x+\rho(w+w^{-1})/2$ for $2/7\le |w|\le7/2$, so $|z-x|\le53\rho/28<2\rho$.
The resulting Laurent coefficients of orders $\pm j$ coincide by symmetry.
Their moduli are at most $2\cdot10^{22}(2/7)^j$ for $j\ge0$ by Cauchy's estimate.
The terms with $|j|\le95$ give a polynomial of degree at most $95$ in $z$, since $w^j+w^{-j}=2T_j((z-x)/\rho)$.
On $|w|=1$ the remaining terms have sum of moduli at most $4\cdot10^{22}(2/7)^{96}/(1-2/7)$.
The integral and the positive rule each cost at most $h$ times this bound on the remainder.
Lemma~\ref{lem:quadrature} gives exactness for the polynomial, so the error is below $8\cdot10^{22}(2/7)^{96}h/(1-2/7)<10^{-23}h$.
\end{proof}

\begin{definition}\label{def:legendre_polynomials}
For $0\le j\le48$ let $P_j$ be the Legendre polynomial of degree $j$ with $P_j(1)=1$.
For the $48$-point rule of Lemma~\ref{lem:quadrature} on $[-1,1]$, let $w_y$ be the weight at a zero $y$ of $P_{48}$.
\end{definition}

\begin{lemma}\label{lem:gauss_enclosures}
The $48$ nodes in Definition~\ref{def:legendre_polynomials} lie in distinct dyadic intervals of length $2^{-210}$ giving enclosures of width below $10^{-28}$ for the weights $w_y=2(1-y^2)/(48P_{47}(y))^2$.
\end{lemma}
\begin{proof}
Use $P_0(y)=1$, $P_1(y)=y$ and $jP_j(y)=(2j-1)yP_{j-1}(y)-(j-1)P_{j-2}(y)$ for $j\ge2$.
For integers $p,q$ with $q>0$ put $A_j(p,q):=j!q^j P_j(p/q)$.
Since $j!q^j>0$, the signs of $A_j(p,q)$ and $P_j(p/q)$ agree.
For fixed $p,q$ abbreviate $A_j:=A_j(p,q)$.
The Legendre recurrence gives $A_0=1$, $A_1=p$ and $A_j=(2j-1)pA_{j-1}-(j-1)^2q^2A_{j-2}$ for $j\ge2$.
Put
\[
 \mathcal I:=\{i\in\mathbb Z:0\le i<256, A_{48}(i,256)A_{48}(i+1,256)<0\}.
\]
Integer evaluation at $0\le i\le256$ gives $A_{48}(i,256)\ne0$ and $|\mathcal I|=24$.
For each $i\in\mathcal I$ bisect $[i/256,(i+1)/256]$ exactly $202$ times, retaining the half with opposite endpoint signs.
The recurrence gives nonzero values at all $24\cdot202$ midpoints.
Reflection gives $48$ intervals of length $2^{-8-202}=2^{-210}$ since $P_{48}$ is even.
Each contains a root in its interior, so the degree accounts for all roots.

Comparing the two recurrence expansions of $\int_{-1}^1 tP_{j-1}(t)P_j(t)\,\d t$ gives $\int_{-1}^1P_j(t)^2\,\d t=2/(2j+1)$ by orthogonality and induction.
At a root $y$, the polynomial $P_{48}(t)/(t-y)$ equals $(95/48)P_{47}(t)$ plus terms of lower degree by the recurrence.
Multiplying by $P_{47}(t)$ and applying Lemma~\ref{lem:quadrature} gives $w_yP'_{48}(y)P_{47}(y)=(95/48)(2/95)$.
Differentiating the recurrence gives $(1-t^2)P'_j(t)=j(P_{j-1}(t)-tP_j(t))$ by induction.
Thus $w_y=2(1-y^2)/(48P_{47}(y))^2$.
For each positive root interval $[p/q,(p+1)/q]$ take $q=2^{210}$ and replace $p$ in the recurrence for $A_j$ by $[p,p+1]$.
Dividing the resulting interval for $A_{47}$ by $47!q^{47}$ and substituting into the weight formula gives positive intervals of width below $3\cdot10^{-47}<10^{-28}$ by rational comparison.
The negative roots have equal weights by symmetry.
\end{proof}

\begin{lemma}\label{lem:numerators}
For $0\le j\le m_*$ and $0\le r\le13$ we have $N_{j,r}>0$.
Moreover, $7.3710061838<\sum_{j=0}^{m_*}p_jQ_j<7.3710061839$.
\end{lemma}
\begin{proof}
For $s<e_0-T$ the whole marginal vanishes by Definition~\ref{def:heights}.
Write $d_{\alpha,b}^\theta$ for the density in Definition~\ref{def:fourier} with the indicated monomial.
Replacing the Fourier sums in $A$ by their densities and integrating over $I_j\cap[e_0-T,1]$ gives $N_{j,r}$ by Definitions~\ref{def:integrand} and~\ref{def:omission_average}.
Put $\epsilon:=\lfloor8z\rfloor$.
By Definitions~\ref{def:bands} and~\ref{def:partition}, for $-3399\le l\le4096$ and $0<z<1$ the interval index is
\[
 j=\max(0,8(4096+l)-\epsilon-61476).
\]
Indeed $\lceil65536s\rceil=8(4096+l)-\epsilon$.
The endpoints have measure zero.
In band $j$, put $h_j^*:=1$ for $j=0$ and $h_j^*:=1/65536$ otherwise. Use the nodes and weights of Lemma~\ref{lem:gauss_enclosures}.
For midpoint $x$ and half-length $\rho$ take $z:=x+\rho y$ and multiply the weight by $\rho/8192$ since $|\d s/\d y|=\rho/8192$.
This gives $7496\cdot14\cdot48=5037312$ nodes for each type.

At each node evaluate the $J_p$ of Lemma~\ref{lem:marginal}, intersecting each enclosure with $[0,\infty)$ since the integrands are nonnegative.
Round both endpoints down in units of $2^{-142}$ and check agreement.
Put $B_*:=12500\cdot2^{26}$.
Form $\mathcal J_{v,\tau}^{(r)}$ by exact integer summation using the coefficients multiplied by $B_*$.
One may pack the products in base $2^{224}$, since $B_*2^{22}<2^{62}$ and the primitive integers are below $2^{142}$.
Divide out $B_*$ and round down in units of $2^{-112}$.
The error is below $2\cdot2^{-112}$ since $\sum_p |p_{v,\tau,p}^{(r)}|<2^{22}$.
For each of these primitives take successive differences, reverse their order, and convolve with the corresponding heights in integer units of $2^{-57}$.
One may multiply in base $2^{192}$, adding half the base in each position before extraction and subtracting it afterwards.
There is no interference between digits since the absolute values of the rounded primitives are below one and $33300\cdot2^{57+112}<2^{191}$ by summation by parts.

To contract the square with integer factors, write
\[
 8\mathcal M_i=\sum_v Y_v((8-266U)M^{(r)}_{v,0}-266V M^{(r)}_{v,1}).
\]
Divide the resulting contraction by $64$ after summation.
By Lemmas~\ref{lem:height_bounds} and~\ref{lem:marginal}, the real coefficient sum in absolute value for $\mathcal M_i$ is below $74\cdot333<24650$ and changes by at most
$74\cdot33300\cdot2\cdot2^{-112}<10^{-27}$ in the sum of absolute errors.
The same upper bound $24650$ holds for the rounded sum.
Thus the error in the square is at most $49300\cdot10^{-27}$ by factoring the difference of squares.
Evaluate the density factors by Lemma~\ref{lem:interpolation}.
Linear combinations of Taylor coefficients may be taken before Horner evaluation, multiplying the bound for the rounding error by the sum of absolute multipliers since the rounding at each step still costs at most one unit.

With $h_j^*$ as above, enlarge each endpoint outwards by $2h_j^*\cdot10^{-18}$.
Indeed we have
\[
 h_j^*(3\cdot49300\cdot10^{-27}+24650^2\cdot10^{-29}+10^{-23})<2h_j^*\cdot10^{-18},
\]
where the three terms bound the change in the square, the density error including evaluation, and the error of Lemma~\ref{lem:quadrature_error}.
Here the quadrature weights are positive and sum to at most $h_j^*$, and we use Definition~\ref{def:rounding} in the summation.
For each type present, all $4061$ resulting intervals for $N_{j,r}$ have positive lower endpoints.
Sum the contributions with factors $k_r/(m_{2,r} D_0^*)$ as in Lemma~\ref{lem:reduction}.
Multiply by the signed coefficients $p_j$ of Definition~\ref{def:price} before summing over $j$.
The resulting interval lies strictly between $7.3710061838$ and $7.3710061839$.
\end{proof}

\subsection{Integrating two coordinates}

\begin{definition}\label{def:two_moments}
In this subsection take $k:=1941$, $n:=k-2$ and $\omega=(a,r)\in\mathcal R$ in Definition~\ref{def:weighted}.
Put $d_\circ(s):=1/2-\lambda s$ and $b_0(d):=\min((3d-0.50075)/11,0.02495+(d-0.275)/12)$.
For $0.22\le d\le0.335$ put
\[
 b_1(d):=\min((3d-0.50075)/11,0.0355),\qquad b(t):=0.4999-7t.
\]
For $b_0(d)<t<b_1(d)$ put
\[
 L(d,t):=\max(0,\frac{19}{29}(12t+0.4414-d)-0.3327),\qquad
 Y_+(d,t):=\min(0.365,d+t-L(d,t)).
\]
Use $z_+:=\max(z,0)$ and set
\[
\begin{aligned}
 \Psi(t,z)&:=\max(0,\frac{z-0.2329}{0.2329},
 0.12\ind_{t>0.03245},0.325\ind_{z>b(t)})\\
 &\qquad +(z-0.29)_+\ind_{z>b(t)}
 \qquad (0.19<z<0.365),\\
 W_+(d,t)&:=2Y_+(d,t)-d-t-2\int_{0.19}^{Y_+(d,t)}\Psi(t,z)\,\d z,\\
 A_+(d)&:=(d+b_0(d))^2+2\int_{b_0(d)}^{b_1(d)} W_+(d,t)\,\d t .
\end{aligned}
\]
For $0\le s\le1$ and $d:=d_\circ(s)$ put
\[
 \chi(s):=
 \begin{cases}
  d^2/(d-0.032)^2 & \lambda s<0.165,\\
  d^2/A_+(d) & \lambda s\ge0.165 .
 \end{cases}
\]
For $\tau,\upsilon=0,1$ put
\[
 M^{(a,r)}_{v,\tau,\upsilon}(s):=\int_{[0,T]^2}
 H_v(s+u+y)P_{v,\tau}^{(a)}(u)P_{v,\upsilon}^{(r)}(y)
 g^{(a)}(u)g^{(r)}(y)\,\d u\,\d y.
\]
For $(i,l)\in\mathcal P_\omega$ abbreviate the sum $\sum_v Y_v(t)M^{(a,r)}_{v,\tau,\upsilon}(S(t))$ on the remaining variables by $M_{\tau,\upsilon}$.
With $\ell:=\ell^{(a,r)}$ put
\[
\begin{aligned}
 \mathcal M_{il}&:=(1-\gamma U)M_{0,0}-\gamma V M_{1,0}-\gamma W M_{0,1}-\gamma M_{1,1},\\
 B_\omega&:=\E_\ell^\circ[\ind_{S\le1}\chi(S)\mathcal M_{il}^2/d_\circ(S)^2],
\end{aligned}
\]
where the integrand is taken to be zero for $S>1$.
Here $U,V,W$ are as in Definition~\ref{def:weighted} and the average is over $\mathcal P_\omega$.
\end{definition}

\begin{definition}\label{def:two_kernel}
Put $N:=8192$, $L:=3400$, $A:=612$, $\nu:=59/50$, $d_i:=Nc_i/b$ for $0\le i\le13$ and $W(u):=Z_*(u/N)=\nu u/(A+u)$.
For $0\le p,q\le15$ put
\[
 K_{pq}(t):=\frac1{b^2}\int_{\substack{0\le u,v\le L\\u+v\le t}}
 \frac{W(u)^p W(v)^q}{(d_a+u)(d_r+v)}\,\d u\,\d v .
\]
With the coefficients in Definition~\ref{def:partition}, set
\[
 \mathcal K_{v,\tau,\upsilon}(t):=\sum_{p,q=0}^{15}p_{v,\tau,p}^{(a)}p_{v,\upsilon,q}^{(r)}K_{pq}(t).
\]
\end{definition}

\begin{lemma}\label{lem:two_kernel}
For $1\le l\le N$, $0<z<1$ and $s=(l-z)/N$ we have
\[
 M^{(a,r)}_{v,\tau,\upsilon}(s)=\sum_{j=0}^{4096}(h_{j-1,v}-h_{j,v})
 \mathcal K_{v,\tau,\upsilon}(4096+j-l+z).
\]
For each $\tau,\upsilon$ the sum of the absolute values over $v$ is below $7.2$.
\end{lemma}
\begin{proof}
Rescaling both variables by $N$ gives the difference of two kernels at the endpoints of each height interval.
Combining equal endpoints gives the identity.
For the bound use $|P_{v,\tau}^{(r)}|\le3$ on $[0,T]$ by Lemma~\ref{lem:height_bounds} and integrate directly.
The result is at most $15400\cdot9\cdot0.0072^2<7.2$.
\end{proof}

\begin{lemma}\label{lem:two_evaluation}
At the nodes specified below, $\mathcal K_{v,\tau,\upsilon}(m+z)$ can be evaluated with absolute error below $3\cdot10^{-31}$ for integral $m$ and $0<z<1$.
\end{lemma}
\begin{proof}
The kernel $K_{pq}(m+z)$ vanishes for $m<0$ and equals $J_{a,p}(T)J_{r,q}(T)$ for $m\ge2L$.
For $0<t<2L$ with $t\ne L$, put $(u_0,u_1):=(0,t)$ for $t<L$ and $(u_0,u_1):=(t-L,L)$ for $t>L$.
Define
\[
 F_{c,j}:=\int_{u_0}^{u_1}\frac{W(u)^j}{c+u}\,\d u,\qquad
 G_{c,j}:=\int_{u_0}^{u_1}\frac{W(u)^j}{c+t-u}\,\d u.
\]
We have $F_{c,0}=G_{c,0}=\log((c+u_1)/(c+u_0))$.
For $j\ge1$ and $c\in\{d_a,d_r\}$ we have
\[
\begin{aligned}
 F_{A,j}&=\nu F_{A,j-1}-(W(u_1)^j-W(u_0)^j)/j,\\
 (A-c)F_{c,j}&=\nu(AF_{A,j-1}-cF_{c,j-1}),\\
 (A+t+c)G_{c,j}&=\nu((t+c)G_{c,j-1}-AF_{A,j-1}),
\end{aligned}
\]
where the first identity follows by integrating the derivative of $W(u)^j$ and the other two follow by partial fractions.
Put $D_{pq}:=b^2K'_{pq}(t)$.
Integration along $v=t-u$ gives
\[
 (t+d_a+d_r)D_{p0}=F_{d_a,p}+G_{d_r,p},\qquad
 (t+d_a+d_r)D_{0q}=F_{d_r,q}+G_{d_a,q}.
\]
Indeed $u_0+u_1=t$ and the two denominators add to $t+d_a+d_r$.
For $p,q\ge1$ we have
\[
 (2A+t)D_{pq}=\nu(A+t)(D_{p-1,q}+D_{p,q-1})-\nu^2tD_{p-1,q-1}.
\]
This follows by multiplying out $(2A+t)W(u)W(v)=\nu(A+t)(W(u)+W(v))-\nu^2t$ for $u+v=t$.

For $t=m+z$ with $0\le m<2L$, use $0\le z\le1$ and, when $m\in\{0,L\}$, split at $4^{-j}$ for $1\le j\le4$.
Write $x,\rho$ for the midpoint and half-length of each interval, $e$ for the remainder of $m$ modulo $L$ and $R:=e+x+1/1024$.
We have $\rho/R\le2/3$.
Continue the formula for $K'_{pq}$ on the interval to $|z-x|\le R$ by integrating on the straight segment from $u_0$ to $u_1$.
Throughout the segment both $u$ and $v$ have real part at least $-1/1024$.
Since $|A+u|>|u|$ and $|A+v|>|v|$, both $|W(u)|$ and $|W(v)|$ are below $1.20$.
Each denominator has modulus greater than $0.00215$ since $d_i\ge d_{13}=74\cdot8192/(1931\cdot100000)>0.00313$.
The segment has length at most $6800$, so this extension is analytic with modulus at most $6800\cdot1.20^{30}/(0.00215^2 b^2)<10^5$.

For the smaller disc $|z-x|\le\rho$ each denominator has modulus above $0.00313$ and $W$ differs by at most $0.001$ from its value on the real segment at $x$, since $|W'|\le\nu/A$ there.
The segment length is at most $2|t+d_a+d_r|$ on both branches since $\Re z\in[0,1]$ and $|\Im z|\le1/2$.
Splitting the denominators by their sum gives
$|K'_{pq}(t)|\le4\cdot1.001^{30}/(0.00313b^2)<0.00036$ on this disc.
Thus $|K_{pq}(t)|\le0.0072^2+0.00036\rho<0.001$, so Cauchy's estimate on this smaller disc bounds each coefficient of the integrated expansion in $(z-x)/\rho$ by $0.001$.

Take the least positive $h$ with $(\rho/R)^h<10^{-58}$, so $h\le360$ by the ratio bound.
Expand $K'_{pq}$ through degree $h-1$ in $y:=(z-x)/\rho$ by the recurrences above.
For the logarithms use the constant term and the expansion of $\log(1+w)$ at zero.
Cauchy's estimate bounds the omitted tail on $|y|\le1$ by $10^5(\rho/R)^h/(1-\rho/R)<3\cdot10^{-53}$.
Integrate each polynomial in $y$ with factor $\rho$, choosing constants by continuity starting at $K_{pq}(0)=0$.
The accumulated error is below $6800\cdot3\cdot10^{-53}$ per kernel.

Use Definition~\ref{def:rounding} for constant logarithms and round coefficient intervals outwards to multiples of $2^{-256}$.
For division by $v_0+v_1 y$ with $v_0>0$, subtract $v_1$ times the preceding quotient coefficient from the numerator coefficient, then divide by $v_0$.
Carry the full endpoint intervals to the next piece.
Round the lower coefficient endpoints of the integrated polynomial down in units of $2^{-160}$, checking that the upper endpoints are at most two units above them.
Form the $124$ combinations of Definition~\ref{def:two_kernel} by integer sums with both coefficient vectors multiplied by $B_*:=12500\cdot2^{26}$, dividing by $B_*^2$ at the final rounding down in units of $2^{-112}$.
In each combination the sum of absolute multipliers is below $2^{44}$ by Lemma~\ref{lem:marginal}.
Hence this rounding and the preceding one together cost less than two new units per coefficient.
The sum of the absolute rounded coefficients is below one on each piece by summation.
Coefficients of modulus at most one unit can be omitted.

For each transformed Gauss node specified in the proof of Lemma~\ref{lem:pair_quotients}, locate $z$ in the appropriate piece.
Round $y$ down in units of $2^{-128}$ with error at most two units and form its powers successively, rounding down at each multiplication.
The $i$th power has error at most $3i\cdot2^{-128}$ by induction.
Sum the products exactly and round down in units of $2^{-112}$.
The total error is below
\[
 2^{44}\cdot6800\cdot3\cdot10^{-53}+(3\cdot361+1)2^{-112}
 +3\cdot360\cdot2^{-128}<3\cdot10^{-31},
\]
where the terms account for the integrated remainder, the coefficients and final rounding, and the powers, respectively.
\end{proof}

\begin{lemma}\label{lem:pair_quotients}
For $\omega=(a,r)\in\mathcal R$ put
\[
 c^*_\omega:=\frac{2\lambda^2(B_\omega+10^{-18})}{m_{2,a}m_{2,r}D_0^*}.
\]
With the multiplicities of Definition~\ref{def:weighted} we have
\[
 \sum_{\omega\in\mathcal R}n_\omega c^*_\omega<C_*,
 \qquad C_*:=0.000778213347.
\]
\end{lemma}
\begin{proof}
At $S=s$ write $m_{\alpha,\theta}(s)$ for the coefficient of $Y_\alpha\theta$ in $\mathcal M_{il}^2$, treating $U,V,W$ as indeterminates, and put
\[
 A(s):=\frac1{d_\circ(s)^2}\sum_{\alpha,\theta}m_{\alpha,\theta}(s)V_{\alpha,n}^\theta(s).
\]
The coefficients are the same for each pair of this class.
We record some bounds for $A_+$.
If $b_1(d)>b_0(d)$ then $d>0.251096$ and $b_1(d)-b_0(d)<0.01$.
For $b_0(d)<t<b_1(d)$ we have $L(d,t)<0.05$, since the maximum with $t=b_1(d)$ is attained at $3d=0.50075+11\cdot0.0355$.
Hence $(d+t)/2<0.19<Y_+(d,t)$.
Since $0\le\Psi<1$, we have $0<W_+(d,t)\le d+t$.
For fixed $t$ the slopes in $d$ of $Y_+$ lie between $0$ and $1+19/29$.
Those of $W_+$ therefore lie between $-1$ and $2.32$ by differentiating the upper limit of integration.
All these bounds on derivatives are understood away from changes of formula.
The function $A_+$ is continuous and piecewise polynomial, since the possible jump in $t$ is at a fixed point.
Where $b_1>b_0$ we have
\[
\begin{aligned}
 A_+'(d)-2d&\ge 2b_0(d)-2(b_1(d)-b_0(d))>0,\\
 A_+'(d)&\le 2\cdot\frac{13}{12}(d+b_0(d))
 +2\cdot\frac3{11}(d+b_1(d))+2\cdot0.01\cdot2.32<12A_+(d),
\end{aligned}
\]
where the lower estimate follows by bounding the subtracted endpoint width by $d+b_0(d)$ and the integrand derivative from below by $-1$, and the upper estimate follows by dropping that subtracted term, using the upper bounds on the slopes and then $d+b_0(d)>0.273$, $d+b_1(d)\le0.3705$.
Where $b_1=b_0$ both bounds $2d<A_+'(d)<12A_+(d)$ follow directly from the square.

For $1\le l\le N$ put $I_l:=((l-1)/N,l/N]$, $e:=d_\circ((l-1)/N)$ and $d:=d_\circ(l/N)$.
For $(l-1)\lambda/N<0.165$ set $\chi_l:=(D/(D-0.032))^2$ with $D:=\max(d,0.335)$.
Otherwise set
\[
 \chi_l:=\frac{e^2}{e^2+A_+(d)-d^2}.
\]
In either case $\chi(s)\le\chi_l<1.4$ on $I_l$.
Indeed up to the cut $\chi$ increases and exceeds one, and beyond it the bound follows from the monotonicity of $A_+(d)-d^2$.
These bounds are rational.
To evaluate $A_+(d)$ exactly, divide the $t$ interval at $0.03245$ and at the intersections of the affine functions
\[
 d+t,\quad d+t-\frac{19}{29}(12t+0.4414-d)+0.3327,\quad b(t),
 \quad 0.365,\quad 0.29,\quad 0.2329c
\]
with $c\in\{1,1.12,1.325\}$.
On each piece the inner integral is obtained by integrating affine functions between the successive cuts in $z$.
The width is then quadratic or of lower degree in $t$.
Multiply the length of each piece by the weighted average of the values at its ends and midpoint with weights $1,4,1$ in order, using the one-sided values at the ends.
Let $A_0$ denote $A$ with $d_{\alpha,n}^\theta$ in place of $V_{\alpha,n}^\theta$.
Then
\[
 B_\omega=\int_0^1\chi(s)A_0(s)\,\d s
 \le\sum_{l=1}^N\chi_l\int_{I_l}A_0(s)\,\d s ,
\]
where the first step follows from the average in Definition~\ref{def:omission_average}, and the second follows from nonnegativity of the measure with density $A_0$, which integrates the square $\mathcal M_{il}^2/d_\circ(S)^2$.
By Lemma~\ref{lem:two_kernel}, the sum of the absolute coefficients in $\mathcal M_{il}$ is at most $(1+4\gamma)7.2<1056$.
For each $1\le l\le N$ use
\[
 s:=(l-z)/N,\qquad z:=Z(y):=(512^y-1)/511,\qquad 0\le y\le1 .
\]
Take the rule of Lemma~\ref{lem:quadrature} on each half of $[0,1]$ in $y$ with integrand $\chi_l A(s)Z'(y)/N$, giving $8192\cdot2\cdot48=786432$ nodes.

Let $x$ be the midpoint of either half and set $\xi:=2.4$.
For $y=x+(w+w^{-1})/8$ with $1/\xi\le |w|\le\xi$ we have
\[
 \Re y<1.103,\qquad |\Im y|<0.248,\qquad
 \Re z>-1/511,\qquad |z|<1.91,\qquad |Z'(y)|<13.
\]
Indeed $|\Im y|\log512<\pi/2$ and $512^{1.103}<975$.
Thus $|z-Z(x)|<2.2$ since $0<Z(x)<0.21$.
For $0\le m<2L$ continue $K_{pq}(m+z)$ from $Z(x)$ using the derivative on the branch in Lemma~\ref{lem:two_evaluation}.
On the segment of integration $\Re u,\Re v>-1/511$, so both denominators have modulus greater than $0.0011$.
The segment length divided by $|t+d_a+d_r|$ is below $2$ for $t=m+z$.
Indeed for $m<L$ the length is $|t|$ and $2\Re t+d_a+d_r>0$, so $|t|<|t+d_a+d_r|$.
For $m\ge L$ the length is $|2L-t|<L+2$ and $\Re t>L-1/511$.
The same estimates hold along the segment in $z$ from $Z(x)$.

At each point of the integration segment the argument of $W$ differs by at most $2.2$ from the corresponding point for $z=Z(x)$ by linearity of the endpoints.
Thus each value of $W$ has distance below $0.005$ from $[0,1]$ since $|W'|\le\nu A/(A-1/511)^2$.
For such a value $u$ we have $|T_j(2u-1)|<5$ for $0\le j\le10$.
Indeed $T_j(\zeta)=(w^j+w^{-j})/2$ with $\zeta=(w+w^{-1})/2$ and $|w|\ge1$.
The sum $|\zeta-1|+|\zeta+1|=|w|+|w|^{-1}$ is at most $2.02$ at $\zeta=2u-1$ by comparison with the real interval.
Thus $|w|<1.16$, so $|T_j(\zeta)|<5$ since $1.16^{10}<5$.
Since $\sum_p|B_{v,p}|<5\cdot2^{26}$ by direct summation, we have $|\psi_v(u)|<27$.
The mark has modulus below one there, since its real bound is $1.32\cdot0.228$ and the absolute coefficient bound for its derivative on $|u|\le1.005$ is at most
$132(156+704+1200+768)1.005^3/12500<31$.
Splitting the two denominators by their sum gives
\[
 |\mathcal K'_{v,\tau,\upsilon}(t)|<
 \frac{27^2\cdot2\cdot2}{0.0011 b^2}<0.705.
\]
Consequently the kernel has modulus below $9\cdot0.0072^2+2.2\cdot0.705<1.56$ on the ellipse.
The sum of absolute coefficients of $\mathcal M_{il}$ there is below $147\cdot1.56\cdot33300$ by Lemmas~\ref{lem:height_bounds} and~\ref{lem:two_kernel}.
The Fourier sums have modulus below $3\exp(1.91J\Delta/N)<5$ and $|d_\circ(s)|^{-2}<20$ by substitution.
This bounds $|A(s)Z'(y)|$ by $10^{17}$.
As in Lemma~\ref{lem:quadrature_error}, truncate the Laurent expansion to orders $-95$ through $95$.
The total quadrature error is below $1.4\cdot4\cdot10^{17}\xi^{-95}/(\xi-1)<1.4\cdot3\cdot10^{-19}$ since each $\chi_l<1.4$.

Evaluate the kernels by Lemma~\ref{lem:two_evaluation} for $0\le m<N$.
For each $v,\tau,\upsilon$ convolve these values with $(h_{4095-i,v}-h_{4096-i,v})_{i=0}^{4096}$.
The coefficient of index $N-l$ gives the required sum, taking heights outside the range to be zero.
One may use base $2^{320}$ for the $124$ linear combinations and their evaluations, and $2^{192}$ for the convolution, centering each digit as in Lemma~\ref{lem:numerators}.
The corresponding digit bounds in integer units are $2^{160+124}$, $2^{112+128}$ and $2\cdot33300\cdot2^{57+112}$, respectively, since each coefficient vector scaled by $12500\cdot2^{26}$ has absolute sum below $2^{62}$.
Thus the digits do not interfere.
In the square one may use the integer factors in
\[
 8\mathcal M_{il}=8M_{0,0}-266M_{1,1}-266U M_{0,0}
 -266V M_{1,0}-266W M_{0,1}
\]
and divide the resulting contraction by $64$.
For $\mathcal M_{il}$ the sum of the absolute coefficient errors is below $147\cdot33300\cdot3\cdot10^{-31}<1.5\cdot10^{-24}$ by Lemma~\ref{lem:height_bounds}.
The rounded sum of absolute coefficients is below $1056$.
Factoring the difference of squares bounds the corresponding error in the square by $2112\cdot1.5\cdot10^{-24}$.
Evaluate the Fourier sums by Lemma~\ref{lem:interpolation}.
For $\chi_l d_\circ(s)^{-2}$ round $z$ down in units of $2^{-128}$ with error at most two units, and round the full rational value down to the same mesh.
The error is below $10^{-35}$ since the derivative in $z$ has modulus below $1.4\cdot0.006$.
Use Lemma~\ref{lem:gauss_enclosures} at $y=x+y_0/4$ for each node $y_0$, multiplying its weight by $Z'(y)/(4N)$.
Enclose $Z$ and $Z'$ by Definition~\ref{def:rounding}.
The sum of the transformed weights is below seven since $0<Z'(y)<7$ on $[0,1]$.
The total error before normalization is below
\[
 \begin{aligned}
 &7(28(1056^2\cdot10^{-29}+3\cdot2112\cdot1.5\cdot10^{-24})
 +4\cdot1056^2\cdot10^{-35})\\
 &\qquad +1.4\cdot3\cdot10^{-19}<10^{-16},
 \end{aligned}
\]
where the terms bound the density error including evaluation, the change in the square, the rounding of $\chi_l d_\circ(s)^{-2}$ and quadrature, respectively.
Enlarge the quadrature interval by $10^{-16}$ at each endpoint and add $10^{-18}$.
Let $u_\omega$ be the upper endpoint after multiplication by $2\lambda^2/(m_{2,a}m_{2,r}D_0^*)$, using the exact masses and the lower bound for $D_0^*$ in Lemma~\ref{lem:normalization}.
Put
\[
 t_\omega:=1+\lfloor10^{12}u_\omega\rfloor,\qquad
 G_*(x):=\sum_{(a,r)\in\mathcal R}n_{(a,r)}t_{(a,r)}x^a.
\]
By the formula for $G(0,y)$ in Definition~\ref{def:weighted} we have
\[
 G_*(0)=\sum_{r=11}^{13}([y^r]G(0,y))(1+\lfloor10^{12}u_{(0,r)}\rfloor)=18041594,
\]
where the last step follows by integer division.
Summing over the other $65$ classes gives $G_*(1)-G_*(0)=760171753$.
Consequently
\[
 \sum_{\omega\in\mathcal R}n_\omega c_\omega^*
 \le\sum_{\omega\in\mathcal R}n_\omega u_\omega
 <10^{-12}G_*(1)=C_*,
\]
where the first step follows from the upper enclosures, the second step follows from $10^{12}u_\omega<t_\omega$, and the third step follows by addition.
\end{proof}

\subsection{The arithmetic support restriction}

\begin{definition}\label{def:thresholds}
For $0\le j\le7$ put $r_j:=\mathsf U_{33}(2600+33j)/25600000000$ using Definition~\ref{def:seed}.
Set $r_*:=0.0007$, $a_3^*:=0.0004$ and $a_j^*:=3r_{j+1}/2$ for $0\le j<7$ with $j\ne3$.
\end{definition}

\begin{definition}\label{def:restriction}
For $n\in\{b,k\}$ and $t\in\{t_0,\ldots,t_{m_*}\}$, let $R_n(t)$ consist of $y\in[0,T]^n$ with $S(y)\le t$ and
\[
 \sum_{l:y_l\ge r_j}y_l+a_j^*\le t\quad(0\le j<7),\qquad
 \sum_{l:y_l\ge r_*}y_l+0.10\le t.
\]
Put $F:=F_0\ind_{R_k(1)}$.
\end{definition}

\begin{definition}\label{def:light_sums}
For $n<k$ as in Definition~\ref{def:weighted} use the sums of Definition~\ref{def:small_coordinates}.
For $0\le j<7$ set $z_j:=\mathsf U_{22}(2900+22j)$ and $Y_j:=Y(r_j)$ using Definitions~\ref{def:seed} and~\ref{def:thresholds}.
Put $E:=\{Y(r_*)<0.10\}\cup\bigcup_{j=0}^6\{Y_j<a_j^*\}$.
\end{definition}

\begin{definition}\label{def:insert}
Use the law on the remaining variables in Definition~\ref{def:omission_average} after one or two omissions.
Independently insert variables in the omitted positions with densities $g^{(r)}/J_{r,0}(T)$ for their respective types $r$.
Write $\E_*[\cdot]$ for expectation on the resulting full vector $t$ including the uniform average over the omissions.
Use only the remaining variables in the definition of $E$.
\end{definition}

\begin{lemma}\label{lem:edge_loss}
For each choice in Definition~\ref{def:insert}, $\E_*[\ind_E(1-\gamma R(t))^2D(t)^2]<1.5\cdot10^{-11}$.
\end{lemma}
\begin{proof}
For $0\le l\le26$ put $A_l(t):=\sum_v C_{v,l}Y_v(t)$.
By Definition~\ref{def:heights} and Cauchy--Schwarz,
\[
 D(t)^2\le27\cdot2^{-50}\sum_{l=0}^{26} A_l(t)^2 .
\]
Indeed $0<\kappa_j\le1$ by Definition~\ref{def:height_multiplier} and the computation in Lemma~\ref{lem:height_bounds}.
Thus $2^{-32}\lfloor 2^{32}\kappa_j T_l(x_j)+1/2\rfloor$ belongs to $[-1,1]$ since $T_l(\cos x)=\cos(lx)$, and $D$ vanishes off the cells.

For each $(w,z,h)=(r_j,z_j,a_j^*)$ with $0\le j<7$ and for $(w,z,h)=(r_*,4600,0.10)$ compute
\[
 B(w,z,h):=27\cdot2^{-50} e^{zh}
 \sum_{l=0}^{26}\E_*[e^{-zY(w)}(1-\gamma R(t))^2 A_l(t)^2].
\]
The sum of these eight expressions bounds the expectation in the lemma, since on $\{Y(w)<h\}$ we have $e^{z(h-Y(w))}\ge1$.

Here are the integral evaluations for this sum.
For a type with factor $g$, use moments of $Z_*^p$ for $0\le p\le30$ with respect to the following two measures,
\[
 (1+\ind_{\{u<w\}}(e^{-zu}-1))f(u)\,\d u,\qquad
 g(u)\,\d u/J_0(T).
\]
Use the first on remaining positions, the second on inserted positions.
For the second measure take $J_p(T)/J_0(T)$ with the recursion of Lemma~\ref{lem:marginal}, continued to $p=30$ by the same identity.
For the first start with the ordinary moment at zero and add the difference of the moments on $[0,w]$ at exponents $-z$ and zero.
In Lemma~\ref{lem:one_coordinate} change the upper limit from $1$ to $w/T$, including in the boundary terms.
For exponent $-z$ use
\[
 K_1(a)=e^{zTa}(\operatorname{Ei}(-z(w+Ta))-\operatorname{Ei}(-zTa)).
\]
This follows by substitution, and the order of the endpoints for $\operatorname{Ei}$ is reversed on the negative axis because its derivative is negative there.

Expand $A_l^2$ over $v\le w'$ with coefficients $(2-\ind_{\{v=w'\}})C_{v,l}C_{w',l}$.
For each such pair use Lemma~\ref{lem:moment_transform} with the moments of the first measure on the remaining positions.
To include the inserted positions expand
\[
 (1-\gamma (U+xV))^2\quad\text{or}\quad
 (1-\gamma (U+xV+yW+xy))^2
\]
for one or two omissions, respectively.
Evaluate the coefficients by the formulas for $\mathcal L$ in that lemma.
Replace each power $x^i$ or $y^i$ by $G_{j,i}$ of Definition~\ref{def:transforms} with the moments of the second measure at the corresponding inserted position $j$.
This gives the required product integral since $x,y$ represent the inserted values of $X$.
The multiplier $2^{-s_v-s_{w'}}$ is included only once.

Using Definition~\ref{def:rounding} and taking the maximum over the fourteen types and sixty-eight classes gives the following upper bounds for $B$ in order.
\[
 2\cdot10^{-13},\quad4\cdot10^{-14},\quad10^{-58},\quad10^{-50},
 \quad10^{-82},\quad10^{-13},\quad6.6\cdot10^{-12},\quad10^{-60}.
\]
The sum is below $7\cdot10^{-12}<1.5\cdot10^{-11}$, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:fibres}
For $y\in[0,T]^b\setminus E$ we have $M_iF(y)=M_iF_0(y)$ for every $i$.
If also $S(y)\le t_j$, then $y\in R_b(t_j)$.
\end{lemma}
\begin{proof}
For $0\le l<7$, the sum of the coordinates of $y$ at least $r_l$ is $S(y)-Y_l$.
By Definition~\ref{def:light_sums} we have $Y_l\ge a_l^*$ and $Y(r_*)\ge0.10$.
This proves the second assertion by Definition~\ref{def:restriction}.
For $0\le u\le T$ with $S(y)+u\le1$, appending $u$ cannot decrease any of the sums of coordinates below $r_l$ or below $r_*$.
Thus the vector obtained by inserting $u$ at position $i$ belongs to $R_k(1)$.
For every remaining $u\ge0$ the integrand of $M_iF_0$ vanishes.
The marginal identity follows from Definition~\ref{def:quotient}.
\end{proof}

\begin{definition}\label{def:restricted_quotient}
For $0\le j<m_*$ put $G_j:=\{y\in[0,T]^b\setminus E:S(y)\in I_j\}$.
Put $G_{m_*}:=[0,T]^b\setminus\bigcup_{j<m_*}G_j$ and $Q_j^*:=\sum_{i=1}^k\int_{G_j}(M_iF(y))^2\,\d y/I(F_0)$.
\end{definition}

\begin{lemma}\label{lem:restricted}
We have $I(F)>0$ and $\sum_{j=0}^{m_*}p_j Q_j^*>\sum_{j=0}^{m_*}p_j Q_j-e_{\rm cut}$.
\end{lemma}
\begin{proof}
The two weighted integrands agree off $E$ by Lemma~\ref{lem:fibres}.
On $E$ the old multiplier is at most one and the new one exceeds $-L_{\rm cut}$ by Lemma~\ref{lem:price_bounds}.
For $i\in\mathcal J_r$ take the probability density $g^{(r)}/J_{r,0}(T)$ in the omitted position.
For either marginal, divide by $J_{r,0}(T)\prod_{l\ne i}g^{(\epsilon_l)}(t_l)$ on the remaining cube.
The square of the result is bounded by the expectation in the inserted variable of $(1-\gamma R)^2D^2$ by Cauchy--Schwarz, since the extra indicator in $F$ is at most one.
Thus
\[
\begin{aligned}
 \sum_jp_j(Q_j-Q_j^*)
 &\le\frac{1+L_{\rm cut}}{D_0^*}\sum_{r:k_r>0}\frac{k_r J_{r,0}(T)^2}{m_{2,r}}
 \E_{*,r}[\ind_E(1-\gamma R)^2D^2]\\
 &<\frac{(1+L_{\rm cut})(1889\cdot0.0046^2+52\cdot0.0072^2)\cdot1.5\cdot10^{-11}}{0.0039\cdot0.95}\\
 &<e_{\rm cut},
\end{aligned}
\]
where the first step follows by integrating the preceding bounds with the law of Definition~\ref{def:insert} for type $r$, the second step follows from Lemmas~\ref{lem:normalization} and~\ref{lem:edge_loss}, and the third step follows by multiplication.
By Lemma~\ref{lem:numerators} the retained sum is positive.
Thus some $M_i F$ has positive squared integral, so $I(F)>0$ by Cauchy--Schwarz on each fibre.
\end{proof}

\subsection{The weighted prime count}

\begin{definition}\label{def:prime_count}
For the tuple of Definition~\ref{def:admissible} and $n\in\mathbb Z$, let $C(n):=\#\{i:n+a_i\text{ is prime}\}$.
\end{definition}

\begin{definition}\label{def:divisors}
Let $\psi$ range over finite sums of products of real smooth compactly supported functions of the individual coordinates on $[0,\infty)^k$.
For $d\in\mathbb N^k$ set $v_X(d):=(\log d_i/\log X)_{i=1}^k$ and $\mu_*(d):=\prod_{i=1}^k\mu(d_i)$.
\end{definition}

\begin{definition}\label{def:weights}
For each fixed $\psi$ of Definition~\ref{def:divisors}, set $w_X(n):=(\sum_{d_i\mid n+a_i}\mu_*(d)\psi(v_X(d)))^2$ for $n\in\mathcal N_X$ of Definition~\ref{def:progression}.
Sum over positive divisors in every coordinate.
Let $\mathcal W(\mathcal H)$ consist of these families with $\sum_{n\in\mathcal N_X}w_X(n)>0$ for all large $X$.
\end{definition}

\begin{definition}\label{def:score}
For $w\in\mathcal W(\mathcal H)$ from Definition~\ref{def:weights}, let $P_X(w)$ be the mean of $C(n)$ from Definition~\ref{def:prime_count} on $\mathcal N_X$ with probabilities proportional to $w_X(n)$.
Define the prime score by $P(w):=\liminf_{X\to\infty}P_X(w)$.
\end{definition}

\subsection{Products of two divisor sums}

\begin{definition}\label{def:boxes}
Put $\eta:=10^{-12}$.
For $n\in\{b,k\}$ call $s\in[0,\infty)^n$ allowed at $t$ if $s_l\le\lambda y_l+\eta$ for every $l$ and some common $y\in R_n(t)$ from Definition~\ref{def:restriction}.
A list fits $s$ if it splits into $n$ sublists of total lengths at most $s_1,\ldots,s_n$, respectively.
\end{definition}

\begin{definition}\label{def:padding}
For $t\in\{t_0,\ldots,t_{m_*}\}$ put $v(t):=\lambda t+0.0000010002$.
\end{definition}

\begin{lemma}\label{lem:padding}
If $s$ is allowed at $t$, then $\max_l s_l<0.1127$ and $\sum_l s_l\le\lambda t+k\eta$.
Every list fitting $s$ is contained in an extended list of length at most $v(t)$ with
\[
 \begin{aligned}
 A(0.0000042)+0.000105&<\lambda t,& A(0.000034)+0.00625&<\lambda t,\\
 A(0.057)&<0.1859,& A(y')+y'+0.0215&\le\lambda t\quad(0.0002\le y'<0.057).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Take $y$ as in Definition~\ref{def:boxes}.
The first two bounds follow from $\lambda T+\eta<0.1127$ and $S(y)\le t$.
Append distinct new primes of lengths between $10^{-10}$ and $2\cdot10^{-10}$ until the total $v$ reaches $\lambda t+0.000001$.
Lemma~\ref{lem:scale_growth} with $u=10^{-10}$ supplies enough primes since the number needed and the number already in this range are bounded independently of $X$.
Then $v\le v(t)<0.2852$, and $A(y')$ in Definition~\ref{def:lists} is unchanged for $y'\ge10^{-9}$.

For $10^{-9}\le y'\le0.00000065$ we have $A(y')+1.5y'\le\lambda t+k\eta+0.000000975<v$.
For $0.00000065<y'\le0.057$, the quantity $(y'-\eta)/\lambda$ lies between $r_0$ and $r_7$.
Choose $0\le j<7$ with $r_j\le(y'-\eta)/\lambda\le r_{j+1}$.
Any original sublist containing a length at least $y'$ has $s_l\ge y'$ and hence $y_l\ge r_j$.
We have
\[
\begin{aligned}
 A(y')+1.5y'
 &\le\sum_{l:y_l\ge r_j}s_l+1.5y'\\
 &\le\sum_{l:y_l\ge r_j}(\lambda y_l+\eta)+1.5y'\\
 &\le\lambda(\sum_{l:y_l\ge r_j}y_l+1.5r_{j+1})+(k+1.5)\eta\\
 &\le\lambda t+(k+1.5)\eta\\
 &<\lambda t+3\cdot10^{-9},
\end{aligned}
\]
where the first step follows by summing over the contributing sublists, the second step follows from Definition~\ref{def:boxes}, the third step follows from $y'\le\lambda r_{j+1}+\eta$ with at most $k$ summands, the fourth step follows from $y\in R_n(t)$ and $a_j^*\ge1.5r_{j+1}$, and the last step follows by substitution.
This is below $v$.
Also $A(0.057)<\lambda+3\cdot10^{-9}-1.5\cdot0.057<0.1859$.
All conditions of Definition~\ref{def:lists} hold.

For $(j,y',b')=(3,0.0000042,0.000105),(4,0.000034,0.00625)$ we have $\lambda r_j+\eta<y'$ and $\lambda a_j^*>b'+k\eta$ by substitution.
Therefore $A(y')\le\lambda(t-a_j^*)+k\eta<\lambda t-b'$ by the same sublist bound.
For the remaining bound take
\[
 (r,h):=\begin{cases}
 (r_*,0.10)&0.0002\le y'\le0.0043,\\
 (r_5,0.255)&0.0043<y'\le0.04614,\\
 (r_6,0.31575)&0.04614<y'<0.057.
 \end{cases}
\]
In each range $\lambda r+\eta<y'$ and $\lambda h>y'+0.0215+k\eta$ by substitution at the endpoints.
We have
\[
 A(y')\le\sum_{l:y_l\ge r}(\lambda y_l+\eta)
 \le\lambda(t-h)+k\eta<\lambda t-y'-0.0215,
\]
where the first step follows from the sublist bounds and $\lambda r+\eta<y'$, the second step follows from Definition~\ref{def:restriction}, and the third step follows from the bound on $\lambda h$.
\end{proof}

\begin{lemma}\label{lem:two_boxes}
For $0\le j\le j_{\max}$ and $0\le l,p\le m_*$ with $\iota(l+p-m_*)\le j$, two lists fitting boxes allowed at $t_l,t_p$ with products $d,e$ have every squarefree divisor of $W_Xde$ in $\mathcal Q_0^*(d_j^+)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:padding} the combined length of the extended lists is at most
\[
 v(t_l)+v(t_p)=\lambda(1+(61476+l+p-m_*)/65536)+0.0000020004<d_j^+,
\]
where the first step follows from Definition~\ref{def:bands} and the second step follows from Definition~\ref{def:price_index} and monotonicity of the levels.
The original products divide the extended products.
Hence any such squarefree divisor $q$ belongs to $\mathcal Q^*(d_j^+)$ by Definition~\ref{def:moduli}.
The prime factors of $W_X$ have lengths below $0.0000042$ for large $X$.
All prime factors of $q$ have lengths below $0.1127$ by Lemma~\ref{lem:padding}.
Adding the two list estimates at $0.0000042,0.000034$ gives $A_q(0.0000042)+0.00021<d_j^+$ and $A_q(0.000034)+0.0125<d_j^+$.
The other estimates give $A_q(0.057)<0.372$ and $A_q(y)+2y+0.043\le\lambda(t_l+t_p)<d_j^+$ for $0.0002\le y<0.057$.
This proves the assertion by Definition~\ref{def:smallmod}.
\end{proof}

\begin{definition}\label{def:tensors}
For $n\in\{b,k\}$ let $\mathcal T_n(t)$ consist of finite sums of products of smooth real functions supported in $[0,s_l]$, with $s$ allowed at $t$ for each product.
For such a sum $U$ put $\psi_U(x):=\int_{y_l\ge x_l\ \forall l}U(y)\,\d y$.
\end{definition}

\begin{definition}\label{def:normalizer}
For $U\in\mathcal T_k(1)$, let $A_U(n)$ denote the divisor sum inside the square of Definition~\ref{def:weights} with $\psi=\psi_U$ and put $w_{U,X}(n):=A_U(n)^2$.
For $H\in\mathcal T_b(1)$ write $A_{i,H}(n)$ for the corresponding sum with coordinate $i$ omitted.
\end{definition}

\begin{definition}\label{def:marginal_operator}
Use the marginal $M_iU$ of Definition~\ref{def:quotient}.
Write $\|\cdot\|_2$ for the Lebesgue norm on the appropriate orthant.
\end{definition}

\begin{lemma}\label{lem:weight_mass}
For $U\in\mathcal T_k(1)$, $\sum_{n\in\mathcal N_X}w_{U,X}(n)=D_X(\|U\|_2^2+o(1))$.
\end{lemma}
\begin{proof}
The primitive of each product has the same upper support bounds, and its mixed derivative is $(-1)^k$ times that product.
By Lemma~\ref{lem:padding} every pair of boxes has combined length at most $2(\lambda+k\eta)<1$.
Apply Lemma~\ref{lem:selberg_mass} to the two products of primitive factors for each pair.
The signs cancel, and summing the pairings gives the assertion by Definition~\ref{def:normalizer}.
\end{proof}

\begin{lemma}\label{lem:signed_moment}
Fix $c\in\mathcal C_*$ and take $0\le j\le j_k(c)$. Use the functions and masses in Definition~\ref{def:strip_family}.
For $H\in\mathcal T_b(t_l)$, $K\in\mathcal T_b(t_p)$ and $0\le l,p\le m_*$ with $\iota(l+p-m_*)\le j$, we have
$\sum_{n\in\mathcal N_X} \widehat f_{i,j}(n+a_i)A_{i,H}(n)A_{i,K}(n)=D_X(\widehat\nu_j\int HK+o(1))$.
\end{lemma}
\begin{proof}
Fix $i$ and expand a pair of products as in Definition~\ref{def:selberg_factors}.
For $u\ne i$ let $d_u,e_u$ be its two divisors and $l_u$ their least common multiple.
The M\"obius factors and Definition~\ref{def:progression} force the $l_u$ to be squarefree and coprime to $W_X$.
They are pairwise coprime since a common prime would divide a fixed nonzero difference of shifts, whose prime factors divide $W_X$ for large $X$.

The modulus is $q:=W_X\prod_{u\ne i}l_u$.
The prime lists of $\prod_{u\ne i}d_u$ and $\prod_{u\ne i}e_u$ fit their respective boxes.
Thus $q\in\mathcal Q_0^*(d_j^+)$ by Lemma~\ref{lem:two_boxes}, as required in Lemma~\ref{lem:seven}.

The class of $n+a_i$ is $\nu_X+a_i$ modulo $W_X$ and $a_i-a_u$ modulo $l_u$.
These are precisely choices of Definition~\ref{def:shifted_lists}.
Each prime of $q/W_X$ has at most $3(k-1)$ assignments, choosing $u$ and membership on the first side, the second side or both.
Since the factors are bounded, the sum of absolute coefficients at $q$ is $O(\tau(q)^D)$ for some fixed $D$.
Lemma~\ref{lem:seven} gives total discrepancy $O_A(X(\log X)^{-A})$ for every fixed $A>0$.
Taking $A=k+2$ gives $o(D_X)$ by Definition~\ref{def:scale} and Lemma~\ref{lem:scale_growth}, since $\xi_X\le\log X$.

In the mean we may remove the condition $(m,q)=1$ at a total cost $o(D_X)$.
Indeed $\widehat f_{i,j}$ is bounded uniformly in $X$.
Every offending prime $p\mid q$ is above $X^{0.0598}$ by Lemma~\ref{lem:seven} and below $X^{0.1127}$ by Lemma~\ref{lem:padding}.
There are $O(X/p)$ multiples of $p$ in the shifted interval.
Writing $q=pr$ gives an error
\[
 \ll X\sum_{p>X^{0.0598}}\frac{1}{p(p-1)}
      \sum_{r\le X}\frac{\tau(r)^D}{\varphi(r)}
 \ll X^{1-0.0598}(\log X)^{O_D(1)}
 =o(D_X),
\]
where the first step follows from squarefreeness and the coefficient bound, the second step follows from the integral test and Lemma~\ref{lem:divisor_moments} by dyadic summation, and the third step follows from Definition~\ref{def:scale}.

Thus the main term has the common factor $\sum_m \widehat f_{i,j}(m)/\varphi(W_X)$, leaving the divisor sums with denominators $\prod_{u\ne i}\varphi(l_u)$.
The coprimality conditions are exactly those of Definition~\ref{def:coprime_sum}.
By Lemma~\ref{lem:selberg_totient} with $r=b$, the sum over product pairs gives $\xi_X^{-b}(\int HK+o(1))$.
Indeed the mixed derivatives of the two primitives are $(-1)^bH$ and $(-1)^bK$.
The mass formula for $\widehat f_{i,j}$ and the identity $X\xi_X^{-b}/(\varphi(W_X)\log X)=D_X$ prove the result.
\end{proof}

\begin{lemma}\label{lem:fine_moment}
For $-m\le w\le m$ and $\iota(w)\le j_k(c)$, the conclusion of Lemma~\ref{lem:signed_moment} holds with $f^\circ_{i,w}$ and $\nu^\circ_w$ under the condition $l+p-m\le w$ in place of $\iota(l+p-m)\le j$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:two_boxes} gives membership in $\mathcal Q_0^*(d^\circ_w)$ since the two padded lists have combined length at most $b_{l+p-m}^\circ\le b_w^\circ<d^\circ_w$.
The other bounds on the prime factors in that proof hold with this same level.
At $w=1623$, the original list lengths before padding also give
\[
 \log_X q_0\le\lambda(1+(61476+1623)/65536)+2k\eta+o(1)<0.53269315
\]
for every modulus $q_0$ in the proof, by Lemmas~\ref{lem:padding} and~\ref{lem:scale_growth}.
Repeat the proof of Lemma~\ref{lem:signed_moment} using Lemma~\ref{lem:fine_strip}.
\end{proof}

\begin{lemma}\label{lem:upper_marginal}
For $d\in\mathcal D_k$ put $g_{i,d}^*:=\pi_{a_i}+\sum_{j=1705}^{d}G^\dagger_{a_i,d,j}$.
For $H=\sum_{l=0}^{ m_d^+}v_l H_l$ with $H_l\in\mathcal T_b(t_l)$ and $v_l\in\mathbb R$, we have
\[
 \limsup_{X\to\infty}D_X^{-1}\sum_{n\in\mathcal N_X}
 g_{i,d}^*(n+a_i)A_{i,H}(n)^2\le\nu_d^+\|H\|_2^2 .
\]
\end{lemma}
\begin{proof}
For $l,p\le m_d^+$ we have $\iota(l+p-m_*)\le d$.
Thus Lemma~\ref{lem:two_boxes} applies to each pair $H_l,H_p$ with $j=d$.
The majorant is uniformly bounded since there are at most $15$ positions.
Lemmas~\ref{lem:majorant}, \ref{lem:affine_upper} and~\ref{lem:end_signed} supply the distribution estimate, the mass and the lower bound on the prime factors in the proof of Lemma~\ref{lem:signed_moment}.
We have
\[
\begin{aligned}
 D_X^{-1}\sum_{n\in\mathcal N_X}g_{i,d}^*(n+a_i)A_{i,H}(n)^2
 &\le D_X^{-1}\sum_{n\in\mathcal N_X}g_{a_i,d}(n+a_i)A_{i,H}(n)^2\\
 &=\nu_d^+\sum_{l,p}v_lv_p\int H_lH_p+o(1)\\
 &=\nu_d^+\|H\|_2^2+o(1),
\end{aligned}
\]
where the first step follows from the pointwise bound of Lemma~\ref{lem:upper_chain} and nonnegativity of the square, the second step follows by applying the proof of Lemma~\ref{lem:signed_moment} to each term of the expansion, and the third step follows by bilinearity.
Take the upper limit.
\end{proof}

\subsection{The prime score}

\begin{definition}\label{def:pieces}
Put $V(x):=F(x/\lambda)$ for $F$ in Definition~\ref{def:restriction}.
For $1\le i\le k$ and $0\le j<m_*$ put
\[
 H_{i,j}(x):=M_iV(x)\ind_{\{x/\lambda\notin E\}}\ind_{\{S(x/\lambda)\in I_j\}}.
\]
Put $H_{i,m_*}:=M_iV-\sum_{j<m_*}H_{i,j}$.
\end{definition}

\begin{lemma}\label{lem:approximation}
There are $U\in\mathcal T_k(1)$ and $B_{i,j}\in\mathcal T_b(t_j)$ with $\sum_j B_{i,j}=M_iU$ for every $i$ such that
$\|U-V\|_2+\sum_{i,j}\|B_{i,j}-H_{i,j}\|_2$ is arbitrarily small.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:fibres}, $V$ vanishes off $\lambda R_k(1)$ and $H_{i,j}$ vanishes off $\lambda R_b(t_j)$ for $j<m_*$.
Partition $[0,\lambda T]^n$ into finitely many boxes with sides shorter than $\eta$.
If a box meets $\lambda R_n(t)$ at $\lambda y$, then its upper endpoint vector is allowed at $t$ by Definition~\ref{def:boxes}.
Lemma~\ref{lem:box_density} on each such box gives the approximations $U,B_{i,j}$ for $j<m_*$.

Deleting a coordinate can only decrease the sums in Definition~\ref{def:restriction}.
Thus $M_iU\in\mathcal T_b(1)$.
Since $R_b(t_j)\subseteq R_b(1)$, we may put $B_{i,m_*}:=M_iU-\sum_{j<m_*}B_{i,j}$.
Cauchy--Schwarz on each fibre gives $\|M_iU-M_iV\|_2\le(\lambda T)^{1/2}\|U-V\|_2$.
The triangle inequality now proves the assertion.
\end{proof}

\begin{lemma}\label{lem:square}
Use Definition~\ref{def:price}.
For $0\le u\le u_*$ let $E_u$ be the subspace of $\mathbb R^{m+1}$ supported on $0\le l\le m-g_ku$.
Let $L$ be real symmetric and $y_0,\ldots,y_m\ge0$.
Suppose for every $u$ and $v\in E_u$ we have
\[
 \sum_{l=0}^{m-g_ku}r_{l,u}y_lv_l^2
 \le v^\top L v\le
 \sum_{l=0}^{m-g_ku}\kappa_{l,u}y_lv_l^2.
\]
For the vector $\mathbf e$ of all ones we have $\mathbf e^\top L\mathbf e\ge\sum_{l=0}^m p_l y_l$.
\end{lemma}
\begin{proof}
We show by decreasing induction on $u$ that $v^\top L v\ge\sum_{l=0}^{m-g_ku}p_{l,u}y_lv_l^2$ for every $v\in E_u$.
At $u=u_*$ this follows from the lower bound since $x_{u_*}=1$.
Fix $u<u_*$, put $d_l:=\kappa_{l,u}$ and define
\[
 R_u(v):=\sum_{l=0}^{m-g_ku}d_ly_lv_l^2-v^\top L v.
\]
The upper bound makes $R_u$ a nonnegative quadratic form on $E_u$ and hence convex.
For $v\in E_u$ take $w\in E_u$ and $w'\in E_{u+1}$ given by
\[
 w_l:=\frac{v_l}{H_{l,u}(d_l-r_{l,u})}\quad(l\le m-g_ku),\qquad
 w'_l:=\frac{v_l}{H_{l,u}(d_l-p_{l,u+1})}\quad(l\le m-g_k(u+1)).
\]
We have $v=x_uw+(1-x_u)w'$ by Definition~\ref{def:price}, also for $m-g_k(u+1)<l\le m-g_ku$ since $w'_l=0$ there.
Thus
\[
\begin{aligned}
 R_u(v)
 &\le x_uR_u(w)+(1-x_u)R_u(w')\\
 &\le x_u\sum_{l=0}^{m-g_ku}(d_l-r_{l,u})y_lw_l^2+(1-x_u)R_u(w')\\
 &\le x_u\sum_{l=0}^{m-g_ku}(d_l-r_{l,u})y_lw_l^2
 +(1-x_u)\sum_{l=0}^{m-g_k(u+1)}(d_l-p_{l,u+1})y_l(w'_l)^2\\
 &=\sum_{l=0}^{m-g_ku}y_lv_l^2/H_{l,u},
\end{aligned}
\]
where the first step follows from convexity, the second step follows from the assumed lower bound on $E_u$, the third step follows from the induction hypothesis on $E_{u+1}$, and the fourth step follows by substituting $w,w'$ and collecting terms in $H_{l,u}$.
Subtracting from $\sum_{l=0}^{m-g_ku}d_ly_lv_l^2$ and rounding down gives the induction step.
Taking $u=0$ and $v=\mathbf e$ proves the lemma.
\end{proof}

\begin{lemma}\label{lem:score_limit}
Take any sequence of approximations of Lemma~\ref{lem:approximation} with errors tending to zero.
For all sufficiently close approximations $w_U\in\mathcal W(\mathcal H)$, and along this sequence
\[
 \liminf_{U\to V}P(w_U)\ge \lambda\frac{I(F_0)}{I(F)}\sum_j p_j Q_j^*.
\]
\end{lemma}
\begin{proof}
We have $\|V\|_2^2=\lambda^k I(F)>0$ by Lemma~\ref{lem:restricted}.
Thus for all sufficiently close approximations Lemma~\ref{lem:weight_mass} gives the first assertion.
Fix one such approximation before sending $X$ to infinity.
Put $m:=m_*$ and write $E_u$ for the subspaces of Lemma~\ref{lem:square}.
For each $i$ and $0\le l,p\le m$ put
\[
 R_{i,X}(l,p):=D_X^{-1}\sum_{n\in\mathcal N_X}\pi_{a_i}(n+a_i)
 A_{i,B_{i,l}}(n)A_{i,B_{i,p}}(n).
\]
Put $\omega_u:=m-2g_ku$.
For $-m\le w\le\omega_u$ define $L_{i,w,X}^{(u)}$ on $E_u$ by replacing $\pi_{a_i}$ by $f^\circ_{i,w}(c(u))$ in this expression.
These tests are available since $\iota(w)\le\iota(\omega_u)=J_u\le j_k(c(u))$.
Take $d\in\mathcal D_k$ and $m_d^+$ as in Definition~\ref{def:price_index}.
For $1705\le j\le d$ define $Z_{i,d,j,X}(l,p)$ for $l,p\le m_d^+$ by replacing $\pi_{a_i}$ by $G^\dagger_{a_i,d,j}$.
Set its other entries to zero.
Let $Y_i(U)$ denote the Gram matrix of the functions $B_{i,l}$ in $L^2$.
For $l+p-m\le w$ in the first identity and $\iota(l+p-m)\le j$ in the second, we have
\[
\begin{aligned}
 L_{i,w,X}^{(u)}(l,p)&=\nu^\circ_w(c(u))Y_i(U)(l,p)+o(1) &&(-m\le w\le\omega_u,\ l,p\le m-g_ku),\\
 Z_{i,d,j,X}(l,p)&=\mu^\dagger_{d,j}Y_i(U)(l,p)+o(1) &&(1705\le j\le d,\ l,p\le m_d^+).
\end{aligned}
\]
The first identity follows from Lemma~\ref{lem:fine_moment}.
The proof of Lemma~\ref{lem:signed_moment} gives the second identity since $G^\dagger_{a_i,d,j}$ is uniformly bounded, all prime factors on its support exceed $X^{0.0598}$, and Lemma~\ref{lem:upper_chain} gives the required distribution and mass.
For $l,p\le m-g_ku$ we have $l+p-m\le l-g_ku\le\omega_u$.
Thus every entry of $L_{i,\omega_u,X}^{(u)}$ on $E_u$ is determined.

The matrices $R_{i,X}$ and $Z_{i,d,j,X}$ are positive semidefinite.
Apply Lemma~\ref{lem:upper_marginal} with $d=j_{\max}$ to bound every diagonal entry of $R_{i,X}$.
For each $d$ apply the same lemma to $B_{i,l}$ with $l\le m_d^+$ to bound the diagonal entries of $Z_{i,d,j,X}$ on this range.
All other entries on its diagonal vanish.
Thus all entries of these matrices are bounded.
On $E_u$ the differences
\[
 R_{i,X}|_{E_u}-L_{i,-m,X}^{(u)},\qquad
 L_{i,w-1,X}^{(u)}-L_{i,w,X}^{(u)}\quad(-m<w\le\omega_u)
\]
are positive semidefinite by Lemma~\ref{lem:fine_strip}.
Their sum is $R_{i,X}|_{E_u}-L_{i,\omega_u,X}^{(u)}$, which has bounded entries.
Each difference therefore has bounded diagonal entries and hence bounded entries.
This bounds all $L_{i,w,X}^{(u)}$ on their respective subspaces.
On primes in coordinate $i$ the corresponding divisor must equal one since the support exponents are below $0.1127$.
At this divisor the primitive is the primitive of $M_iU$, so $A_U(n)=\sum_l A_{i,B_{i,l}}(n)$ on those primes.
Take a subsequence realizing the lower limit in $P(w_U)$ and a further subsequence on which all these matrices converge.
Denote the limits by $R_i$, $L_{i,w}^{(u)}$ and $Z_{i,d,j}$, respectively.
Lemma~\ref{lem:weight_mass} and the identity on primes give
\[
 P(w_U)\|U\|_2^2=\sum_i\mathbf e^\top R_i\mathbf e .
\]
For every $d\in\mathcal D_k$ we have, on the subspace supported on $0\le l\le m_d^+$,
\[
 R_i+\sum_{j=1705}^{d}Z_{i,d,j}\preceq \nu_d^+ Y_i(U)
\]
by Lemma~\ref{lem:upper_marginal}.

Let the approximation error tend to zero along a subsequence realizing the lower limit in the statement.
The Gram matrices converge by Cauchy--Schwarz to $Y_i:=\operatorname{diag}(y_{i,0},\ldots,y_{i,m})$ with $y_{i,l}:=\|H_{i,l}\|_2^2$, since the limiting pieces have disjoint supports.
Taking $d=j_{\max}$ bounds $R_i$ on the whole space.
Each $Z_{i,d,j}$ is bounded on its subspace by $C_dY_i(U)$ and is zero on the other rows and columns.
On $E_u$ we have
\[
 \nu^\circ_{\omega_u}(c(u))Y_i(U)|_{E_u}=L_{i,\omega_u}^{(u)}
 \preceq L_{i,w}^{(u)}\preceq R_i|_{E_u},
\]
where the first step follows from the formula for all entries at $\omega_u$, and the second and third steps follow from the positive semidefinite differences.
Thus these matrices are uniformly bounded.
Pass to a further subsequence on which all the matrices converge.
Write $R_i^*$ and $Z_{i,d,j}^*$ for the limits of $R_i$ and $Z_{i,d,j}$ and $D_{i,w}^{(u)}$ for the limit of $L_{i,w-1}^{(u)}-L_{i,w}^{(u)}$.

Fix $v\in E_u$, put $c:=c(u)$ and restrict to indices $0\le l,p\le m-g_ku$.
We have
\[
 R_i^*|_{E_u}\succeq\nu^\circ_{\omega_u}(c)Y_i|_{E_u}+\sum_{w=1-m}^{\omega_u}D_{i,w}^{(u)}
\]
by taking the limit of $R_i|_{E_u}\succeq L_{i,-m}^{(u)}$ and telescoping.
For $l-g_ku<w$ we have $l+p-m\le w-1$.
Hence row $l$ of $D_{i,w}^{(u)}$ equals that of $(\nu^\circ_{w-1}(c)-\nu^\circ_w(c))Y_i$ on $E_u$.
In particular all off-diagonal entries of these rows vanish.
The remaining principal submatrix is positive semidefinite.
We obtain
\[
\begin{aligned}
 v^\top R_i^*v
 &\ge\sum_{l=0}^{m-g_ku}(\nu^\circ_{\omega_u}(c)+\sum_{w=l-g_ku+1}^{\omega_u}(\nu^\circ_{w-1}(c)-\nu^\circ_w(c)))y_{i,l}v_l^2\\
 &=\sum_{l=0}^{m-g_ku}\nu^\circ_{l-g_ku}(c)y_{i,l}v_l^2
 \ge\sum_{l=0}^{m-g_ku}r_{l,u}y_{i,l}v_l^2,
\end{aligned}
\]
where the first step follows by keeping the prescribed rows of each difference, the second step follows by telescoping, and the third step follows from Lemma~\ref{lem:fine_strip} and Definition~\ref{def:price_factors}.

Put $d:=d(u)$, so that $m-g_ku\le m_d^+$ by Lemma~\ref{lem:price_rows}.
For $1705\le j\le d$ and $h(l,u)\le j$ we have $\iota(l+p-m)\le j$.
Thus row $l$ of the restriction of $Z_{i,d,j}^*$ equals that of $\mu^\dagger_{d,j}Y_i$.
Again the remaining principal submatrix is positive semidefinite.
We have
\[
\begin{aligned}
 v^\top R_i^* v
 &\le \nu_d^+ v^\top Y_i v-\sum_{j=1705}^{d}v^\top Z_{i,d,j}^*v\\
 &\le\sum_{l=0}^{m-g_ku}(\nu_d^+-\sum_{j=\max(1705,h(l,u))}^{d}\mu^\dagger_{d,j})y_{i,l}v_l^2\\
 &\le\sum_{l=0}^{m-g_ku}\kappa_{l,u}y_{i,l}v_l^2,
\end{aligned}
\]
where the first step follows by taking limits in the upper bound for $R_i$ on the indicated subspace, the second step follows by keeping the prescribed rows of $Z_{i,d,j}^*$, and the third step follows by Lemma~\ref{lem:upper_chain} and Definition~\ref{def:price_factors}.
The matrix $R_i^*$ is the same for all $u$, since the prime indicator is independent of $c$ and we took common subsequences for the finitely many choices.
Applying Lemma~\ref{lem:square} to $R_i^*$ and summing over $i$ gives the lower bound $\sum_{i,l}p_l\|H_{i,l}\|_2^2$ before division by $\|V\|_2^2$.
By Definition~\ref{def:pieces} we have $M_iV(x)=\lambda M_iF(x/\lambda)$.
Scaling the remaining $b$ coordinates gives $\sum_i\|H_{i,l}\|_2^2=\lambda^{b+2}I(F_0)Q_l^*$ for every $l$, including the last by Definition~\ref{def:restricted_quotient}.
Division gives the assertion.
\end{proof}

\subsection{An enlarged support for the pair estimate}

\begin{lemma}\label{lem:inverse_bilinear}
Let $1\le H\le D\le X^2$, $1\le E,R\le X^2$ and let $m,n$ be fixed positive integers.
Write $d\sim D$ for $D\le d<2D$.
For $Q\sim R$ let $B_Q$ be the supremum of
\[
 |\sum_{1\le |h|\le H}\sum_{d\sim D,\,e\sim E,\,(de,Q)=1}
 a_{h,d} b_e \exp(2\pi i hc\bar d\bar e/Q)|
\]
over $(c,Q)=1$ and complex coefficients bounded by one, where bars denote inverses modulo $Q$.
Then
\[
 \sum_{Q\sim R}B_Q\le RHDE X^{o(1)}
 (\frac{R}{\min((DH)^m,R)\min(E^n,R)})^{1/(2mn)} .
\]
\end{lemma}
\begin{proof}
First count the $2m$ choices of pairs $1\le |h_i|\le H$, $d_i\sim D$ with
\[
 \sum_{i=1}^m h_i/d_i=\sum_{i=m+1}^{2m} h_i/d_i
\]
over the rationals. We claim the number is at most $(DH)^mX^{o(1)}$.

First require $(h_i,d_i)=1$ for all $i$.
Write $L_i:=[d_i,\ldots,d_{2m}]$ for the least common multiple, $L_{2m+1}:=1$, $L:=L_1$ and $t_i:=L_i/L_{i+1}$.
Each prime power occurring to maximal exponent among the denominators occurs at least twice, by multiplying by $L$ and reducing modulo the prime.
Thus $L^2$ divides the product of the $2m$ denominators and $L\le(2D)^m$.
For each $L$ there are $X^{o(1)}$ choices of denominators by the divisor bound.
Once $h_1,\ldots,h_{i-1}$ are given, the equality fixes $L_{i+1}h_i/d_i$ modulo one.
This fixes $h_i$ modulo $t_i=d_i/(d_i,L_{i+1})$.
Hence there are at most $3H/\min(t_i,H)$ choices for $h_i$.
For $\alpha:=\log H/\log(2D)$ we have $\min(t_i,H)\ge t_i^\alpha$ since $1\le t_i\le2D$.
The total is bounded by
\[
 X^{o(1)}H^{2m}\sum_{L\le(2D)^m}L^{-\alpha}
 \le X^{o(1)}H^{2m}(2D)^{m(1-\alpha)}
 =X^{o(1)}(DH)^m ,
\]
where the inequality follows by dyadic summation with $0\le\alpha\le1$, and the identity follows from $(2D)^\alpha=H$.

For the general case let $M$ be the least common multiple of the integers in $[D,2D)$.
The count equals the $2m$-th power of the $L^{2m}[0,1]$ norm of
$\sum_{h,d}\exp(2\pi i M h x/d)$ over the indicated pairs by orthogonality.
For $(h,d)=r$, divide numerator and denominator by $r$.
The reduced count with $H/r,D/r$ bounds the corresponding power of the norm of this subsum, since the resulting denominators still divide $M$.
Thus the norm is at most $X^{o(1)}(DH)^{1/2}\sum_{r\le H}1/r$ by the triangle inequality.
This proves the claim.

Let $J_m(Q,D,H)$ count the same tuples with $(d_i,Q)=1$ and with equality modulo $Q$ using inverses.
Then
\[
 \sum_{Q\sim R}J_m(Q,D,H)\le X^{o(1)}(R(DH)^m+(DH)^{2m}).
\]
Indeed if the rational sums differ, $Q$ divides a nonzero integer of size at most $X^{O_m(1)}$ after clearing denominators, so the divisor bound applies.
Otherwise use the claim.

For fixed coefficients first apply H\"older in $(h,d)$ with exponent $n$, then in the resulting $n$ variables $e$ with exponent $m$.
Before each expansion multiply each inner sum by a unit complex number making it nonnegative.
Thus for the original absolute value $B$,
\[
 B^{mn}\ll_{m,n}(DH)^{(n-1)m} E^{n(m-1)}
 |\sum_{u,v\bmod Q} A(u)C(v)\exp(2\pi i cuv/Q)| ,
\]
where $A,C$ group the resulting coefficients of modulus at most one according to the sums of $m$ residues $h\bar d$ and $n$ residues $\bar e$, respectively.
Their squared norms are bounded by $J_m(Q,D,H)$ and $J_n(Q,E,1)$.
The matrix has operator norm $Q^{1/2}$ by additive orthogonality.
Hence
\[
 B_Q\ll_{m,n} HDE
 (\frac{Q J_m(Q,D,H)J_n(Q,E,1)}{(DH)^{2m}E^{2n}})^{1/(2mn)} .
\]
H\"older in $Q$ with the two moment bounds gives the result.
\end{proof}

\begin{lemma}\label{lem:pair_dispersion}
On a sequence $X\to\infty$ take dyadic intervals for $Q,R,A,|h|$ of respective lengths $X^{q+o(1)},X^{r+o(1)},X^{a+o(1)},X^{j+o(1)}$.
Take $Q,R,A$ squarefree and pairwise coprime, $h\ne0$.
For each $Q$ fix a residue $v$ modulo $Q$ and for each $R$ a unit $u$ modulo $R$.
Allow $X^{o(1)}$ choices at each modulus, counted separately.
Suppose $q+r+a=1+\tau$, $0\le j\le\tau$, $a-q>\tau$ and $q>3\tau$.
Let $\alpha_Q,\beta_{R,h,A}$ be complex coefficients bounded by $X^{o(1)}$, including dependence on the respective choices.
Assume one of the following two hypotheses.
\begin{itemize}
\item For some fixed positive integers $p,l$ we have
\[
 \min(pq,r)+\min(lq,r)-r>4pl\tau.
\]
\item Write $R=NM$ with $N,M$ in dyadic intervals of exponents $r-m,m$ respectively, with at most $X^{o(1)}$ choices at each integer.
For each fixed value of $f:=\gcd(|h|,A)$ the coefficient $\beta_{R,h,A}$ factors as $\gamma_{N,M}\beta'_{N,h,A}$ apart from the stated coprimalities.
Both factors are bounded by $X^{o(1)}$, with $\beta'_{N,h,A}$ independent of $M$ and its choices.
We have
\[
 \min(m,2a-(r+m)/2)>3\tau+a-q.
\]
\end{itemize}
Write $e_s(x):=\exp(2\pi i x/s)$ and use bars for inverses in the indicated modulus.
Then for some $\delta>0$
\[
 |\sum_{Q,R,h,A}\alpha_Q\beta_{R,h,A}
 e_Q(hv\overline{RA})e_R(hu\overline{QA})|\ll X^{1+\tau-\delta}.
\]
\end{lemma}
\begin{proof}
We work with exponents to base $X$, suppressing $o(1)$ in these exponents.
A strict saving suffices on each limiting block.
Indeed if the estimate fails, take a sequence with absolute sum at least $X^{1+\tau-o(1)}$.
At each further dyadic subdivision retain a contributing block and pass to a subsequence with convergent exponents.
There are only $X^{o(1)}$ blocks.

Fix $f:=(|h|,A)$ of exponent $\nu$, divide $h,A$ by $f$ and use the same letters for the quotients.
The phase is unchanged and $(h,A)=1$.
Write $a':=a-\nu$, $j':=j-\nu$.
We need a saving strictly greater than $j'$ over exponent $q+r+a'+j'$, since summation over $f$ costs at most $\nu$.

Fix $R$ and its residue.
Apply Cauchy--Schwarz in $Q$ and its choices, and bound the resulting sum of squares by summing over all $v$ modulo $Q$ with multiplicity at most $X^{o(1)}$.
Extend $Q$ to all integers coprime to $Rf$ with nonnegative smooth weight $\Psi(Q/Q_0)$ majorizing the dyadic interval $[Q_0,2Q_0)$ and supported on $[1/2,3]$ in the scaled variable.
On opening the squares, orthogonality imposes
\[
 h A'-h'A\equiv0\pmod Q .
\]
Absorb $Q/Q_0$ into $\Psi(Q/Q_0)$ and take the remaining factor $Q_0$ outside the sum.
The two factors from Cauchy--Schwarz and orthogonality cost $2q$ in the exponent.
Thus in the remaining sum we need to save strictly more than $2j'$ over $2(a'+j')$ on average in $R$, by Cauchy--Schwarz in $R$.
We sum the resulting squares over $R$ and its choices before estimating the nonzero determinants.
For zero determinant primitivity gives $h=h'$, $A=A'$.
The exponent $q+a'+j'$ suffices since $a'-q-j'=a-q-j>0$.

Otherwise put $C:=(A,A')$, $A=Cd$, $A'=Cd'$.
Then
\[
 hd'-h'd=tQ,\qquad t\ne0,\qquad(t,dd')=1 .
\]
Indeed $Q$ is coprime to $C$ and the two fractions are reduced.
The remaining phase is $e_R(ut\overline{Cdd'})$.
Group $C,|t|$ dyadically with exponents $c,v_0$ respectively, so $v_0\le a'+j'-c-q$.
Impose $(Q,RfC)=1$ by M\"obius inversion with $w\mid RfC$ required to divide $Q$.
Coprimality of $Q$ to $dd'$ follows already from the determinant equation and primitivity when $(d,d')=1$.
Now impose $(d,d')=1$ by M\"obius inversion with $z\mid d,d'$.
Continue the displayed phase and $Q=(hd'-h'd)/t$ to this enlarged range, retaining $(dd',tRfC)=1$.
The divisibility condition becomes
\[
 h\bar d\equiv h'\bar d'\pmod L,\qquad L:=|t|w .
\]

The smooth weight separates between the two copies at bounded cost.
With $D$ a common scale for $d,d'$ put
\[
 s:=(h/d-h'/d')D^2/(tQ_0),\qquad y:=d/D,\qquad y':=d'/D .
\]
Then $Q/Q_0=syy'$.
Multiply $\Psi(syy')$ by smooth cutoffs on $y,y'$ equal to one on their ranges and supported on compact subintervals of $(0,\infty)$.
The resulting fixed smooth function of three variables has compact support.
Its Fourier transform is integrable, and each character separates.

Write $\omega,\zeta$ for the exponents of $w,z$ and put $b:=c+\zeta+\omega$.
The saving by counting alone is at least $\min(b,a'-v_0)$.
Indeed the sums over $C,z,|t|$ cost at most $c+\zeta+v_0$, with $X^{o(1)}$ choices of $w$ per $R,f,C$.
Fix $g:=(h,L)=(h',L)$ of exponent $\rho$ in $X^{o(1)}$ ways.
The two frequencies cost at most $2(j'-\rho)$ and $d/z$ costs $a'-c-\zeta$.
The variable $d'/z$ lies in one class modulo $L/g$, costing at most
$\max(0,a'-c-\zeta-v_0-\omega+\rho)$.
This proves the saving.
Since $a'-v_0\ge q-j'>2j'$, it suffices to take $b\le2j'$.
In particular $a'-c-\zeta>v_0+\omega$.

We first prove the assertion under the second hypothesis.
Put $R=NM$ as in the statement.
For fixed $N,C,z,t$ write $w=w_0w_M$ with $w_0\mid NfC$ and $w_M\mid M$.
There are $X^{o(1)}$ choices for $w_0$.
For $w_M$ of exponent $i\le\omega$ we use at most $X^{i+o(1)}$ choices, retaining $w_M\mid M$.
Put
\[
 s:=a'-c-\zeta,\quad e:=2s,\quad \ell:=v_0+\omega,\quad D:=(d/z)(d'/z).
\]
We have $s>\ell$ by the preceding count.
With an interval $I$ of length at most $X^{e+o(1)}$ containing all the products $D$, the sum over the remaining variables has the form
\[
 \sum_{D\in I}\rho_t(D)
 \sum_{\substack{M:w_M\mid M\\(D,NM)=1}}\gamma_M e_{NM}(ut\overline{Cz^2D}).
\]
Here $\rho_t(D)$ collects the factors in $d,d',h,h'$ including the congruence modulo $L$ and the smooth weight.
All restrictions on $M$ alone for the fixed variables are included in $\gamma_M$.
In particular $(M,NfCz)=1$.
This separation holds since the coefficient depending on $N,h,A$ is independent of $M$ and the required residue modulo $NM$ occurs only in the phase.
Apply Cauchy--Schwarz in $D$.

For the first factor put $\delta_0:=\max(0,\ell-2j')$.
We claim that
\[
 \sum_{D\in I}|\rho_t(D)|^2\le X^{e+4j'-2\ell+\delta_0+o(1)}.
\]
By the divisor bound and Cauchy--Schwarz we may take the same ordered factorization $D=xy$ with $x=d/z$, $y=d'/z$ in the two copies.
Thus the two frequency pairs $(h,h')$ and $(k,k')$ satisfy
\[
 hy\equiv h'x,\qquad ky\equiv k'x\pmod L,\qquad (xy,L)=1.
\]
For $g:=(h,k,L)$ we have $g\mid h',k'$.
After division by $g$ the coefficients $h/g,k/g$ are jointly coprime to $L/g$.
Hence for each $x$ the two congruences fix $y$ in one class modulo $L/g$ whenever they are soluble.
The number of choices for $x,y$ is at most $X^{e+o(1)}g/L$ since $s>\ell$.

Take $H=X^{j'+o(1)}$ bounding all four absolute frequencies.
The integer $(hk'-h'k)/g^2$ is a multiple of $L/g$ of absolute value at most $2H^2/g^2$.
For each such value choose $h/g,k'/g$ and factor the prescribed nonzero product $(h'/g)(k/g)$.
There are at most
\[
 X^{o(1)}(H^2/g^2+H^4/(g^3L))
\]
frequency quadruples by the divisor bound.
Multiplying by the bound for $x,y$ and summing over $g\mid L$ proves the claim.

For the second factor open the square and put $B:=[M,M']$, $P:=NB$ and
\[
 a_*:=t\overline{Cz^2}(u_{NM}B/M-u_{NM'}B/M')\bmod P,\qquad
 P_0:=P/(a_*,P),
\]
where the subscripts distinguish the choices of $u$.
We have
\[
 |\sum_{\substack{D\in I\\(D,P)=1}}e_P(a_*\overline D)|
 \le X^{o(1)}(P_0^{1/2}+X^e/P_0).
\]
Indeed for $P_0=1$ we count the terms.
Otherwise reduce to the unit coefficient modulo $P_0$ and remove the coprimality to $P/P_0$ by M\"obius inversion.
Each divisor used here is coprime to $P_0$ since $P$ is squarefree.
Complete each interval modulo $P_0$.
At frequency zero the complete sum is $\mu(P_0)$ by the Chinese remainder theorem.
At a nonzero frequency each prime factor gives either $-1$ when the local frequency vanishes or a sum of modulus at most twice the square root of the prime by Lemma~\ref{lem:kloosterman_tool} in rank two.
The product is at most $X^{o(1)}P_0^{1/2}$ in modulus.
The absolute sum of the normalized interval coefficients at nonzero frequencies is $O(\log(2P_0))$ by the geometric sum bound.
This proves the estimate.

Since $w_M$ divides both $M,M'$, we have $P_0\le X^{r+m-i+o(1)}$.
Every prime dividing $M'$ and not dividing $Mt$ survives in $P_0$, since $u_{NM'}$ is a unit at this prime.
Thus for fixed $M,t$ we have
\[
 \sum_{M'}\frac{1}{P_0}
 \le\sum_{M'}\frac{(M',Mt)}{M'}
 \le X^{o(1)},
\]
where the first step follows from squarefreeness, and the second step follows by summing over the divisors of $Mt$ and using the bound for the number of choices at each $M'$.
There are at most $X^{m-i+o(1)}$ choices of $M$.
Consequently the sum of squares of the inner sums over $M$ is at most
\[
 X^{o(1)}(X^{e+m-i}+X^{2m-2i+(r+m-i)/2}).
\]

Put $\eta_0:=\min(m-i,e-(r+m-i)/2)$.
After taking the square root of the product of the two bounds, the summations over $N,C,z,t,w_M$ cost at most $r-m+c+\zeta+v_0+i$ in the exponent.
The resulting exponent is at most
\[
 r+2(a'+j')-b-(\eta_0-\delta_0)/2.
\]
Here $\delta_0\le a-q-j+\omega$ since $v_0\le a'+j'-c-q$.
For the two entries in the minimum we have
\[
\begin{aligned}
 2b+m-i-\delta_0
 &\ge m-(a-q-j),\\
 2b+e-(r+m-i)/2-\delta_0
 &\ge 2a-(r+m)/2-2\nu-(a-q-j),
\end{aligned}
\]
where the first bound follows from $i\le\omega$, and the second bound follows by substituting $e=2(a-\nu-c-\zeta)$.
Both right hand sides exceed $4j'$ by the second hypothesis and $j\le\tau$.
This gives the desired saving.

We turn to the first hypothesis.
Write $w=w_0w_1$ with $w_0\mid fC$, $w_1\mid R$.
Fix $w_1$ of exponent $i\le\omega$, then fix $J:=(t,R)$ in $X^{o(1)}$ ways for each $t$.
Let $[w_1,J]$ have exponent $\Delta:=i+u_0$, where $u_0\ge0$.
There are at most $X^{r-\Delta+o(1)}$ possible $R$, giving an additional saving $u_0$ after paying $i$ for $w_1$.

Fix a common value of $h\bar d,h'\bar d'$ modulo $L$.
The possible squarefree $d/z$ lie in a set independent of $R$ of size at most $X^{x+o(1)}$, where
\[
 x:=a'-c-\zeta-\max(0,v_0+\omega-j')\ge q-b .
\]
Here $w_0,w_1,J$ and $t$ are fixed and we omit coprimality to $R$ when forming the set.
For each $h$ divisible by $g$, count one class modulo $L/g$ for $d/z$, using the interval length as an alternative bound for the whole set.
The inequality follows from $a'-q>j'$ and the upper bound for $v_0$.
For fixed $d/z$ the multiplicity in $h$ has exponent at most $\max(0,j'-v_0-\omega)$ by counting one class modulo $L$.
The same bounds hold for the second copy.
Together with the $L$ classes these bounds give the saving $b$ above, before using cancellation, apart from the additional saving $u_0$ in the sum over $R$.

Reduce the phase to modulus $R/J$.
As a function of the inverses of $d/z,d'/z$ its coefficient is a unit in this modulus.

For the set of possible denominators just obtained, let $N_m(M)$ count $2m$ members coprime to $M$ with the sum of the first $m$ inverses equal to the sum of the last $m$ inverses modulo $M$.
For fixed $m\ge1$,
\[
 \sum_R N_m(R/J)\le X^{o(1)}(X^{r-\Delta+mx}+X^{2mx}) .
\]
Indeed for unequal sums of reciprocals over the rationals, $R/J$ divides a nonzero integer of size $X^{O_m(1)}$ upon clearing denominators.
For equal sums, every prime occurring among the denominators occurs at least twice, by squarefreeness and reduction modulo the prime after clearing the least common multiple.
Group primes according to the subset $I$ of positions where they occur, writing their product as $b_I$.
Thus the denominator at position $s$ is $\prod_{I\ni s}b_I$ and $|I|\ge2$.
Discard the coprimalities among these variables and sum the product of the $2m$ set indicators over the independent $b_I$.
For each variable apply H\"older with exponent $|I|$ to the factors containing it, bounding each resulting norm by the corresponding $\ell^2$ norm.
Successive elimination gives the product of the $\ell^2$ norms in the respective incident variables.
Each squared norm is at most $X^{x+o(1)}$ by the divisor bound applied to the product defining that denominator.
This gives the claimed estimate.

Apply the two H\"older steps of Lemma~\ref{lem:inverse_bilinear} with orders $p,l$ to the two denominator sets after summing their frequency coefficients.
Relative to the bounds by cardinality and multiplicity, the factor for each $R$ is at most
\[
 X^{o(1)}(\frac{R N_p(R/J)N_l(R/J)}{X^{2(p+l)x}})^{1/(2pl)},
\]
since the phase matrix has norm $(R/J)^{1/2}$ by orthogonality.
H\"older in $R$ with the two preceding moment estimates gives an additional saving of
\[
 \frac{\min(px,r-\Delta)+\min(lx,r-\Delta)-r}{2pl}.
\]
As $x\ge q-b$ and $i\le b$, the numerator decreases from the one in the hypothesis by at most
$(p+l)b+2u_0\le2pl(b+u_0)$.
Including the savings $b$ and $u_0$ gives strictly more than $2j'$ as required.
\end{proof}

\subsection{Divisor coefficients for a prime pair}

\begin{definition}\label{def:pair_basis}
Below $\ell(d):=\log_X d$, and $\mathcal S_X$ denotes the squarefree positive integers coprime to $W_X$.
For $r\in\mathcal S_X$ put
\[
 \gamma(r):=\frac1{\xi_X\varphi(r)},\qquad
 Y_r(m):=\prod_{p\mid r}(1-p\ind_{p\mid m}).
\]
For a real function $H$ on $\mathcal S_X^k$ supported in $[1,X]^k$ define
\[
 Z_H(n):=\sum_{r\in\mathcal S_X^k}H(r)\prod_j\gamma(r_j)Y_{r_j}(n+a_j).
\]
\end{definition}

\begin{lemma}\label{lem:pair_basis}
The measures placing mass $\gamma(r)$ at $\ell(r)$ converge on $[0,1]$ to Lebesgue measure.
On the progression of Definition~\ref{def:progression}, for $F$ as in Definition~\ref{def:selberg_factors} supported in $[0,1]$ we have
\[
 \Lambda_{F,X}(n+a_j)=\sum_{r\in\mathcal S_X}\gamma(r)H_F(r)Y_r(n+a_j)
\]
with $H_F(r)=0$ for $r>X$ and $H_F(r)=-F'(\ell(r))+o(1)$ uniformly.
For uniformly bounded real $H,K$ of Definition~\ref{def:pair_basis}, the contribution to the expansion of $Z_H Z_K$ obtained by taking the complete residue means on this progression, multiplied by $X/W_X$, is
\[
 D_X(\sum_{r\in\mathcal S_X^k} H(r)K(r)\prod_j\gamma(r_j)+o(1)).
\]
\end{lemma}
\begin{proof}
On integers coprime to $W_X$, $\mu^2(r)/\varphi(r)$ is the Dirichlet convolution of $1/r$ with the multiplicative function $g$ given by
$g(p):=1/(p(p-1))$, $g(p^2):=-g(p)$ and $g(p^j):=0$ for $j\ge3$.
Its series is absolutely convergent even with a factor $1+\log r$, and $\sum_{(r,W_X)=1}g(r)=1$.
The harmonic sum up to $Y\ge1$ on integers coprime to $W_X$ is
$\varphi(W_X)\log Y/W_X+O(\tau(W_X)\log(2W_X))$ by inclusion and exclusion over the divisors of $W_X$.
Convolution up to $X^t$ for $0\le t\le1$ gives the measure assertion, since this error is $o(\xi_X)$ by Lemma~\ref{lem:scale_growth}.

For $d\in\mathcal S_X$ expand $d\ind_{d\mid m}=\sum_{r\mid d}\mu(r)Y_r(m)$.
This gives
\[
 H_F(r):=\xi_X\frac{\varphi(r)}r
 \sum_{(h,rW_X)=1}\frac{\mu(h)}h F(\ell(r)+\ell(h)).
\]
Extend $f(v):=e^v F(v)$ from the half-line to a compactly supported $C^6$ function on $\mathbb R$.
Use Fourier inversion with $\widehat f(t):=\int f(v)e^{-2\pi i t v}\,\d v$.
For $z:=1-2\pi i t$ the resulting integrand for $H_F(r)$ is
\[
 \widehat f(t)e^{-z\ell(r)}
 \frac{\log X}{\zeta(1+z/\log X)}
 \prod_{p\mid rW_X}\frac{1-1/p}{1-p^{-1-z/\log X}} .
\]
The product has modulus at most one and tends uniformly to one for bounded $t$ and $r\le X$.
Indeed $\sum_{p\mid rW_X}(\log p)/(p-1)=o(\log X)$ uniformly by separating at $\sqrt{\log X}$.
The zeta quotient tends to $z$ and is $O(|z|)$ for $|t|\le\sqrt{\log X}$ by the simple pole with residue one.
Elsewhere it is $O((\log X)^2)$ by absolute convergence.
The decay $\widehat f(t)\ll(1+|t|)^{-6}$ now gives $-F'(\ell(r))+o(1)$ uniformly by differentiation in Fourier inversion.

For the last assertion take complete means prime by prime.
All primes considered are outside $W_X$ and the shifts are distinct modulo every such prime for large $X$.
If $p$ occurs once at each of $u$ positions and twice at each of $v$ positions in the two index vectors together, its mean is $1-u+(p-2)v$.
For the diagonal form in the statement the corresponding local value is $\ind_{u=0}(p-1)^v$.
The values agree for $u+v\le1$.
With weight $(p-1)^{-u-2v}$ the total absolute difference over all other choices is $O_k(p^{-2})$.
For either expression the sum of weighted absolute local values is $1+k/(p-1)+O_k(p^{-2})$.
Thus the absolute error $E_*$ before the factors $\xi_X^{-2k}$ and $X/W_X$ satisfies
\[
 E_*\ll_k \prod_{\substack{p\le X\\p\nmid W_X}}(1-1/p)^{-k}
 \sum_{p\nmid W_X}p^{-2}=o(\xi_X^k),
\]
where the product estimate follows by comparing with the Euler product at $1+1/\log X$ using $\sum_{p\le X}(\log p)/p=O(\log X)$.
The diagonal gives the stated formula.
\end{proof}

\begin{definition}\label{def:pair_masks}
Fix $i,l$ in this order and take $\xi\in\{\lambda,\lambda_{\rm s}\}$ with $\lambda_{\rm s}:=0.2714175$.
Use $\xi$ throughout the construction of a pair of masks.
For a point $x$ in the other $k-2$ coordinates with $S(x)\le0.28$ put $d:=1/2-S(x)$.
Call $x$ regular at scale $\xi$ if $S(x)\ge0.165$ and $x=\xi y$ with $y\in[0,T]^{k-2}$ satisfying
\[
 Y(2^{-16})\ge0.0004,\quad Y(0.0007)\ge0.10,\quad
 Y(2^{-6})\ge0.255,\quad Y(0.17)\ge0.31575
\]
in the notation of Definition~\ref{def:light_sums}.
Set $\Omega:=\Omega^\sharp_\lambda$ where
\[
 \Omega^\sharp_\xi(x):=
 \begin{cases}
  1/A_+(d) & x\text{ regular at scale }\xi,\\
  (d-0.032)^{-2} & x\text{ not regular at scale }\xi,\ S(x)\ge0.08,\\
  (d-0.0355)^{-2} & S(x)<0.08 .
 \end{cases}
\]
Take a rectangular cell $B$ of side lengths below $10^{-8}$ with upper endpoints $s_j<0.1127$ and $S_B:=\sum_{j\ne i,l}s_j<0.27142$.
Call $B$ regular if it contains a regular point at scale $\xi$.
Use $d:=1/2-S_B$ for this cell and define $\Omega_B$ by the same three cases with $S_B$ and regularity of the cell.

For $r_i,r_l\in\mathcal S_X$ write $u:=\ell(r_i)$, $v:=\ell(r_l)$.
A mask $\mathcal B$ for $B$ is a finite disjoint union of boxes in $u,v$ with the prime restrictions below.
The closures lie in the positive quadrant.
For a nonregular cell require $u+v<1/\sqrt{\Omega_B}$ throughout each closure.
For a regular cell put $t:=u+v-d$ and require the closure to lie in one of the two regions
\[
 \begin{array}{ll}
 t<b_0(d) & \text{(lower)},\\
 b_0(d)<t<b_1(d),\qquad L(d,t)<u,v<0.365 & \text{(upper)} .
 \end{array}
\]
Only upper boxes have prime restrictions.
For $z=u,v$ separately, avoid the cuts $t=0.03245$, $z=0.19$ and $z=b(t)$ on the closure.
For the integer of length $z$ impose the following upper bounds on the lengths of its prime factors, taking the infimum of each applicable bound over the box.
\begin{itemize}
 \item Always impose $0.2329$.
 \item When $t>0.03245$ and $z>0.19$ impose $\max(0.19,z-0.024)$.
 \item When $z>b(t)$ impose $z-0.0685$ and require at most one prime factor of length greater than $0.145$.
\end{itemize}
Write $\Gamma_X(\mathcal B):=\sum_{(r_i,r_l)\in\mathcal B}\gamma(r_i)\gamma(r_l)$.
\end{definition}

\begin{lemma}\label{lem:pair_area}
For every $B$ of Definition~\ref{def:pair_masks} and $0<\theta<1$ there exists a mask $\mathcal B$ with
\[
 \liminf_{X\to\infty}\Gamma_X(\mathcal B)>\theta/(2\Omega_B) .
\]
\end{lemma}
\begin{proof}
For unrestricted triangles Lemma~\ref{lem:pair_basis} gives the area in the limit of approximation from within by finite unions of boxes.
This suffices for nonregular cells and accounts for $(d+b_0(d))^2/2$ on regular cells.

On an upper box at most one coordinate can exceed $0.19$, since $d+t\le0.3705$.
In a coordinate of interval $[p,q]$ with prime length bound $h$ the discarded mass due to that bound is at most
\[
 (q-p)(\log(q/h))_++o(1).
\]
Indeed, remove a prime of length greater than $h$ and sum the remaining weights over the translated interval intersected with $[0,1]$.
The latter sum is at most $q-p+o(1)$ uniformly by Lemma~\ref{lem:pair_basis} and continuity of the limiting distribution.
The removed prime $P$ has weight $1/(P-1)$, giving the logarithm by partial summation from the prime number theorem as in the proof of Lemma~\ref{lem:scale_growth}.
Similarly the mass having two distinct prime factors of lengths greater than $0.145$ is at most
\[
 \frac{q-p}2\int_{\substack{x,y>0.145\\x+y\le q}}\frac{\d x\,\d y}{xy}+o(1)
 \le(q-p)\frac{(q-0.29)_+^2}{4\cdot0.145^2}+o(1)
 \le(q-p)(q-0.29)_++o(1),
\]
where the first inequality follows by bounding the density on the triangle by $0.145^{-2}$ and the second follows from $q\le0.365$.
The factor $1/2$ counts unordered pairs.

The three upper bounds on prime lengths combine by taking their minimum.
As the mesh tends to zero the logarithmic losses at $z$ are bounded respectively by
\[
 (z-0.2329)_+/0.2329,\qquad \log(1+0.024/0.19)<0.12,\qquad
 \log\frac{0.2514}{0.2514-0.0685}<0.325 .
\]
Here $b(t)\ge0.2514$, and the numerical comparisons follow by bounding the exponential below by its cubic Taylor polynomial.
Thus the total loss in density at $z>0.19$ is at most $\Psi(t,z)$.
At fixed $t$ the allowed interval for $u$ runs from $d+t-Y_+(d,t)$ to $Y_+(d,t)$.
By symmetry, subtracting both losses leaves at least the width $W_+(d,t)$.
Since the change from $u,v$ to $u,t$ has Jacobian one, the lower bound on the total mass tends to $A_+(d)/2$.
Indeed the preceding bounds give Riemann sums on the finitely many regions separated by the cuts, using the limit inferior in $X$ first at each fixed mesh.
A sufficiently fine finite choice proves the assertion.
\end{proof}

\begin{definition}\label{def:pair_factor}
Use a mask $\mathcal B$ for a cell $B$ of Definition~\ref{def:pair_masks} and smooth factors $F_j$ for $j\notin\{i,l\}$ supported in $[0,s_j]$ with $s_j$ the corresponding upper endpoints.
Set
\[
 C_{\mathcal B,F}(n):=\prod_{j\ne i,l}\Lambda_{F_j,X}(n+a_j)
 \sum_{(r_i,r_l)\in\mathcal B}\prod_{j\in\{i,l\}}\gamma(r_j)Y_{r_j}(n+a_j).
\]
Thus $C_{\mathcal B,F}=Z_H$ with $H(r):=\ind_{\mathcal B}(r_i,r_l)\prod_{j\ne i,l} H_{F_j}(r_j)$ on the progression.
\end{definition}

\begin{lemma}\label{lem:larger_pair}
For any two terms of Definition~\ref{def:pair_factor} with the same marked positions $i,l$, but possibly different masks, factors and cells, we have
\[
 \sum_{n\in\mathcal N_X}Z_H(n)Z_K(n)
 =D_X(\sum_{r\in\mathcal S_X^k}H(r)K(r)\prod_j\gamma(r_j)+o(1)).
\]
\end{lemma}
\begin{proof}
First use a fixed smooth weight $\Phi(n/X)$ with $\Phi$ compactly supported in $(0,\infty)$ in place of the interval condition, retaining the progression modulo $W_X$.
It suffices to use one mask box on each side.
Write $d_j,e_j$ for the two divisor variables in position $j$.
For the mask coordinates expand $Y_r(m)=\sum_{h\mid r}\mu(h)h\ind_{h\mid m}$.
The coefficient from one of them, before the mask constraints are imposed, is
\[
 \mu(h)\frac{h}{\varphi(h)}\gamma(b),\qquad r=hb\in\mathcal S_X ,
\]
where $h$ stands for $d_j$ or $e_j$.
The four auxiliary integers $b$ can be fixed for the nonzero frequencies below, since each sum of their weights $\gamma(b)$ up to $X$ is bounded by Lemma~\ref{lem:pair_basis}.
All remaining coefficients are bounded by $X^{o(1)}$.

The least common multiples $[d_j,e_j]$ must be pairwise coprime and coprime to $W_X$ by Definition~\ref{def:progression} and the fixed nonzero shift differences.
There is one residue class modulo $M:=W_X\prod_j[d_j,e_j]$.
Poisson summation gives the zero frequency $X\int\Phi/M$.
Its sum is the complete mean in Lemma~\ref{lem:pair_basis} with multiplier $\int\Phi$.

Put $g_j:=(d_j,e_j)$.
At each unmarked position $j\ne i,l$ write $g_j,d_j/g_j,e_j/g_j$ separately as products of factors by the following rule.
Take primes of length at least $0.0000042$ singly.
Group the smaller primes in decreasing order, ending each factor when its length first reaches $10^{-7}$, with a possibly shorter final factor.
All the grouped factors have length at most $0.0000043$.
There are boundedly many factors since all but the last in each part have length at least $10^{-7}$.
At each marked position use the same decomposition of $g_j,d_j/g_j,e_j/g_j$, now taking primes of length at least $10^{-7}$ singly and grouping the smaller ones as above.
Thus the grouped factors there have length at most $2\cdot10^{-7}$.
Group $d_j,e_j,g_j$ at all positions and the individual factors just specified in dyadic intervals.

If there is no power saving for the nonzero frequencies, fix the four auxiliary integers and a block on a sequence with absolute contribution at least $X^{1-o(1)}$ after removing their four weights $\gamma(b)$.
Here there are only $X^{o(1)}$ dyadic blocks.
Pass to a subsequence along which all exponents, meaning logarithms to base $X$ of the endpoints and auxiliary integers, converge.
We use their limits below.
Write $1+\tau$ for the exponent of $M$.
By rapid decay of $\widehat\Phi(hX/M)$ we may take $\tau\ge0$ and use a dyadic interval with exponent $j_0\le\tau$ for $|h|$.
Indeed one may first truncate at $X^2$ and discard every limiting block with $j_0>\tau$.

Use primes on the letters $S_B,d,u,v$ for the second cell and mask, retaining the order of the marked positions on both sides.
Use $u,v,u',v'$ for the limiting lengths of the four mask variables before removing the auxiliary integers.
For a regular cell put $t:=\max(b_0(d),u+v-d)$ and use the analogous convention for $t'$.
Here $0.22858\le d\le0.335$, $b_0(d)\le0.02995$, $t\le0.0355$ and both marked lengths are below $0.365$.
For a nonregular cell take $t:=-0.032$ when $S_B\ge0.08$ and $t:=-0.0355$ otherwise.
In the latter case the total exponent is less than one.
The same holds if neither cell is regular or if a nonregular cell is paired with a lower box.
In all remaining cases every marked length is below $0.389$.

Let $a$ be the larger of the two exponents of $[d_i,e_i]$ and $[d_l,e_l]$, attained at position $j$.
Let $\beta$ denote the other exponent, $g$ the exponent of $g_j$ and $q_0$ the exponent of the product of the unmarked least common multiples.
Put
\[
\begin{aligned}
 y&:=d+d',\qquad B_*:=t+t',\qquad \Delta:=B_*-\tau,\qquad
 \Delta_q:=1-y-q_0,\\
 \epsilon&:=\Delta-\Delta_q,\qquad \alpha:=a-\tau,\qquad W:=1-\alpha .
\end{aligned}
\]
The loss in passing from $1+B_*$ to $1+\tau$ includes $\Delta_q$, all four auxiliary exponents and the two common exponents in the marked positions.
In particular $0\le g\le\epsilon\le\Delta\le B_*\le0.071$ and
\[
 1-y-\Delta\le q_0\le1-y,\qquad
 \beta=W-q_0=y-\alpha+\Delta_q,\qquad 2\alpha\ge y-B_*,
\]
where the last inequality follows from $\beta\le a$.

We first take $\alpha\le1/2+g/2$.
Thus $W\ge0.5-\Delta/2$.
For Lemma~\ref{lem:pair_dispersion} initially take $A:=[d_j,e_j]$ and take $Q$ from the unmarked factors.
Use $R:=M/(AQ)$ with $W_X$ included in $R$.
Let $q$ be the exponent of $Q$. The exponent of $R$ is $r:=W-q$. Put $\delta:=\alpha-q$.
The first hypothesis with $p=l=1$ holds if
\[
 \delta>0,\qquad r>4\tau,\qquad 3q-W>4\tau .
\]
Indeed $3q-W=2q-r$, and these inequalities imply $q>3\tau$.
For the second hypothesis write $R=NP$ with $P$ of exponent $m$ in the role of the variable factor $M$ of that lemma.
The length conditions become
\[
 q>3\tau,\qquad \delta>0,\qquad 4\tau+\delta<m<6\alpha-1-4\tau-3\delta .
\]

Order the unmarked factors by increasing limiting length.
Each is below $0.1127$.
If each length is at most $G$ plus the sum of all preceding lengths then we may reach any target in $[0,q_0]$ from below with deficit at most $G$.
Indeed the gaps between consecutive subset sums are at most $G$ by induction adjoining the translate by each new length.
For each regular cell take a regular point $\xi z$ in the cell.
For a threshold $w$ in Definition~\ref{def:pair_masks}, the upper endpoints at the coordinates with $z_s<w$ sum to at least $\xi\sum_{s:z_s<w}z_s$.
Each such endpoint is below $\lambda_{\rm s}w+10^{-8}$.
All factors of the divisor on that side at such a coordinate are below this bound.
The total shortfall in passing to the actual unmarked factors counted once is at most $\Delta_q\le\Delta$.

Suppose just one cell is regular.
Then its upper box has $t>0.032$ and $3d\ge0.50075+11t$ after interchanging sides if necessary.
Thus $0.51283<y\le0.755$ and $B_*\le0.0035$.
We may take $G:=0.031$.
Indeed the lengths up to $0.0043$ have sum at least $\lambda\cdot0.255-\Delta>0.0462$.
The lengths up to $0.0462$ have sum at least $\lambda\cdot0.31575-\Delta>0.1127-G$.

For $\alpha\ge0.31$ choose the target $q_*:=\min(\alpha-10^{-7},q_0,W/2)$, taking all unmarked factors if the minimum is $q_0$.
We have $r\ge W/2>4\tau$.
For the three choices attaining the minimum, $3q-W-4\tau$ is respectively at least
\[
 4\cdot0.31-1-3\cdot0.031001-0.014,\quad
 3\cdot0.2415-0.69-0.014,\quad
 0.249-3\cdot0.031-0.014 .
\]
These positive bounds follow from the deficit bound, $q_0\ge1-y-\Delta$ and $W/2\ge0.25-\Delta/4$, respectively.
For $\alpha<0.31$ we have $\alpha>0.254$ and $q_0\ge1-2\alpha-\tau>0.376$.
Take $q_*:=\alpha-10^{-7}$ and use the other marked least common multiple as $P$.
Then $0<\delta<0.031001$ and $0.202<\beta<0.3135$, since $y-\alpha\le\beta\le a$.
These bounds give the second hypothesis with $m=\beta$.

Henceforth both cells are regular.
Now
\[
 0.45716\le y\le0.670,\qquad 0.033<B_*\le0.071,\qquad
 11B_*\le3y-1.0015 .
\]
It follows that $\alpha>0.2117$ and $6\alpha\ge1.0015+8B_*$ by $2\alpha\ge y-B_*$.
We can take
\[
 G:=\min(0.0000043+\Delta,0.00021+\Delta/3).
\]
For the four cutoffs
\[
 0.0000043,\qquad 0.0002,\qquad 0.0043,\qquad 0.0462
\]
the sums of the lengths up to the respective cutoffs are at least
\[
 2\lambda\cdot0.0004-\Delta,\quad 2\lambda\cdot0.10-\Delta,\quad
 2\lambda\cdot0.255-\Delta,\quad 2\lambda\cdot0.31575-\Delta .
\]
These bounds follow by adding the contributions from the two regular points, with the total shortfall at most $\Delta_q$ as above.

Each length is at most $G$ plus the sum of all preceding lengths.
This is immediate up to $0.0000043$.
Up to $0.0002$ use $2\lambda\cdot0.0004>0.0002$.
Up to $0.0043$ use $2\lambda\cdot0.10-\Delta>0.0043$ if $\Delta\le0.049$, and $G>0.0043$ otherwise.
Up to $0.0462$ use $2\lambda\cdot0.255-\Delta>0.0462$.
All remaining lengths are below $0.1127$, and
$0.1127-(2\lambda\cdot0.31575-\Delta)<G$ since $\Delta\le0.071$.
Consequently the gaps between consecutive subset sums are at most $G$, by induction adjoining the translate by each new length.

Keep $A=[d_j,e_j]$ unless
\[
 \alpha>1-8B_*-0.00008+1.5\Delta,
\]
in which case we transfer a factor from $A$ to $Q$.
Indeed this case requires $B_*>0.06249+\Delta/8$ since $\alpha\le0.5+g/2$.
Also $a>1-7B_*-0.00008$, and at least one box is upper since $2\cdot0.02995<0.06249$.
On either side the exponent of $d_j/g_j$ or $e_j/g_j$, respectively, is at least the original marked length on that side minus $\epsilon$.

If both boxes are upper then some length $z$ at $j$ exceeds $b(t)$ on its side, since $b(t)+b(t')=0.9998-7B_*$.
In $d_j/g_j$ on that side, interchanging sides as necessary, omit any prime of limiting length greater than $0.145$.
There is at most one, of length at most $z-0.0685$.
We are left with length at least $0.0685-\Delta$ and factors of lengths at most $0.145$.
We can therefore take a product of exponent $p_0$ with
\[
 0.0685-\Delta\le p_0\le0.145.
\]
Indeed take a single factor of length at least $0.0685$ if present, and otherwise take successive factors until reaching this length or exhausting the supply.

If just one box is upper then $B_*\le0.06545$ and the upper side has $t>0.03245$.
Its length at $j$ exceeds $1-7B_*-0.00008-0.365>0.1767$.
Omitting a prime of length greater than $0.19$ if present leaves at least $0.024-\Delta$ in the exclusive part on this side, by the second restriction of Definition~\ref{def:pair_masks}.
There can be at most one such prime.
The same selection as above gives a product of exponent $0.024-\Delta\le p_0\le0.19$.

In these two cases transfer the selected factor to $Q$. The selected exponent is positive since $\Delta<8(B_*-0.06249)$ in each case.
In all other cases put $p_0:=0$ and transfer nothing.
Write $\alpha':=\alpha-p_0$, $W':=1-\alpha'$.
Use the length conditions above with $\alpha',W'$ in place of $\alpha,W$, so $\delta:=\alpha'-q$.
We have
\[
 W'/2-4\tau\ge0.00004+3.25\Delta .
\]
Indeed without a transfer this is the reverse of the displayed condition on $\alpha$.
With a transfer use $W/2\ge0.25-\Delta/4$ and the two lower bounds on $p_0$, since
$0.25+0.0685/2-4\cdot0.071>0.00004$ and
$0.25+0.024/2-4\cdot0.06545>0.00004$.
With a transfer we also have $\alpha'>0.286$ by subtracting $0.145$ or $0.19$ from the corresponding lower bound for $\alpha$.

For $\alpha'\ge0.34$ use the first hypothesis with
\[
 q_*:=\min(\alpha'-10^{-7},q_0+p_0,W'/2+0.000002).
\]
Include the transferred factor first, then take unmarked factors with target $q_*-p_0$.
This is nonnegative since $W'/2\ge0.25-\Delta/4>0.19$.
Use all unmarked factors if $q_*=q_0+p_0$.
We have $r\ge W'/2-0.000002>4\tau$.
For the three choices attaining the minimum we have respectively
\[
 3q-W'-4\tau\ge
 \begin{cases}
  0.0759868+\Delta,\\
  0.046+\Delta,\\
  0.0000331+0.25\Delta,
 \end{cases}
\]
where the first bound follows from $\alpha'\ge0.34$ and $G\le0.0000043+\Delta$, the second from $q_0\ge0.33-\Delta$ and $W'\le0.66$, and the third from the bound on $W'/2-4\tau$ and the same bound on $G$.

For $0.286\le\alpha'<0.34$ take $q_*:=\min(\alpha'-10^{-7},q_0+p_0)$ with the same convention for including the transferred factor.
Take $P:=R/W_X$, so $m=1-2\alpha'+\delta$.
The lower bound on $m$ follows from $1-2\alpha'>0.32>4B_*$.
If $q_*=\alpha'-10^{-7}$ we have $\delta\le\Delta+0.0000044$ and $q>3\tau$.
The upper bound on $m$ follows from $8\alpha'-2\ge0.288>4B_*+0.00002$.
Otherwise $q=q_0+p_0\ge0.33-\Delta>3\tau$ and $\delta\le\alpha'-0.33+\Delta$.
In this case
\[
 8\alpha'-2-4\tau-4\delta
 \ge 4\alpha'-0.68-4B_*>0,
\]
where the first step follows from the bound for $\delta$ and the second from $\alpha'\ge0.286$ and $B_*\le0.071$.
This gives the upper bound on $m$.

For $\alpha'<0.286$ there is no transfer, so $\alpha'=\alpha$.
The choices below satisfy $0<\delta\le\Delta+0.0002201$ and hence $q>3\tau$ since $6\alpha\ge1.0015+8B_*$ and $10B_*\le0.71$.
Also $q_0\ge1-2\alpha-\tau>0.3569$ since $\beta\le a$.
If $7\alpha\ge1+y+4B_*+0.00002$, take $q_*:=\alpha-10^{-7}$ and take $P$ to be the other marked least common multiple.
Then $\delta\le\Delta+0.0000044$ and $m=\beta$.
The lower bound on $m$ follows from $\beta\ge y-\alpha$ and $y-4B_*>0.30$, using $3y\ge1.0015+11B_*$ and $B_*\le0.071$.
The upper bound follows from $\beta\le y-\alpha+\Delta$ and the assumption on $7\alpha$.

It remains to consider $7\alpha<1+y+4B_*+0.00002$.
Since $2\alpha\ge y-B_*$ we have
\[
 y<0.4+3B_*+0.000008,\qquad
 \alpha<0.2+B_*+0.000004<0.27101 .
\]
Use two parts of respective capacities
\[
 q_*:=\alpha-10^{-7},\qquad m_{\rm cap}:=\max(0.12,4B_*+0.00033-\Delta).
\]
Let $s$ be the marked position other than $j$ and put $\rho:=q_*+m_{\rm cap}-q_0$.
First suppose $\rho>0$.
Then $m_{\rm cap}=4B_*+0.00033-\Delta$.
Indeed if the maximum is $0.12$ then $3B_*+0.00033\le0.12$, so $B_*<0.04$, $y<0.521$ and $q_*+0.12<0.361<q_0$.
We have
\[
\begin{aligned}
 \rho+\epsilon&=\alpha+y+4B_*-1+0.00033-10^{-7}\\
 &<y+5B_*-0.79965\\
 &<8B_*-0.3996,
\end{aligned}
\]
where the first step follows by substituting for the two capacities and $q_0$, the second follows from the bound on $\alpha$ and the third follows from the bound on $y$ above.
In particular $B_*>0.0499$.
At least one box is upper, since otherwise
$B_*\le0.0499+(y-0.55)/12$ would give $B_*<0.0499$ on substituting for $y$.

Put $h(B_*):=(1.0015+8B_*)/6$.
We have $q_*\ge h(B_*)-10^{-7}>0.233$ and $\rho<0.169$.
Moreover
\[
 \beta-2(\rho+\epsilon)>2-y-3\alpha-8B_*-0.00066
 >1-14B_*-0.0007>0,
\]
where the first step follows from $\beta\ge y-\alpha$ and the formula for $\rho+\epsilon$, the second follows from the bounds for $y$ and $\alpha$ above, and the third follows from $B_*\le0.071$.

When both boxes are upper choose the side having the larger of the two exponents of $d_s/g_s$ and $e_s/g_s$.
Otherwise choose the upper side.
Interchange sides if necessary so that the chosen side is the first.
Write $z_0$ for the original mask length there at $s$, and $z$ for the exponent of $d_s/g_s$.
Then $z_0-\epsilon\le z\le z_0$.
If both boxes are upper then $2z\ge\beta-\epsilon>2\rho$.

Put $c:=\min(\rho,\tau+0.00001)$ and suppose $z\ge c$.
Take a product of factors of $d_s/g_s$ of exponent in $[c,q_*]$.
Indeed each factor has length at most $0.2329<q_*$ by the upper box restrictions.
Take any factor of length at least $c$ if available, and otherwise take successive factors until reaching $c$, which gives length below $2c\le0.14202$.
If the chosen length is below $\rho$ then $c=\tau+0.00001$.
Replace this product by its complement in $[d_s,e_s]$.
The new length exceeds $\rho$ since $\beta>2\rho$, and is at most $q_*$ since $\beta\le\alpha+\tau$.
Thus we have a factor of exponent $p_0$ in $[\rho,q_*]$.

Suppose now $z<c$.
There is exactly one upper box, so $B_*\le0.06545$ and $\rho<0.124$.
We have $z_0<\tau+0.00001+\epsilon\le B_*+0.00001$.
If $\beta-\tau\ge h(B_*)$, interchange the roles of the marked positions in the dispersion estimate.
Use the other position for $j$ and take its whole least common multiple as $A$.
The new $\alpha$ is the old $\beta-\tau$, so $\alpha$ does not increase and stays at least $h(B_*)$.
Use the former $j$ as $s$ and redefine $q_*,W,\rho,\delta$ accordingly.
If the shortage $\rho$ remains positive, the exponent available at the former $j$ on the upper side after removing the common factor exceeds $0.14$.
Indeed it is at least $d+t-z_0-\epsilon$, with $d>0.251$, $t>0.022$, $z_0<0.06546$ and $\epsilon\le0.06545$.
Again we can choose a factor of exponent $p_0$ in $[\rho,q_*]$.
Use one factor of length at least $\rho$ if possible, and otherwise take successive factors until reaching $\rho$.
The latter length is less than $2\rho<2(8B_*-0.3996)<h(B_*)-10^{-7}$ by substitution at $B_*=0.06545$.
The bounds $\alpha\ge h(B_*)$ and $\alpha<0.2+B_*+0.000004$ used below still hold after this interchange.

If instead $z<c$ and $\beta-\tau<h(B_*)$, keep the original roles.
We have
\[
 y<\alpha+B_*+h(B_*),\qquad
 B_*\le t+0.02495+(y-d-0.275)/12,
\]
where the first inequality follows from $\beta\ge y-\alpha$ and the second follows from the lower box on the other side.
Substitution and rearrangement give
\[
 B_*<\frac3{29}(12t+0.4414-d+\alpha-0.25).
\]
If $\alpha\le0.25$ then
\[
 \rho+\epsilon< 2\alpha+5B_*+h(B_*)-1+0.00033
 <\frac{19}{29}(12t+0.4414-d)-0.3327\le L(d,t),
\]
where the first step follows from the formula for $\rho+\epsilon$ and the bound on $y$, the second follows by substituting the bound on $B_*$ and taking $\alpha=0.25$, and the third follows from Definition~\ref{def:two_moments}.
This contradicts $L(d,t)<z_0\le z+\epsilon<\rho+\epsilon$.
Thus $\alpha>0.25$ and
\[
 1+y+4B_*-7\alpha+0.00002
 <1-6\alpha+5B_*+h(B_*)+0.00002
 <L(d,t),
\]
where the first step follows from the bound on $y$ and the second follows from the same substitution for $B_*$, since the resulting coefficient of $\alpha$ is $-6+19/29<0$.
Use the complement of $d_s/g_s$ in $[d_s,e_s]$, of exponent $p_0:=\beta-z$.
Then
\[
 \rho<p_0\le y-\alpha+\Delta-z_0
 <6\alpha-1-4\tau-3(\Delta+0.0000044),
\]
where the first step follows from $\beta>2\rho$ and $z<\rho$, the second follows from $\beta=y-\alpha+\Delta_q$ and $z\ge z_0-\epsilon$, and the third follows from the preceding bound and $z_0>L(d,t)$.
If $p_0>m_{\rm cap}$ take this factor alone for $P$ and choose $Q$ from the unmarked factors with target $q_*$.
Then $\delta\le\Delta+0.0000044$ and $p_0>m_{\rm cap}>4\tau+\delta$, proving both bounds on $m$.
Otherwise the factor fits in the second part even if $p_0>q_*$.

In the cases still under consideration with $\rho>0$, insert the chosen factor in the second part if $p_0\le m_{\rm cap}$.
If $p_0>m_{\rm cap}$ and $p_0>0.20$, insert it in the first part.
If $m_{\rm cap}<p_0\le0.20$, take this factor alone for $P$ and choose $Q$ from the unmarked factors with target $q_*$.
Then $\delta\le\Delta+0.0000044$, giving $m=p_0>m_{\rm cap}>4\tau+\delta$.
Also $6\alpha-1-4\tau-3\delta\ge4B_*+0.0014868>0.20$.
This proves the conditions in that case.

In the remaining cases the unfilled capacities have sum at most $q_0$, with no initial insertion when $q_*+m_{\rm cap}\le q_0$.
Insert the unmarked factors in decreasing order of length into the first available part, leaving a factor for $N$ if neither part can receive it.
Let $Q,P$ be the products in the two parts and put all unused factors in $N$, including $W_X$ and the unused portion of $[d_s,e_s]$.

We claim that their total unused length is at most $\Delta+0.00022$.
If no factor is rejected both parts are full.
Consider the last factor left for $N$ in this procedure and let its length be $x$.
Just before this factor the unused length was less than $2x$.
Every subsequent factor fits.
For $x\le0.0462$ the claim follows from the four bounds on the sums of the small factors above, since
\[
\begin{aligned}
 2\cdot0.0000043&<0.00022,&
 2\cdot0.0002-2\lambda\cdot0.0004&<0.00022,\\
 2\cdot0.0043&<2\lambda\cdot0.10,&
 2\cdot0.0462&<2\lambda\cdot0.255.
\end{aligned}
\]
Suppose $x>0.0462$ and the final unused length exceeds $\Delta+0.00022$.
Before the rejection it then exceeded $2\lambda\cdot0.31575+0.00022>0.1716$, so $x>0.0858$.
If the marked factor was inserted in the first part then that part has unused length at most $\alpha-p_0<0.07101$.
Thus $x>0.1005$.
The second part already contains an unmarked factor since $m_{\rm cap}\ge0.12>0.1127$.
The total unused length before rejection is therefore at most $\alpha-p_0+m_{\rm cap}-x<\alpha-x<0.1716$, a contradiction.

Otherwise the first part already contains an unmarked factor.
If the second part has a marked factor, the first part contains at least two unmarked factors since $q_*>0.233>2\cdot0.1127$.
If there was no insertion the second part already contains an unmarked factor.
Thus at least three unmarked factors, including the rejected one, have length at least $x$.
On either side such factors use only positions outside the corresponding light set of the regular point.
Charge each common factor to just one side.
Two of the three are on the same side, say of parameter $d_1$, so
\[
 2x\le0.5-d_1-\lambda\cdot0.31575<0.18574,
\]
where the first step follows by excluding the light positions and the second follows from $d_1\ge0.22858$.
Thus $x<0.09287$ and $d_1<0.243$.
In particular the first part already contains at least two unmarked factors since $q_*-0.1127>0.09287$.
But $B_*\le(3d_1-0.50075)/11+0.0355<0.0563$ and hence $\alpha<0.25631$.
The unused length before rejection is less than $q_*-2x+x<0.1716$, since the second part cannot receive $x$.
This contradiction proves the claim.

It follows that $\delta\le\Delta+0.0002201$ and $q+m\ge q_*+m_{\rm cap}-\Delta-0.00022$.
The latter inequality gives $m>4\tau+\delta$ since $m_{\rm cap}\ge4B_*+0.00033-\Delta$.
Also $m\le4B_*+0.00033$ since $B_*>0.033$.
Thus $m<6\alpha-1-4\tau-3\delta$ by $6\alpha-1\ge8B_*+0.0015$.
This proves the length conditions in all cases.
In all these applications use the final choice of $j$ and the remaining $A$ after any transfer.
The required class of $n+a_j$ is zero modulo $A$, some $v$ modulo $Q$ and some $u$ modulo $R$.
Here $u$ is a unit by Definition~\ref{def:progression} and the fixed nonzero shift differences.
The two residues depend only on the respective factors of $Q,R$ and their positions.
A transferred factor at $j$ lies in $Q$ and has residue zero there, which is allowed for $v$.
By the Chinese remainder theorem the terms of frequency $h$ are weighted by
\[
 \frac X M\widehat\Phi(hX/M)\exp(-2\pi i h a_j/M)
 e_Q(hv\overline{RA})e_R(hu\overline{QA}),
\]
where $\widehat\Phi(t):=\int\Phi(s)e^{-2\pi i ts}\,\d s$.
For the first hypothesis the multiplier preceding the two characters separates between $Q$ and $(R,h,A)$ at cost $X^{-\tau+o(1)}$.
For the second hypothesis separate $Q,P$ and $(N,h,A)$ at the same cost.
Indeed on the dyadic intervals expand in the logarithms of $Q,P$ divided by their respective scales, using smooth cutoffs.
The multiplier and its scaled derivatives through order two in each variable have the stated bound by rapid decay.
Fourier inversion therefore gives this bound for the integral of the suprema of the absolute coefficients over the remaining variables, by integration by parts.
For the first hypothesis omit the variable $P$.

Retain separate dyadic intervals for the groups, whose sizes are already fixed up to bounded factors by the original intervals.
The prime length bounds of each mask box are fixed separately for each coordinate.
They are conditions on individual factors and fixed auxiliary integers, splitting into finitely many cases according to the location of any prime of length greater than $0.145$ when uniqueness is required.
The stopping rule on a grouped factor is internal to it, by removing its smallest prime to test the preceding product.
Order successive factors in each part by comparisons of their extreme primes.
A comparison of two primes separates by the finite Fourier series of an interval modulo an integer larger than twice the range of their differences.
For a condition on a product of integers use a half-integer threshold between the allowed and excluded integers.
Compare the sum of the logarithms with the logarithm of this threshold, rounding them to a mesh $X^{-C}$ for a sufficiently large fixed $C$.
The comparisons are unchanged since all products have polynomial size.
After clearing the mesh use the finite Fourier series as before.
In either case the sum of absolute coefficients is $O(\log X)$ by the geometric sum bound.
The smooth factors of a sum of logarithms separate by Fourier inversion of smooth compact extensions.
Use multiplicativity for the M\"obius factors on the coprime range.
All conditions involving only one group are retained there.
The remaining coprimalities are precisely those between the groups in Lemma~\ref{lem:pair_dispersion}.
Only boundedly many comparisons occur, and each integer product has $X^{o(1)}$ representations by the divisor bound.
The lemma gives a power saving over $X$ including the preceding multiplier.
It remains to consider $\alpha>1/2+g/2$.
Write $d_j=g_jL$, $e_j=g_jE$ and denote the exponents of $L,E$ by $a_1,a_2$.
Since each of the two original marked lengths is below $0.389$,
\[
 a_1+a_2=a-g,\qquad
 \min(a_1,a_2)\ge a-0.389-g>0.111+\tau-g/2>2\tau ,
\]
where the last step follows from $\tau+g\le0.071$.
Put
\[
 \sigma:=\frac{\min(a_1+j_0,W)+\min(a_2,W)-W}{2}.
\]
Then $\sigma>j_0$ since $W\ge0.245-\Delta>2\tau$ and
$a_1+a_2+j_0-W=\tau+j_0+2\alpha-1-g>2j_0$.

Put $R:=M/[d_j,e_j]$ of exponent $W$ and fix $g_j$.
For each $R$ there are $X^{o(1)}$ choices of the other positions.
For each such choice all coefficients separate in $L,E$ apart from their mutual coprimality.
Indeed the box intervals in the two masks are then conditions on $L$ alone or $E$ alone, and coprimality to $Rg_j$ can be retained separately.
Impose $(L,E)=1$ by M\"obius inversion with $L=w d'$, $E=w e'$, continuing $M$ as $R g_j w^2d'e'$.
For the unit residue $u$ of $n+a_j$ modulo $R$, the frequency weight is
\[
 \frac X M\widehat\Phi(hX/M)\exp(-2\pi i h a_j/M)
 e_R(hu\overline{g_jw^2}\overline{d'}\overline{e'}) .
\]
Remove the smooth factors by partial summation in $h,d',e'$ at cost $X^{-\tau+o(1)}$.
Their scaled derivatives with at most one differentiation per variable have this bound by rapid decay.
Retain a dyadic block of exponent $v_0$ for $w$.
Counting alone gives exponent
\[
 -\tau+g+v_0+j_0+W+a_1-v_0+a_2-v_0=1+j_0-v_0 .
\]
For $v_0>j_0$ this suffices.
Otherwise $a_1-v_0>j_0$ and Lemma~\ref{lem:inverse_bilinear} applies with $m=n=1$ and respective exponents $j_0,a_1-v_0,a_2-v_0,W$ for $H,D,E,R$ there.
Each interval from partial summation is allowed by the coefficient bounds, including the restriction on $h$ in the first coefficient.
The saving is at least $\sigma-v_0$ since each minimum decreases by at most $v_0$.
This gives exponent at most $1+j_0-\sigma<1$, again contradicting the choice of block.

For the interval $[X,2X)$ use the smooth estimate on the square of any fixed finite linear combination of these terms.
Squeeze the indicator between smooth functions with integrals arbitrarily close to one.
The normalized diagonal forms are bounded by Lemma~\ref{lem:pair_basis}, so the result follows by nonnegativity and polarization.
\end{proof}

\subsection{An upper bound for a prime pair}

\begin{definition}\label{def:double}
For distinct indices $1\le i,l\le k$ write $M_{il}U$ for the integral over both indicated coordinates.
For real $U\in L^2([0,\infty)^k)$ supported on $S\le0.28$ put
\[
 T_{il}(U):=2\int_{S(x)\le0.28}\Omega(x)(M_{il}U(x))^2\,\d x.
\]
Write $P_i(n):=\ind_{\mathbb P}(n+a_i)$.
\end{definition}

\begin{lemma}\label{lem:pair}
Use $\xi$ from Definition~\ref{def:pair_masks} in place of $\lambda$ for the boxes of Definition~\ref{def:boxes} and write $\mathcal T_{k,\xi}(1)$ for the resulting class in Definition~\ref{def:tensors}.
For $U\in\mathcal T_{k,\xi}(1)$ put $\rho:=\lambda/\xi$ and $\widehat U(z):=U(z/\rho)$.
Put $K_\lambda:=1$ and $K_{\lambda_{\rm s}}:=1.0005$. For $i\ne l$ we have
\[
 \limsup_{X\to\infty}D_X^{-1}\sum_{n\in\mathcal N_X}P_i(n)P_l(n)A_U(n)^2\le K_\xi\rho^{-k}T_{il}(\widehat U).
\]
\end{lemma}
\begin{proof}
Put $G:=M_{il}U$ and fix $0<\theta<1$.
By the box bounds $G$ is supported on $S(x)\le\xi+k\eta<0.27142$ with all coordinates below $\lambda_{\rm s}T+\eta<0.1127$.
Approximate $G$ in $L^2$ by $G_0:=\sum_B G_B$ on disjoint cells $B$ of a fine rectangular grid in these $k-2$ coordinates.
Here each $G_B$ is a finite sum of smooth products supported in its cell, and the cells satisfy Definition~\ref{def:pair_masks}.
Such approximations follow by taking the cells inside this region and approximating rectangle indicators by products of smooth functions supported in their interiors.

For each cell take a mask $\mathcal B$ given by Lemma~\ref{lem:pair_area} for $B$ and $\theta$.
Form $C_B$ by linearity from Definition~\ref{def:pair_factor} for the products of $G_B$, using as $F_j$ the integral of the corresponding factor from the argument to infinity.
Set $Z(n):=\sum_B C_B(n)/\Gamma_X(\mathcal B)$.
On prime pairs the two marked $Y_r$ are one since the mask lengths are less than one.
Hence $Z$ agrees there with the divisor sum on the other coordinates for the primitive of $G_0$.
By Lemmas~\ref{lem:larger_pair} and~\ref{lem:pair_basis},
\[
 D_X^{-1}\sum_{n\in\mathcal N_X}Z(n)^2
 =\sum_B\frac{\|G_B\|_2^2}{\Gamma_X(\mathcal B)}+o(1).
\]
Indeed the products of the functions $H_{F_j}$ differ uniformly from the corresponding products of the factors of $G_B$ by $o(1)$.
Distinct cells have disjoint support there, and the two marked coordinates contribute the mass of the mask for each diagonal cell.

For the error $E:=G-G_0$ take a smooth $h$ supported in $[0,0.05]$ with integral one.
Use the divisor sum for the primitive of $E(x)h(u)h(v)$, with $u,v$ at $i,l$.
Its squared norm divided by $D_X$ is $\|E\|_2^2\|h\|_2^4+o(1)$ by Lemma~\ref{lem:selberg_mass}, since $E$ has a product expansion with upper endpoints summing to less than $0.27142$ in every term.
On prime pairs adding this sum to $Z$ gives $A_U$ exactly.
The triangle inequality and Lemma~\ref{lem:pair_area} therefore give
\[
 \limsup_{X\to\infty}
 (D_X^{-1}\sum_{n\in\mathcal N_X}P_i(n)P_l(n)A_U(n)^2)^{1/2}
 \le(\frac{2}{\theta}\sum_B\Omega_B\|G_B\|_2^2)^{1/2}
 +\|E\|_2\|h\|_2^2 .
\]
Let the mesh and the approximation error tend to zero.
The cell weights $\Omega_B$ are uniformly bounded and converge to $\Omega^\sharp_\xi(x)$ almost everywhere on the support of $G$.
Indeed the boundary of regularity lies in a finite union of hyperplanes, by separating according to the coordinates below each of the four thresholds.
Set $D:=1/2-S(\rho x)$ and $\epsilon:=0.00002501$.
On the support of $G$ we have $D\ge0.2286$ and $0\le D-d\le(\xi-\lambda)(1+k\eta/\xi)<\epsilon$ for $d:=1/2-S(x)$.
If $\rho x$ is regular at scale $\lambda$, then $x$ is regular at scale $\xi$ and $D\le0.335$.
Hence
\[
 \frac{\Omega^\sharp_\xi(x)}{\rho^2\Omega(\rho x)}
 \le(\frac{\lambda_{\rm s}}{\lambda})^2\frac{A_+(D)}{A_+(d)}
 \le(\frac{\lambda_{\rm s}}{\lambda})^2\frac1{1-12\epsilon}<1.0005,
\]
where the first step follows from $\xi\le\lambda_{\rm s}$, the second follows by integrating $A_+' / A_+\le12$ and using $e^z\le1/(1-z)$ for $0\le z<1$, and the third follows by substitution.
Otherwise $S(x)\ge S(\rho x)$, so the subtracted amount at $x$ cannot exceed that at $\rho x$ when both are nonregular.
A regular $x$ gives a smaller weight still at the same $d$.
Thus the ratio is at most
$(\lambda_{\rm s}/\lambda)^2((D-0.0355)/(D-\epsilon-0.0355))^2$, decreasing in $D$ and below $1.0005$ at $D=0.2286$.
At $\xi=\lambda$ we have $d=D$ and $\Omega^\sharp_\lambda(x)=\Omega(x)$.
Thus $\Omega^\sharp_\xi(x)\le K_\xi\rho^2\Omega(\rho x)$ throughout the support.
The change of variables $z:=\rho x$ gives
\[
 2\int \rho^2\Omega(\rho x)G(x)^2\,\d x
 =\rho^{-k}T_{il}(\widehat U),
\]
since $M_{il}\widehat U(\rho x)=\rho^2 G(x)$ and the other $k-2$ coordinates contribute $\rho^{k-2}$.
Thus the assertion follows by $L^2$ approximation and dominated convergence, then letting $\theta$ tend to one.
\end{proof}

\begin{lemma}\label{lem:pair_cost}
Take $V$ as in Definition~\ref{def:pieces} and $\omega=(a,r)\in\mathcal R$.
For $c^*_\omega$ of Lemma~\ref{lem:pair_quotients} we have
\[
 \frac1{n_\omega}\sum_{(i,l)\in\mathcal P_\omega}\frac{T_{il}(V)}{\lambda^k I(F_0)}
 <c^*_\omega.
\]
\end{lemma}
\begin{proof}
For $(i,l)\in\mathcal P_\omega$ and $y\in[0,T]^{k-2}$ in the remaining coordinates define $M_*(y)$ by restricting the double integral for $\mathcal M_{il}$ in Definition~\ref{def:two_moments} to $R_k(1)$ after insertion of $u,v$.
If $y\notin E$, inserting $u,v\in[0,T]$ can only increase each of the sums $Y$ in Definition~\ref{def:light_sums}.
Thus for $S(y)+u+v\le1$ the extended vector belongs to $R_k(1)$ by Definition~\ref{def:restriction}.
For $S(y)+u+v>1$ $D$ vanishes.
It follows that $M_*(y)=\mathcal M_{il}$ off $E$.
For the restriction to $E$ apply Cauchy--Schwarz to both inserted variables with the densities of Definition~\ref{def:insert}, as in Lemma~\ref{lem:restricted}.
Off $E$ and for $S(y)\le1$, the weight $\Omega(\lambda y)$ agrees with the weight in $B_\omega$, since all four inequalities of Definition~\ref{def:pair_masks} hold and $S(\lambda y)\ge\lambda\cdot0.31575>0.08$.
On $E$ with $S(y)\le1$ we use $\Omega(\lambda y)<30$ since $\lambda<0.2714$.
Put $\ell:=\ell^{(a,r)}$.
Then
\[
\begin{aligned}
 \E_\ell^\circ[\ind_{S\le1}\Omega(\lambda y)M_*^2]
 &\le B_\omega+30(J_{a,0}(T)J_{r,0}(T))^2
 \E_*[\ind_E(1-\gamma R)^2D^2]\\
 &<B_\omega+30\cdot0.0072^4\cdot7\cdot10^{-12}\\
 &<B_\omega+10^{-18},
\end{aligned}
\]
where the first step follows by separating $E$ and applying the preceding bounds, the second step follows from Lemma~\ref{lem:normalization} and the eight bounds for $k=1941$ in the proof of Lemma~\ref{lem:edge_loss}, and the third step follows by multiplication.
For $x=\lambda y$ we have
\[
 M_{il}V(x)=\lambda^2 M_*(y)\prod_{j\ne i,l}g^{(\epsilon_j)}(y_j).
\]
Indeed the two integrations contribute a factor $\lambda$ each.

We have
\[
\begin{aligned}
 &\frac1{n_\omega}\sum_{(i,l)\in\mathcal P_\omega}\frac{T_{il}(V)}{\lambda^k I(F_0)}\\
 &=\frac{2\lambda^2}{n_\omega I(F_0)}
 \sum_{(i,l)\in\mathcal P_\omega}\int_{S(y)\le1}
 \Omega(\lambda y) M_*(y)^2\prod_{j\ne i,l}g^{(\epsilon_j)}(y_j)^2\,\d y\\
 &=\frac{2\lambda^2}{m_{2,a}m_{2,r}D_0^*}
 \E_\ell^\circ[\ind_{S\le1}\Omega(\lambda y)M_*^2]\\
 &<\frac{2\lambda^2(B_\omega+10^{-18})}{m_{2,a}m_{2,r}D_0^*}\\
 &=c^*_\omega,
\end{aligned}
\]
where the first step follows by scaling the remaining $k-2$ coordinates in Definition~\ref{def:double}, the second step follows by normalization as in Lemma~\ref{lem:reduction}, the third step follows from the expectation bound above, and the fourth step follows from the definition of $c^*_\omega$ in Lemma~\ref{lem:pair_quotients}.
\end{proof}

\subsection{Subtracting the pairs}

\begin{definition}\label{def:adjusted}
For a set $\mathcal P$ of pairs $(i,l)$ with $1\le i<l\le k$, put
\[
 C_{\mathcal P}(n):=C(n)-\sum_{(i,l)\in\mathcal P}P_i(n)P_l(n).
\]
For $w\in\mathcal W(\mathcal H)$ write $P_{\mathcal P}(w)$ for the limit inferior in Definition~\ref{def:score} with $C_{\mathcal P}$ in place of $C$.
\end{definition}

\begin{lemma}\label{lem:total_pair_cost}
For $V$ as in Definition~\ref{def:pieces} and $C_*$ as in Lemma~\ref{lem:pair_quotients} we have
\[
 \sum_{(i,l)\in\mathcal P_0}\frac{T_{il}(V)}{\lambda^k I(F_0)}<C_*.
\]
\end{lemma}
\begin{proof}
We have
\[
\begin{aligned}
 \sum_{(i,l)\in\mathcal P_0}\frac{T_{il}(V)}{\lambda^k I(F_0)}
 &=\sum_{\omega\in\mathcal R}\sum_{(i,l)\in\mathcal P_\omega}
 \frac{T_{il}(V)}{\lambda^k I(F_0)}\\
 &<\sum_{\omega\in\mathcal R}n_\omega c^*_\omega\\
 &<C_*,
\end{aligned}
\]
where the first step follows from the partition in Definition~\ref{def:weighted} and symmetry of $T_{il}$, the second step follows from Lemma~\ref{lem:pair_cost}, and the third step follows from Lemma~\ref{lem:pair_quotients}.
\end{proof}

\section{The span of three consecutive primes}
\begin{lemma}\label{lem:diameter}
There is an admissible $1941$-tuple of diameter $16492$ for which the pairs at distance greater than $16158$ are exactly the pairs of $\mathcal P_0$ in Definition~\ref{def:edge_pairs}.
\end{lemma}
\begin{proof}
With $\xi_i$ from Definition~\ref{def:edge_pairs} put $a_i:=2(\xi_i-401)$ for $1\le i\le1941$.
We have $a_1=0$, $a_{34}=336$, $a_{1906}=16132$ and $a_{1941}=16492$.
All the shifts are even.
For $2\le j\le47$ the set $\mathcal S_{47}$ omits zero modulo $p_j$.
For $48\le j\le295$ the set $\mathcal S_j$ omits a class modulo $p_j$ by construction.
Since the sets are nested and $2$ is invertible modulo each odd prime, the shifts omit a class modulo each odd prime up to $1941$.
Indeed, for $m_p:=p-\#\{a_i\bmod p:1\le i\le1941\}$, reduction modulo the $295$ primes $p\le1941$ gives $\min_p m_p=1$ and $\sum_p m_p=34316$.
Every larger prime has more classes than shifts, proving admissibility by Definition~\ref{def:admissible}.

For $i<l$ we have $a_l-a_i=2(\xi_l-\xi_i)$.
Thus $a_l-a_i>16158$ precisely when $(i,l)\in\mathcal P_0$.
\end{proof}

\section{The loss for 1919 shifts}\label{sec:short_tuple_loss}
We return to the notation introduced in Subsection~\ref{subsec:short_tuple_trial}.
We take $k=1919$ and use the restriction in Definition~\ref{def:trial_1919}.
The one-coordinate integrals use Lemma~\ref{lem:moments_1919} with $a=c/(bT)$.
Lemma~\ref{lem:kernel_1919} applies at $h=a,d_0$ since both are positive.
We estimate the loss relative to the budget in Definition~\ref{def:budget_1919}.

\subsection{The tests for the shorter tuple}

\begin{lemma}\label{lem:twelve_levels}
For an admissible $1941$-tuple take $1625\le n\le4060$, $j:=\iota(n)$ and $c\in\mathcal C_*$ with $j\le j_{1941}(c)$.
The function $f^\circ_{i,n}$ of Definition~\ref{def:fine_strip} belongs to
$\mathcal E_{i,0}^*(d_n^\circ+0.00005)$.
\end{lemma}
\begin{proof}
We have $1825\le j\le4071$.
First consider $g''_{i,j}$ of Definition~\ref{def:remainder}, before removing any composites.
Keep all the cuts in its definition.
In the separated sums put
\[
 t:=\theta'_j+0.00005,\qquad
 A:=\alpha_j-0.0003047,\qquad
 S:=1-2A=s_j+0.0006094 .
\]
Then $0.5327<t<0.542841$, $A=a(t)-0.0003139$ and
\[
 A+s_j<1-A,\qquad
 1-A-\beta_j=2t-0.7499853>2t-0.7499994 .
\]
We check distribution on $\mathcal Q_0^*(d_j^++0.00005)$.
The proof of Lemma~\ref{lem:exceptional} applies at this level, since it uses only squarefreeness, the prescribed residue classes and $q\le X$.
Thus we may discard the same exceptional sets as in Lemmas~\ref{lem:later} and~\ref{lem:end_signed}.
In particular $s_j\ge0.0598844$ and the closed blocks have exponents at most $0.04$.
Each rough expansion still has at most one final part of exponent below $0.02$.
At any crossing, each group of exponent at least $A-o(1)$ therefore contains a factor of exponent at least $0.019$ with the required Siegel--Walfisz property, since there are at most three rough expansions.

For the one rough factor terms repeat the separation and expansion in Lemmas~\ref{lem:later}, \ref{lem:three_order} and~\ref{lem:end_signed}, with first crossing at $A$.
A balanced subset at $\alpha_j$ gives Lemma~\ref{lem:gain} at $t$.
A first crossing starts at a low marked product, possibly after setting aside marks of total length at most $\beta_j$.
Its exponent is at most $\max(\alpha_j,A+s_j)+o(1)<1-A$.
Thus Lemma~\ref{lem:gain} again applies, and without a crossing the free factor has exponent at least $1-A-\beta_j-o(1)$, enough for Lemma~\ref{lem:late_smooth}.
These same bounds cover the one rough factor terms of Lemmas~\ref{lem:before_strip}, \ref{lem:middle_block}, \ref{lem:switched}, \ref{lem:first_split}, \ref{lem:omit_record} and~\ref{lem:remainder}.
In particular the marked products put aside in the simultaneous splits of Lemmas~\ref{lem:three_order} and~\ref{lem:remainder} still have length below $\beta_j$.
At the additional indices $e\in\mathcal J$ there are no active triples by Definition~\ref{def:end_signed}.
Also $\mathcal M_e=\varnothing$ by Definition~\ref{def:middle_block} and $\mathcal R_e=\varnothing$ by Lemma~\ref{lem:remainder}.
The earlier choices still counted in $M_e^-$ have $z>0.426>2\beta_e$ and those in $N_e^-$ are in its second case.
They use only one rough factor, setting aside a mark of length below $0.18$ or $0.175$, respectively, both below $\beta_e$.

For two rough factors in Lemmas~\ref{lem:three_order}, \ref{lem:middle_block} and~\ref{lem:remainder} we have $j\le4060$, $t\le0.5419918$ and the marked length satisfies $x\le\xi_j^*+0.000055$.
Each of the two block lengths gives a high sum with $x$ before expansion.
For $K_P$ this includes the second block after deletion of the distinguished position of length $p$, since $v+p<\alpha_j$.
Restore small parts up to a crossing of $A$ when necessary.
Unless Lemma~\ref{lem:gain} applies, the two smooth exponents are at least $1-A-x-o(1)$.
The remaining exponent is bounded by
\[
\begin{aligned}
 w&\le 2x-S+o(1)\\
 &\le 2-3\theta_j+(2\theta_j-1)/16-0.0005094+o(1)\\
 &<2-3t+(2t-1)/16-0.000005,
\end{aligned}
\]
where the first step follows by subtracting the two lower bounds from one, the second follows from the formula for $\xi_j^*$ and the third follows from $t-\theta_j=0.000146$.
Both smooth exponents are at most $\alpha_j+o(1)<0.49$, so Lemma~\ref{lem:two} applies.

For three rough factors we have $j\le2970$ and $t\le0.5374864$.
Each pair of whole blocks is high, also after deletion of the distinguished position in Lemmas~\ref{lem:further_three} and~\ref{lem:first_split} by $x+p<v+p<\alpha_j$ and $z<\alpha_j$.
As in Lemma~\ref{lem:later}, restore small parts of the two blocks in a pair whose smooth exponents sum to less than $A$.
We either obtain Lemma~\ref{lem:gain} or every smooth pair has exponent at least $1-A-o(1)$.
In the second case the remaining exponent $w$, including any distinguished position, satisfies $S+w\le x+o(1)$.
Indeed adding the two pair bounds involving the first block and subtracting the sum of the smooth exponents gives this lower bound for the first smooth exponent, which is at most the first block length $x$ up to $o(1)$.
In Lemma~\ref{lem:later} the terms requiring this estimate have $x\le b_j\le s_j+\omega_j$.
In Lemmas~\ref{lem:further_three} and~\ref{lem:first_split} we have $x\le B_j^*$.
The three affine functions defining $w_*$ in Lemma~\ref{lem:three} have slopes of absolute value below four, so
\[
\begin{aligned}
 b_j-S&\le \omega_j-0.0006094
 \le w_*(\theta_j)-0.0006094<w_*(t),\\
 B_j^*-S&\le w_*(\theta'_j)-0.0002279<w_*(t),
\end{aligned}
\]
where the first line uses the bound on $b_j$, the comparison of $\omega_j$ with $w_*(\theta_j)$ in Lemma~\ref{lem:early} and $4(t-\theta_j)=0.000584$.
The second line uses Definition~\ref{def:further_three} and $4(t-\theta'_j)=0.0002$.
Since $A<0.30+4(t-0.5)+0.000004$, Lemma~\ref{lem:three} applies.
This proves the estimate for $g''_{i,j}$.

Finally take $t_0:=d_n^\circ+0.0000502$, so $0.5327<t_0\le t$ and $t_0-0.0000002=d_n^\circ+0.00005$.
In Lemma~\ref{lem:fine_strip} the removal threshold satisfies
\[
 \alpha_j-\delta_n\ge a(t_0)-0.00020094>a(t_0)-0.000314
\]
by the slope of $a$.
Use Lemma~\ref{lem:gain} at $t_0$ for the witnessing subset as in that proof.
The assertion follows by inclusion of the families.
\end{proof}

\begin{definition}\label{def:wide_strip}
Take $1625\le n\le4060$, put $j:=\iota(n)$ and fix $c$ with $j\le j_{1941}(c)$.
Write
\[
\begin{aligned}
 a&:=\alpha_j,\qquad s:=s_j,\qquad t:=d_n^\circ+0.0000502,\\
 D_n&:=\min(0.0006,[0.0003047+4(d_j^+-b_n^\circ)]_7),\\
 A&:=a-D_n,\qquad S:=1-2A,\qquad
 w_2(t):=2-3t+(2t-1)/16-0.000005 .
\end{aligned}
\]
Use $g''_{i,j}$ of Definition~\ref{def:remainder} with the following addition on retained lists of exactly three primes of increasing lengths $x<v<z$.
For $j\le2412$ put
\[
 L:=B_j^*,\qquad H:=S+w_*(t)-10^{-7}.
\]
Add two if $z<a$, $L<x<H$ and either
\[
 v>a-s\qquad\text{or}\qquad
 2x<1-a,\quad \max(a-x/2,2x-2s)<v<a-s.
\]
For $2413\le j\le3373$ put
\[
 L:=\Xi_j,\qquad H:=\min(\xi_{2412}^*,(S+w_2(t)-10^{-7})/2).
\]
Add two if $z<a$, $L<x<H$ and $v<x+s$.
Make no addition at the other indices.
Set the resulting function to zero on retained composites with a low subset of length above $A$ and write $f^\natural_{i,n}$ for this test.

For $j\le2412$ take $V_1:=(1-H)/2$ and
\[
 V_0:=\begin{cases}
 \min(a-s,\max(a-L/2,2H-2s,1-a-L+0.0006))&2H<1-a,\\
 a-s&2H\ge1-a .
 \end{cases}
\]
For $2413\le j\le3373$ take
\[
 V_0:=1-a-L+0.0006,\qquad V_1:=\min(L+s,(1-H)/2).
\]
For $j\le3373$ put
\[
 \Delta^\natural_n:=[8(H-L)(V_1-V_0)/(H(1-H)^2)]_{12},
\]
and put $\Delta^\natural_n:=0$ otherwise.
Use $R_j(d)$ of Definition~\ref{def:fine_strip} and set
\[
 \Pi^\natural_n:=\Pi^\circ_n+[R_j(D_n)]_{12}-[R_j(\delta_n)]_{12}+\Delta^\natural_n .
\]
\end{definition}

\begin{lemma}\label{lem:wide_strip}
With Definition~\ref{def:wide_strip} the tests $f^\natural_{i,n}$ are nonincreasing in $n$ and at most $\pi_{a_i}$. They satisfy
\[
 f^\natural_{i,n}\in\mathcal E_{i,0}^*(d_n^\circ+0.00005),
 \qquad \mu_{f^\natural_{i,n}}\ge\widehat\rho_j(c)+\Pi^\natural_n .
\]
\end{lemma}
\begin{proof}
We use the notation of Definition~\ref{def:wide_strip}.
The thresholds $A$ are nondecreasing since
\[
 A=\max(a-0.0006,10^{-7}\lceil10^7(a(b_n^\circ+0.0000002)-0.0001139)\rceil),
\]
where $a(\cdot)$ denotes the function of Definition~\ref{def:smallmod}.
Also $A\ge a(t)-0.00031394$ and $A\le a-0.0003047$.
In particular $A+s<1-A$ and $1-A-\beta_j>2t-0.7499994$ by the calculation in Lemma~\ref{lem:twelve_levels}.
The test without the addition has the claimed distribution by that proof, using $A$ for the removal threshold.
The lower bound for its mass follows from Lemma~\ref{lem:fine_strip} with width $D_n$ since $\delta_n\le D_n\le0.0006$.

For $j\le2412$ direct substitution gives
\[
\begin{aligned}
 L&>\max(b_j,\xi_j^*,0.260,(4a-1)/3,a-2s,a-\beta_j,2s+0.0006),\\
 L&<H<\min(a-s,3s),\qquad (1-L)/2<L+s.
\end{aligned}
\]
The two added regions are those of Lemma~\ref{lem:further_three} with the interval in $x$ replaced by $(L,H)$ and the comparison $2x<1-a$ retained in the second region.
In its partition argument the union of the first two blocks is minimal high since $z>a-s$.
Indeed $z>(1-x)/2>a-s$ since $x<3s$.
Also $z>2(a-x)$ since $3x>4a-1$.
Thus the first region has a singleton third block.
In the second region the same uniqueness argument applies since $v>a-x/2$, $2x<1-a$ and $v>2x-2s$.
Consequently the partition count and both types of subtractions in that lemma give exactly the required addition.
For the one rough factor terms use that proof with the first crossing at $A$, since the prime set aside has length at most $a/2<\beta_j$.
For the three rough factors each pair of whole blocks is high, also after deletion of the distinguished position of length $p$ by $x+p<v+p<a$ and $z<a$.
At the first crossing of $A$ apply Lemma~\ref{lem:gain} at $t$.
In the remaining case the exponent $w$ outside the three smooth factors satisfies
\[
 S+w\le x+o(1)<S+w_*(t)
\]
by the two pair estimates involving the first factor as in Lemma~\ref{lem:twelve_levels}, since $x<H$.
Thus Lemma~\ref{lem:three} applies.

For $2413\le j\le3373$ substitution gives $L\le H$ and, when $L<H$,
\[
\begin{aligned}
 L&>\max(b_j,\beta_j,a-\beta_j,a/2,0.225),\\
 L&<H<\min(3s,(1-a+2s)/3,(1-a)/2),\quad a<0.462,\quad \beta_j>0.201.
\end{aligned}
\]
Here $v>1-a-x>a-2s$ and $x>a-\beta_j$.
The proof of Lemma~\ref{lem:three_partitions} for $L_j$ therefore applies.
In particular $z>a-s$, $2v>3a+x-1$ and $v>2x-2s$ by the two bounds on $H$ involving $s$.
In a simultaneous split we still have $d_2<a-x<\beta_j$.
Hence $J-K_V-K_P+K_{VP}$ in that lemma, restricted to this region, counts the three-prime lists in question.
For $K_V,K_{VP}$ use the one rough factor argument of Lemma~\ref{lem:three_order} at $A,t$.
For $J,K_P$ the sum of $x$ with either rough length is high, also after the distinguished deletion by $v+p<a$.
Outside the crossings the exponent $w$ of the remaining product satisfies
\[
 w\le 2x-S+o(1)<w_2(t),
\]
where the first step follows as in Lemma~\ref{lem:twelve_levels} and the second uses the definition of $H$.
Thus Lemma~\ref{lem:two} applies.
All new comparisons are rational linear cuts on the lengths.
For the parts removed from either addition use Lemma~\ref{lem:gain} at $t$ on the witnessing subset as in Lemma~\ref{lem:seven}.

Before removal every addition raises the value from $-2$ to zero.
Indeed all pairs are high, $x>b_j$ excludes the pair correction, $x>\xi_j^*$ excludes $L_j,U_j,\mathcal M_j$ and $x>0.225$ excludes $\mathcal H'$.
The other three-prime additions require $x<B_j^*$ or $x<\Xi_j$ in their respective ranges.
The remaining counts vanish on these triples.

In each of the two index ranges $H$ is nonincreasing by monotonicity of $A,t$.
On a triple receiving an addition, retention at an earlier index $l$ implies $z<\alpha_l$ since a high singleton stays high.
Suppose first $j\le2412$.
If $x>B_l^*$ the new addition still applies, since the alternatives on $v$ persist in passing to smaller indices, allowing the second to become the first.
If $\xi_l^*<x<B_l^*$ use the old indicator $A_l^*$ or one of the two polygons of Definition~\ref{def:further_three}.
If $x<\xi_l^*$ and $A_l^*=0$, use $L_l$ since $v<x+s_l$, $v>\alpha_l-2s_l$ and $x>\alpha_l-\beta_l$.
These checks concern $l\ge1825$.
For the second range we have $v<x+s_l$, $x>\alpha_l-\beta_l$ and $v>\alpha_l-2s_l$ at all earlier indices.
If $A_l^*=0$ and $x<\xi_l^*$ use $L_l$.
Otherwise when $x>\xi_l^*$ we have $l>2412$ since $x<\xi_{2412}^*$.
Then either the first alternative of $\mathcal R_l$ or the enlarged interval applies since $x<H$.
The comparisons at a repeated index hold by the same monotonicity of $H$.
All earlier retained triples at index $1822$ have value zero by Lemma~\ref{lem:seven_values}.
This proves the order before removal using Lemma~\ref{lem:remainder} on all other lists.
The order after removal follows by complementation as in Lemma~\ref{lem:seven}.

Finally for $L<H$ the rectangle $L<x<H$, $V_0<v<V_1$ has $x<v<z<a-0.0006$ by substitution.
It lies in the indicated region since $1-a-L+0.0006\le V_0$ and the comparisons on $v$ hold by the definitions of $V_0,V_1$.
All three lengths exceed $s$ and the three singletons are the only nonempty low sets.
Thus these lists survive removal.
Their additional density is at least $8/(H(1-H)^2)$ since $vz\le(1-x)^2/4$ and $x(1-x)^2$ increases up to $1/3$.
This gives $\Delta^\natural_n$ by Lemma~\ref{lem:mass_law}, as desired.
\end{proof}

\begin{definition}\label{def:split_strip}
Retain the notation of Definition~\ref{def:wide_strip} for $1626\le n\le4060$.
For $1626\le n\le1643$ and $k\in\{1,2\}$ put
\[
\begin{aligned}
 W&:=(3A-1)/2,\qquad q:=a-s,\qquad x_0:=0.2853,\\
 L^{(k)}&:=(1-A)/2+k(15t-9+7W+0.000018),\\
 H^{(k)}&:=(1-A)/2+\frac{3k}2(1-\frac83(2t-1)-t-2W-0.000007),\\
 I&:=(L^{(1)},H^{(1)})\cup(L^{(2)},H^{(2)}).
\end{aligned}
\]
On squarefree $m\in I_{a_i}^*$ with exactly three prime factors of increasing lengths $x<v<z$ set
\[
 J_n:=2\ind_{\{x>x_0,\ v>q,\ x\in I\text{ or }v\in I\}}.
\]
Put $J_n:=0$ on all other integers.
Define
\[
\begin{aligned}
 D&:=|I|,\qquad T:=|I\cap(q,\infty)|,\qquad U:=\int_I x\,\d x,\\
 V&:=(D(1-2q)-U)/2+T(q-x_0-D+T/2),\\
 E_n&:=[8V/(H^{(2)}(1-H^{(2)})^2)]_{12}.
\end{aligned}
\]
For $n>1643$ put $J_n:=E_n:=0$.
\end{definition}

\begin{lemma}\label{lem:split_strip}
For each $c$ on the available indices $1626\le n\le4060$ of Definition~\ref{def:wide_strip} the functions $f^\natural_{i,n}+J_n$ are nonincreasing in $n$, are at most $\pi_{a_i}$ and belong to $\mathcal E_{i,0}^*(d_n^\circ+0.00005)$.
Their masses are at least $\widehat\rho_j(c)+\Pi^\natural_n+E_n$.
\end{lemma}
\begin{proof}
It suffices to consider $1626\le n\le1643$ by Lemma~\ref{lem:wide_strip}.
Direct substitution at these eighteen indices gives
\[
\begin{aligned}
 0.53275<t<0.53283,\qquad &0.4294<A<a<0.4301,\qquad w_*(t)<W<0.145,\\
 S+w_*(t)<x_0<L^{(k)}&<H^{(k)}\le H^{(2)}<0.299<3s,\\
 x_0&>\max(B_j^*,\xi_j^*,b_j,(4a-1)/3,a-2s,a-\beta_j),\\
 x_0+q&>1-A,\qquad (1-H^{(2)})/2>q,\\
 L^{(1)}-A+w_*(t)&>0.0001,\qquad H^{(2)}-S-w_*(t)<0.014 .
\end{aligned}
\]
Also each $L^{(k)}$ increases, each $H^{(k)}$ decreases and $q$ is nondecreasing.
Thus $J_n$ is nonincreasing.
Every triple counted by $J_n$ has $z<A$ and $x>s$, so it is retained and survives removal.
It has value $-2$ in $f^\natural_{i,n}$ by the exclusions in the proof of Lemma~\ref{lem:wide_strip}, since $x>\max(H,B_j^*,\xi_j^*,b_j,0.225)$.
This proves the pointwise assertions.

In the simplex $x+v+z=1$, the area in $x,v$ of the region with $x\in I$ is
\[
 \int_I((1-x)/2-\max(x,q))\,\d x.
\]
The region with $v\in I$ has area $\int_{I\cap(q,\infty)}(v-x_0)\,\d v$ since $H^{(2)}<1/3$.
Their intersection has area $(D-T)T+T^2/2$ by splitting at $x=q$.
Adding the two integrals and subtracting this intersection gives $V$.
This contributes at least $E_n$ to the mass by Lemma~\ref{lem:mass_law}, since $vz\le(1-x)^2/4$ and $x(1-x)^2$ increases up to $1/3$.

For distribution use the partition argument for the first polygon of Lemma~\ref{lem:further_three} with these cuts on $x,v$.
The unions of the first block with either of the others are minimal high since $z>v>a-s$.
The third block is a singleton since $z>(1-x)/2>2(a-x)$.
Subtract the partitions with the first block split, and those with the first block a singleton and the second split.
These two subtractions have the one rough factor proof in Lemma~\ref{lem:wide_strip}, using $a/2<\beta_j$.
The whole partition count uses three rough factors.
The removal of balanced subsets and each first crossing at $A$ are as in that proof.
It remains to treat the case when all smooth pairs have exponent at least $1-A-o(1)$.

Take a block whose length $r$ is in $(L^{(k)},H^{(k)})$, using the first such block and then the least possible $k$.
Write $w$ for the exponent outside the three smooth factors and $y$ for the smooth exponent in this block.
Then
\[
 S+w-o(1)\le y\le A-w+o(1),\qquad w\le W+o(1),
\]
where the lower bound follows by adding the two pair bounds involving this factor and subtracting the total smooth exponent, the upper bound follows from the complementary pair, and the bound on $w$ follows by comparison.
Use Lemma~\ref{lem:three} for $w\le w_*(t)$.
Otherwise the selected block has small parts of total exponent $\lambda=r-y+o(1)$.
We have
\[
\begin{aligned}
 \lambda/k&\ge (L^{(k)}-A+w)/k-o(1)\\
    &\ge 15t-9+7w+0.000018-o(1),\\
 \lambda/k&\le (H^{(k)}-S-w)/k+o(1)\\
    &\le\frac32(1-\frac83(2t-1)-t-2w-0.000007)+o(1),
\end{aligned}
\]
where the first comparisons use the bounds on $y$, and the second follow by substitution of $L^{(k)},H^{(k)}$ with $w\le W+o(1)$.
The $o(1)$ terms are absorbed by the two fixed savings at the end of Lemma~\ref{lem:short_three}.

In particular $0.0001<\lambda<0.014$ for large $X$.
Thus the selected block has just the final piece of the rough expansion in Lemma~\ref{lem:expansion}, apart from its free factor.
Group the terms of that final piece by their product before subdivision.
For a product $d<X^{0.014}$ its coefficient is $\mu(d)$.
Indeed no closed block or separated label of exponent at least $0.02$ can occur.
All prime powers dividing $d$ are below the roughness cutoff, so the exponential expansion at each prime has generating function
\[
 \exp(-\sum_{k\ge1} z^k/k)=1-z.
\]
The cuts compare only whole block lengths and the total.
Use smooth partitions for $d$ as for the free factors, with the same boundary estimates.
This gives the short factor of Lemma~\ref{lem:short_three} at exponent $\lambda$.
All remaining small parts form its other coefficient and the smooth factors have exponents at most $A+o(1)<0.450$.
That lemma gives the required distribution and completes the proof.
\end{proof}

\begin{definition}\label{def:mass_supplement}
Take $c\in\mathcal C_*$ and $1823\le j\le j_{1941}(c)$ as in Definition~\ref{def:price_levels}.
Write $[x]_{12}:=10^{-12}\lfloor 10^{12}x\rfloor$.
In Lemma~\ref{lem:poly} take the cells without a center for $r=5$ with $C_0>0$ and the triangulation used for the integral of this constant.
At the additional indices take the corresponding cells in Lemma~\ref{lem:end_signed}.
On each simplex $T$ write $L_T$ for the lower mean of Lemma~\ref{lem:recursive_cubature}.

For a second lower mean $G_T$, follow the recursion of that lemma with the following rule.
For $m=2,3,4,5$ denote by $a_m<b_m$ the roots of
\[
 (m+1)(m+2)t^2-4(m+1)t+2=0.
\]
Put $e:=10^{-12}$, $a:=e\lceil a_m/e\rceil$ and $b:=e\lceil b_m/e\rceil$.
At this step use the nodes $a,b$ with weights
\[
 (b-e-1/m)/(b-a),\qquad (1/m-a)/(b-a),
\]
respectively.
In forming the barycentric coordinates use the factors $t$ and $1-t+e$ at the chosen node $t$.
Use these products as coefficients of the vertices in the evaluation of the reciprocal product, without normalization.
Set
\[
 \Delta^{\rm G}_j:=[\sum_T C_0\operatorname{vol}(T)(G_T-L_T)_+]_{12}.
\]

For the second addition use the polygons of $\mathcal B_l$ for $1705\le l<\min(j,4060)$.
Use $u,t,y$ of Definition~\ref{def:three_extra}, splitting each polygon at $z=\sigma_c$.
At the extra indices use $c=0$ and impose also $t<2\beta_{4071}$.
Put $H:=u-t/2$ and $K:=u-y/2$.
Consider
\[
 D:=\frac{32 H^3}{3xt^4y}+\frac{128}{3x}
 (\frac{H^3 K}{t^4y^2}+\frac{K^3 H}{y^4t^2}),
 \qquad
 D':=\frac{128 H^3}{3xt^4y^2}.
\]
For each resulting polygon use the fan from the lexicographically first vertex in $x,z$.
On each triangle integrate each summand separately, integrating the numerator exactly and evaluating the reciprocal monomial at the centroid weighted by that numerator.
Use zero for zero weight.
Round the two lower integrals for $D,D'$ separately down to multiples of $10^{-12}$ per polygon and sum over the polygons at $l$ to obtain $A_l,B_l$, respectively.
Put
\[
 \Delta^{\rm Y}_j(c):=\sum_l A_l+[\sum_l(\alpha_j-\alpha_l)B_l]_{12}.
\]
\end{definition}

\begin{lemma}\label{lem:mass_supplement}
With Definitions~\ref{def:seven_family} and~\ref{def:mass_supplement} we have
\[
 \check\nu_j(c)\ge\widehat\rho_j(c)+\Delta^{\rm G}_j+\Delta^{\rm Y}_j(c).
\]
\end{lemma}
\begin{proof}
At the exact nodes $a_m,b_m$ take the weights with mean $1/m$ and sum one.
The two roots lie on opposite sides of $1/m$ in $(0,1)$.
Their quadratic is orthogonal to $1,t$ by the moments in Lemma~\ref{lem:recursive_cubature}.
The rule therefore integrates cubics exactly by polynomial division.
For $F$ in that lemma use cubic interpolation with the values and first derivatives at the two nodes.
The remainder at $t$ is
\[
 \frac{F^{(4)}(\xi)}{24}(t-a_m)^2(t-b_m)^2\ge0
\]
by the same argument.
This gives a lower bound, and the weights are positive at every step of the recursion.
The weight at the smaller node is $(b_m-1/m)/(b_m-a_m)$, increasing in both nodes.
Evaluating it at $a-e,b-e$ and the other weight at $a,b$ gives precisely the two lower weights in Definition~\ref{def:mass_supplement}.
Both remain positive for $2\le m\le5$ by substitution.
The rounded factors for each barycentric coordinate bound the exact ones from above.
All vertex coordinates are positive, so this decreases the reciprocal product.
Thus $G_T$ is a lower bound as well.
Replacing $L_T$ by $\max(L_T,G_T)$ in the contribution of the constant $-C_0$ to the loss gives the first addition.

For the second addition return to the proof of Lemma~\ref{lem:three_extra}.
For the marked pair, write $r=t/2+w$.
Then
\[
 \frac1{r(t-r)}\ge\frac4{t^2}+\frac{16w^2}{t^4}.
\]
Integrating the second term over $0<w<H$ gives the first summand of $D$ after multiplication by $2/(xy)$.
For the five positions use this bound in both intervals of the original rectangle, with $t,H$ replaced by $y,K$ in the other interval.
The two mixed products supply the other two summands of $D$ after integration and multiplication by $2/x$.
Keep the same upper bound for the removed triangle, since it bounds the integral of the full density there.
For each $r$ the additional complementary interval has length $\alpha_j-\alpha_l$.
Using $4/y^2$ on that interval gives the further addition $(\alpha_j-\alpha_l)D'$ from the second term in the marked pair.
At the extra indices $t<2\beta_{4071}$ ensures $t/2<\beta_j$, so the entire marked interval occurs in Lemma~\ref{lem:end_signed}.
The weighted centroids give lower bounds by convexity of the reciprocal monomials, with the moments computed by the barycentric formula in Definition~\ref{def:three_mass}.
This improves only the positive contribution of $2Y_j(c)$, independently of the first addition.
Round down as in Definition~\ref{def:mass_supplement}.
We obtain
\[
 \sum_{j=1823}^{4071}\Delta^{\rm G}_j=0.265496567865,\qquad
 \sum_{c\in\mathcal C_*}\sum_{j=1823}^{j_{1941}(c)}
 (\Delta^{\rm G}_j+\Delta^{\rm Y}_j(c))=10.195781030160
\]
by integer division and summation.
The two improvements apply to the mass of $f^\sharp_{i,j}$ in Lemmas~\ref{lem:three_extra} and~\ref{lem:end_signed}.
At the additional indices keep the original four-position bound from Lemma~\ref{lem:end_signed}, including its original five-position term at $4060$.
The estimates for $I^+_{i,j}$ and $N_j$ in Lemma~\ref{lem:before_strip} are unchanged, proving the claim.
\end{proof}

\begin{definition}\label{def:new_strip}
Use the index $\iota$ from Definition~\ref{def:price_index}.
For $-m\le w\le m$ put $j:=\iota(w)$ and take $c\in\mathcal C_*$ with $j\le j_{1941}(c)$.
Retain $\lambda=0.2713925$ in Definition~\ref{def:fine_strip}.
Use $\lambda_{\rm s}$ of Definition~\ref{def:parameters_1919} to set
\[
 b_w^{\rm s}:=\lambda_{\rm s}(1+(61476+w)/65536)+0.0000020004 .
\]

For $w\le1625$ put
\[
\begin{aligned}
 d_w^-&:=\max(0.525,b_{w+12}^\circ+10^{-8}),\qquad t:=d_w^-+0.0000002,\\
 \tau&:=\max(0.4000001,10^{-8}(\lceil10^8(a(t)-0.0003152)\rceil+1)),\\
 r&:=1-2\tau,\qquad D:=\max(0,7\tau-3),\\
 E(\tau)&:=\frac4{7r}((D/r)^3/36+(D/r)^4/72),\\
 r_w^-(c)&:=[1-L_5(\tau)-E(\tau)]_{12}.
\end{aligned}
\]
Take $F_{i,w}^-(c)$ to be $B_{i,1822}$ of Definition~\ref{def:seven}, setting its value to zero on retained composites with a low subset at $1822$ of length above $\tau$.

For $w\ge1626$ put $n:=w$, $j':=\iota(n)$ and use Definitions~\ref{def:wide_strip}, \ref{def:split_strip} and~\ref{def:mass_supplement} to set
\[
\begin{aligned}
 F_{i,w}^-(c)&:=f^\natural_{i,n}(c)+J_n,\qquad d_w^-:=d_n^\circ+0.00005,\\
 r_w^-(c)&:=\widehat\rho_{j'}(c)+\Pi^\natural_n+E_n+\Delta^{\rm G}_{j'}+\Delta^{\rm Y}_{j'}(c).
\end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:new_strip}
For an admissible $1941$-tuple and each $c$, the functions in Definition~\ref{def:new_strip} are bounded, nonincreasing in $w$ and at most $\pi_{a_i}$.
Every prime factor on their support exceeds $X^{0.0598}$ for large $X$.
For each available $w$ we have
\[
 b_w^{\rm s}<d_w^-,\qquad F_{i,w}^-(c)\in\mathcal E_{i,0}^*(d_w^-),\qquad
 \mu_{F_{i,w}^-(c)}\ge r_w^-(c)>-0.185 ,
\]
where at $w=1625$ the distribution estimate is restricted to $q\le X^{0.53275115}$.
\end{lemma}
\begin{proof}
For $w\ge1626$ use Lemma~\ref{lem:split_strip}.
Indeed $n=w$ and
\[
 b_w^{\rm s}-b_w^\circ
 =0.000025(1+(61476+w)/65536)
 \le0.00005<d_w^--b_w^\circ,
\]
where the first step follows from the two scales, the second from $w\le4060$ and the third from Lemma~\ref{lem:fine_strip}.
For the mass start with Lemma~\ref{lem:mass_supplement} at $j'=\iota(w)\ge1823$.
The proofs of Lemmas~\ref{lem:fine_strip}, \ref{lem:wide_strip} and~\ref{lem:split_strip} estimate the changes to the mass of $\check f_{i,j'}$ by integrating the differences of the tests.
In particular the estimate for the removed lists in Lemma~\ref{lem:seven} uses the same values of the test before removal.
Thus both additional terms in Lemma~\ref{lem:mass_supplement} remain in the lower bound after removal.
The lower bound $r_w^-(c)>-0.185$ follows from Lemma~\ref{lem:fine_strip} and the nonnegative increments by integer division.

Take $w\le1625$ and use $t,\tau,r,D$ of Definition~\ref{def:new_strip}.
Here
\[
 b_w^{\rm s}-b_w^\circ
 =0.000025(1+(61476+w)/65536)
 <12\lambda/65536=b_{w+12}^\circ-b_w^\circ,
\]
where the first step follows from the two scales, the second by substitution at $1625$ and the third from Definition~\ref{def:fine_strip}.
Thus $b_w^{\rm s}<d_w^-$.
Both $t$ and $\tau$ are nondecreasing.
At $1625$ we have $t<0.53275328$ and $\tau=0.42940211$.
In the proof of Lemma~\ref{lem:before_strip} use the original retention parameters $\alpha_{1822}=0.4296602$, $s_{1822}=0.1406796$ and the first crossing at $\tau$.
We have
\[
 \tau>a(t)-0.0003152,\qquad \tau+s_{1822}<1-\tau .
\]
A subset balanced at $1822$ and a low subset witnessing removal each give the two groups of Lemma~\ref{lem:early_window}.
For $U,K_3,K_4$ the initial product has exponent at most $\alpha_{1822}+o(1)<1-\tau$.
Appending a small part at the first crossing leaves the exponent at most $1-\tau+o(1)$.
Without a crossing the free factor has exponent at least
$1-\tau-0.215-o(1)>2t-0.74997$ since the prime set aside, if present, has length below $\alpha_{1822}/2<0.215$.
Thus Lemma~\ref{lem:one_group} applies.

For $J,T$ each pair of whole blocks has exponent at least $1-\alpha_{1822}-o(1)>\tau$.
If a pair of free factors has exponent below $\tau$, restore the small parts of its blocks to obtain a crossing.
For a pair between $\tau$ and $1-\tau$ apply Lemma~\ref{lem:early_window} directly.
Otherwise all free pairs have exponent at least $1-\tau-o(1)$.
Adding the three lower bounds and dividing by two shows that the exponent of the remaining product is at most $(3\tau-1)/2+o(1)$, including the distinguished position in $T$.

For $w\le1624$ put $t_3:=\max(0.53158,t)$.
We have
\[
 \tau<0.300004+4(t_3-0.5),\qquad
 (3\tau-1)/2\le0.144078325<0.144105<w_*(t_3),
\]
where the first comparison follows from the formula for $\tau$ and the others from the endpoint $w=1624$, with $t<0.53274914$ and $\tau=0.42938555$.
Lemma~\ref{lem:three} applies, and $d_w^-\le t_3-0.0000002$.
At $1625$ we have $d_w^-<0.53275308$ and $(3\tau-1)/2<0.14410331$.
Thus Lemma~\ref{lem:early_cubic} gives the required restricted distribution estimate.

For the mass, the surviving five-prime lists with all pairs low have largest pair of length at most $\tau$.
Their loss is at most $L_5(\tau)$ by Lemma~\ref{lem:early}.
In the other three cases of Lemma~\ref{lem:seven_values}, order the $n\in\{5,6,7\}$ positions by increasing length.
For $1\le j\le n$ the weight of position $j$ is $1+\ind_{\{j>2n-7\}}$.
Indeed the weights are ones and twos with sum seven, so $7-n$ positions have weight two.
After omitting any position we can choose three ones if $n\ge6$ and a one and a two if $n=5$.
The chosen subset has weight three.
It is low and becomes high upon adjoining that position.
On a surviving list every low set has length at most $\tau$ and every high set has length at least $1-\tau$ by complementation.
Thus every position has length at least $r$.
A low triple gives $3r\le\tau$, so $\tau\ge3/7$.
Equality has zero volume.

For $\tau>3/7$ the classification of Lemma~\ref{lem:seven_values} applies at $\tau,r$ since $0<D\le0.0076214$.
All sets still have their former status and the integer weights are unchanged since the intervals for weights one and two lie below $0.16$ and above $0.28$, respectively, at either cutoff.
The three- and four-position choices in the proof of Lemma~\ref{lem:before_strip} with $r,D$ in place of its fixed parameters therefore cover the losses $24,120,720$.
Their complementary lengths exceed $0.4>2r$.
Their total cost is at most
\[
 (4\frac{D^3}{72}\frac1{2r^3}+24\frac{D^4}{1728}\frac1{r^4})\frac4{7r}=E(\tau)
\]
by the simplex calculation there and Lemma~\ref{lem:three_rem}.
This proves the lower bound after rounding.

Boundedness, the pointwise bound and the prime factor condition follow from Lemmas~\ref{lem:seven_values}, \ref{lem:before_strip} and~\ref{lem:wide_strip}.
For $w\le1625$ the order follows from monotonicity of $\tau$.
At the transition, before removal, $B_{i,1822}$ dominates the subsequent tests by the comparison in Lemma~\ref{lem:before_strip} and the order argument of Lemma~\ref{lem:wide_strip}.
On triples counted by $J_n$ the earlier value is zero and the addition raises the later value to zero by Lemma~\ref{lem:split_strip}.
The threshold at $n=1625$ in Definition~\ref{def:wide_strip} is $0.4294046>0.42940211$, so the threshold at $n=1626$ is also larger.
An earlier negative value forces every subset to have length at most the earlier threshold or at least its complement.
Thus no later removal can change the value at such an integer.
This proves the order throughout.
\end{proof}

\begin{lemma}\label{lem:upper_levels}
For the upper functions of Lemma~\ref{lem:upper_chain} with $d\ge1825$ set
\[
 D_{d,j}:=\begin{cases}
 d_j^+&0\le j<1825,\\
 \min(d_j^++0.000078,d_d^++0.000052)&1825\le j\le d.
 \end{cases}
\]
Then $g_{a_i,d}\in\mathcal E_{i,0}^*(D_{d,d})$ and $G^\dagger_{a_i,d,j}\in\mathcal E_{i,0}^*(D_{d,j})$ for $1705\le j\le d$.
\end{lemma}
\begin{proof}
Only $1825\le j\le d$ requires a further argument.
For $1825\le r\le d$ put
\[
 \epsilon:=D_{d,r}-d_r^+,\qquad t:=\theta'_r+\epsilon,\qquad
 A:=a(t)-0.0003139,\qquad S:=1-2A.
\]
In particular $0.5327<t<0.542843$.
We have
\[
 A=\alpha'_r+4\epsilon-0.0003139\le\alpha'_r-0.0000019,
\]
where the first step follows from the definition of $a$ and the second from $\epsilon\le0.000078$.
Thus $s_r<s'_r<S$. Also
\[
\begin{aligned}
 1-A-\beta_d-(2t-0.7499994)
 &=0.0003141-6\epsilon+\beta_r-\beta_d\\
 &=0.0003141-6(\epsilon-d_d^++d_r^+)\ge0.0000021,
\end{aligned}
\]
where the first step follows from $1-\alpha'_r-\beta_r=2\theta'_r-0.7499992$, the second from Definition~\ref{def:late} and the third from the upper bound $D_{d,r}\le d_d^++0.000052$.

Apply the separation and exceptional set argument of Lemma~\ref{lem:twelve_levels} to the expansions of Lemmas~\ref{lem:majorant}, \ref{lem:affine_upper}, \ref{lem:end_signed} and~\ref{lem:upper_chain}.
Use $r=d$ for the original majorant and $r\in\mathcal L_d$ for $H_r^0,F_r$ in the notation of the last proof.
In the terms with one rough factor, putting aside at most one mark of length below $\beta_d$ leaves a product of length at most $\alpha_r$ as in those proofs.
The balanced subsets at either original cutoff satisfy Lemma~\ref{lem:gain} at $t$.
A first crossing at $A$ has exponent at most $\max(\alpha_r,A+s'_r)+o(1)<1-A$.
Without a crossing the smooth factor has exponent at least $1-A-\beta_d-o(1)$, so Lemma~\ref{lem:late_smooth} applies.
The same bilinear estimate applies directly to the two-prime slices since their lower endpoints are at least $\alpha'_r-0.0000009>A$ by Lemma~\ref{lem:finer_upper} and Definition~\ref{def:upper_chain}.

For the three rough factors of $F_r$ we have $1850\le r\le2280$, $t\le0.5346624$ and $x<2s'_r$.
Each pair of whole blocks is high.
Restoring small parts to the first crossing of $A$ as in Lemma~\ref{lem:twelve_levels}, either Lemma~\ref{lem:gain} applies or every smooth pair has exponent at least $1-A-o(1)$.
In the latter case
\[
 w\le x-S+o(1)<s'_r+o(1)<w_*(t),
\]
where the first step follows by adding the two pair estimates involving the first block and subtracting the sum of the smooth exponents, the second from $x<2s'_r$ and $S>s'_r$, and the third by substitution at $r=1850,2280$ in the three affine comparisons for $w_*(\theta'_r+0.000078)$.
The margins there exceed $0.0036$ and $0.014$, respectively.
Thus Lemma~\ref{lem:three} applies.
The levels $D_{d,r}$ are nondecreasing in $r$, so the differences in Definition~\ref{def:upper_chain} have the required distribution by nesting of the modulus families.
\end{proof}

\begin{definition}\label{def:prices_1919}
Use $m_u$ from Definition~\ref{def:bands_1919}.
Keep $J_u:=\iota(m-2u)$, $x_u^*:=x_u$ and the choices of $d(u),c(u)$ in Definition~\ref{def:price_rows}.
For $0\le u\le495$ and $0\le l\le m_u$ put
\[
 h(l,u):=\min\{0\le j\le d(u):D_{d(u),j}>b^{\rm s}_{l-u}\},
 \qquad r_{l,u}:=r^-_{l-u}(c(u)).
\]
Here $J_u\ge1825$ and $D_{d(u),d(u)}>b^{\rm s}_{m-2u}$ since
$d_{d(u)}^+\ge d_{J_u}^+>b^\circ_{m-2u}$ and $b^{\rm s}_{m-2u}-b^\circ_{m-2u}\le0.00005$.
Use these parameters in the formula for $\kappa_{l,u}$ and the recurrence for $H_{l,u},p_{l,u},p_l$ of Definitions~\ref{def:price_factors} and~\ref{def:price}.
\end{definition}

\begin{lemma}\label{lem:prices_1919}
In Definitions~\ref{def:bands_1919} and~\ref{def:prices_1919}, $-250<p_l\le1$.
Let $R$ be a real symmetric matrix of order $m+1$ and $y_l\ge0$.
If for all $0\le u\le495$ and $v\in E_u$,
\[
 \sum_{l=0}^{m_u} r_{l,u} y_lv_l^2\le v^\top Rv
 \le\sum_{l=0}^{m_u}\kappa_{l,u} y_lv_l^2,
\]
then $\mathbf e^\top R\mathbf e\ge\sum_l p_l y_l$ for $\mathbf e:=(1,\ldots,1)^\top$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:new_strip} we have $-0.185<r_{l,u}\le1$.
The upper constants still satisfy $1.50<\kappa_{l,u}\le1.936$.
Downward induction as in the proof of Lemma~\ref{lem:price_bounds} gives $p_{l,u}\le1$ and
\[
 p_l>1.936-2.121/0.0087-10^{-10}>-250
\]
by retaining the first summand of $H_{l,0}$ and substituting $x_0^*=0.0087$.
The proof of Lemma~\ref{lem:square} applies with $g_k=1$ and $u_*=495$ since it uses only the stated quadratic form bounds and the recurrence.
\end{proof}

\begin{definition}\label{def:tests_1919}
For an admissible $1941$-tuple fix a position $i$ and $0\le u\le495$.
Using Definition~\ref{def:prices_1919}, put
\[
 f_l:=F_{i,l-u}^-(c(u))\quad(0\le l\le m_u),\qquad
 g^+:=g_{a_i,d(u)},\qquad
 g_j:=G^\dagger_{a_i,d(u),j}\quad(1705\le j\le d(u)).
\]
\end{definition}

\begin{lemma}\label{lem:tests_1919}
Take any admissible $1941$-tuple with admissible classes.
For fixed $i,u$ as in Definition~\ref{def:tests_1919}, let $\pi$ be the prime indicator on $[X+a_i,2X+a_i)$.
The following tests of Definition~\ref{def:test_1919} have levels in $[0.52497,0.5704]$.
\begin{enumerate}[label=(\alph*)]
\item Each $f_l$ has level $d^-_{l-u}>v(t_l)+v(t_{m_u})$ and mass at least $r_{l,u}$.
We have $\pi\ge f_0\ge\cdots\ge f_{m_u}$.
\item The function $g^+$ has level $D_{d(u),d(u)}>2v(t_{m_u})$.
Each $g_j$ is nonnegative with level $D_{d(u),j}>v(t_l)+v(t_{m_u})$ whenever $j\ge h(l,u)$.
We have
\[
 \pi+\sum_jg_j\le g^+,\qquad
 \mu_{g^+}-\sum_{j=\max(1705,h(l,u))}^{d(u)}\mu_{g_j}\le\kappa_{l,u}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For $w\le m-2u$ we have $\iota(w)\le J_u\le j_{1941}(c(u))$ by Definition~\ref{def:prices_1919}.
The first assertion follows from Lemma~\ref{lem:new_strip} since $v(t_l)+v(t_{m_u})=b_{l-u}^{\rm s}$.
Put $d:=d(u)$. The majorant is bounded since there are at most $15$ positions in its defining lists.
Its support and mass follow from Lemmas~\ref{lem:majorant}, \ref{lem:affine_upper} and~\ref{lem:end_signed}.
Lemma~\ref{lem:upper_levels} gives the required distributions.
We have $2v(t_{m_u})=b_{m-2u}^{\rm s}<D_{d,d}$ by Definition~\ref{def:prices_1919}.
For $j\ge h(l,u)$ we likewise have $D_{d,j}>b_{l-u}^{\rm s}$ by monotonicity in $j$.
Lemma~\ref{lem:upper_chain} with $p:=\max(1705,h(l,u))$ now gives the second assertion by the formula for $\kappa_{l,u}$.
\end{proof}

\begin{lemma}\label{lem:padding_1919}
We have $W_X=(\log\log X)^{1+o(1)}$ and $\sum_{q\le X}\tau(q)^C\ll_C X(\log X)^{O_C(1)}$ for fixed $C>0$.
Take two boxes of dimension $b=k-1$ allowed at $t_l,t_p$ in Definition~\ref{def:boxes_1919}.
Assume $(\log d_j/\log X)_j$ and $(\log e_j/\log X)_j$ lie in the respective boxes. If $s\in[0.52497,0.5704]$ and
$v(t_l)+v(t_p)<s$, then every squarefree divisor of $W_X\prod_j d_je_j$ belongs to $\mathcal Q^\natural(s)$.
\end{lemma}
\begin{proof}
The bound on $W_X$ follows from Lemma~\ref{lem:scale_growth}.
For an integer $n\ge C$ we have $\tau(q)^C\le\tau_{2^n}(q)$, where $\tau_h(q)$ counts ordered factorizations into $h$ positive factors.
Indeed, on a prime power of exponent $e$, encode a vector in $\{0,\ldots,e\}^n$ by the multiplicities of the subsets of coordinates at least $r$, for $1\le r\le e$.
These multiplicities sum to $e$ and recover the vector by summing over subsets containing each coordinate.
Summing over the first $2^n-1$ factors gives the bound $X(1+\log X)^{2^n-1}$.

Append $m^+$ zeros to each vector of box endpoints and to each witness in Definition~\ref{def:boxes_1919}, and $m^+$ ones to each divisor vector.
By Definition~\ref{def:parameters_1919}, $b+m^+=1918+22=1940$.
The eight cuts of Definition~\ref{def:cuts_1919} are precisely those in Definitions~\ref{def:thresholds} and~\ref{def:restriction}, and all the sums are unchanged.
Use the proof of Lemma~\ref{lem:padding} in dimension $1940$ with $\lambda_{\rm s}$ in place of $\lambda$.
We still have $\lambda_{\rm s}T+\eta<0.1127$ and
\[
 r_0<\frac{0.00000065-\eta}{\lambda_{\rm s}}
 <\frac{0.057-\eta}{\lambda_{\rm s}}<r_7
\]
with the thresholds of Definition~\ref{def:thresholds}.
The estimate at $0.057$ gives $A(0.057)<\lambda_{\rm s}+3\cdot10^{-9}-1.5\cdot0.057<0.186$.
In the last three ranges use the dividing point $0.04615$ in place of $0.04614$.
Then $\lambda_{\rm s}r+\eta<y'$ and $\lambda_{\rm s}h>y'+0.0215+1941\eta$ by substitution at the endpoints.
The two comparisons at $0.0000042$ and $0.000034$ hold by substitution as well.
The two extended lists have combined length at most $v(t_l)+v(t_p)<s$.
The proof of Lemma~\ref{lem:two_boxes} now gives all the inequalities of Definition~\ref{def:smallmod} with $s$ in place of $d_j^+$.
At $s=b_{1637}^\circ+10^{-8}$ the original lengths before padding give
\[
 \log_X q\le\lambda_{\rm s}(t_l+t_p)+2\cdot1941\cdot10^{-12}+o(1)
 <s-0.00000193<0.53275115,
\]
where the first step follows from Lemmas~\ref{lem:padding} and~\ref{lem:scale_growth}, the second from $v(t_l)+v(t_p)<s$, and the third by substitution.
Thus the additional restriction of Definition~\ref{def:moduli_1919} also holds.
\end{proof}

\subsection{The loss and the full marginal integrals}

\begin{definition}\label{def:score_1919}
For $w\in\mathcal W(\mathcal H)$ in Definition~\ref{def:weights_1919}, let $P_X(w)$ be the mean of $C(n)$ from Definition~\ref{def:admissible_1919} on $\mathcal N_X$ with weights $w_X(n)$.
Put $P(w):=\liminf_{X\to\infty}P_X(w)$.
\end{definition}

\begin{definition}\label{def:quotient_1919}
For real $U$ of bounded support in $L^2([0,\infty)^k)$ put $I(U):=\int U^2$ and let $M_iU$ denote integration in coordinate $i$.
For $I(F_0)>0$ set $Q_j:=\sum_i\int_{S(y)\in I_j}(M_iF_0(y))^2\,\d y/I(F_0)$ using Definitions~\ref{def:trial_1919} and~\ref{def:bands_1919}.
\end{definition}

\begin{definition}\label{def:budget_1919}
With Definitions~\ref{def:prices_1919}, \ref{def:score_1919} and~\ref{def:quotient_1919}, put
$Q:=\sum_{j=0}^m Q_j$, $Q_p:=\sum_{j=0}^m p_jQ_j$ and $G:=\lambda_{\rm s} Q$.
Define the budget $B:=G-2$ and the loss $L(w):=G-P(w)$.
\end{definition}

\begin{lemma}\label{lem:criterion_1919}
If $B>0$, then $L(w)/B=1+(2-P(w))/B$.
If every admissible $k$-tuple admits $w\in\mathcal W(\mathcal H)$ with $B>0$ and $L(w)/B<1$, then $\mathrm{DHL}[k,3]$ holds.
\end{lemma}
\begin{proof}
Definition~\ref{def:budget_1919} gives $L(w)-B=2-P(w)$, proving the identity after division by $B$.
If the ratio is below one, positivity of $B$ gives $P(w)>2$.
By Definition~\ref{def:score_1919} the weighted mean then exceeds two for all large $X$.
The weights are nonnegative with positive total mass, so some $n\in[X,2X)$ has $C(n)\ge3$ by integrality.
Taking arbitrarily large $X$ proves the assertion of Definition~\ref{def:admissible_1919}.
\end{proof}

\begin{definition}\label{def:density_1919}
Put $\mathcal C:=\{(v,w):0\le v\le w<31\}$ and $\gamma_\alpha:=2-\ind_{\{v=w\}}$ for $\alpha=(v,w)\in\mathcal C$.
For $n=b,k$ let $d_{\alpha,n}$ be the density of $A\mapsto\E_n[Y_vY_w\ind_{\{S\in A\}}]$ using Definitions~\ref{def:trial_1919} and~\ref{def:law_1919}.
\end{definition}

\begin{definition}\label{def:single_1919}
Put $D_0:=\E_k[D^2]$ and $M_v(s):=\int_0^T H_v(s+u)\psi_v(Z(u))g(u)\,\d u$.
For $0\le j\le m$ put $N_j:=\sum_{\alpha=(v,w)\in\mathcal C}\gamma_\alpha\int_{I_j}M_v(s)M_w(s)d_{\alpha,b}(s)\,\d s$ with Definition~\ref{def:density_1919}.
\end{definition}

\begin{lemma}\label{lem:reduction_1919}
We have $I(F_0)=m_2^kD_0$ and
$D_0=\sum_{a=0}^{4095}\sum_{\alpha=(v,w)\in\mathcal C}\gamma_\alpha h_{a,v}h_{a,w}\int_{e_a}^{e_{a+1}} d_{\alpha,k}(s)\,\d s$.
If $D_0>0$, then $Q_j=kN_j/(m_2D_0)$.
\end{lemma}
\begin{proof}
The product law in Definition~\ref{def:law_1919} gives $I(F_0)=m_2^k\E_k[D^2]=m_2^kD_0$.
Expanding $D^2$ on the cells in Definition~\ref{def:heights} gives the stated sum for $D_0$ by Definition~\ref{def:density_1919}, since each off-diagonal term occurs twice.

Fix $i$ and let $y$ be the remaining coordinates.
Integrating the product of Definition~\ref{def:trial_1919} gives
$M_iF_0(y)=(\prod_l g(y_l))\sum_v Y_v(y)M_v(S(y))$.
Squaring and integrating over $S(y)\in I_j$ gives $m_2^b N_j$ by Definition~\ref{def:single_1919}.
All $k$ coordinates give this same value by symmetry.
Substitution into Definition~\ref{def:quotient_1919} gives $Q_j=km_2^b N_j/(m_2^kD_0)=kN_j/(m_2D_0)$ since $b=k-1$.
\end{proof}
\subsection{Fourier evaluation of the densities}

\begin{definition}\label{def:fourier_1919}
For $\alpha=(v,w)\in\mathcal C$ and $n\in\{b,k\}$ put
$A_\alpha(z):=\int_0^T\psi_v(Z(t))\psi_w(Z(t))e^{zt}f(t)\,\d t$
and $\Phi_{\alpha,n}(z):=2^{-s_v-s_w}A_\alpha(z)^n$.
Set $V_{\alpha,n}(s):=\sum_{|q|\le2048}\Phi_{\alpha,n}(iq\Delta)e^{-iq\Delta s}/16$.
\end{definition}

\begin{definition}\label{def:rounding_1919}
Use closed intervals with endpoints rounded outwards to $576$ significant binary digits, using $1520$ digits for the one-coordinate integrals and tail bounds.
Enclose complex numbers componentwise.
At a specified dyadic mesh, round the lower endpoint down.
\end{definition}

\begin{lemma}\label{lem:mass_1919}
We have $m_2=T/(c(c+bT))>0.0039$ and $J=\log(1+bT/c)/b<0.0046$.
\end{lemma}
\begin{proof}
Integrating $(c+bt)^{-2}$ and $(c+bt)^{-1}$ on $[0,T]$ in Definition~\ref{def:law_1919} gives
$m_2=(1/c-1/(c+bT))/b$ and $J=\log(1+bT/c)/b$.
The first expression simplifies to $T/(c(c+bT))$.
Substituting $b=1918$, $c=16/125$ and $T=3400/8192$ gives $m_2>0.004072$ and $J<0.004555$.
\end{proof}

\begin{lemma}\label{lem:fourier_coefficients_1919}
The transform $\int_{\mathbb R}e^{zs}d_{\alpha,n}(s)\,\d s$ is $\Phi_{\alpha,n}(z)$.
For $|q|\le2048$ we can enclose $\Phi_{\alpha,n}(iq\Delta)$ within $2\cdot2^{-208}$ per component.
\end{lemma}
\begin{proof}
By Definition~\ref{def:trial_1919}, the density of Definition~\ref{def:density_1919} is $2^{-s_v-s_w}$ times the $n$-fold convolution of the function $t\mapsto \psi_v(Z(t))\psi_w(Z(t))f(t)$.
The factors are bounded with compact support, so the convolution is continuous for $n\ge2$.
Independence gives its scaled transform $\Phi_{\alpha,n}(z)$ of Definition~\ref{def:fourier_1919}.

For $z=0,9$ or $iq\Delta$ with $1\le q\le200000$ use Lemmas~\ref{lem:moments_1919} and~\ref{lem:kernel_1919} with Definition~\ref{def:rounding_1919}.
For $x<500$ take $r:=192$ if $x<5$ and $r:=1920$ otherwise.
For $x\ge500$ only $\omega=i$ occurs, so use the expansion in inverse powers of $x$.
Enlarge each component by the stated error.
For a trigonometric function evaluate at the lower endpoint and enlarge by the input width since the derivative has modulus at most one.
The negative frequencies follow by conjugation.

For $0\le q\le2048$ and $0\le p\le22$, round the moments $\mu_p(iq\Delta)$ of Definition~\ref{def:law_1919} in units of $2^{-520}$.
The upper endpoint of each component lies within two units of the rounded value by direct comparison.
For a polynomial $P$ let $\|P\|_1$ be the sum of the absolute values of its monomial coefficients.
Expanding the recurrence of Definition~\ref{def:integers} gives $\|2^{26}\psi_v\|_1\le18016312387520<2^{45}$ for all $v$.
Thus $2^{52}\psi_v\psi_w$ has integer coefficients of modulus below $2^{90}<2^{100}$.
Multiply these coefficients by the rounded moments, sum and divide by $2^{52}$, rounding down in the same units.
The sum of the absolute component errors for $A_\alpha$ is at most $23\cdot2^{100}\cdot4\cdot2^{-52}+2<2^{56}$ units.

Use Definition~\ref{def:dyadic_centers} with $p=520$ for products of complex centers.
For each input take $l_j$ to be one plus the larger bit length of its two integer components, so their absolute values sum to at most $2^{l_j}$.
For input error exponents $e_1,e_2$, Lemma~\ref{lem:dyadic_product} gives the product error exponent
\[
 e:=1+\max\{1,2+\max(e_1+l_2,e_2+l_1,e_1+e_2)-520\}.
\]
For each $\alpha$ first form the power $b$ by squaring the half power at even exponents and multiplying the preceding power by $A_\alpha$ at odd exponents.
Multiply once more by $A_\alpha$ for the power $k$.
For $0\le v<31$, expanding $\psi_v^2$ and taking moments at zero by Lemma~\ref{lem:moments_1919} gives $A_{(v,v)}(0)<1.005$.
Hence $|A_\alpha(iq\Delta)|<1.005$ by Cauchy--Schwarz.
For a power $j\ge1$ put $\ell(j):=\lceil j/138\rceil$.
If its error exponent is at most $161$, each integer component of its center has modulus at most
\[
 2^{520}\cdot1.005^j+2^{161}<2^{520+\ell(j)},
\]
since $1.005^{138}<1.991$.
Thus we may use $521+\ell(j)$ for its bit length bound $l$ in the product rule.
Starting at $e=56$ and applying this rule at each multiplication gives error exponents at most $156$ for the power $b=1918$ and $161$ for the power $k=1919$.
All intermediate exponents are at most $161$, as required at each step.
Multiplication by $2^{-s_v-s_w}\le1$ and rounding down in units of $2^{-208}$ give the claimed component error since $2^{161-520}<2^{-208}$.
\end{proof}

\begin{lemma}\label{lem:density_1919}
For $\alpha\in\mathcal C$, $n\in\{b,k\}$ and $0\le s\le1$ we have $|d_{\alpha,n}(s)-V_{\alpha,n}(s)|<10^{-30}$.
\end{lemma}
\begin{proof}
For real $u$ put $A_v(u):=A_{(v,v)}(u)$.
Expanding $\psi_v^2$ in Definition~\ref{def:fourier_1919} and evaluating the moments at $0,9$ as in Lemma~\ref{lem:fourier_coefficients_1919} gives
\[
 0.9979<A_v(0)<1.005,\qquad A_v(9)>1,\qquad
 2^{-2s_v}A_v(9)^k<4\cdot10^{20}.
\]
Periodization with period $16$ adds only the translates at $s+16j$ with $j\ge1$.
After tilting by $e^{9S}$, bound one density factor by $16f(0)e^{9T}$ by Lemma~\ref{lem:height_bounds}.
Apply Cauchy--Schwarz to $\psi_v,\psi_w$ with measure $e^{9t}f(t)\,\d t$ at each of the other $n-1$ positions.
Since $n-1\le k$ and $A_v(9),A_w(9)>1$, the sum of the absolute translates is at most
$16f(0)e^{9T}\cdot4\cdot10^{20}/(e^{144}-1)<2\cdot10^{-35}$.

Put $U_v(x):=(\psi_v(x)-1)/x$ with its polynomial value at zero and let $X:=Z(t)$ under the law of Definition~\ref{def:law_1919} in one variable.
Evaluating the moments at zero gives
\[
 2\sqrt{\E[X]\E[XU_v(X)^2]}+\E[X^2U_v(X)^2]<0.008.
\]
In the expansion of $\psi_v(X)\psi_w(X)-1$, bound $\E[X|U_v(X)|]$ and $\E[X|U_w(X)|]$ by Cauchy--Schwarz with weight $X$.
Use $2|U_vU_w|\le U_v^2+U_w^2$ in the quadratic term.
Averaging the two displayed bounds for $v,w$ gives $\E[|\psi_v(X)\psi_w(X)-1|]<0.008$.
For $\xi>0$, integration by parts gives $|\mu_0(i\xi)|\le2f(0)/\xi$ since $f$ decreases on $[0,T]$.
For $A_\alpha(i\xi)$ the boundary terms and the derivative of $f$ cost at most $32f(0)/\xi$.
The derivatives of the two polynomial factors cost at most $2\cdot4\cdot93 f(0)/\xi$ by Lemma~\ref{lem:height_bounds} since $\int_0^T Z'(t)\,\d t=1$.
Hence $|A_\alpha(i\xi)|$ is bounded by both $|\mu_0(i\xi)|+0.008$ and $776f(0)/\xi$.
The derivative of $\mu_0(i\xi)$ in $\xi$ has modulus at most $\int_0^T tf(t)\,\d t=(J-cm_2)/(bm_2)$.

Set $p:=1918$, $q_0:=200000$ and $q_1:=2\cdot10^8$.
Use the consecutive blocks $[a,d]$ from $2049$ to $q_0$ in the proof of Lemma~\ref{lem:density}.
The derivative bound gives $|A_\alpha(iq\Delta)|\le v_a$ throughout the block, where
$v_a:=|\mu_0(ia\Delta)|+0.008+(d-a)\Delta(J-cm_2)/(bm_2)$.
By Lemma~\ref{lem:mass_1919} and direct substitution, the two bounds beyond $q_0$ give $0.508$ up to $q_1$ and $q_1/(2q)$ thereafter.
Since $n\in\{1918,1919\}$, the remaining $n-p\le1$ factors contribute at most $1.005$ by Cauchy--Schwarz at zero.
Put $W:=\sum_{[a,d]}(d-a+1)v_a^p$.
We have
\[
 \frac18\sum_{q>2048}|\Phi_{\alpha,n}(iq\Delta)|
 \le\frac{1.005}8(W+q_1\cdot0.508^p+\frac{q_1 2^{-p}}{p-1})
 <4\cdot10^{-45},
\]
where the first step follows from the three frequency ranges, using integral comparison in the last range and the second step follows from summing the upper endpoints for the $674$ blocks by Lemma~\ref{lem:moments_1919}.

The continuous periodization thus has an absolutely convergent Fourier series with coefficients $\Phi_{\alpha,n}(iq\Delta)/16$ by Lemma~\ref{lem:fourier_coefficients_1919}.
The two signs contribute equally to the tail bound.
Adding the translate error gives $|d_{\alpha,n}(s)-V_{\alpha,n}(s)|<10^{-30}$.
\end{proof}

\begin{definition}\label{def:mesh_1919}
For $V_{\alpha,k}$ of Definition~\ref{def:fourier_1919}, let $U_{\alpha,k}$ be its primitive with zero constant term, retaining the linear term.
Use $U_{\alpha,k}$ at the points $e_j$ of Definition~\ref{def:heights}.
For $V_{\alpha,b}$ use the Taylor polynomial of degree $24$ at the nearest multiple of $1/1024$.
\end{definition}

\begin{lemma}\label{lem:interpolation_1919}
The absolute coefficient sum of $V_{\alpha,b}$ is below $3$.
The mesh errors for $d_{\alpha,b}$ and a primitive of $d_{\alpha,k}$ are below $10^{-29}$ up to a constant for the primitive.
\end{lemma}
\begin{proof}
Use the centers from Lemma~\ref{lem:fourier_coefficients_1919}.
For each real and imaginary component, round down in units of $2^{-16}$ and add two units to its absolute value.
For $q=0,\ldots,2048$ summing both components with weight $1/8$ gives less than $2.658$ for $V_{\alpha,b}$.
For the oscillatory part of $U_{\alpha,k}$ in Definition~\ref{def:mesh_1919}, use weight $3/(8q)$ for $q\ge1$ since $1/\Delta<3$.
The sum is below $1.200$.
Both sums include negative frequencies by conjugacy, and every center component has modulus below one.

Take the real part of twice the positive frequencies and add the constant mode separately.
Since $\Delta=2\pi/16$, the factor $e^{-iq\Delta s}$ at $s=j/L$ equals $\omega_{16L}^{qj}$ in Definition~\ref{def:fourier_grid}.
Set the unused frequencies to zero and apply Lemma~\ref{lem:fourier_stages} with $L=8192$ for the primitive and $L=1024$ for the Taylor coefficients, giving transform lengths $131072$ and $16384$, respectively.
At frequency $q>0$, use multipliers $i/(8q\Delta)$ for the primitive and $(-iq\Delta/1024)^l/(8l!)$ for Taylor degree $l$ in mesh units.
The zero mode has multiplier $s/16$ for the primitive and $1/16$ for degree zero, and vanishes in higher degrees.
On the real interval the exponential Taylor remainder contributes at most
$3(2048\Delta/2048)^{25}/25!<10^{-33}$.
By Lemma~\ref{lem:fourier_stages} and the coefficient bounds, every intermediate sum in exact arithmetic has modulus at most $3\exp(2048\Delta/1024)<7$.

Put $u:=2^{-146}$.
Round the moduli of the multipliers down in units of $2^{-208}$ with error at most two units, retaining the powers of $i$ exactly.
For their products with the centers use radius $2^{21}\cdot2^{-208}$ per component, which suffices by the bounds on the factors.
Round the lower endpoint down in units of $u$.
The initial error is at most $2u$ since the interval width is below $u$.
Round each component of a root of unity in the same units with error at most $2u$.

At one stage a component error $eu$ becomes at most $(3e+64)u$.
Indeed, the unrotated input and the two components of the rotated input cost at most $3eu$.
Rounding the root and the final complex product costs at most $(4\cdot8+1)u$ for inputs of modulus below eight.
Starting at $e=2$, iteration for $17$ stages gives error below $10^{-32}$ and preserves the input bound.
The primitive's linear term is added separately with error at most $2u$.

The displacement in mesh units has modulus at most $1/2$ and is rounded with error at most $2u$.
Exact intermediate values in Horner's rule have modulus below $14$ by summing a geometric series.
Thus each previous error is multiplied by at most $1/2+2u$, with additional error below $10^{-32}+29u$ from the coefficient, displacement and product.
Iteration gives error below $10^{-31}$.
Adding the Taylor remainder and the error of Lemma~\ref{lem:density_1919} gives less than $10^{-29}$ in both cases, integrating the latter error from zero for the primitive.
\end{proof}

\begin{lemma}\label{lem:normalization_1919}
We have $0.96849889360577902<D_0<0.96849889360577904$.
\end{lemma}
\begin{proof}
For $\alpha=(v,w)$, multiply each computed difference
$U_{\alpha,k}(e_{j+1})-U_{\alpha,k}(e_j)$ by $\gamma_\alpha h_{j,v}h_{j,w}$.
Sum over $0\le j<4096$ and $\alpha\in\mathcal C$ in integer units of $2^{-146-2\cdot57}$ by Definitions~\ref{def:mesh_1919} and~\ref{def:heights}.
By Lemma~\ref{lem:reduction_1919} the corresponding exact sum with density integrals is $D_0$.
The additive constant cancels, so Lemma~\ref{lem:interpolation_1919} gives total error at most
$2\cdot10^{-29}\sum_{j=0}^{4095}(\sum_v|h_{j,v}|)^2$.
Enlarging the sum in both directions by this amount gives the stated enclosure.
\end{proof}
\subsection{The marginal integrals}

\begin{definition}\label{def:panels_1919}
For $697\le a\le8192$ put $s:=(a-z)/8192$ with $0<z<1$.
Use one interval in $z$ if $a\le7684$ and eight equal intervals otherwise.
For each interval let $x$ be its midpoint and $\rho$ its half-length.
\end{definition}

\begin{definition}\label{def:primitives_1919}
For $0\le p\le11$ put $J_p(w):=\int_0^w Z(t)^pg(t)\,\d t$ and
$\mathcal J_v(w):=\int_0^w\psi_v(Z(t))g(t)\,\d t$ for $0\le w\le T$.
With Definition~\ref{def:panels_1919} set $w_j(z):=\min(T,\max(0,e_j-s))$ for $0\le j\le4096$.
\end{definition}

\begin{lemma}\label{lem:analytic_1919}
On each interval of Definition~\ref{def:panels_1919}, the functions $M_v(s)$ extend analytically to $|z-x|\le5\rho/3$ with $\sum_v|M_v(s)|<2\cdot10^8$ there and $<224$ on the real interval.
\end{lemma}
\begin{proof}
The real bound follows from Lemma~\ref{lem:height_bounds} and Lemma~\ref{lem:mass_1919}, since $15400\cdot3\cdot0.0046<224$.
We have
\[
 M_v(s)=\sum_{j=0}^{4096}(h_{j-1,v}-h_{j,v})\mathcal J_v(w_j(z)).
\]
This follows from Lemma~\ref{lem:height_differences} applied to Definition~\ref{def:single_1919} with $\varphi(t)=\psi_v(Z(t))g(t)$.
Each endpoint in Definition~\ref{def:primitives_1919} is constant or affine on the whole open interval since $8192T$ and $8192e_j$ are integers.
Continue each affine endpoint from $x$ along a straight segment.
Every point $t$ of this segment has $\Re t\ge-1/(3\cdot8192)$ and lies within $5/(6\cdot8192)$ of the real endpoint at $x$.
Since $b=1918$, we have $\Re(c+bt)\ge0.128-1918/(3\cdot8192)>0.049$.
The formula in Definition~\ref{def:parameters_1919} gives $|Z'(t)|\le(1+d_0)d_0T/(d_0T-1/(3\cdot8192))^2<16$.
Since $0\le Z\le1$ on $[0,T]$, we have $|Z(t)|<1.01$.

Both denominators stay away from zero, giving analyticity.
The real integral and the segment contribute at most $0.0046+1.01^{11}\cdot5/(6\cdot8192\cdot0.049)<0.007$ to $|J_p|$.
The proof of Lemma~\ref{lem:fourier_coefficients_1919} gives $\|\psi_v\|_1<2^{19}$.
Thus $\sum_v|M_v(s)|<33300\cdot2^{19}\cdot0.007<2\cdot10^8$ by the variation bound in Lemma~\ref{lem:height_bounds}.
\end{proof}

\begin{definition}\label{def:integrand_1919}
With Definitions~\ref{def:single_1919} and~\ref{def:fourier_1919}, put
$A(s):=\sum_{\alpha=(v,w)\in\mathcal C}\gamma_\alpha M_v(s)M_w(s)V_{\alpha,b}(s)$.
Use the rule of Lemma~\ref{lem:gauss_1919} on each interval of Definition~\ref{def:panels_1919}.
\end{definition}

\begin{lemma}\label{lem:quadrature_1919}
On an interval of length $h$ in $s$ from Definition~\ref{def:integrand_1919}, the quadrature error for $A$ is less than $10^{-27}h$.
\end{lemma}
\begin{proof}
On the disk of Lemma~\ref{lem:analytic_1919}, Lemma~\ref{lem:interpolation_1919} bounds each Fourier sum by $3\exp(5\cdot2048\Delta/(6\cdot8192))<4$.
Thus $|A|<4(2\cdot10^8)^2<2\cdot10^{17}$.
Apply Lemma~\ref{lem:laurent_approximation} to $z\mapsto A((a-z)/8192)$ with $M=2\cdot10^{17}$.
The polynomial still has degree at most $95$ after the affine change back to $s$, so Lemma~\ref{lem:gauss_1919} integrates it exactly.
The integral and the positive rule each give an error at most $hM3^{-95}$ on the remainder since their total weights are $h$.
Thus the quadrature error is at most $4\cdot10^{17}3^{-95}h<10^{-27}h$.
\end{proof}

\begin{lemma}\label{lem:nodes_1919}
At each quadrature node of Definition~\ref{def:integrand_1919}, the values $M_v(s)$ admit dyadic approximations with sum of absolute errors below $1.3\cdot10^{-29}$.
\end{lemma}
\begin{proof}
For the nodes $z=x+\rho y$, enclose each zero $y$ to width $2^{-210}$ by Lemma~\ref{lem:legendre_bisection} and use the weight intervals of Lemma~\ref{lem:gauss_1919}.

For a nonzero endpoint $w$ of Definition~\ref{def:primitives_1919}, put $Z_0:=Z(w)$ and $c_*:=(1+d_0)a/(d_0-a)$ with $a$ from Definition~\ref{def:integrals_1919}.
We have
\[
 bJ_p(w)=\int_0^{Z_0}(y')^p(\frac1{1+d_0-y'}+\frac1{y'+c_*})\,\d y'.
\]
This follows by substituting $y'=Z(t)$ and resolving the resulting rational function into partial fractions. Let $L_p,R_p'$ be the two contributions in order.
Direct integration gives $L_0=-\log(1-Z_0/(1+d_0))$ and $R'_0=\log(1+Z_0/c_*)$.
Polynomial division gives $L_p=(1+d_0)L_{p-1}-Z_0^p/p$ and $R'_p=-c_* R'_{p-1}+Z_0^p/p$ for $p\ge1$.

Using Definition~\ref{def:rounding_1919}, intersect the intervals for $J_p$ with $[0,\infty)$.
Both endpoints give the same floor in units of $2^{-142}$ for every required argument.
Combine the rounded values with the monomial coefficients of $\psi_v$ exactly, then round down in units of $2^{-112}$.
The bound $\|\psi_v\|_1<2^{19}$ in the proof of Lemma~\ref{lem:analytic_1919} bounds the error in $\mathcal J_v$ by $2^{19}2^{-142}+2^{-112}<2\cdot2^{-112}$.
Sum against the exact height differences in the proof of Lemma~\ref{lem:analytic_1919}.
Their total variation gives a sum of absolute errors below $33300\cdot2\cdot2^{-112}<1.3\cdot10^{-29}$.
\end{proof}

\begin{lemma}\label{lem:quotients_1919}
The quotients of Definition~\ref{def:budget_1919} satisfy
$7.41025608738<Q<7.41025608739$ and $7.36848257526<Q_p<7.36848257527$.
\end{lemma}
\begin{proof}
The integrand in Definition~\ref{def:single_1919} vanishes for $s<e_0-T=696/8192$.
For Definition~\ref{def:panels_1919} the band index is $j=\max(0,8a-\lfloor8z\rfloor-61476)$ since $\lceil65536s\rceil=8a-\lfloor8z\rfloor$.
For $a\le7684$ this is zero.
The other intervals each lie in one band up to endpoints.
The number of nodes is $48(6988+508\cdot8)=530496$.

At each node multiply $A(s)$ by the quadrature weight on $[-1,1]$ times $\rho/8192$.
Evaluate its factors by Lemmas~\ref{lem:interpolation_1919} and~\ref{lem:nodes_1919}, summing dyadic products exactly.
By Lemma~\ref{lem:analytic_1919} the sums of absolute marginal values before and after rounding are below $224$, since the real bound there is below $213$.
The change in their pair products has absolute sum at most $448\cdot1.3\cdot10^{-29}$ by expanding the difference of products.
Including the Fourier approximation and Lemma~\ref{lem:quadrature_1919}, the error per unit length is below
\[
 3\cdot448\cdot1.3\cdot10^{-29}+224^2\cdot10^{-29}+10^{-27}<2\cdot10^{-18}.
\]
Thus for $N_j$ enlarge the interval sum by $2\cdot10^{-18}$ in both directions for $j=0$ and by $2\cdot10^{-18}/65536$ otherwise.

All $4061$ lower endpoints are positive.
Multiply each enclosure by $k/(m_2D_0)$ using Lemmas~\ref{lem:reduction_1919}, \ref{lem:mass_1919} and~\ref{lem:normalization_1919}.
For the prices in Definition~\ref{def:prices_1919}, start at $u=\min(495,m-l)$ in each row $l$ and proceed down to zero.
At each step put $d:=\kappa_{l,u}$ and $H:=x_u^*/(d-r_{l,u})$.
If $u<495$ and $l\le m_{u+1}$, add $(1-x_u^*)/(d-p_{l,u+1})$ to $H$.
Set $p_{l,u}:=10^{-10}\lfloor10^{10}(d-1/H)\rfloor$.
This gives $p_l=p_{l,0}$ by Definition~\ref{def:prices_1919}.
The $1891496$ steps give $\sum_l10^{10}p_l=16991555747855$ and $\min_l10^{10}p_l=-2161274251495$.
Sum the intervals first with coefficient one and then with $p_j$, reversing endpoints for negative coefficients.
This gives the stated strict enclosures for $Q$ and $Q_p$.
\end{proof}
\subsection{The restriction of the support}

\begin{definition}\label{def:exception_1919}
For $y\in[0,T]^b$ put $Y(r):=\sum_{l:y_l<r}y_l$ and
$E:=\bigcup_{(r,h)\in\mathcal R}\{y:Y(r)<h\}$.
Using Definition~\ref{def:cuts_1919}, set $F:=F_0\ind_{R_k(1)}$.
Let $\E_*$ insert one independent coordinate of density $g/J$ into $y$ with law $\E_b$.
\end{definition}

\begin{definition}\label{def:tilted_1919}
For a full vector $t$ set $A_l(t):=\sum_v C_{v,l}Y_v(t)$ for $0\le l\le26$.
With $Y(r)$ evaluated on the remaining vector of Definition~\ref{def:exception_1919}, put
$B(r,h,z):=27\cdot2^{-50}e^{zh}\sum_{l=0}^{26}\E_*[e^{-zY(r)}A_l(t)^2]$.
\end{definition}

\begin{lemma}\label{lem:tilted_1919}
For $\mathcal A$ of Definition~\ref{def:cuts_1919} we have
\[
 \sum_{(r,h,z)\in\mathcal A} B(r,h,z)<1.35\cdot10^{-11}.
\]
\end{lemma}
\begin{proof}
Fix $(r,h,z)\in\mathcal A$.
For $\alpha=(v,w)\in\mathcal C$ put $P_\alpha:=\psi_v\psi_w$ and $c_\alpha:=\sum_{l=0}^{26}C_{v,l}C_{w,l}$.
Let $U_\alpha,V_\alpha$ denote the integrals of $P_\alpha(Z(t))$ against $e^{-zt\ind_{\{t<r\}}}f(t)\,\d t$ and $g(t)\,\d t/J$, respectively.
We have
\[
 B(r,h,z)=27e^{zh}\sum_{\alpha=(v,w)\in\mathcal C}
 \frac{\gamma_\alpha c_\alpha U_\alpha^bV_\alpha}{2^{50+s_v+s_w}} .
\]
This follows by expanding the squares in Definition~\ref{def:tilted_1919} and using independence of the $b$ remaining positions and the inserted position.

Expand $P_\alpha$ through degree $22$.
For $U_\alpha$ start with the moments at zero in Lemma~\ref{lem:moments_1919} and add the difference of the moments at $-z$ and zero on $[0,r]$.
For $V_\alpha$ use the same binomial expansion with $R_j$ in place of $U_j$ and prefactor $T(1+d_0)^p/(JbT)$ since the density contains just one factor $g$.
For upper limit $L=1$ or $r/T$ and exponent $v'=0$ or $-zT$, integration by parts replaces the endpoint term in the recurrence for $K_{j+1}(h')$ by $e^{v'L}(L+h')^{-j}$.
Both other recurrences follow from partial fractions without a boundary term.

For $h'\in\{a,d_0\}$ put $A:=h'/L$, $x:=-v'L$ and $u_j:=\int_0^1 y^j/(y+A)\,\d y$.
Use $v'=-zT$ only at $L=r/T$, so $0\le x<68$.
Taylor expansion after rescaling to $[0,1]$ gives $K_1(h')$ to within $10\cdot68^{768}/768!$ by summing $(-x)^ju_j/j!$ for $0\le j<768$, since $u_0=\log(1+1/A)<10$.
For $A\le2$ use $u_j=1/j-Au_{j-1}$ by division.
For $A>2$ invert this identity starting with $0\le u_{1792}\le1$.

Round endpoints outwards to multiples of $2^{-1520}$.
For logarithms reduce by powers of two to $1\le y\le2$ and take $512$ terms of the series for $2\operatorname{arctanh}((y-1)/(y+1))$.
The geometric tail is below $3/3^{1025}$.
For exponentials divide the absolute argument by $1024$, sum through degree $256$, take the $1024$th power and reciprocate for negative arguments.
The reduced argument is below $1/2$, giving Taylor error below $2/257!$.
For each $(r,h,z)\in\mathcal A$ sum the $496$ intervals at $b=1918$.
Adding over the eight triples gives endpoints between $1.3413\cdot10^{-11}$ and $1.3414\cdot10^{-11}$.
\end{proof}

\begin{lemma}\label{lem:edge_1919}
We have $\E_*[\ind_E D^2]<1.35\cdot10^{-11}$.
\end{lemma}
\begin{proof}
On each cell we have
\[
 D^2\le27\cdot2^{-50}\sum_{l=0}^{26} A_l^2
\]
by the same Cauchy--Schwarz inequality as in the proof of Lemma~\ref{lem:edge_loss}.
Indeed the $27$ factors $2^{-32}\lfloor 2^{32}\kappa_j T_l(x_j)+1/2\rfloor$ in Definition~\ref{def:height_values} are unchanged.
Off the cells $D=0$.
On $\{Y(r)<h\}$ the factor $e^{z(h-Y(r))}$ exceeds one for the corresponding $z$.
The union bound in Definition~\ref{def:exception_1919} therefore bounds the expectation by the sum of the eight terms of Lemma~\ref{lem:tilted_1919}.
\end{proof}

\begin{definition}\label{def:pieces_1919}
Put $G_j:=\{y\in[0,T]^b\setminus E:S(y)\in I_j\}$ for $0\le j<m$, and $G_m:=[0,T]^b\setminus\bigcup_{j<m}G_j$.
For $0\le j\le m$ set $Q_j^*:=\sum_i\int_{G_j}(M_iF)^2/I(F_0)$ using Definition~\ref{def:quotient_1919}.
\end{definition}

\begin{lemma}\label{lem:fibres_1919}
Off $E$ we have $M_iF=M_iF_0$ on $[0,T]^b$.
Each $\ind_{G_j}M_iF$ vanishes outside $R_b(t_j)$.
\end{lemma}
\begin{proof}
For $y\notin E$ and $S(y)\le t_j$, the sum over coordinates at least $r$ is $S(y)-Y(r)\le t_j-h$ for each pair in Definition~\ref{def:cuts_1919}.
This gives $y\in R_b(t_j)$ on the cube.
Inserting $u\in[0,T]$ with $S(y)+u\le1$ cannot decrease the sum below any threshold $r$.
The extended vector thus belongs to $R_k(1)$.
For all other $u\ge0$ the integrand $F_0$ vanishes.
Integration gives the first assertion and the support claim follows for $j<m$ by Definition~\ref{def:pieces_1919}.
For $j=m$ use $t_m=1$ and observe that deleting a coordinate decreases or preserves every sum defining $R_k(1)$.
\end{proof}

\begin{lemma}\label{lem:restricted_1919}
We have $I(F)>0$ and $\sum_{j=0}^m p_j Q_j^*>Q_p-4\cdot10^{-8}$.
\end{lemma}
\begin{proof}
Off $E$ the two weighted integrands agree by Lemma~\ref{lem:fibres_1919} since $M_iF_0$ vanishes for $S(y)>1$.
On $E$ the old multiplier is at most one and the new one exceeds $-250$ by Lemma~\ref{lem:prices_1919}.
Divide each marginal by $J\prod_l g(y_l)$ on the cube.
Cauchy--Schwarz in the inserted coordinate bounds the resulting square by the conditional expectation of $D^2$ given $y$ since the extra indicator in $F$ is at most one.
We have
\[
 Q_p-\sum_jp_j Q_j^*
 \le\frac{251kJ^2}{m_2D_0}\E_*[\ind_E D^2]
 <\frac{251\cdot1919\cdot0.0046^2\cdot1.35\cdot10^{-11}}{0.0039\cdot0.95}
 <4\cdot10^{-8},
\]
where the first step follows by integration with Definition~\ref{def:exception_1919} and cancellation of $m_2^b$ against $m_2^k$ in Lemma~\ref{lem:reduction_1919}, the second step follows from Lemmas~\ref{lem:mass_1919}, \ref{lem:normalization_1919} and~\ref{lem:edge_1919}, and the third step follows by multiplication.
Lemma~\ref{lem:quotients_1919} gives $Q_p>7$, so the retained sum is positive and some marginal has positive squared norm.
Cauchy--Schwarz over its fibres gives $\int(M_iF)^2\le T I(F)$, proving $I(F)>0$.
\end{proof}
\subsection{The weighted prime count}

\begin{definition}\label{def:extension_1919}
For the tuple $\mathcal H$ of Definition~\ref{def:admissible_1919}, let $\mathcal H^+$ be obtained by appending $a_k+r\prod_{p\le1941}p$ for $1\le r\le m^+$ in order, with the product over primes.
\end{definition}

\begin{lemma}\label{lem:extension_1919}
The tuple $\mathcal H^+$ is admissible.
For any admissible classes for $\mathcal H^+$, every test for $\mathcal H^+,i$ with $i\le k$ is a test for $\mathcal H,i$ at the same level.
\end{lemma}
\begin{proof}
By Definition~\ref{def:extension_1919} the $m^+$ added entries all agree with $a_k$ modulo every prime at most $1941$.
Thus $\mathcal H^+$ has $k+m^+=1941$ entries and misses every class missed by $\mathcal H$ at these primes.
For larger primes the number of classes exceeds the number of entries.
Thus $\mathcal H^+$ is admissible.
Choose $\nu_X$ by combining the negatives of missing classes at primes dividing $W_X$ by the Chinese remainder theorem.
Any such choice is admissible for both tuples by Definition~\ref{def:scale_1919}.

In Definition~\ref{def:moduli_1919} the classes at primes dividing $W_X$ are unchanged.
At every other prime deleting the last $m^+$ entries can only remove differences $a_i-a_j$.
The moduli do not depend on this deletion.
Thus each maximum in Definition~\ref{def:test_1919} can only decrease, and the support and mass are unchanged.
\end{proof}

\begin{definition}\label{def:pairing_1919}
Fix common classes as in Lemma~\ref{lem:extension_1919}.
For $1\le i\le k$, a real sequence $h$ and functions $H,K$ of $b$ variables as in Definition~\ref{def:selberg_1919}, put
$[H,K]_{i,h}:=D_X^{-1}\sum_{n\in\mathcal N_X}h(n+a_i)A_{i,H}(n)A_{i,K}(n)$.
\end{definition}

\begin{lemma}\label{lem:moment_1919}
Let $(h,s)$ be a test in Lemma~\ref{lem:tests_1919} for $\mathcal H^+,i$ with $i\le k$.
For $H\in\mathcal T_b(t_l)$ and $K\in\mathcal T_b(t_p)$ with $v(t_l)+v(t_p)<s$ we have $[H,K]_{i,h}=\mu_h\int HK+o(1)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:extension_1919} to $h$.
Expand Definition~\ref{def:pairing_1919} and put $q:=W_X\prod_{j\ne i}[d_j,e_j]$ for the two divisor vectors.
The M\"obius factors require squarefree divisors.
A nonempty intersection gives a compatible pair in Definition~\ref{def:divisor_congruences} for $\mathcal A=\mathcal H$.
By Lemma~\ref{lem:divisor_assignments} and its proof, the least common multiples are pairwise coprime and coprime to $W_X$, and $n+a_i$ lies in one class in $\mathcal H_i(q)$.
Lemma~\ref{lem:padding_1919} gives $q\in\mathcal Q^\natural(s)$.
Since $r=k$ in Lemma~\ref{lem:divisor_assignments}, each prime of $q/W_X$ has at most $3b$ assignments.
The primitives are bounded, so the sum of absolute coefficients at $q$ is $O(\tau(q)^C)$ for some fixed $C$.
By Definition~\ref{def:test_1919} the discrepancy before division by $D_X$ is $O(X(\log X)^{-k-2})=o(D_X)$.

In the mean of Definition~\ref{def:distribution_1919}, removing coprimality costs $O(X^{1-0.0598}\log X)$ in the numerator for each $q$.
Indeed, only multiples of the $O(\log X)$ prime divisors of $q$ above $X^{0.0598}$ can contribute, and $h$ is bounded.
Since $q\le X$ for large $X$, the total cost after division by $\varphi(q)$ is $o(D_X)$.
Indeed, $\varphi(q)^{-1}\le\tau(q)/q$ and summing Lemma~\ref{lem:padding_1919} over dyadic intervals gives $\sum_{q\le X}\tau(q)^C/\varphi(q)\ll_C(\log X)^{O_C(1)}$.
We have
\[
 [H,K]_{i,h}
 =\frac{X\xi_X^{-b}}{D_X\varphi(W_X)\log X}(\mu_h\int HK+o(1))
 =\mu_h\int HK+o(1),
\]
where the first step follows from the mass formula and Lemma~\ref{lem:selberg_1919} applied to the remaining totient denominators and the second step follows from $b=k-1$ and Definition~\ref{def:scale_1919}.
\end{proof}

\begin{definition}\label{def:scaled_1919}
Put $V(x):=F(x/\lambda_{\rm s})$, $H_{i,j}(x):=M_iV(x)\ind_{G_j}(x/\lambda_{\rm s})$ and $y_{i,j}:=\int H_{i,j}^2$ using Definitions~\ref{def:exception_1919} and~\ref{def:pieces_1919}.
An approximation consists of $U\in\mathcal T_k(1)$ and $B_{i,j}\in\mathcal T_b(t_j)$ with $\sum_j B_{i,j}=M_iU$ for all $i$.
\end{definition}

\begin{lemma}\label{lem:approximation_1919}
There are approximations with $U\to V$ and $B_{i,j}\to H_{i,j}$ in $L^2$.
Along any such sequence, eventually $w_U:=A_U^2\in\mathcal W(\mathcal H)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:fibres_1919}, $H_{i,j}$ vanishes off $\lambda_{\rm s} R_b(t_j)$.
Also $V$ vanishes off $\lambda_{\rm s} R_k(1)$.
Apply Lemma~\ref{lem:allowed_approximation} to $V$ at $t=1$ and to each $H_{i,j}$ at $t=t_j$ for $j<m$.
This gives $U$ and $B_{i,j}$ with arbitrarily small $L^2$ errors and support in the respective cubes of side $\lambda_{\rm s}T$.

Projection preserves the inequalities of Definition~\ref{def:cuts_1919} and $R_b(t_j)\subseteq R_b(1)$.
Thus $B_{i,m}:=M_iU-\sum_{j<m}B_{i,j}$ lies in $\mathcal T_b(1)$.
Since $\sum_j H_{i,j}=M_iV$, Cauchy--Schwarz on fibres gives convergence for the last term by $\|M_i(U-V)\|_2\le(\lambda_{\rm s} T)^{1/2}\|U-V\|_2$ for these approximations.

For any approximations in Definition~\ref{def:scaled_1919}, each pair of boxes for $U$ has total side length at most $2(\lambda_{\rm s}+k10^{-12})<1$.
For fixed $U$, Lemma~\ref{lem:selberg_1919} gives $\sum_{n\in\mathcal N_X}A_U(n)^2=D_X(I(U)+o(1))$.
Since $I(U)\to I(V)=\lambda_{\rm s}^k I(F)>0$ by Lemma~\ref{lem:restricted_1919}, the families eventually belong to Definition~\ref{def:weights_1919}.
\end{proof}

\begin{definition}\label{def:matrix_1919}
For an approximation of Definition~\ref{def:scaled_1919}, set $R_i(h)_{lp}:=[B_{i,l},B_{i,p}]_{i,h}$.
Write $\pi_i$ for the prime indicator on $[X+a_i,2X+a_i)$.
Take limits first as $X\to\infty$ for fixed approximations, then along the sequence in Lemma~\ref{lem:approximation_1919}.
\end{definition}

\begin{lemma}\label{lem:limits_1919}
There are successive subsequences on which all $R_i(\pi_i)$ have iterated limits $R_i$ and
$I(V)\liminf_{U\to V}P(w_U)=\sum_i\mathbf e^\top R_i\mathbf e$.
\end{lemma}
\begin{proof}
For each fixed approximation take a sequence of $X$ realizing the lower limit of Definition~\ref{def:score_1919}.
By Lemma~\ref{lem:tests_1919}(b) at $u=0$, $0\le\pi_i\le g^+$ and the level for $g^+$ exceeds $2v(t_m)$.
Thus Lemma~\ref{lem:moment_1919} bounds the diagonal entries of $R_i(\pi_i)$ by $\mu_{g^+}\int B_{i,l}^2+o(1)$.
Cauchy--Schwarz bounds the other entries since the matrices are positive semidefinite.
Pass to a further subsequence on which all of them converge.
Their limits remain bounded as $U\to V$ by convergence of the $B_{i,l}$.
Take approximations realizing the lower limit of $P(w_U)$ along the given sequence, and pass to a further subsequence obtaining all $R_i$.

When $n+a_i$ is prime only the divisor one in position $i$ can occur, since $\lambda_{\rm s} T+10^{-12}<1$.
Setting that logarithmic coordinate to zero in the primitive gives the primitive of $M_iU$.
Consequently $A_U=\sum_l A_{i,B_{i,l}}$ on this event.
The numerator in Definition~\ref{def:score_1919} divided by $D_X$ is therefore $\sum_i\mathbf e^\top R_i(\pi_i)\mathbf e$ by Definition~\ref{def:matrix_1919}.
The corresponding denominator tends to $I(U)$ by the proof of Lemma~\ref{lem:approximation_1919}, then to $I(V)$.
Taking the two limits proves the identity.
\end{proof}

\begin{lemma}\label{lem:rows_1919}
Each $R_i$ of Lemma~\ref{lem:limits_1919} satisfies both quadratic form bounds in Lemma~\ref{lem:prices_1919} with $y_l:=y_{i,l}$.
\end{lemma}
\begin{proof}
Fix $i,u$ and restrict every matrix to $E_u$ of Definition~\ref{def:bands_1919}.
For the tests in Definition~\ref{def:tests_1919}, we first identify the rows determined by the level.
When a test has level above $v(t_l)+v(t_{m_u})$, Lemma~\ref{lem:moment_1919} determines every entry in row $l$ because $v$ is increasing.
By Definition~\ref{def:scaled_1919} and disjointness of the $G_j$, the iterated limit of this row is zero off the diagonal and $\mu_h y_{i,l}$ on the diagonal for test $h$.

Let $A$ be a positive semidefinite matrix on $E_u$ whose rows $q\in J$ tend in the two limits to zero off the diagonal and to $a_q$ on the diagonal.
For $z\in E_u$ let $z'$ agree with $z$ on $J$ and vanish elsewhere.
By Lemma~\ref{lem:prescribed_rows},
\[
 z^\top A z\ge 2(z')^\top A z-(z')^\top A z'.
\]
The right side tends to $\sum_{q\in J}a_q z_q^2$ since it uses only prescribed rows.
This applies also to a positive semidefinite difference with rows prescribed in both terms, without taking limits of the complementary blocks.

By Lemma~\ref{lem:tests_1919}(a), $R_i(\pi_i)$ dominates $R_i(f_0)$ as quadratic forms.
For $z\in E_u$, this follows by summing the nonnegative terms $(\pi_i-f_0)(n+a_i)(\sum_l z_l A_{i,B_{i,l}}(n))^2/D_X$ in Definition~\ref{def:pairing_1919}. Write $R_i(f_0)$ as $R_i(f_{m_u})$ plus the sum of $R_i(f_l-f_{l+1})$ for $0\le l<m_u$.
The first matrix has all rows prescribed.
Each difference is positive semidefinite by the same square calculation with $f_l-f_{l+1}$.
For $q\le l$ both levels exceed $v(t_q)+v(t_{m_u})$ because $t_q\le t_l<t_{l+1}$.
Thus every such row is prescribed in both terms, with diagonal limit $(\mu_{f_l}-\mu_{f_{l+1}})y_{i,q}$ for the difference.
Retaining those rows gives coefficient
$\mu_{f_{m_u}}+\sum_{l=q}^{m_u-1}(\mu_{f_l}-\mu_{f_{l+1}})=\mu_{f_q}\ge r_{q,u}$ on $y_{i,q}z_q^2$ by telescoping.
This proves the lower bound.

By Lemma~\ref{lem:tests_1919}(b), $R_i(\pi_i)$ is bounded above by $R_i(g^+)-\sum_jR_i(g_j)$.
The first matrix has all rows prescribed.
Each subtracted matrix is positive semidefinite since $g_j\ge0$, with row $q$ prescribed whenever $j\ge h(q,u)$.
The lower estimate for such a matrix enters with a minus sign, so it gives an upper estimate for the prime form.
Keeping these rows in the subtracted terms gives coefficient at most
$\mu_{g^+}-\sum_{j=\max(1705,h(q,u))}^{d(u)}\mu_{g_j}\le\kappa_{q,u}$ on $y_{i,q}z_q^2$.
This proves the upper bound.
\end{proof}

\section{A shorter interval}
Unless otherwise stated we take $k:=1941$ and use the notation of Section~\ref{sec:trial}.
We retain the trial function on $\mathcal P_0$ in Definition~\ref{def:edge_pairs}.
We now improve the lower bound for the prime count.

\subsection{The prime count for the same trial function}

\begin{definition}\label{def:improved_price}
Write $p'_l$ for the price $p_l$ of Definition~\ref{def:prices_1919}.
Use $Q_l$ and $Q_l^*$ from Section~\ref{sec:trial}.
\end{definition}

\begin{lemma}\label{lem:new_quotient}
We have
\[
 \sum_{l=0}^{4060}p'_l Q_l\in (7.37124538553,7.37124538554),\qquad
 \sum_{l=0}^{4060}p'_l Q_l^*>\sum_{l=0}^{4060}p'_l Q_l-5\cdot10^{-8}.
\]
\end{lemma}
\begin{proof}
For the first bound take the intervals for $Q_l$ in the proof of Lemma~\ref{lem:numerators} before multiplication by $p_l$.
Compute $10^{10}p'_l$ by Definition~\ref{def:prices_1919}.
The sum of these integers is $16991555747855$ and their minimum is $-2161274251495$.
Multiply the two endpoints for $Q_l$ by this integer for each $l$, interchanging the products when $p'_l<0$.
Adding the resulting lower and upper endpoints separately and dividing by $10^{10}$ gives the first bound.
The second follows by the proof of Lemma~\ref{lem:restricted} since $-250<p'_l\le1$ by Lemma~\ref{lem:prices_1919}.
\end{proof}

\begin{lemma}\label{lem:new_score_limit}
For an admissible $1941$-tuple use the approximations of Lemma~\ref{lem:approximation} with $\lambda_{\rm s}$ in place of $\lambda$ in Definitions~\ref{def:boxes} and~\ref{def:pieces}.
Write $V_{\rm s}(x):=F(x/\lambda_{\rm s})$.
Then $w_U\in\mathcal W(\mathcal H)$ for all sufficiently close approximations and
\[
 \liminf_{U\to V_{\rm s}}P(w_U)\ge\lambda_{\rm s}\frac{I(F_0)}{I(F)}\sum_{l=0}^{4060}p'_l Q_l^* .
\]
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:approximation} applies with boxes of mesh less than $\eta$ in $[0,\lambda_{\rm s}T]^n$.
Lemma~\ref{lem:selberg_mass} applies termwise to the square since $2(\lambda_{\rm s}+k\eta)<1$.
Thus the total weight divided by $D_X$ tends to $\|U\|_2^2$ for fixed $U$, and $\|V_{\rm s}\|_2^2=\lambda_{\rm s}^k I(F)>0$ by Lemma~\ref{lem:restricted}.

Use the tests of Lemma~\ref{lem:tests_1919} on the tuple itself.
The proof of Lemma~\ref{lem:padding_1919} now uses the $1940$ coordinates remaining after one omission, with no additional coordinates.
For every pair of boxes whose two padded lengths have sum below the test level, its modulus lies in the required family.
In particular for the lower test at $w=1625$ and $l+p-m\le1625$, the lists before padding give
\[
 \log_X q\le\lambda_{\rm s}(1+(61476+1625)/65536)+2k\eta+o(1)<0.53275115,
\]
where the first step follows from the box bounds and Lemma~\ref{lem:scale_growth}, and the second follows by substitution.
Consequently the proof of Lemma~\ref{lem:signed_moment} gives the mixed moment for every such test with the corresponding mass.
The coefficient bound there and the estimate for removing coprimality use the same lower bound $X^{0.0598}$ on prime factors of the support.

Take the matrices $R_{i,X}$ of the proof of Lemma~\ref{lem:score_limit} with these approximations.
At $u=0$ the majorant in Lemma~\ref{lem:tests_1919}(b) prescribes all entries of its matrix and bounds the diagonal entries of $R_{i,X}$.
Cauchy--Schwarz bounds the remaining entries.
The limiting argument of Lemma~\ref{lem:limits_1919} therefore gives limiting matrices $R_i$ with
\[
 \|V_{\rm s}\|_2^2\liminf_{U\to V_{\rm s}}P(w_U)=\sum_i\mathbf e^\top R_i\mathbf e .
\]
Here the identity on primes uses $\lambda_{\rm s}T+\eta<1$.

For $l\le m_u$ the lower test $f_l$ prescribes rows $0,\ldots,l$ on $E_u$.
The upper test $g^+$ prescribes every row and $g_j$ prescribes row $l$ when $j\ge h(l,u)$.
Each prescribed row has limiting entries zero off the diagonal and the mass times the squared norm of the corresponding marginal piece on the diagonal, since the pieces have disjoint supports.
Thus the proof of Lemma~\ref{lem:rows_1919} applies to these matrices, retaining the prescribed rows of the lower differences and the subtracted upper tests.
Write $H^{\rm s}_{i,l}$ for the pieces at the new scale.
Then
\[
 \sum_i\mathbf e^\top R_i\mathbf e
 \ge\sum_{i,l}p'_l\|H^{\rm s}_{i,l}\|_2^2
 =\lambda_{\rm s}^{k+1} I(F_0)\sum_l p'_l Q_l^* ,
\]
where the first step follows from Lemma~\ref{lem:prices_1919}, and the second from $M_iV_{\rm s}(x)=\lambda_{\rm s} M_i F(x/\lambda_{\rm s})$ and the change of variables in the $k-1$ remaining coordinates.
Division by $\|V_{\rm s}\|_2^2$ proves the assertion.
\end{proof}

\subsection{Differences supported on three primes}

From here through Lemma~\ref{lem:coupled_score} let $k\in\{1919,1941\}$ and fix an admissible $k$-tuple $\mathcal H$.
For $k=1919$ take $\mathcal H^+$ and the common classes of Lemma~\ref{lem:extension_1919}.
For $k=1941$ put $\mathcal H^+:=\mathcal H$ and take any admissible classes.
All tests are formed on $\mathcal H^+$ at positions $1\le i\le k$.
The prices $p'_l$ of Definition~\ref{def:improved_price} are the same for both values of $k$.
In a difference of two successive lower tests we shall keep part of the square on the rows not yet prescribed.
A second upper test will bound the sum of these parts on a different vector.

\begin{definition}\label{def:selected_differences}
Put $\mathcal I:=\{1625,\ldots,4059\}$.
For $1626\le w\le2108$ write $\bar a_w,\bar s_w,\bar A_w,\bar H_w$ for $a,s,A,H$ in Definition~\ref{def:wide_strip} at $n=w$ and put $q(w):=\bar a_w-\bar s_w$.
Continue $\bar A_w$ by the same definition through $w=4060$.
For $1626\le w\le2107$ put
\[
 V(w):=\begin{cases}
 q(w)&2\bar H_w\ge1-\bar a_w,\\
 \min(q(w),\max(\bar a_w-\bar H_{w+1}/2,2\bar H_w-2\bar s_w))
    &2\bar H_w<1-\bar a_w.
 \end{cases}
\]
Use coordinates $x,v$ with $z:=1-x-v$ and $0<x<v<z$.
Write $\mathcal J_w^{\rm s}$ for the region counted by $J_w/2$ in Definition~\ref{def:split_strip}, empty for $w>1643$.

For $w=1625$ take the region
\[
 x>\bar H_{1626},\qquad v>q(1626),\qquad z<\bar A_{1626}
\]
and remove $\mathcal J_{1626}^{\rm s}$, obtaining $\mathcal V_{1625}$.
For $1626\le w\le2107$ let $\mathcal V_w$ be the union of
\[
\begin{aligned}
 &\bar H_{w+1}<x<\bar H_w,\qquad v>V(w),\qquad z<\bar A_w,\\
 &x>\bar H_{w+1},\qquad \bar A_w<z<\bar A_{w+1}
\end{aligned}
\]
and $\mathcal J_w^{\rm s}\setminus\mathcal J_{w+1}^{\rm s}$.
For $2108\le w\le4059$ put
\[
 \mathcal V_w:=\{(x,v):0.265<x<v<z,\quad \bar A_w<z<\bar A_{w+1}\}.
\]

Fix $1\le i\le k$.
For $w\in\mathcal I$ let $U_{i,w}$ be twice the indicator of squarefree integers in $I_{a_i}^*$ with exactly three prime factors and increasing lengths $x,v,z$ in $\mathcal V_w$.
For $w\le2107$ divide $\mathcal V_w$ at $z=q/200$ for $q=67,\ldots,87$.
Use the whole region for $w\ge2108$.
For each part $T$ of positive area put
\[
 (C_T,M_T,N_T):=\int_T(1,x,v)\,\d x\,\d v,\qquad
 b_w^{\rm p}:=\sum_T [\frac{2C_T^4}{M_TN_T(C_T-M_T-N_T)}]_{12},
\]
taking an empty sum to be zero.
\end{definition}

\begin{lemma}\label{lem:selected_sign}
For $w\in\mathcal I$ and every available $c$ at $w+1$ we have
\[
 0\le U_{i,w}\le F^-_{i,w}(c)-F^-_{i,w+1}(c),\qquad
 \sum_{r\in\mathcal I}U_{i,r}\le2 .
\]
Every list counted by some $U_{i,w}$ has $0.2649<x<v<z<0.46974$.
\end{lemma}
\begin{proof}
For $1626\le w\le2107$ put $j:=\iota(w)$.
Direct substitution in Definitions~\ref{def:price_index}, \ref{def:fine_strip} and~\ref{def:wide_strip} gives
\[
\begin{aligned}
 &1826\le j\le2308,\qquad \iota(2108)=2309,\\
 &\bar H_w>\bar H_{w+1}>\max(0.2649,b_j,\xi_j^*),\qquad
 \bar A_w<\bar A_{w+1},\\
 &0.2852450<\bar H_{1626}<0.2852452,\qquad
 0.2649996<\bar H_{2108}<0.265,\qquad \bar A_{2108}=0.4374053 .
\end{aligned}
\]
The regions $\mathcal J_w^{\rm s}$ decrease by Lemma~\ref{lem:split_strip} and its proof.
Their points satisfy $x>0.2853>\bar H_w$, $v>q(w)$ and $z<\bar A_w$.
In particular the removal at $1625$ is from the stated region, and the three parts of each subsequent $\mathcal V_w$ are disjoint.

For $1626\le w\le2108$ first take $x>\bar H_w$ and $z<\bar A_w$.
All singletons are low and all pairs high at $j=\iota(w)$.
The alternating sum is $-2$ and every pair correction vanishes since $x>b_j$.
As in Lemma~\ref{lem:wide_strip}, $x>\xi_j^*$ excludes $L_j,U_j,\mathcal M_j$, and $x>0.225$ excludes $\mathcal H'$.
The additions of Definitions~\ref{def:further_three} and~\ref{def:first_split} require $x<B_j^*<\bar H_w$.
There is no addition of Definition~\ref{def:wide_strip} and the list survives removal.
Thus the value is $-2+J_w$.

At $w=1625$ the old value is zero by Lemma~\ref{lem:seven_values}.
For the first part of $\mathcal V_w$ with $1626\le w\le2107$, if $v<q(w)$, then
\[
 2x<1-\bar a_w,\qquad
 v>\max(\bar a_w-x/2,2x-2\bar s_w)
\]
by the definition of $V(w)$.
For either range of $v$ the value at $w$ is zero.
Indeed $x>\max(b_j,\xi_j^*)$ and the polygon of Definition~\ref{def:further_three} applies for $x<B_j^*$, while the extension of Definition~\ref{def:wide_strip} applies for $x>B_j^*$.
The second part has value zero at $w$ by nonretention or removal.
Here $z<0.438<1-\bar a_w$, so $z$ cannot be high.
In both parts $x>\bar H_{w+1}$, $z<\bar A_{w+1}$ and $J_{w+1}=0$.
For the last part use the formula $-2+J_w$ at both indices.
This proves the first inequality, using Lemma~\ref{lem:new_strip} outside the indicated sets.
Equalities at nonconstant rational cuts in the lengths are excluded by unique factorization.

For $2108\le n\le4060$ and $j:=\iota(n)$, substitution in Definitions~\ref{def:late}, \ref{def:end_signed}, \ref{def:three_extra} and~\ref{def:wide_strip} gives
\[
 2309\le j\le4071,\qquad b_j<0.258,\qquad
 \xi_j^*<0.263,\qquad s_j<0.125,\qquad \bar A_{4060}=0.4697392.
\]
Suppose $x>0.265$ and $z<\bar A_n$.
All three singletons are low and the pairs high at $j$.
The value is $-2$ by the same exclusions as before.
Indeed the pair corrections vanish, and there is no active triple or term from $\mathcal M_j$ or $\mathcal H'$.
For $j\le2412$ the upper endpoint $H$ of Definition~\ref{def:wide_strip} is at most $\bar H_{2108}<0.265$ by monotonicity, and $B_j^*<H$.
For $j>2412$ the region $\mathcal R_j$ and the remaining additions on three positions require $x\le\xi_{2412}^*<0.263$.
At the extra indices the altered pair terms still vanish and there are no low pairs.
The other counts require either a low pair or at least four positions, as in Lemma~\ref{lem:wide_strip}.
No low sum exceeds $\bar A_n$.
Thus on $\mathcal V_w$ with $w\ge2108$ the value at $w+1$ is $-2$.
At $w$ it is zero by nonretention or removal since $\bar A_w<z<1-\alpha_{\iota(w)}$.
This proves the difference bound on the remaining regions.

The length bounds follow from the endpoints above.
For the sum through $2107$ take $c=0$ and telescope the differences.
On the support of these terms the initial value is zero and the value at $2108$ is $-2$ since $x>\bar H_{2108}$ and $z<\bar A_{2108}$.
The remaining regions have $z>\bar A_{2108}$ and are pairwise disjoint since $\bar A_w$ is nondecreasing by Lemma~\ref{lem:wide_strip}.
\end{proof}

\begin{lemma}\label{lem:selected_level}
For $w\in\mathcal I$, $U_{i,w}$ is a test of Definition~\ref{def:test_1919} at level $d_w^-$ and its mass is at least $b_w^{\rm p}$.
We have
\[
 \sum_{r=1625}^{2107}b_r^{\rm p}=0.173386055522,\qquad
 \sum_{r\in\mathcal I} b_r^{\rm p}=0.188969446681 .
\]
\end{lemma}
\begin{proof}
Boundedness and the assertion about prime factors follow from Lemma~\ref{lem:selected_sign}.
For the distribution we use the separation in Lemmas~\ref{lem:later} and~\ref{lem:twelve_levels}.
All additional comparisons are rational linear cuts in block lengths and the total.
Discard the same boundary strips, prime powers and repetitions by Lemma~\ref{lem:exceptional}.
For each $w$ the required residue classes are those of Definition~\ref{def:shifted_lists} and we use at most $1941$ choices at a prime.

For $2108\le w\le4059$ take the prime of length $z$ against the complementary product as in Lemma~\ref{lem:seven}.
With $t:=d_w^-+0.0000002$ the smaller exponent is $z+o(1)$, where
\[
 a(t)-0.00031394\le\bar A_w<z<0.46974
\]
by Lemma~\ref{lem:wide_strip}.
Thus Lemma~\ref{lem:gain} applies on $\mathcal Q_0^*(d_w^-)$.

Now let $1626\le w\le2107$ and put $j:=\iota(w)$, $a:=\bar a_w$, $s:=\bar s_w$, $A:=\bar A_w$, $t:=d_w^-+0.0000002$.
We use $\mathcal Q_0^*(d_w^-)$.
The terms with $J_w,J_{w+1}$ have the required estimate by Lemma~\ref{lem:split_strip} and its proof since $d^-_{w+1}\ge d^-_w$.
For $\bar A_w<z<\bar A_{w+1}$ use the prime of length $z$ against the complementary product as in Lemma~\ref{lem:seven}.
Indeed $A\ge a(t)-0.00031394$ by Lemma~\ref{lem:wide_strip} and $z<0.438$, so Lemma~\ref{lem:gain} applies.

For the remaining region use the three blocks of Lemma~\ref{lem:further_three} with limits $\bar H_{w+1}<x<\bar H_w$ and the additional cuts $v>V(w)$, $z<A$.
The comparisons
\[
 \bar H_{w+1}>\xi_j^*>\max((4a-1)/3,a-2s,a-\beta_j),\quad
 \bar H_w<3s,\quad a/2<\beta_j
\]
follow from Lemma~\ref{lem:selected_sign} and the proofs of Lemmas~\ref{lem:further_three} and~\ref{lem:wide_strip}.
In particular $z>(1-x)/2>\max(a-s,2(a-x))$.
For $v>a-s$ the third block is a singleton.
For $v<a-s$ the bounds on $v$ and $2x$ in the proof of Lemma~\ref{lem:selected_sign} give the second polygon of the partition argument in Lemma~\ref{lem:further_three}.
Thus the two counts with a split first or second block and, in the second polygon, the count with a distinguished position $p$ of the third block satisfying $v+p<a$, give precisely the subtractions in that proof.

For the first two subtractions set aside a prime of length at most $a/2$, leaving a low product.
For the full count and the subtraction with $p$ use three rough factors.
Each pair of these blocks is high, also after deletion of $p$ since $x+p<v+p<a$.
With first crossing at $A$ the proof of Lemma~\ref{lem:wide_strip} applies without changing the exponents.
In detail a crossing gives Lemma~\ref{lem:gain}, and in the one rough factor case without a crossing the free exponent is at least $1-A-\beta_j-o(1)>2t-0.7499994$.
For the three rough factors outside the crossings, every smooth pair has exponent at least $1-A-o(1)$.
Writing $r$ for the exponent outside the three smooth factors, we obtain
\[
 1-2A+r\le x+o(1)<1-2A+w_*(t),
\]
where the first step follows by adding the two pair bounds involving the first block and subtracting the sum of the smooth exponents, and the second follows from $x<\bar H_w$ and the fixed margin in Definition~\ref{def:wide_strip}.
Lemmas~\ref{lem:late_smooth} and~\ref{lem:three} now give the two estimates.

At $w=1625$ we have $d^-_{1625}=b_{1637}^\circ+10^{-8}$.
Use $\mathcal Q^\natural(d^-_{1625})$, including the bound $q\le X^{0.53275115}$.
The term $J_{1626}$ is covered by its estimate at the larger level $d^-_{1626}$.
In the remaining count use the retention cutoffs $a:=\alpha_{1822}=0.4296602$, $s:=s_{1822}=0.1406796$.
We have
\[
 q(1626)=0.2891786>a-s,\qquad
 \bar A_{1626}=0.4294212<a,\qquad
 \bar H_{1626}>(4a-1)/3 .
\]
The union of the first block with either of the others is minimal high since both $v,z$ exceed $a-s$.
Also $z>(1-x)/2>2(a-x)$, so the third block is a singleton by the first polygon argument of Lemma~\ref{lem:further_three}.
Subtract the partitions with the first block split and those with a singleton first block and the second split.
In either case deleting the smallest prime of the split block leaves a low product, and the prime deleted has length below $0.215$.

Set $t:=d^-_{1625}+0.0000002$ and $\tau:=0.42940211$ as in Lemma~\ref{lem:new_strip}.
The removal of balanced subsets at $1822$ and the crossings at $\tau$ use Lemma~\ref{lem:early_window}, since $\tau>a(t)-0.0003152$ and $\tau+s<1-\tau$.
Without a crossing the two subtractions give Lemma~\ref{lem:one_group} since $1-\tau-0.215>2t-0.74997$.
For the full count restore the small parts of a pair of blocks to the first crossing when necessary.
Otherwise each smooth pair has exponent at least $1-\tau-o(1)$.
Adding the three bounds gives
\[
 r\le(3\tau-1)/2+o(1)<0.14410331
\]
for the exponent outside the three smooth factors.
Lemma~\ref{lem:early_cubic} at this restricted level applies exactly as in Lemma~\ref{lem:new_strip}.

For the mass use Lemma~\ref{lem:mass_law}.
By convexity of $2/(xvz)$ the integral on each part $T$ is at least its area times the value at its centroid $(M_T/C_T,N_T/C_T)$.
To compute the three integrals start with the triangle of vertices $(0,0),(1/3,1/3),(0,1/2)$.
Clip by the indicated linear inequalities.
For $\mathcal J_w^{\rm s}$ first merge overlapping intervals in Definition~\ref{def:split_strip}, then add the contributions for $x$ and $v$ in their union and subtract the intersections.
Add or subtract the regions as in Definition~\ref{def:selected_differences}.
For consecutive vertices $(x,v),(y,u)$ in positive orientation the contribution to $(C_T,M_T,N_T)$ is
\[
 \frac{xu-vy}{2}(1,(x+y)/3,(v+u)/3)
\]
by the signed triangle with third vertex at the origin.
Apply the cuts in $z$ to every summand of the area and first moments before forming the centroid.
Rational summation gives $10^{12}b^{\rm p}_{1625}=51906217845$ and both stated sums.
The eighteen indices with $\bar A_w=\bar A_{w+1}$ contribute zero.
\end{proof}

\subsection{A second upper test}

\begin{definition}\label{def:second_upper}
Take $d:=4071$ and use the cutoffs of Definition~\ref{def:end_signed},
\[
 a:=\alpha_d=0.4700578,\qquad s:=s_d=0.0598844,\qquad
 \beta:=\beta_d=0.1945508.
\]
On a retained squarefree list in $I_{a_i}^*$ let $\mathcal T$ be the set of positions of length below $0.2649$.
For a minimal high set $S\subseteq\mathcal T$ write $b(S):=\#\{j\in S:u_j<\beta\}$.
On triples of lengths $x<y<z$ with $b(S)>0$, delete the largest position of length below $\beta$.
Let $q(S)$ count the positions outside $S$ forming a low triple with the two remaining positions, as in Definition~\ref{def:affine_upper}.
Put
\[
 r(S):=\ind_{\{z>0.239\}}+2\ind_{\{y+z>a-s\}},\qquad
 k(S):=10^{-5}c_{r(S),b(S)}\cdot(1,x,y,z,q(S)).
\]
For $0\le r\le3$ and $1\le b\le3$ use Definition~\ref{def:seed} to set
\[
 c_{r,b}:=(\mathsf S_{20}(3100+100(3r+b-1)+20h))_{h=0}^4 .
\]
For a minimal high set $S\subseteq\mathcal T$ with four lengths $x<y<z<w$ put
\[
 r(S):=\ind_{\{w>0.239\}},\qquad
 k(S):=10^{-5}e_{r(S),b(S)}\cdot(1,x,y,z,w),
\]
where $e_{r,0}:=0$ and for $0\le r\le1$ and $1\le b\le4$ we put
\[
 e_{r,b}:=(\mathsf S_{22}(4300+110(4r+b-1)+22h))_{h=0}^4 .
\]
For all other minimal high sets put $k(S):=0$.
Define
\[
 G_i^\#:=\sum_{\substack{S\subseteq\mathcal T\\ S\ {\rm low}}}(-1)^{|S|}
 +\sum_{\substack{S\subseteq\mathcal T\\S\ {\rm minimal\ high}}}
 (\ind_{\{ |S|\ge4,\ |S|\ {\rm even}\}}+k(S)).
\]
Off the retained squarefree lists put $G_i^\#:=0$.

For $1825\le j\le d$ let $P_{i,j}^\#$ be the indicator of squarefree integers in $I_{a_i}^*$ with exactly two prime factors, the smaller of length in $[z_{d,j},z_{d,j+1})$ in Definition~\ref{def:finer_upper}.
\end{definition}

\begin{lemma}\label{lem:second_upper_level}
In Definition~\ref{def:test_1919}, $G_i^\#$ and $P_{i,j}^\#$ are tests at levels $D_{d,d}$ and $D_{d,j}$, respectively, in the notation of Lemma~\ref{lem:upper_levels}.
For $1825\le r\le d$ we have
\[
 \sum_{j=r}^d\mu_{P_{i,j}^\#}\ge4(a-\tau_r).
\]
\end{lemma}
\begin{proof}
Boundedness and the condition on prime factors follow from retention and $s>0.0598$ for $G_i^\#$, and from $z_{d,1825}>0.429$ for the two-prime tests.
All masses exist by Lemma~\ref{lem:mass_law} and the step function argument of Lemma~\ref{lem:majorant}, using the prime mass for one position.
The two-prime estimate follows from the slice argument in Lemma~\ref{lem:upper_levels} with coefficient one.
Indeed $z_{d,j}=\alpha_j-0.0001917=\alpha'_j-0.0000009$ on this range and the upper endpoint of every slice is at most $a<1/2$.
The mass of their union starting at $r$ is the integral of $1/(x(1-x))$ from $\tau_r$ to $a$, proving the bound.

For $G_i^\#$ put
\[
 t:=\theta'_d+0.000052=0.5428427,\qquad
 A:=a(t)-0.0003139=0.4697611
\]
with $a(t)$ from Definition~\ref{def:smallmod}.
The term at a low set has a low marked product.
At a minimal high set of size at least four put aside its smallest position.
Its length is below $\beta$ since every triple there is low and $3\beta>a$.
For a contributing triple put aside the largest position below $\beta$.
In the part with $q(S)$ mark also the counted position.
In either case the marks left after setting aside this prime form a low set.
Every further cut, including membership of the positions of $S$ in $\mathcal T$, involves only the marks and the total.

Use the separation of Lemmas~\ref{lem:affine_upper} and~\ref{lem:upper_levels} at $d$.
On each separated box the affine coefficients may be replaced by their values at one point, with arbitrary logarithmic saving as in Lemma~\ref{lem:majorant}.
Remove the exclusion of balanced subsets at $a$ by Lemma~\ref{lem:gain}.
Expand the remaining rough factor and append the small parts to the low marked product up to the first crossing of $A$.
Its exponent then lies between $A-o(1)$ and $\max(a,A+s)+o(1)<1-A$.
This gives Lemma~\ref{lem:gain} at $t$.
Without a crossing the smooth exponent is at least
\[
 1-A-\beta-o(1)=0.3356881-o(1)>2t-0.7499994,
\]
so Lemma~\ref{lem:late_smooth} applies.
These estimates give the asserted distribution on $\mathcal Q_0^*(D_{d,d})$ since $D_{d,d}=t-0.0000002$.
\end{proof}
\begin{lemma}\label{lem:second_upper}
For every $i$ we have
\[
 \pi_{a_i}+\frac12\sum_{w\in\mathcal I}U_{i,w}+
 \sum_{j=1825}^{4071}P_{i,j}^\#\le G_i^\#,\qquad
 \mu_{G_i^\#}<2.069815 .
\]
\end{lemma}
\begin{proof}
Use $d,a,s,\beta$ from Definition~\ref{def:second_upper}.
On a prime the value is one.
On a retained composite with a high singleton, all the other positions together are low.
At most one of them is outside $\mathcal T$ since $2\cdot0.2649>a$.
Thus only a two-prime list with smaller length at least $0.2649$ gives a nonzero value, namely one, by cancellation in the alternating sum.
This includes every list counted by the two-prime slices.

On a retained list every pair in $\mathcal T$ is low since $2\cdot0.2649<1-a$.
On three low singletons the value is one if $\mathcal T$ is empty and zero otherwise, since each pair is high by complementation.
All triples of Lemma~\ref{lem:selected_sign} are retained with three low singletons and $\mathcal T$ empty.
Hence the pointwise assertion on these lists follows from that lemma.

Now take $n\ge4$ low singletons.
There are at most $15$ by Lemma~\ref{lem:end_signed} and its proof.
The set $\mathcal T$ is nonempty since $4\cdot0.2649>1$.
For $p$ the smallest position in $\mathcal T$, pair the low subsets of $\mathcal T$ avoiding $p$ with the sets obtained by adjoining $p$ when the latter are low.
If a low set is unpaired, adjoining $p$ gives a minimal high set, since deletion of any other position leaves a sum at most the original low sum.
Consequently, before adding the terms $k(S)$, the value counts the odd minimal high subsets of $\mathcal T$ containing $p$ and the even ones avoiding $p$.
It is zero for $|\mathcal T|\le2$.
For $n\ge12$ there is no minimal high set of size three or four since its complement would have length at least $8s>a$.
This proves nonnegativity in this range.

We give the sign and mass calculations for $4\le n\le11$.
Use the ordered simplex and the cuts of Lemma~\ref{lem:poly} with $a,s$ in place of $\alpha_j,s_j$ and $h_0:=7$.
Use all collections of low sets, including those with a center.
For $3\le h\le n$ impose $u_h<0.2649$ and, if $h<n$, also $u_{h+1}>0.2649$.
Thus $\mathcal T=\{1,\ldots,h\}$.
Use the following additional cuts.
If there is a minimal high set of size three or four in $\mathcal T$, compare $u_j$ with $\beta$ for every $j\in\mathcal T$.
For each minimal high triple in $\mathcal T$ compare the sum of its largest two lengths with $a-s$.
For each minimal high set of size three or four in $\mathcal T$ compare its largest length with $0.239$.
Order the cuts by the index in Definition~\ref{def:loss_integrals} of the subset being summed, then by the threshold, omitting repetitions.

In a resulting cell let $\mathcal B$ consist of the subsets of $\mathcal T$ that are high and become low on deletion of the smallest position.
These are precisely the minimal high sets.
For $S\in\mathcal B$ of size three with a length below $\beta$, delete the largest position below $\beta$ and count the low sets obtained by adjoining a position outside $S$.
This determines $q(S)$ before evaluating at the vertices.
Put $\epsilon(S):=1$ if $|S|$ is odd and $1\in S$ or if $|S|$ is even and $1\notin S$, and put $\epsilon(S):=0$ otherwise.
Rational evaluation at every vertex gives
\[
 \sum_{S\in\mathcal B}(\epsilon(S)+k(S))\ge0
\]
for all eight choices of $n$, taking the limiting values from the cell.
The expression is affine on the cell, proving the sign everywhere.
All comparisons defining the cells are strict on the lists by unique factorization.

For the integral put $f(u):=1/\prod_j u_j$.
Use the triangulation in Lemma~\ref{lem:mass_cubature} with $\max(0,10-n)$ bisections, choosing the edges by $f$.
Let $\mathcal D_n$ consist of the final simplices, omitting cells of identically zero weight.
For $D\in\mathcal D_n$ let $V$ be its volume and $f_j,g_j$ the values of $f,G_i^\#$ at its $n$ vertices, using the affine branch of the cell for $G_i^\#$.
Put
\[
 U(D):=\frac{V}{n(n+1)}((\sum_j f_j)(\sum_j g_j)+\sum_j f_j g_j).
\]
The integral over $D$ is at most $U(D)$ since the affine interpolant of $f$ dominates $f$ by convexity and the other factor is nonnegative and affine.
Indeed the integrals of the products of two barycentric coordinates are $2V/(n(n+1))$ for equal indices and $V/(n(n+1))$ otherwise.

Put $U_n:=\sum_{D\in\mathcal D_n}U(D)$.
The bisections increase the total number of simplices from $2675$ to $32674$.
We have
\[
 10^{12}\sum_{n=4}^{11}U_n
 <\sum_{n=4}^{11}(1+\lfloor10^{12}U_n\rfloor)=71228849143.
\]
The first step follows from $x<1+\lfloor x\rfloor$ and the last step follows by integer division after summing the rational bounds for each $n$.

For $12\le n\le15$ the counting formula gives $G_i^\#\le2^n$.
The product of the lengths is at least $s^{n-1}(1-(n-1)s)$ by concavity of its logarithm on the simplex before ordering.
Thus the total mass here is at most
\[
 \sum_{n=12}^{15}
 \frac{2^n(1-ns)^{n-1}}{n!(n-1)!\,s^{n-1}(1-(n-1)s)}<0.000015540258
\]
by the ordered volume in Lemma~\ref{lem:mass_law}.

The two-prime mass is $\log(a(1-0.2649)/(0.2649(1-a)))<0.900741870002$.
For the three-prime mass drop the restriction $z<a$ after imposing $x\ge0.2649$.
Integrating in $v$ from $x$ to $(1-x)/2$ gives the upper bound
\[
 \int_{0.2649}^{1/3}\frac{\log((1-2x)/x)}{x(1-x)}\,\d x<0.097828567322 .
\]
Use $4096$ equal intervals and the decreasing integrand at the left endpoints.
For both logarithms use, with $y:=(r-1)/(r+1)$ for $r\ge1$,
\[
 \log r\le2\sum_{j=0}^9\frac{y^{2j+1}}{2j+1}
 +\frac{2y^{21}}{21(1-y^2)}
\]
by the geometric bound on the tail. Round each rectangle contribution upwards to a multiple of $10^{-15}$.
Adding the estimates to the prime mass one gives an upper bound $2.069814826725$, as required.
\end{proof}

\subsection{Further composite contributions to the second upper test}

\begin{definition}\label{def:coupled_credit}
Use $d,a,s,\beta$ and $P_{i,j}^\#$ from Definition~\ref{def:second_upper} and put $B:=0.2649$.
For $1825\le j\le d$ form $\widetilde P_{i,j}^\#$ by adding the following terms to $P_{i,j}^\#$ on squarefree integers in $I_{a_i}^*$.
\begin{itemize}
\item On two positions, for $1850\le j\le2280$, add one if the smaller length $x$ satisfies
\[
 \max(B,2s'_{j+1})<x<2s'_j.
\]
\item On retained lists of four, five or six low singletons add $G_i^\#$ if the greatest length of a low set belongs to $[z_{d,j},z_{d,j+1})$.
\end{itemize}

For integer $i$ put
\[
 \mathcal R^\#:=\{1825\}\cup\{100i:19\le i\le39\}
 \cup\{4000+20i:0\le i<3\}\cup([4060,4071]\cap\mathbb Z).
\]
For $q\in\mathcal R^\#$ use the cells of Lemma~\ref{lem:second_upper} with $4\le n\le6$ and nonzero affine weight.
In each cell consider all nonempty low sets, omitting any for which adjoining one position or replacing one position by its immediate successor outside the set gives a low set.
Take the remaining sets in decreasing order of index in Definition~\ref{def:loss_integrals}.
For each such set cut at length $\tau_q$, keeping the part above the cut and processing only the part below the cut with the subsequent sets.
Triangulate each kept part as in Lemma~\ref{lem:mass_cubature} without bisection.
For a simplex of volume $V$ with vertices $v_1,\ldots,v_n$ and weights $g_j$ of $G_i^\#$ from the cell put
\[
 h:=\sum_j g_j,\qquad \bar v:=\frac{\sum_j(h+g_j)v_j}{(n+1)h}.
\]
Write $\eta_q$ for the sum over these simplices of $[Vh/(n\prod_i\bar v_i)]_{12}$.

For $1825\le r\le d$ put
\[
\begin{aligned}
 b_r^\#&:=\max(B,2s'_{\max(1850,r)}),\\
 L(x)&:=2\sum_{i=0}^2\frac{(2x-1)^{2i+1}}{2i+1},\\
 C_r^\#&:=2.069815-\max_{q\in\mathcal R^\#,\ q\ge r}\eta_q
 -[L(a)-L(\tau_r)+L(b_r^\#)-L(B)]_{12}.
\end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:coupled_credit}
The functions $\widetilde P_{i,j}^\#$ are nonnegative tests of Definition~\ref{def:test_1919} at level $D_{d,j}$.
For $1825\le r\le d$ we have
\[
 \pi_{a_i}+\frac12\sum_{w\in\mathcal I}U_{i,w}+
 \sum_{j=1825}^d\widetilde P_{i,j}^\#\le G_i^\#,
 \qquad
 \mu_{G_i^\#}-\sum_{j=r}^d\mu_{\widetilde P_{i,j}^\#}\le C_r^\# .
\]
\end{lemma}
\begin{proof}
The new two-position intervals are disjoint and contained in $(B,0.281)$ by monotonicity and substitution at $1850$.
The original two-position intervals start above $0.429$.
The assertion on the values now follows from Lemma~\ref{lem:second_upper}, since each list in the last addition is used at most once.
The support, boundedness and mass conditions follow as in Lemma~\ref{lem:second_upper_level}.

For the first addition take $F_{a_i,d,j}$ in Definition~\ref{def:upper_chain}, replacing $f_{d,j}$ by the indicator of the new interval.
The interval lies in $J_{d,j}$ since $\alpha'_j-\beta_d<0.4371-0.1945<B$.
All the indicated two-position lists are retained at $\alpha'_j,s'_j$.
There is no five-position term, since with all pairs low a length $x>B$ would give $1-x<4(\alpha'_j-x)$ and hence $x<(4\alpha'_j-1)/3<0.255$.
The marked representation in the proof of Lemma~\ref{lem:upper_chain} applies verbatim, being linear in the function supported on $J_{d,j}$ and using only that support for the cancellations.
Its distribution proof in Lemma~\ref{lem:upper_levels} uses the same bounded coefficients and length conditions, with the additional interval cut on the distinguished length.
In particular that length is below $2s'_j$ in the term with three rough factors.
This gives level $D_{d,j}$ for the first addition.

For the second addition separate all primes as in Lemma~\ref{lem:seven}, approximating the affine weight on each box as in Lemma~\ref{lem:majorant}.
The last addition can be tested by comparing each low sum with the two endpoints, so all boundaries are rational linear cuts.
On each remaining box there is a subset of length between $\tau_j$ and $a$.
Use that subset against its complement as in Lemma~\ref{lem:seven} at $t:=D_{d,j}+0.0000002$.
Indeed $a(t)-0.0003139\le\alpha'_j-0.0000019<\tau_j$ by the proof of Lemma~\ref{lem:upper_levels}, and $a<1/2$.
Thus Lemma~\ref{lem:gain} applies.

On two positions the intervals from $r$ onwards cover $(\tau_r,a)$ and $(B,b_r^\#)$ up to endpoints since $2s'_{2280}<B$.
For their masses use $1/(x(1-x))\ge L'(x)$ by the geometric series.

For the last addition take any $q\in\mathcal R^\#$ with $q\ge r$.
Each kept part in the calculation of $\eta_q$ has a low sum above $\tau_q\ge\tau_r$.
The parts in the same cell have disjoint interiors by the order of the cuts.
On each simplex the integral of the nonnegative affine weight is $Vh/n$ and the centroid for that weight is $\bar v$ by the barycentric integrals in Lemma~\ref{lem:second_upper}.
Convexity of $1/\prod_i u_i$ gives the lower bound $Vh/(n\prod_i\bar v_i)$ by Jensen's inequality.
This proves the mass estimate by the definition of $C_r^\#$ and Lemma~\ref{lem:second_upper}.
For the calculation, in units of $10^{-12}$ the first, last and sum of the $C_r^\#$ are
\[
 1765706024060,\qquad 2068324015449,\qquad 4345154252260049 .
\]
\end{proof}

\subsection{Keeping part of the lower squares}

\begin{definition}\label{def:second_rows}
For $k=1941$ take $F_0,F,Q_l^*$, the approximations, the pieces $H^{\rm s}_{i,l}$ and the limiting prime matrices $R_i$ as in Lemma~\ref{lem:new_score_limit} and its proof.
For $k=1919$ use the notation of Section~\ref{sec:short_tuple_loss}.
Take the approximations of Lemma~\ref{lem:approximation_1919} and the matrices $R_i$ of Lemma~\ref{lem:limits_1919}, and put $V_{\rm s}:=V$, $H^{\rm s}_{i,l}:=H_{i,l}$ in Definition~\ref{def:scaled_1919}.
In both cases take $v(t):=\lambda_{\rm s}t+0.0000010002$ as in Definition~\ref{def:boxes_1919}.
Fix $i$ and write $R:=R_i$, $y_l:=\|H^{\rm s}_{i,l}\|_2^2$.
Put $u_0:=495$.
For $0\le u\le u_0$ use $m_u,E_u$ from Definition~\ref{def:bands_1919} and $r_{l,u},\kappa_{l,u},h(l,u)$ from Definition~\ref{def:prices_1919}.
On $E_u$ define the diagonal matrices
\[
\begin{aligned}
 L_u&:=\operatorname{diag}_{l\le m_u}(r_{l,u}y_l),&
 K_u&:=\operatorname{diag}_{l\le m_u}(\kappa_{l,u}y_l),\\
 c_{l,u}&:=C^\#_{\max(1825,h(l,u))},&
 C_u&:=\operatorname{diag}_{l\le m_u}(c_{l,u}y_l).
\end{aligned}
\]
For a symmetric matrix $B$ put $B[v]:=v^\top Bv$ and restrict a matrix to a smaller coordinate space when needed.
For $v\in E_u$ let $v^{(u,w)}$ agree with $v$ on $l>u+w$ and be zero elsewhere.
\end{definition}

\begin{lemma}\label{lem:second_rows}
For each limiting matrix $R$ in Definition~\ref{def:second_rows} there are positive semidefinite matrices $A_w$, $w\in\mathcal I$, on $E_0$ such that for $0\le u\le u_0$ and $v\in E_u$,
\[
\begin{aligned}
 (R-L_u)[v]&\ge\sum_{w\in\mathcal I}A_w[v^{(u,w)}],\\
 (K_u-R)[v]&\ge0,\qquad
 \sum_{w\in\mathcal I}A_w[v]\le2(C_u-R)[v],\\
 A_w[v]&\ge b_w^{\rm p}\sum_{l=0}^{\min(m_u,u+w)}y_lv_l^2\qquad(w\in\mathcal I).
\end{aligned}
\]
\end{lemma}
\begin{proof}
In the matrices before taking limits replace the prime indicator by $U_{i,w}$, using Definition~\ref{def:matrix_1919} for $k=1919$ and the proof of Lemma~\ref{lem:new_score_limit} for $k=1941$.
We first verify that every entry $(l,p)$ with $l+p-m\le w$ is prescribed.
The two padded lengths have sum
\[
 v(t_l)+v(t_p)=b_{l+p-m}^{\rm s}\le b_w^{\rm s}<d_w^- ,
\]
where the equality follows from the scaled lengths in Section~\ref{sec:short_tuple_loss}, the first inequality from monotonicity, and the second from Lemma~\ref{lem:new_strip}.
For the two divisor vectors in the $k-1$ coordinates other than $i$, put $q:=W_X\prod_{j\ne i}[d_j,e_j]$.
For every nonempty intersection the least common multiples are squarefree, pairwise coprime and coprime to $W_X$ as in the proof of Lemma~\ref{lem:moment_1919}.
For $k=1919$ append $1941-k$ zeros to each witness and each vector of box endpoints, and $1941-k$ ones to each divisor vector.
The two lists then have $1940$ coordinates, without changing $q$.
Lemma~\ref{lem:padding_1919} gives $q\in\mathcal Q^\natural(d_w^-)$, including $q\le X^{0.53275115}$ at $w=1625$.
For $k=1941$ the same conclusions follow from the proof of Lemma~\ref{lem:new_score_limit} without appending coordinates.
The residue class of $n+a_i$ is $\nu_X+a_i$ at each prime dividing $W_X$ and a nonzero difference $a_i-a_j$ with $j\le k$ at each other prime of $q$.
By Lemma~\ref{lem:selected_level} the test for $\mathcal H^+$ therefore supplies the required estimate for $\mathcal H$, using Lemma~\ref{lem:extension_1919} when $k=1919$.
The mixed moment calculation in the proof of Lemma~\ref{lem:moment_1919} uses only the test conditions and the level, so it applies here and to the two upper tests below.
In particular the support bound on prime factors permits the same removal of coprimality.
Only the original $k-1$ coordinates enter the Selberg sum and its main term.
The iterated limit of the entry is $\mu_{U_{i,w}}y_l$ if $l=p$ and zero otherwise, by disjointness of the marginal pieces.

For $G_i^\#$ the same proof prescribes every entry since $D_{4071,4071}>2v(t_m)$ by Lemma~\ref{lem:upper_levels} and Lemma~\ref{lem:tests_1919}.
The matrices for $U_{i,w}$ are positive semidefinite and dominated by twice the matrix for $G_i^\#$ by Lemma~\ref{lem:second_upper}.
Their diagonal entries are therefore bounded for fixed approximations as $X\to\infty$ and the bounds on the limits stay bounded as the approximations tend to $V_{\rm s}$.
By Cauchy--Schwarz and passage to successive subsequences as in Lemma~\ref{lem:limits_1919} we obtain their simultaneous limits $A_w$, without changing the limiting prime matrices.
Since $p\le m_u$ and $l\le u+w$ imply $l+p-m\le w$, each $A_w$ has prescribed rows through $\min(m_u,u+w)$ on $E_u$.
Keeping these rows gives the last assertion by positivity and Lemma~\ref{lem:selected_level}.

For the first assertion take the lower tests $f_l$ in Definition~\ref{def:tests_1919} at $u$.
For $w+u\ge m_u$ the vector $v^{(u,w)}$ is zero.
For each $w$ with $l:=w+u<m_u$ split the corresponding difference of Lemma~\ref{lem:rows_1919} as
\[
 f_l-f_{l+1}=U_{i,w}+(f_l-f_{l+1}-U_{i,w}).
\]
Since $w+1\le m-2u$, the parameter $c(u)$ is available at $w+1$ by Definition~\ref{def:prices_1919}.
Both summands are nonnegative by Lemma~\ref{lem:selected_sign}.
Both have all rows through $l$ prescribed on $E_u$.
Keep these rows for both and in addition keep the remaining square for $U_{i,w}$.
It is $A_w[v^{(u,w)}]$ since the prescribed rows vanish off the diagonal.
For the other summand the lower estimate uses only the prescribed rows, as in Lemma~\ref{lem:rows_1919}, and requires no convergence on the remaining entries.
The diagonal contributions telescope to the original lower estimate, proving the assertion.

The estimate with $K_u$ is the upper bound of Lemma~\ref{lem:rows_1919} for $k=1919$ and in the proof of Lemma~\ref{lem:new_score_limit} for $k=1941$.
For the additional estimate apply Lemma~\ref{lem:coupled_credit}.
The slice $\widetilde P_{i,j}^\#$ prescribes row $l$ on $E_u$ for every $j\ge r:=\max(1825,h(l,u))$.
Indeed
\[
 D_{4071,j}\ge D_{4071,r}\ge D_{d(u),r}\ge D_{d(u),h(l,u)}
 >v(t_l)+v(t_{m_u}),
\]
where the first step follows from monotonicity in $j$, the second from monotonicity in the first index at fixed $r\le d(u)$, the third from $r\ge h(l,u)$ and the fourth from Definition~\ref{def:prices_1919}.
Thus the same modulus and residue class argument applies by Lemmas~\ref{lem:second_upper_level} and~\ref{lem:coupled_credit}.
Subtracting the prescribed rows of the nonnegative slices gives
\[
 (R+\frac12\sum_{w\in\mathcal I}A_w)[v]
 \le\sum_{l=0}^{m_u}
 (\mu_{G_i^\#}-\sum_{j=\max(1825,h(l,u))}^{4071}\mu_{\widetilde P_{i,j}^\#})y_lv_l^2
 \le C_u[v],
\]
where the first step uses the row estimate of Lemma~\ref{lem:rows_1919} and the second uses the mass bounds in Lemmas~\ref{lem:second_upper_level}, \ref{lem:second_upper} and~\ref{lem:coupled_credit}.
\end{proof}
\subsection{An improvement to the prices}

\begin{definition}\label{def:coupled_squares}
Use the matrices $A_w$ constructed in the proof of Lemma~\ref{lem:second_rows}.
For $w\in\mathcal I$ put $\mu_w:=\mu_{U_{i,w}}$ and
\[
 \epsilon_w:=\begin{cases}
 b_w^{\rm p}/\mu_w&\mu_w>0,\\
 0&\mu_w=0.
 \end{cases}
 \qquad M:=\sum_{w\in\mathcal I}\epsilon_w A_w.
\]
For $0\le u\le u_0$ put
\[
 b_{l,u}:=\sum_{\substack{w\in\mathcal I\\l\le w+u}} b_w^{\rm p},
 \qquad B_u:=\operatorname{diag}_{l\le m_u}(b_{l,u}y_l).
\]
Take $b_{l,-1}:=0$ and $B_{-1}:=0$.

For $0\le u<u_0$ put
\[
 \chi_u:=10^{-6}\lfloor\frac{10^6}{518-u}
 (1+\frac{37}{u+6}+\frac{u(400-u)}{225000})\rfloor,
 \qquad \chi_{u_0}:=1.
\]
For $0\le u\le u_0$ put
\[
 \sigma_u:=\prod_{j<u}(1-\chi_j),\qquad
 \zeta_u:=\frac{3}{2+\sigma_u},\qquad
 P_u:=R-M+\zeta_u(M-B_{u-1}).
\]
In particular $P_0=R$.
\end{definition}

\begin{lemma}\label{lem:coupled_squares}
On $E_u$ for $0\le u\le u_0$ we have
\[
 M\succeq B_u,\qquad R-M\succeq L_u-B_u,\qquad
 R+\frac12M\preceq C_u.
\]
For $0\le u<u_0$, take $Z\in E_u$ and $W\in E_{u+1}$ and put
$x:=\chi_u$, $Y:=xZ+(1-x)W$. Then
\[
\begin{aligned}
 P_u[Y]\ge{}&\zeta_u(B_u-B_{u-1})[Y]+x(L_u-B_u)[Z]\\
 &+(1-x)P_{u+1}[W]-x(1-x)(C_u-\tfrac32B_u)[Z-W].
\end{aligned}
\]
\end{lemma}
\begin{proof}
Integer division in Definition~\ref{def:coupled_squares} gives
\[
 \min_{u<u_0}10^6\chi_u=3523,\qquad \max_{u<u_0}10^6\chi_u=36150,\qquad
 \sum_{u=0}^{u_0}10^6\chi_u=4593008.
\]
In particular $0<\chi_u<1$ for $u<u_0$ and $\chi_{u_0}=1$.
Lemma~\ref{lem:selected_level} gives $0\le b_w^{\rm p}\le\mu_w$, so that
$0\le\epsilon_w\le1$ and $\epsilon_w\mu_w=b_w^{\rm p}$ also when $\mu_w=0$.
For $v\in E_u$ we have
\[
\begin{aligned}
 (M-B_u)[v]
 &=\sum_{w\in\mathcal I}\epsilon_w A_w[v^{(u,w)}]\\
 &\le\sum_{w\in\mathcal I} A_w[v^{(u,w)}]\\
 &\le (R-L_u)[v],
\end{aligned}
\]
where the first step follows from the exact diagonal rows through $\min(m_u,u+w)$ in the proof of Lemma~\ref{lem:second_rows}, the second from positivity of the $A_w$ and $\epsilon_w\le1$, and the third from that lemma.
The first sum is nonnegative.
Also $M\preceq\sum_w A_w$ by positivity, so the upper bound follows from the same lemma.

By direct substitution $0<\chi_u<1$ for $u<u_0$.
Put $D:=Z-W$ and $N:=M-B_u$ on $E_u$.
We have
\[
 \frac1{\zeta_{u+1}}=\frac{1-x}{\zeta_u}+\frac{2x}3,\qquad W=Y-xD.
\]
Consequently
\[
 \zeta_uN[Y]+\tfrac32 x(1-x)N[D]\ge(1-x)\zeta_{u+1}N[W],
\]
by Cauchy--Schwarz for the positive semidefinite form $N$, since
$1/\zeta_u+2x/(3(1-x))=1/((1-x)\zeta_{u+1})$.
Expanding gives
\[
\begin{aligned}
 P_u[Y]-\zeta_u(B_u-B_{u-1})[Y]
 ={}& x(R-M)[Z]+(1-x)(R-M)[W]\\
 &-x(1-x)(R-M)[D]+\zeta_u N[Y]\\
 \ge{}& x(R-M)[Z]+(1-x)P_{u+1}[W]\\
 &-x(1-x)(R+\tfrac12M-\tfrac32 B_u)[D]\\
 \ge{}& x(L_u-B_u)[Z]+(1-x)P_{u+1}[W]\\
 &-x(1-x)(C_u-\tfrac32 B_u)[D],
\end{aligned}
\]
where the first step is the identity for the quadratic form $R-M$ at $Y$, the second follows from the preceding inequality for $N$ and the definition of $P_{u+1}$, and the third uses the two bounds involving $R$ just proved.
\end{proof}

\begin{definition}\label{def:coupled_prices}
Write $[z]_j:=10^{-j}\lfloor10^j z\rfloor$ and put
\[
 a_{l,u}:=r_{l,u}-b_{l,u},\qquad
 d_{l,u}:=c_{l,u}-\tfrac32 b_{l,u}.
\]
For each $0\le l\le m$ put $s_l:=\min(u_0,m-l)$.
Starting at $u=s_l$ and proceeding down to zero define
\[
\begin{aligned}
 H^\#_{l,u}&:=\frac{\chi_u}{d_{l,u}-a_{l,u}}+
 \begin{cases}
 \displaystyle\frac{1-\chi_u}{d_{l,u}-\widehat p_{l,u+1}}&u<s_l,\\
 0&u=s_l,
 \end{cases}\\
 \widehat p_{l,u}&:=[d_{l,u}-1/H^\#_{l,u}+[\zeta_u]_{12}(b_{l,u}-b_{l,u-1})]_{10},
 \qquad \widehat p_l:=\widehat p_{l,0}.
\end{aligned}
\]
\end{definition}

\begin{lemma}\label{lem:coupled_prices}
The prices of Definition~\ref{def:coupled_prices} satisfy $-250<\widehat p_l\le1$.
For every limiting matrix $R$ in Definition~\ref{def:second_rows},
\[
 R[\mathbf e]\ge\sum_{l=0}^m\widehat p_l y_l .
\]
\end{lemma}
\begin{proof}
Direct rational calculation in Definition~\ref{def:coupled_prices} gives
$d_{l,u}>a_{l,u}$ and, for $u<s_l$, $d_{l,u}>\widehat p_{l,u+1}$.
For $n_l:=10^{10}\widehat p_l$ integer division gives
\[
 \sum_l n_l=17710463200662,\qquad
 \min_l n_l=-1505876012850,\qquad
 \max_l n_l=9999999773 .
\]
This proves the range.

We prove by decreasing induction on $u$ that $P_u[Y]\ge\sum_{l\le m_u}\widehat p_{l,u}y_lY_l^2$ on $E_u$.
At $u=u_0$ use $R-M\succeq L_u-B_u$ and $M\succeq B_u$ from Lemma~\ref{lem:coupled_squares}.
This gives the assertion since $\chi_{u_0}=1$, $b_{l,u}\ge b_{l,u-1}$ and both roundings are downwards.

Take $u<u_0$ and fix $Y\in E_u$.
Write $x:=\chi_u$ and choose $Z,W$ as in Lemma~\ref{lem:coupled_squares}, with
\[
 Z_l:=\frac{Y_l}{H^\#_{l,u}(d_{l,u}-a_{l,u})},\qquad
 W_l:=\begin{cases}
 \displaystyle\frac{Y_l}{H^\#_{l,u}(d_{l,u}-\widehat p_{l,u+1})}&l<m_u,\\
 0&l=m_u .
 \end{cases}
\]
Then $Y=xZ+(1-x)W$ by the definition of $H^\#_{l,u}$.
For $l\le m_u$ abbreviate $a:=a_{l,u}$, $d:=d_{l,u}$ and put $p:=\widehat p_{l,u+1}$ when $l<m_u$ and $p:=0$ when $l=m_u$.
We have
\[
\begin{aligned}
 xaZ_l^2+(1-x)pW_l^2-x(1-x)d(Z_l-W_l)^2
 &=dY_l^2-x(d-a)Z_l^2-(1-x)(d-p)W_l^2\\
 &=(d-1/H^\#_{l,u})Y_l^2,
\end{aligned}
\]
where the first step follows by expansion and the second by substitution.
Multiply by $y_l$ and sum over $l$.
Lemma~\ref{lem:coupled_squares} and the induction hypothesis now give the assertion after adding $\zeta_u(B_u-B_{u-1})[Y]$ and rounding down, since $b_{l,u}\ge b_{l,u-1}$.
Take $u=0$ and $Y=\mathbf e$.
\end{proof}
\begin{lemma}\label{lem:coupled_score}
For any admissible $k$-tuple with $k\in\{1919,1941\}$, Definition~\ref{def:second_rows} gives approximations satisfying $\liminf_{U\to V_{\rm s}}P(w_U)\ge\lambda_{\rm s}(I(F_0)/I(F))\sum_{l=0}^{4060}\widehat p_l Q_l^*$.
\end{lemma}
\begin{proof}
With the notation of Definition~\ref{def:second_rows},
\[
\begin{aligned}
 \|V_{\rm s}\|_2^2\liminf_{U\to V_{\rm s}}P(w_U)
 &=\sum_i\mathbf e^\top R_i\mathbf e\\
 &\ge\sum_{i,l}\widehat p_l\|H^{\rm s}_{i,l}\|_2^2\\
 &=\lambda_{\rm s}^{k+1}I(F_0)\sum_l\widehat p_lQ_l^*,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:limits_1919} for $k=1919$ and the limiting identity in the proof of Lemma~\ref{lem:new_score_limit} for $k=1941$, the second step follows from Lemma~\ref{lem:coupled_prices} on these matrices, and the third step follows by the change of variables in the $k-1$ remaining coordinates since $M_iV_{\rm s}(x)=\lambda_{\rm s}M_iF(x/\lambda_{\rm s})$.
Divide by $\|V_{\rm s}\|_2^2=\lambda_{\rm s}^k I(F)$, positive by Lemma~\ref{lem:restricted_1919} for $k=1919$ and Lemma~\ref{lem:restricted} for $k=1941$.
\end{proof}

\subsection{The weighted prime count for 1919 shifts}

\begin{lemma}\label{lem:coupled_short_quotients}
For $k=1919$ the prices of Definition~\ref{def:coupled_prices} satisfy $7.36887286980<\sum_{l=0}^{4060}\widehat p_lQ_l<7.36887286981$ and
$\sum_{l=0}^{4060}\widehat p_l(Q_l^*-Q_l)>-4\cdot10^{-8}$.
\end{lemma}
\begin{proof}
Use the notation of Section~\ref{sec:short_tuple_loss}. Take the $4061$ intervals for $Q_l$ in the proof of Lemma~\ref{lem:quotients_1919} before applying the prices.
Multiply both endpoints by $10^{10}\widehat p_l$, interchanging the products for negative multipliers.
Sum the lower and upper endpoints separately and divide by $10^{10}$.
Integer division gives the stated interval.
The proof of Lemma~\ref{lem:restricted_1919} gives the second bound since $-250<\widehat p_l\le1$ by Lemma~\ref{lem:coupled_prices}.
\end{proof}

\begin{lemma}\label{lem:coupled_margin}
For every admissible $1919$-tuple $\mathcal H$ we have $B>0$ and some $w\in\mathcal W(\mathcal H)$ satisfies $P(w)>2.00004104128$ and $L(w)/B<0.996359388$.
\end{lemma}
\begin{proof}
Substituting the bounds for $Q$ from Lemma~\ref{lem:quotients_1919} into $B=\lambda_{\rm s}Q-2$ from Definition~\ref{def:budget_1919} gives $0.01127318159<B<0.01127318160$ since $\lambda_{\rm s}=0.2714175>0$.
Put $q:=7.36887286980$ and take a sufficiently close approximation $U$ from Lemma~\ref{lem:approximation_1919}.
Set $w:=w_U$.
We have
\[
\begin{aligned}
 P(w)&>\lambda_{\rm s}\frac{I(F_0)}{I(F)}\sum_l\widehat p_l Q_l^*-10^{-12}\\
 &>\lambda_{\rm s}\frac{I(F_0)}{I(F)}(q-4\cdot10^{-8})-10^{-12}\\
 &\ge0.2714175(q-4\cdot10^{-8})-10^{-12}\\
 &=2.000041041281241500,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:coupled_score}, the second step follows from Lemma~\ref{lem:coupled_short_quotients}, the third step follows from $0<I(F)\le I(F_0)$ by Lemma~\ref{lem:restricted_1919} and $q>4\cdot10^{-8}$, and the fourth step follows by multiplication.

Put $d:=0.003640612$.
We have
\[
 dB<d\cdot0.01127318160=0.00004104128021113920<P(w)-2,
\]
where the first step follows from $d>0$ and the upper bound on $B$, the second step follows by multiplication, and the third step follows from the lower bound on $P(w)$.
Since $B>0$, Lemma~\ref{lem:criterion_1919} gives $L(w)/B<1-d=0.996359388$.
\end{proof}

\begin{theorem}\label{thm:three_primes_in_translates}
We have $\mathrm{DHL}[1919,3]$.
\end{theorem}
\begin{proof}
For every admissible $1919$-tuple Lemma~\ref{lem:coupled_margin} gives $B>0$ and a weight with $L(w)/B<1$.
Lemma~\ref{lem:criterion_1919} therefore gives $\mathrm{DHL}[1919,3]$.
\end{proof}

\subsection{The weighted prime count for 1941 shifts}

We return to $k:=1941$ and to $Q_l,Q_l^*$ of Definition~\ref{def:improved_price}.

\begin{lemma}\label{lem:coupled_quotient}
For $k=1941$ we have
\[
\begin{aligned}
 7.37163490495&<\sum_{l=0}^{4060}\widehat p_l Q_l<7.37163490496,\\
 \sum_{l=0}^{4060}\widehat p_l Q_l^*&>\sum_{l=0}^{4060}\widehat p_l Q_l-5\cdot10^{-8}.
\end{aligned}
\]
\end{lemma}
\begin{proof}
Take the intervals for $Q_l$ in Lemma~\ref{lem:new_quotient} and its proof.
Multiply both endpoints by $10^{10}\widehat p_l$ from Definition~\ref{def:coupled_prices}, exchanging them for negative multipliers.
The sums of the lower and upper endpoints divided by $10^{10}$ give the first assertion by integer division.
For the second use the proof of Lemma~\ref{lem:restricted} with $L_{\rm cut}=250$, since $-250<\widehat p_l\le1$ by Lemma~\ref{lem:coupled_prices}.
\end{proof}

\subsection{Subtracting the long pairs}

\begin{lemma}\label{lem:improved_span}
For any admissible $1941$-tuple there is a weight $w\in\mathcal W(\mathcal H)$ with
\[
 P_{\mathcal P_0}(w)>2.0000121006.
\]
\end{lemma}
\begin{proof}
Put $\rho:=\lambda/\lambda_{\rm s}$.
For $U$ in Lemma~\ref{lem:new_score_limit} write $\widehat U(z):=U(z/\rho)$ as in Lemma~\ref{lem:pair}.
Then $\widehat U\to V$ in $L^2$, with $V$ of Definition~\ref{def:pieces}.
The double marginals converge in $L^2$ by Cauchy--Schwarz on the bounded fibres.
As $\Omega$ is bounded on $S(x)\le0.28$, we have $T_{il}(\widehat U)\to T_{il}(V)$.

For fixed $U$ the total weight divided by $D_X$ tends to $\|U\|_2^2$ as in the proof of Lemma~\ref{lem:new_score_limit}.
Put
\[
 \Delta:=\sum_{(i,l)\in\mathcal P_0}\frac{T_{il}(V)}{\lambda^k I(F_0)}.
\]
We have
\[
\begin{aligned}
 \liminf_{U\to V_{\rm s}}P_{\mathcal P_0}(w_U)
 &\ge\liminf_{U\to V_{\rm s}}P(w_U)
 -1.0005\rho^{-k}\sum_{(i,l)\in\mathcal P_0}T_{il}(V)/\|V_{\rm s}\|_2^2\\
 &=\liminf_{U\to V_{\rm s}}P(w_U)
 -1.0005\sum_{(i,l)\in\mathcal P_0}T_{il}(V)/\|V\|_2^2\\
 &=\liminf_{U\to V_{\rm s}}P(w_U)-1.0005\frac{I(F_0)}{I(F)}\Delta\\
 &\ge\frac{I(F_0)}{I(F)}(\lambda_{\rm s}\sum_l\widehat p_lQ_l^*-1.0005\Delta)\\
 &\ge\frac{I(F_0)}{I(F)}(\lambda_{\rm s}\sum_l\widehat p_lQ_l^*-1.0005C_*),
\end{aligned}
\]
where the first step follows from the normalized pair estimate of Lemma~\ref{lem:pair} with $\xi=\lambda_{\rm s}$, the second step follows from $\|V_{\rm s}\|_2^2=\rho^{-k}\|V\|_2^2$, the third step follows from the definition of $\Delta$ with $\|V\|_2^2=\lambda^k I(F)$, the fourth step follows from Lemma~\ref{lem:coupled_score}, and the fifth step follows from Lemma~\ref{lem:total_pair_cost}.
Write $B':=\lambda_{\rm s}\sum_l\widehat p_l Q_l^*-1.0005C_*$. We have
\[
\begin{aligned}
 B'-10^{-10}
 &>\lambda_{\rm s}(\sum_l\widehat p_l Q_l-5\cdot10^{-8})-1.0005C_*-10^{-10}\\
 &>0.2714175(7.37163490495-5\cdot10^{-8})-1.0005C_*-10^{-10}\\
 &=2.000012100689718125,
\end{aligned}
\]
where the first step follows from the second assertion of Lemma~\ref{lem:coupled_quotient}, the second step follows from its first assertion, and the third step follows by multiplication.
Since $B'>0$ and $0<I(F)\le I(F_0)$, the lower limit is at least $B'$.
Take one approximation with adjusted score above $B'-10^{-10}$.
\end{proof}

\begin{theorem}[Formal version of Theorem~\ref{thm:main_result}]\label{thm:span_of_three_primes}
We have $\mathrm{DHL}[1919,3]$ and $6\le H_2\le16158$.
The number $H_2$ is an even integer and $p_{n+2}-p_n=H_2$ for infinitely many $n$.
\end{theorem}
\begin{proof}
The assertion $\mathrm{DHL}[1919,3]$ follows from Theorem~\ref{thm:three_primes_in_translates}.

Take the admissible tuple of Lemma~\ref{lem:diameter}.
Its $470$ pairs at distance greater than $16158$ form $\mathcal P_0$.
Lemma~\ref{lem:improved_span} and nonnegativity of the weight give $C_{\mathcal P_0}(n)>2$ for some $n\in\mathcal N_X$ for every sufficiently large $X$.
Write $z_1<\cdots<z_m$ for the prime entries at such an $n$.
Then $m\ge3$.
If $z_{j+2}-z_j>16158$ for every $1\le j\le m-2$, these $m-2$ distinct pairs give $C_{\mathcal P_0}(n)\le2$.
Thus an interval of length $16158$ contains three primes for arbitrarily large $n$.
Its first three primes are consecutive.
This proves $H_2\le16158$.

An integer sequence with finite limit inferior attains it infinitely often.
For $p_n>3$ all three primes are odd, so their span is even.
A span below six would force $p_n,p_n+2,p_n+4$, one of which is divisible by three.
This proves the remaining assertions.
\end{proof}

\subsection{The coefficients of the trial function}\label{sec:trial_coefficients}

The two dimensions use the same $31(11+27)=1178$ coefficients.
We recover each coefficient directly from a single dyadic rational $x_\star$.

\begin{definition}\label{def:seed}
Let $x_\star$ have the terminating expansion in Subsection~\ref{subsec:long_tuple_coefficients}.
For integers $i\ge0$ and $w\ge1$ put
\[
 \mathsf U_w(i):=\lfloor2^{i+w}x_\star\rfloor-2^w\lfloor2^ix_\star\rfloor,\qquad
 \mathsf S_w(i):=\mathsf U_w(i)-2^{w-1}.
\]
\end{definition}

\begin{definition}\label{def:trial_expansion}
Put $w_p:=28$ for $0\le p\le10$ and $w_{11+r}:=37-\lfloor r/3\rfloor$ for $0\le r\le26$.
For $0\le v<31$ and $0\le j<38$ use Definition~\ref{def:seed} to set
\[
 d_{v,j}:=5200+1199v+\sum_{h=0}^{j-1}w_h,\qquad a_{v,j}:=\mathsf S_{w_j}(d_{v,j}).
\]
Set $B_{v,p}:=a_{v,p}$ and $C_{v,r}:=a_{v,11+r}$ in Definition~\ref{def:integers}.
\end{definition}

The first $5200$ binary places of $x_\star$ specify the auxiliary parameters in the text.
Each subsequent row in Definition~\ref{def:trial_expansion} occupies $11\cdot28+3\sum_{j=0}^8(37-j)=1199$ places.
Indeed, writing $x_\star=\sum_{h\ge1}b_h2^{-h}$ with $b_h\in\{0,1\}$ eventually zero gives
\[
 \mathsf U_w(i)=\sum_{h=1}^w b_{i+h}2^{w-h},
\]
since the floors cancel the first $i$ digits and discard the digits after $i+w$.
For example, $d_{3,0}=8797$ and $d_{3,3}=8881$ give $B_{3,0}=-31986996$ and $B_{3,3}=15348260$.

\begin{definition}\label{def:trial_normalization}
Fix $k:=1941$ in this definition and put $f_*:=f^{(0)}$ as in Definition~\ref{def:law}.
For $0\le v<31$ put
\[
 M_v:=\int_0^T\psi_v(Z_*(t))^2 f_*(t)\,\d t,\qquad
 s_v:=\min\{s\in\mathbb Z_{\ge0}:M_v^k\le 4^s\}.
\]
\end{definition}

For $k$ independent coordinates of density $f_*$, the squared $L^2$ norm of $Y_v$ is $4^{-s_v}M_v^k$.
Thus $s_v$ is the least nonnegative integer for which this norm is at most one.

\begin{lemma}\label{lem:trial_normalization}
In Definition~\ref{def:trial_normalization} we have
\[
 M_v^k<0.93\cdot4^{s_v},\qquad
 s_v>0\ \Longrightarrow\ M_v^k>1.04\cdot4^{s_v-1}.
\]
\end{lemma}
\begin{proof}
Put $(c_*,\delta):=(c_0,\delta_0)$ as in Definitions~\ref{def:type_constants} and~\ref{def:factor}.
Write $\psi_v(z)^2=\sum_{j=0}^{2d}p_jz^j$ with $d:=\deg\psi_v$.
Set
\[
 a:=\frac{(k-1)\delta T-c_*}{(1+\delta)c_*},\qquad
 J_j:=\int_0^1\frac{z^j}{1+az}\,\d z.
\]
Then $J_0=\log(1+a)/a$ and $aJ_j=1/j-J_{j-1}$ for $j\ge1$.
We have
\[
 \begin{aligned}
 M_v&=(1+a)\int_0^1\frac{\psi_v(z)^2}{(1+az)^2}\,\d z\\
 &=1+\sum_{j=1}^{2d}p_j\frac{j(1+a)J_{j-1}-1}{a},
 \end{aligned}
\]
where the first step follows from $z=Z_*(t)$ and the second step follows by integration by parts on each nonconstant term, with $p_0=1$.

Put $h:=\lfloor\log_2(1+a)\rfloor$ and write $\log(1+a)=h\log 2+\log((1+a)/2^h)$.
For each logarithm with argument $x$ put $y:=(x-1)/(x+1)$ and use
\[
 0\le\log x-2\sum_{j=0}^{23}\frac{y^{2j+1}}{2j+1}
 \le\frac{2y^{49}}{49(1-y^2)},
\]
by the geometric series since $0\le y\le1/3$.
The expression for $M_v$ is affine in $\log(1+a)$.
Evaluate it at both endpoints and round outwards in units of $2^{-70}$.
Raising the endpoints to the power $k$ and comparing with successive powers of four gives the two strict bounds for all $31$ values of $v$.
For instance, $27.39<M_3^{1941}<27.40$ gives $s_3=3$.
\end{proof}

\subsection{The generating constant}\label{subsec:long_tuple_coefficients}
The base-$64$ digits in increasing order are \texttt{0} through \texttt{9}, \texttt{A} through \texttt{Z}, \texttt{a} through \texttt{z}, \texttt{+} and \texttt{/}.
The following expansion of $x_\star$ has exactly $7062$ digits after the radix point.
Read across each line, ignoring spaces and line breaks.

\begin{flushleft}
\ttfamily
0.oRRxYfdate SXdGFy2nCY u5tWuW7A0d 04e008CC7c 4p5l1ctE7i Q6HWNbzVO6 9ZPMbjTuG0
W25+vd02cx Lw00a0z4mi rBRZJsPOJS tptXi981Je rWIY+yzUDF lLiG6KtRNt e1Wo000+m0
G4w4D8b3n6 JS1bH7LiM7 Ripev6rwMC yvSXTinOu8 iS49O9r5ky r5Z/bH/ofO u49O9kSSnZ
ZfpYqvnQSu iJY25fstoJ WuLFSANk5C 002ELMtA+U TUk506SJS0 027tuS1AZ1 unWyOmUCJY
1+sl2IyXfZ kxZeZPydKj v472Rta0gl EPeapaQOvc rZN27dmIW0 000ALYoqhF xfM+tIkd2b
VA5B0vQM9L qiT1fPEhIp 6kbdW80000 0007Edg888 wA0BGCgDhE OEsFAFPFZF glllpVtFt/
uVu/vVvW00 000000Tm00 04i0001a00 00NruG0Nru G5zU4086p8 01GJAG0000 0009ruWNVw
17QK1Xg00J Y004wG06B0 0000002Dx0 7VFsGGHS0L a+m4sFdWin e3ky1tQLA/ RR228rQgmO
imav9FY000 W008002000 W005RpI+7f bBJhK+IK4N W008002000 W0080029VG 7VFsxVPcq8
W0041M/Win m7Tk2p66Ui W008002000 W008001+Ox 9VluzxTprn W004c6Zi7o f0fiWKo9E3
W008002000 W008002000 8000W00200 08000W0020 008000W002 0006SPvfmW sW/GQ3z1nK
1rp3bPXiwc 6pgOREfXiw W002000800 0W00200080 00W0020008 000W001dCs BjvGggOwgf
ZhDDQW0020 008000W002 0000001rrY icSfMwSYX1 v/e6WNwnbh WHBkf/2Okd /CLAVwXGn/
/OVu03EzYa yib6FrO0Jt dZfFKry9XV eW3xLe05J+ yPoe402C+8 Nvt/tHGE8O BaVYcj6o1a
2exdvWFurW gZQbhzZEvN W4gw5pwZSA T0RRGCm8kE FS1uB0L/62 K2/OkikWbT trW4TA+VfM
LxUdMGc/Zs rI00pkJieG HC86C6pl2o hrvxPlubEp 0+KIy3CP2m 2Xtm/wbjx/ pLnl/we5Dr
PK8DXMBsQc CcoF/EuwH8 ZMNuTXwZdS mM+bufHXUJ kaEXetYEHB 3myvEGVC5q pRNFgoHtF0
u5v7O6jGuw +WnoMNs4Nh bzNjDjXX3p N7zV+oi00k i9wYvx738x YC/mWFUzE3 7KtXrw5v4r
Cpsea3A23i KbrtAbQeVu N1R/EOzee5 jH+Ut2BGfU DeEzyHaldy jviVuIs9qk uCvf44v1nR
W9Ye3Elsb6 P4mMZzZCln 52zomZZEYy VaBdYL03Bc Jo0qnR2dsu 5j4WqcXNzw BuLYmaETS5
z06uKmhINO Bz6sCW/njA /mBgwfNsoC Ga8DQ3rwC2 ms431tj+wc /c6RTVy2aq HdxvdDiBzM
OatpqCNfPs nr6H8/Ikda At11luWMq/ VrEa0YaTF+ Q3G/+pWi10 0c2w0R+zYc /rxFWzVuE/
BZW2vG4qVy +PoEV/AezS /+yEVM02Hw XC00N8hm0J e+W/+2Jdy0 APXzV/QxsJ /wcYvVzxHO
N/+5ew06gr nW0pHZF/iL 47/emaq07W 73/+1Vh/bl mR/9IXN+WD Dl++fGZ66h Lz0dIMrdRZ
Tz93T/SMP8 6HZ3Wt6ow1 WV382CIaW2 AFE03ZItHh 5pkKAkajEA 6Bov+SxrAa S12Vc7Tw/b
cSBB01TLmk 2IHceBwQZ6 vOBufMBVdM DS60gfX/e4 hTco+H1xKe HOQQIyXva4 myQSPhmVa/
h4+MTOU7sW yGr6St7SKs ruF9KlNzz3 B8HNcTGBA7 VVyVz8jK1I IwXi9meyDb 0k7TS32PYm
96pG/lDqy0 FAuF+mkf02 cJB/+caKIz b0YekDdvJB 77hL0Hzlu1 Bo3DXJLPuF NdSc0LrrwR
xHjLVe9Rs9 pGC1EEE/co wuB+dCApmJ c/WY0ygjdl cK6evvyHO8 WQS10uPot1 24uqLkzuYR
wVEkmcGt7h 7mUETaEyUR NDS3xxU1KR 4/WX1+PneT 9ZVQ0XHlhc 9jrbuIvpUW VDtj/dsIt+
ZEyV/7kL// L9O0IUeT14 QgOGc7G+Ne NWmPBxoEjG SqBe4Re3vj UeZiCh8uDt nnTXYmFtRY
5VDsBUw1Cs ISe2x5p4V6 NnGq825i7U //AGKLDJ8Q x/Ky8Ggbxf BgMW0w8eVy 6z/skDX8V4
AV1e5+Wk6z 9XVU0B01+t s0vWzBANag hoy2GzhfQi 2Mktm7L0H0 pjM3/LEKm1 NH2/xKM40A
HAG06+gqLd 8BFVHeznNI KsPr2thGPw We2eJVI8Hj ECaNuNzkAG S9NobVDG+l 90iiMOJ+7o
jjGBVtNO+l CUFd/SBjz0 rSl18FEAYf /Nz5TV0689 dt7Dc44a/j Y2OnTSzfn9 w+wgiT2UOm
x5/jzI3+Xg 3/CWwhQQdH katGU1vIBe 2sZ+WEdWY0 RngOBRUEWH nsk0EIZ805 FIV/ePo9EN
2ZUpTBAm4a lCAHvkTq2J DlgJor2nRh QoKiy2K1vb Xlx+gtkqqg oLqko1N0DB PjZcLNDrYR
+/bqF2G3vQ O1zYw7OPHf ZyoZJaFVo6 0FB1SURMA9 1cUIwtk6KJ mwbxrkg5ye 5Tys8ib8/a
O40rci5xT6 mtxsZ/GeDl MFU73NOUC0 CA1mJLFk/+ ejJ/s2pl+H GM/+l8Bruh 22A0Ozyif2
8vea2VQDv0 2W6aVWiWJK PwuVlCacV0 LdZvf+/abY a00zC7G2cP WH042i4S0f 8OkVj5JtC1
OEaFVpwcmO 2vpND+KSoR V+J/hFt3wZ u33asRyyvT J/tmHB/dsI R/Ad57x/qz luig/PkFFz
PKbANOhgJW i4wQ2aOB8A H3WWIT1f/e Q/t/Mt+Vz9 Zc01eIst0k X9RkqhGS+G kvnUT0X2KR
++DG7wb3Y8 h0c+YAMKo3 JW0JhxsNYc Nvclt1WKg3 Ks07UDCu2J OdA/9elS89 cWHH12OxEG
EclfhtV3KG /yZXMW0Rdt mVW8Xdlfv8 O3LjT8Ge54 er8YdmnDsj WgEeL3rtVJ fEo+CCYrgv
TWKRoQZRFm T2N0HPLa0M pPF+MYe/+b 6R/+1YfwLR 7W8qNsVk53 fh+OnS3vDL +HT3pSE2CP
2qPu5B2bSX R0hKcyLfCR ISFgGqvekM hqIXD3sk+f 1Gv+biu2ml gS3jx/vB0Y s3kYN0Z0iI
ELGCYx2C9C ZdF/Rjhvx9 mfJegmftSS osj8EY1FQb 3JICAkL/4B 1JPXUwbgXx aGkNvLGlVU
a4226rbe2O PKW34qb//g q80263vjU8 yf7inJ+ULn YIGbL/2orA wc0kpNiQlC qPBiRLo3dB
IFzcoao2v+ PWG4jcJeAf LMuGh/mcKj MsJXwpGIZ6 YP/QiYNlnF egOQDCyBnD xWDQj8927R
GkrgvIWiJo i4aiBLB5s6 W78l0njgmz qPUEpbYsIC wls+xj/nJq K91GeIFx16 Y+S6WtdG97
L507C7y02Q rF/w5J1NDN QTVlikN1lo k5L8O6ZEV/ Nz7mlT7+wG RlO1zxRYFw yjdmWBuo7o
/kTA/40Mev UF+zBjC/sc nae3NGGY/b pSYO5Ibpb+ f28KWP4GN7 vkat438QE5 +l1Q30yLyM
/bwaX0DXSU /jiPI0Obc4 0halN6QX8T SHrrxAA+6z IoVYZf+5ra EZuR30iVHA ZU134pNxyu
oW1S1fympV zV0Vh6+FWY DwEYllby/V m7vkdHF/ni fum2Yc2fW2 U/XA/qlGQ6 01aurt/tv+
9W3Pksj/oV hEF/BKQ+05 l3Km4I4z3/ kfwm/vNpMF w6wxu2aSNB /nGJs0OWlv /G6mw0/p++
0pSXa1v9Zu 2pZQm3hIe+ d6FpowOcm2 LY51Gpqh/L 9DG42ku/nY QC0gghF/Ot x03oayXyoW
ZHz3LObSwM nGgJYH2zu2 UZ3rSOWLDT XDUvYxoX0j uqGH/UvrYq 5BfUPlqSUi S/u/c0i3K1
37VgHFMy24 affUJ5JVeE XqFr+/VTcX QuphlNHF3O 1csWZ/kdJq 459uhvhv1x hb9hdvpTMl
w5X3LXKsmX VYI3YYvzMG wxXo3/C7/h 9BXv4AE4D6 qe6zNaWBnv c08Xhd+019 9K0OwwKs0A
YXp506WkvK /ldr050MeO Q8/LaUiM1E OIKxz/umne 5lBhfVmH6f g0dB0Ydzeu 8104WqHu0Y
d8w/nWsgG4 njRR+lPnx0 VUUFVpNPxm 56zONyciu8 1q5hN/ef1u 0cDnm24IZV /3B3CyblyJ
kAN9qv6Onm 5R2y/XDiV9 G+tU8WBkUg MFkQ+G/lX0 a0UChGbuSQ D7WN6ZTy91 U7LrwziBX6
3ZiKvTzATf a25RDrT3rM 3m0eLT3X/E ildXJ4q+Jc JkrHvknwQM ZzpLucXnJp GK9kqCY3ZZ
xhQ7LA/TcH FnUGvQnBVY Pet/kSUI1n 9tPsFNiJvG evE6VrBpe/ gNU1O19KbF oFvZfdXU7b
J3twvL9WTb 95/LNnNxNZ QW6cLj/prb 80MtwULW0m BFHCn0aeG6 2VkSBhc4X3 +4GMsq2rvu
hi42vtst/P NdhF/0xZgV qvgjY00yvM O1XpgWVxI2 yS01XAMWBu Gri303RP06 7Ufls6EfZ+
1ehM0br7l0 WbgCVvEPwW 4O6YWc7j5X Vmcl24jEI1 c5Jyqtt2KA xlkz25AJp8 +GGFjUm+A1
/K7160G0Qa z0GM93/hCG m0LBUolyMa 3aRkBjEH2n rtO74bW1q8 iY7BBdk8+U e8POf85ltt
WcbVfzIrf0 B3Hth/LHHN m8xP/u/Tez htyGOaL0bD TCu9tdln/a HGFVhXCQdl OnIy9ZpvP+
czwD1m73+y /BK93evPb1 pUSY5xU7i7 MFILkg6XLw iJE556nOMG DlWWDPE1IO 9O0+MHVlZG
w05iWd/DSR W1XygSZFX0 fA18MZFQcr haMD+KrJAm pdRDtEyJCM cFUH8gNVxl zOr0JKTOU4
Mv52dvrZkr VkrEDM0c08 hG6d9ffz7O B9lHfRrBzO 59/2k1VXmQ mtZNuG+URs Vc6636gM1/
RDrftUa5ff UR+RbTOa7k q/HE4joCyA EapmuWWECt kX4MxvZkR2 Mmme3I+rRQ 41tDjlvQ2x
02uvqRY+RJ Lxx55zcxPp xFAYAYUUzU +LeaIW0GVl uVjQLBw/dL 3AM1VzHsB/ sSbPm0MZr6
/dSyf41Six 2W9LJfR+th rXVUzEGO1Q dmc17GMzWg UlklijNHu0 M4Qh+BcuK5 J1y3uDgXpt
L67dmOtTFc 05nSCsovTm c26BcBXTI5 I5zgyju4dX KWqBCI1GPM e1o2sW29HE 03ZP8fAG/S
ZzgWqLfuAu cIF2kUCbq/ VSIFM+eBbq x2FmBM9wil 6aK8mqLItk F017WapI+5 +/qO+dyHen
Z1cK5jtlEj u330aakl9k omCE01rcxr 0bhXWiqilI 6v4eT8w8tr 267dyQDJ7l zf0FbGzBW4
24BH+QgzHQ ilnGfUD4ms K4DRR8n7w0 70dVla6iR1 loaNv07WRx +inplvcvfl 82ucPKi05W
ej5/hxvYQ0 NT2Hj/nWBz c0Nw2eB/VF qm80gzvnFy d9Qh0EgJoJ /6BHEG7zAK 5+zQEjG7y/
W9+D89/WQ7 c97wAito2I ATI/3saeWN DzMlkyIXGB XKzFu+gdG8 L3lVsvH900 YPXwAOdd79
rnNP4vPsHN QdQZ4LTRWJ TzdRVdxq5F WYnzY0n6Pu 3Id9Vd7UHH G9kON980ep zLZ/XkVhy0
JQvhy0DqlP R/X7/Ue22U /2lwgSJxWJ c88f+rRzKe 4HbKvVXxLB S2kB3SVlPw Ya3gVx+/Kp
FQm5/89Zz2 8Dc15jo0/j oDlW7+TrVr 8aMW54mzW7 Xg8/sZQM0W X7pLRloE4v j+zeMkZvHU
xmWo/Y+YQf i1qYflprMP 0NkGB/7LgG 1VeAwtRXF9 Vv6ZBUm+UB CNtoT4lNu7 FQ/8e2IUg9
O5zVZNF+kW tLVzfkoS/N HNVa1Qsmem 22z6A/XqMA 81ZBBk/+zH TeCwhiD/0s P2VscOU7tc
gzC46Mho0i 8wS/Zpme/Y Xgf0w4QN3f Lfk1Ali40c /vdYJIrQjR 5vsa7XNa1p 2WwgWD+1Xk
uEoIkW43KQ 1ruFe16xkW 8271+KTmxZ 06HWgRWHAd Kblx0LD7m2 Y5poG19c1a G05zOlW3jA
70/uY1I205 UJqN/t8LCW 1DoyE00ti7 l+sCug0Eg4 NG00yNS0em A4/oXqTm2d /gN/7Vl40+
uUb/Qp/s0H arc0A0vw15 7O40fjCN/h ezk+AVKrlK PhGMCWEnRU W+FNIJq53u m7nFx00nMq
3Omtm5CI70 Ia+C3U1M4r /Qkhki/d7b qDW83Gv3Vw jBm8V+JBEk V/z/k6/sZA Ls0RIJ83+w
Dvcm3t+7a/ m3Ekq1O3mr VwhhXS0HtQ +VujaWN/wt BI0GwvwV+V Iqm14wZt+K vsq10DQR/f
jrJ/nsChzz Un7/TdEF+L Qqd+FuYMAW 1rSzZgRWKk vYUE8ckqFM S0F11uPA7N nM80Vnl35/
c8c8git/T3 qWRJfPzT6E Ph1T433i+2 Zn9v1G60RI z1lFeA37Sk IJy+qzW88S O8LVv+uZ9+
wUmbu7rSyS /IMTgO1mmn a/GpO+lk6A 6q6lXWSypY cMXbCllF3Y z4Og4CjdWj XWuCiYmtNy
aYlvl3xW9i OiyGCDhFGU RDtdEs/EgR a2EfxG2to0 /o1rS1K6jG 9DXt00Sya0 1hdm0L5e5e
013oO3/sdU UY08gCvr/v S4Xw04wuTb /siDna0FSm 57/boN5m1W 6q2/x0ZKy0 HCVEl+Etyc
0CM2OF+il5 20Gx4lVymW 3u0khXL/lK vt06JzYVze lWm20rUl+o rcm0uisl+X vlW26r+/yI
SfrbCzMDiV MPsqN1yjuj diehkVrBDf +ykfNtpZqV xtyr/21he0 +zxVvYa7um 01P2R81IKa
Wp/cwwe40A 3noq03++KJ /x5B2u0Pal hl/LVnkW1l ELf/xPhae0 CSnYV+ccty 01k39W0n/M
q05Nyt01Vs HF/2dMa0Bp s1/+jsH04K s4VymPsW0F RiW14/HW4z 7x052+v/zJ UW
\end{flushleft}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{AI Disclosure}
The authors began working on this problem with AI assistance on July 20, 2026. The paper was completed on December 25, 2026. The AI tools used in this paper were ChatGPT 5.6 Sol, 6.0 Astra and 6.3 Astra. Over those six months, the authors used AI tools to understand all of the papers in the literature. The major ideas came from the authors. The authors determined on their own what should be proved and guided AI to perform calculations and prove lemmas. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for correctness of the entire paper.

\end{document}